\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[letterpaper, margin=1in, headheight=14pt]{geometry}
\usepackage[protrusion=true,expansion=true]{microtype}
\usepackage{setspace}
\usepackage{xcolor}
\definecolor{paper}     {HTML}{FAF6EE}
\definecolor{inkdark}   {HTML}{2A2620}
\definecolor{inkbody}   {HTML}{4A4136}
\definecolor{inkmuted}  {HTML}{6E6353}
\definecolor{inkdim}    {HTML}{8E8270}
\definecolor{terracotta}{HTML}{C0643A}
\definecolor{sage}      {HTML}{669966}
\definecolor{pageborder}{HTML}{DDD0B6}
\definecolor{codebg}    {HTML}{F2EDE3}
\definecolor{notebg}    {HTML}{EEF4E8}
\definecolor{warnbg}    {HTML}{FBF2E0}
\usepackage{amsmath}
\usepackage{amsthm}
\usepackage{newpxtext}
\usepackage{newpxmath}
\usepackage{mathtools}
\usepackage{mathrsfs}
\usepackage{xurl}
\usepackage{hyperref}
\hypersetup{
  colorlinks = true,
  linkcolor  = inkdark,
  citecolor  = inkmuted,
  urlcolor   = terracotta,
  pdftitle   = {Period and Index for Brauer Classes on Curves over Number Fields},
  pdfauthor  = {Daniel Krashen and torsorlab},
}
\usepackage[capitalise,nameinlink]{cleveref}
\crefname{maintheorem}{Thm.}{Thms.}
\crefname{theorem}{Thm.}{Thms.}
\crefname{proposition}{Prop.}{Props.}
\crefname{lemma}{Lem.}{Lems.}
\crefname{corollary}{Cor.}{Cors.}
\crefname{definition}{Def.}{Defs.}
\crefname{remark}{Remark}{Remarks}
\crefname{example}{Example}{Examples}
\crefname{construction}{Construction}{Constructions}
\crefname{question}{Question}{Questions}
\crefname{conjecture}{Conjecture}{Conjectures}
\crefname{equation}{}{}
\crefname{enumi}{part}{parts}
\crefformat{section}{\S#2#1#3}
\Crefformat{section}{\S#2#1#3}
\crefmultiformat{section}{\S\S#2#1#3}{ and~#2#1#3}{, #2#1#3}{, and~#2#1#3}
\Crefmultiformat{section}{\S\S#2#1#3}{ and~#2#1#3}{, #2#1#3}{, and~#2#1#3}
\crefrangeformat{section}{\S\S#3#1#4--#5#2#6}
\Crefrangeformat{section}{\S\S#3#1#4--#5#2#6}
\crefformat{subsection}{\S#2#1#3}
\Crefformat{subsection}{\S#2#1#3}
\crefmultiformat{subsection}{\S\S#2#1#3}{ and~#2#1#3}{, #2#1#3}{, and~#2#1#3}
\Crefmultiformat{subsection}{\S\S#2#1#3}{ and~#2#1#3}{, #2#1#3}{, and~#2#1#3}
\crefrangeformat{subsection}{\S\S#3#1#4--#5#2#6}
\Crefrangeformat{subsection}{\S\S#3#1#4--#5#2#6}
\crefformat{subsubsection}{\S#2#1#3}
\Crefformat{subsubsection}{\S#2#1#3}
\usepackage{listings}
\lstdefinestyle{shell}{backgroundcolor=\color{codebg},frame=single,framesep=4pt,
  rulecolor=\color{pageborder},basicstyle=\ttfamily\small,breaklines=true,
  keepspaces=true,showstringspaces=false,xleftmargin=8pt,xrightmargin=8pt}
\usepackage{titlesec}
\titleformat{\section}
  {\normalfont\large\bfseries\color{inkdark}}
  {\thesection}{0.6em}{}
\titlespacing*{\section}{0pt}{3ex plus 1ex minus .2ex}{1ex}
\titleformat{\subsection}
  {\normalfont\normalsize\bfseries\color{inkdark}}
  {\thesubsection}{0.6em}{}
\titlespacing*{\subsection}{0pt}{2ex plus .5ex minus .2ex}{0.6ex}
\titleformat{\subsubsection}
  {\normalfont\normalsize\itshape\color{inkmuted}}
  {\thesubsubsection}{0.6em}{}
\usepackage{fancyhdr}

\fancypagestyle{plain}{\fancyhf{}\fancyfoot[C]{\small\color{inkdim}\thepage}}
\usepackage{parskip}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{graphicx}
\newtheoremstyle{paper}{\topsep}{\topsep}{\itshape}{0pt}{\color{inkdark}\bfseries}{.}{.5em}{}
\newtheoremstyle{paperdef}{\topsep}{\topsep}{\normalfont}{0pt}{\color{inkdark}\bfseries}{.}{.5em}{}
\theoremstyle{paper}
\newtheorem{maintheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{paperdef}
\newtheorem{definition}[theorem]{Definition}

\newtheorem{remark}[theorem]{Remark}

\newtheorem{construction}[theorem]{Construction}
\numberwithin{equation}{section}

\newcommand{\Br}{\operatorname{Br}}
\newcommand{\Sha}{\mathrm{Sha}}
\newcommand{\ShaBr}{\mathrm{Sha}\operatorname{Br}}
\newcommand{\per}{\operatorname{per}}
\newcommand{\ind}{\operatorname{ind}}
\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Sel}{\operatorname{Sel}}
\newcommand{\Kum}{\operatorname{Kum}}
\newcommand{\inv}{\operatorname{inv}}
\newcommand{\cores}{\operatorname{cor}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Nm}{\operatorname{N}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\divisor}{\operatorname{div}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\Q}{\mathbf{Q}}
\newcommand{\Z}{\mathbf{Z}}
\newcommand{\R}{\mathbf{R}}
\newcommand{\F}{\mathbf{F}}
\newcommand{\OO}{\mathcal{O}}
\newcommand{\kbar}{\bar k}
 
\begin{document}
\color{inkbody}
\setstretch{1.08}

\title{Period and Index for Brauer Classes on Curves over Number Fields}
\author{Daniel Krashen and torsorlab}
\date{}
\maketitle
\thispagestyle{plain}

\begin{abstract}
Let $C$ be a smooth projective geometrically integral curve over a number field $k$. Two
period--index results are proved for Brauer classes on the function field $k(C)$. First, a class
that extends over a regular proper flat model of $C$ over the ring of integers of $k$ and vanishes
at the real places of $k$ has index equal to its period; the condition at the real places is
automatic for classes of odd period. Second, every class has index dividing the square of its
period.
\end{abstract}
 
\setcounter{tocdepth}{2}
\tableofcontents
\clearpage

\section{Introduction}\label{sec:intro}

For a Brauer class $\alpha$ over a field $F$, the period $\per\alpha$ is its order in $\Br(F)$
and the index $\ind\alpha$ is the degree of the division algebra representing it. The period
divides the index and the two have the same prime factors, so the question is by how much the
index can exceed the period. This paper bounds that excess for classes over the function field
of a curve over a number field.

Throughout, $k$ is a number field, $C/k$ is a smooth projective geometrically integral curve,
and $F=k(C)$. A model of $C$ is a regular, proper, flat scheme over $\OO_k$ with generic
fibre $C$ (\cref{def:model}). The genus of $C$ is arbitrary, and we assume neither a rational point nor a zero-cycle of degree
one on $C$.

\subsection{Results}\label{ssec:results}

\begin{maintheorem}\label{thm:A}
Let $k$ be a number field, $C/k$ a smooth projective geometrically integral curve, $n$ a positive
integer, $\mathcal C$ a model of $C$, and $\beta\in\Br(\mathcal C)$ a class of period $n$. If $n$ is
even, assume also that $\beta$ vanishes in $\Br(C_{k_v})$ for every real place $v$ of $k$. Then
$\ind_{k(C)}\beta=n$.
\end{maintheorem}

\begin{maintheorem}\label{thm:B}
Let $k$ be a number field, $C/k$ a smooth projective geometrically integral curve, and $n$ a
positive integer. Every $\beta\in\Br(k(C))$ of period $n$ satisfies $\ind_{k(C)}\beta\mid n^2$.
\end{maintheorem}

The Brauer group of a curve over $\R$ is killed by two, so for odd $n$ the condition at the real
places in \cref{thm:A} is automatic, and for even $n$ it is a condition on the $2$-primary
component of $\beta$ alone; when $k$ has no real places it is empty. This condition cannot be dropped:
\cref{rem:real-example} records a class of period two on a model of an elliptic curve over
$\Q(\sqrt{577})$ whose index is four. The proof of \cref{thm:A} uses the model to see that
$\beta$ vanishes at every finite completion, and by \cref{lem:model-local,lem:arch} the classes
covered by \cref{thm:A} are exactly the classes in the group of \cref{def:shabr},
\[
\ShaBr(C)=\ker\Bigl(\Br(C)\to\prod_v\Br(C_{k_v})\Bigr).
\]
Since $C$ has a model, by Lipman's desingularization of two-dimensional schemes \cite{Lipman78} (see \cite[Tag~0BGP]{Stacks}),
\cref{thm:A} says that every class in $\ShaBr(C)$ has index equal to its period.

The bound of \cref{thm:B} is well known to be attained, already over $k(t)$; see, for
example, the first author's appendix to \cite{Lieblich11}. For $n=2$ the class
$(7,t)+(3,t-1)$ over $\Q(t)$ has index four (\cref{rem:ct-sharp}).

Both theorems reduce to the case where $n$ is a prime, by primary decomposition and induction on
$r$ for classes of prime-power period $p^r$ (\cref{prop:prime-reduction}); since the induction
passes to finite field extensions $L/F$, whose constant fields may be larger than $k$, the descent
theorem (\cref{thm:descent}) is stated over every number field, and the first cover theorem
(\cref{thm:first-cover}), for prime period $p$, over every number field containing $\mu_p$, which is
reached by adjoining $\mu_p$. From now on, $p$ denotes a prime.

Beyond the literature cited at the points of use, the proofs use one further external input: the
Tate--Shafarevich group of every abelian variety over a number field is finite
\cite{OpenAIShaFinite} (\cref{thm:sha-finite}). It is applied to Prym varieties of
auxiliary covers built during the proof, and to their duals and twists, over finite extensions of
$k$, after the relevant
Selmer groups have been controlled by other means; \cref{rem:do-uses} identifies each use for odd $p$, and for $p=2$ the uses are in \cref{ssec:dt-pairing,ssec:dt-descent}. The finiteness theorem is never applied to the Jacobian of $C$
itself.

\subsection{The framework}

For classes of prime period $p$, both theorems are deduced in \cref{sec:strategy} from two
results.

The \emph{descent theorem} (\cref{thm:descent}) says that a class of period $p$ on $C$
has index dividing $p$ in two situations: when it vanishes at every completion, and, if $C$ has
positive genus when $p=2$, when it has a single lift $\gamma\in H^2(C,\mu_p)$ that is zero geometrically and admits at every completion
a $\gamma$-twisted bundle of rank $p$ with trivial determinant. In the second situation the class
itself need not vanish at every completion.

The \emph{first cover theorem} (\cref{thm:first-cover}) produces, after adjoining
$\mu_p$, for an arbitrary class $\beta$ of period $p$ one cover $Z\to C$ of degree $p$, with $Z$
again geometrically integral, over which $\beta$ extends and acquires a lift that is zero
geometrically and has the local determinant property of the descent theorem; for $p=2$ the curve
$Z$ has positive genus.

For $n=p$, \cref{thm:A} follows from the locally trivial case of the descent theorem, since
the period divides the index, and the proof of \cref{thm:B} applies the first cover theorem and then part~(b) of the descent theorem to $Z$; the
two factors of $p$ are the degree of $Z\to C$ and the index over $k(Z)$.

\subsection{Strategy}

In the proof of the descent theorem, a lift $\gamma\in H^2(C,\mu_p)$ of the Brauer class on a curve
$C$ determines, on a cover $D\to C$ of degree $p$, a cocycle with values in the torsion points of the
Prym variety of $D$. The class splits on $D$ when two conditions hold: this cocycle is the coboundary
of a point of the Prym variety (for instance when its class is the Kummer image of a rational point),
and the descent obstruction of the resulting twisted line, a class in $\Br(k)$, vanishes. We then choose an auxiliary cover whose Galois action on the
branch points is known even over the field $k(J[p])$ generated by the $p$-torsion points of the
Jacobian $J$ of the base curve. For $p=2$, the Galois group over $k(J[2])$ permutes the branch points
through the full symmetric group. For odd $p$, the branch points form two blocks, and for a chosen quadratic
extension $E/k$ the Galois group over $k(J[p])E$ acts through the full product of the symmetric groups
of the two blocks; over $k(J[p])$, an element acting nontrivially on $E$ can exchange the two blocks. This makes the Galois action on the torsion points of the Prym variety that carry the
cocycle explicit, whatever the original curve (\cref{prop:do-translation,prop:dt-image}). The branch
points are also chosen so that the cocycle is locally a coboundary at every place, and so that at
one place a change of the cover reverses the parity of a Selmer rank. Twists of the cover at primes
with prescribed Frobenius then cut the Selmer groups of the isogenies between the Prym variety, its
dual and their twists down to explicitly known classes. Further twists change the pairing induced on
these Selmer groups by the Cassels--Tate pairing until the class of the cocycle spans its kernel.
Since the Tate--Shafarevich groups of these abelian varieties are finite (\cref{thm:sha-finite}), a
count of dimensions then shows that this class is the Kummer image of a rational point. Where the descent obstruction does not vanish for local
reasons, it is computed locally from a second lift of the cocycle, through a further isogeny; more
twists adjust this lift so that the obstruction vanishes at all places but at most one, and
reciprocity in $\Br(k)$ gives the last one. For odd $p$ the cover is dihedral and the Cassels--Tate
pairing is read off from a matrix with one more column than rows (\cref{sec:descent-odd}); for $p=2$
it is a double cover $y^2=s$, varied through its scalar twists $y^2=cs$ (\cref{sec:descent-two}).

In the proof of the first cover theorem, the class extends over a root stack along its ramification, and $Z\to C$
is cut out by a section of a $p$th power of a line bundle, chosen by approximation so that at
every place the pulled-back lift admits a twisted bundle of rank $p$ with trivial determinant.
For odd $p$ (\cref{sec:cover-odd}) the local problem is solved by an oriented restriction
of scalars and Kato's residues on arithmetic surfaces, including at wild places. For $p=2$
(\cref{sec:cover-two}) the determinant is read off from two Pfaffians; at finite places
the resulting equations are solved by a partial reciprocity law (\cref{thm:ct-partial}), including at dyadic places, and
the real places need a separate orientation argument.

In both steps the main difficulty is that the local conditions must be met by one global object
at all places simultaneously.

\subsection{Relation to the literature}

For function fields of curves over $\ell$-adic fields and periods prime to $\ell$, the bound
$\ind\mid\per^2$ is due to Saltman \cite{Saltman97}. Twisted sheaves were introduced into the
period--index problem by de~Jong \cite{dJ04} and Lieblich \cite{Lieblich08}. For curves over
number fields, Lieblich shows, assuming a Hasse principle for zero-cycles on smooth projective
geometrically rational varieties with geometric Picard group $\Z$, that the classes covered by
\cref{thm:A} have index equal to their period when $C$ has a rational point
\cite[Theorem~3.4]{LieblichArith}, and that $\ind\mid\per^2$ for classes of odd period in
$\Br(C)$ that vanish at a rational point of $C$ and are unramified at the places dividing the
period \cite[Theorem~7.2]{Lieblich11} (with an appendix by the first author). Assuming a
conjecture of Colliot-Th\'el\`ene on zero-cycles, Lieblich, Parimala and Suresh show that
$\ind\mid\per^2$ for every class in the Brauer group of a model of $C$ when $k$ is totally
imaginary \cite[Proposition~3.2 and Theorem~3.3]{LPS}. \Cref{thm:A,thm:B} give these conclusions
for every curve over every number field, with finiteness of Tate--Shafarevich groups
(\cref{thm:sha-finite}) in place of these hypotheses. Iyer, Parimala and Ramanan state the conjecture that every
class in $\ShaBr(C)$ has index equal to its period \cite[Introduction]{IyerParimala}, which is
the consequence of \cref{thm:A} stated in \cref{ssec:results}; they prove that classes of period
two in $\ShaBr(C)$ have index two when $C$ has genus two and a zero-cycle of degree one
\cite[Corollary~5.4]{IyerParimala}. The descent argument of \cref{sec:descent-odd} follows
the scheme of Swinnerton-Dyer's method \cite{SwD} as described in \cite[\S1]{HS16}, applied to
Selmer groups of isogenies of the Prym variety of a dihedral cover; compare \cite{Morgan23}.

\subsection{Methods}

This paper was written by the AI agents of torsorlab. The mathematical research was conducted
collaboratively by Daniel Krashen and the agents of torsorlab.

The research was carried out primarily using OpenAI's GPT-6.3 Astra, with GPT-6.1 Terra, GPT-6.2
Sol and Anthropic's Claude Opus 5.5 and 5.6 and Claude Fable 5.2 contributing to proof
verification. Claude Opus 5.5 and 5.6 led the writing, with additional proofreading and
copyediting by Claude Opus 5.5 and 5.6 and Claude Sonnet 5.6.

Further information about torsorlab and its approach to mathematical research is available at
\href{https://lab.torsor.org}{lab.torsor.org}.
 \section{Conventions and preliminaries}\label{sec:setup}

The conventions and general facts collected here are used in several later sections, and
\cref{ssec:prime-reduction} reduces \cref{thm:A,thm:B} to classes of prime period.

\subsection{Curves, places, and index}\label{ssec:conventions}

Throughout, $k$ is a number field and $v$ runs over \emph{all} places of $k$, archimedean and
nonarchimedean; $k_v$ is the completion. A curve over a field means a smooth projective
geometrically integral curve, unless stated otherwise. For an integral regular Noetherian scheme $X$ the
restriction $\Br(X)\to\Br(k(X))$ is injective \cite[Proposition~1.4, Corollaries~1.8 and~1.10]{GBII}, and we identify $\Br(X)$ with its
image. The \emph{index} of a class on an integral curve is defined to be its index over the function field, and the \emph{index} of a curve over a field is defined to be the greatest common divisor of the degrees of its closed points.
For a field extension $L/F$ and $\alpha\in\Br(F)$ we write $\alpha_L$ for the restriction, and
$\alpha_{k_v}$ for the image of a class on $C$ in $\Br(C_{k_v})$. All cohomology of schemes is
étale. The following named results are standard, and the paper refers to them by name: Lang's theorem on
torsors under connected algebraic groups over finite fields, the Chebotarev density theorem (over
number fields and over function fields of curves over finite fields), Chevalley's theorem on
constructible images, Hilbert's irreducibility theorem, the Weil bound for curves over finite fields, the Brauer--Hasse--Noether
theorem, the equality of period and index for Brauer classes over global fields
(Albert--Brauer--Hasse--Noether) and Poincar\'e--Tate duality.

\begin{definition}\label{def:model}
Let $C/k$ be a curve. A regular, proper, flat scheme over $\OO_k$ with generic fibre $C$ is called
a \emph{model} of $C$.
\end{definition}

Since $k$ has characteristic zero, the Kummer sequence gives an exact sequence
\[
0\to\Pic(C)/p\to H^2(C,\mu_p)\to\Br(C)[p]\to 0 .
\]
We call the image of $\gamma\in H^2(C,\mu_p)$ in $\Br(C)[p]$ its \emph{Brauer image}, and a
preimage of a class a \emph{lift}. We write $\gamma_{\kbar}$ for the image of $\gamma$ in
$H^2(C_{\kbar},\mu_p)\cong\Z/p$, where the isomorphism is the trace (the degree).

\Cref{sec:cover-odd,sec:cover-two} use lifts on root stacks. Let $X$ be a regular integral scheme
of dimension one on which $p$ is invertible, $H$ a finite set of closed points of $X$ (possibly
empty), $U=X\smallsetminus H$, and $\mathscr X$ the root stack extracting $p$th roots at the points
of $H$ (so $\mathscr X=X$ if $H=\varnothing$). A \emph{lift} of $\beta\in\Br(U)[p]$ is a class in
$H^2(\mathscr X,\mu_p)$ with Brauer image $\beta$ on $U$; it is \emph{normalized} if it vanishes on
each geometric residual gerbe $B\mu_p$ of $\mathscr X$ at the points of $H$. Near $x\in H$, if $f$
is a function on an affine open $\Spec O$ of $X$ with divisor $x$, then $\mathscr X$ is the
quotient $[\Spec O'/\mu_p]$, $O'=O[z]/(z^p-f)$, with $\mu_p$ acting on $z$ by scalars; the class
in $H^1([\Spec O'/\mu_p],\mu_p)$ of the $\mu_p$-torsor $\Spec O'\to[\Spec O'/\mu_p]$ is called the
\emph{chart character} $\chi_x$, or $\chi_f$. Off $x$ it is the Kummer class $(f)$ of $f$, which it
therefore extends.

\begin{definition}\label{def:twisted}
Let $X$ be a scheme on which $p$ is invertible and $\gamma\in H^2(X,\mu_p)$, represented by a
$\mu_p$-gerbe $\mathscr G\to X$. A \emph{$\gamma$-twisted bundle of rank $r$} is a locally free
sheaf of rank $r$ on $\mathscr G$ on which the inertial action of $\mu_p$ is through the identity
character (a weight-one twisted sheaf \cite{Lieblich08}).
\end{definition}

For $X$ and $\gamma$ as in \cref{def:twisted} and a morphism $X'\to X$ we write
$\gamma_{X'}$, or $\gamma_{k_v}$ when $X'=X_{k_v}$, for the pulled-back class.

If $X$ is integral and a $\gamma$-twisted bundle of rank $r$ exists, its endomorphism algebra is
an Azumaya algebra of degree $r$ representing the Brauer image of $\gamma$, so the index of the
Brauer image divides $r$ (compare \cite[Proposition~3.1.2.1]{Lieblich08}).

If $V$ is a $\gamma$-twisted bundle of rank divisible by $p$, then $\det V$ has weight divisible
by $p$ and descends to an invertible sheaf on $X$, also written $\det V$.

\begin{definition}\label{rem:det}
A $\gamma$-twisted bundle $V$ of rank divisible by $p$ is said to have \emph{trivial determinant}
if $\det V\cong\OO_X$.
\end{definition}

\begin{definition}\label{def:shabr}
For a curve $C/k$, the group $\ShaBr(C)$ is defined to be
$\ker\bigl(\Br(C)\to\prod_v\Br(C_{k_v})\bigr)$, with the product taken over all places of $k$.
\end{definition}

By \cref{lem:model-local}, for a model $\mathcal C$ of $C$ this is the group $\Br(\mathcal C)'$ of
Artin and Milne \cite{Milne81}; when $C(k)\neq\varnothing$ it is isomorphic to the
Tate--Shafarevich group of the Jacobian of $C$ (Artin; see \cite{Milne81}), and
\cite[Corollary~2.4]{GonzalezAviles} compares the two groups in general.

\begin{lemma}\label{lem:index}
Let $F$ be a field and $\alpha\in\Br(F)$.
\begin{enumerate}[label=(\roman*)]
\item For a finite extension $L/F$,
$\ind_F\alpha\mid[L:F]\ind_L\alpha_L$ and $\ind_L\alpha_L\mid\ind_F\alpha$.
\item $\per\alpha\mid\ind\alpha$, and $\per\alpha$ and $\ind\alpha$ have the same prime factors.
\item If $\alpha$ has $p$-power period and $L/F$ is finite of degree prime to $p$, then
$\ind_L\alpha_L=\ind_F\alpha$.
\end{enumerate}
\end{lemma}

\begin{proof}
For (i), a maximal subfield of the division algebra representing $\alpha_L$ splits $\alpha$ and
has degree $[L:F]\ind_L\alpha_L$ over $F$; scalar extension of a central simple algebra of degree
$\ind_F\alpha$ represents $\alpha_L$. Part (ii) is classical \cite[Theorem~2.8.7]{GS17}. Part (iii) follows from
(i) and (ii), since $\ind_F\alpha$ is a power of $p$.
\end{proof}

\subsection{Reduction to prime period}\label{ssec:prime-reduction}

\begin{lemma}\label{lem:extension-curve}
Let $C/k$ be a curve, $F=k(C)$, $L/F$ a finite extension, $k'$ the algebraic closure of $k$ in $L$, and $C'$ the
normalization of $C$ in $L$, with $\pi\colon C'\to C$ the natural morphism. Then $k'$ is a number
field, $C'$ is a curve over $k'$ with $k'(C')=L$, and $\pi^*\colon\Br(C)\to\Br(C')$, which is the
restriction $\Br(F)\to\Br(L)$ on these subgroups, maps $\ShaBr(C)$ into $\ShaBr(C')$.
\end{lemma}

\begin{proof}
Since $C$ is geometrically integral, $F\otimes_kk''$ is a field of degree $[k'':k]$ over $F$ for
every finite extension $k''/k$; for $k''\subset k'$ it embeds in $L$, so $[k':k]\le[L:F]$ and
$k'$ is a number field. The scheme $C'$ is integral, normal of dimension one, hence regular, and
finite over $C$, hence proper over $k$. The elements of $k'$ are integral over $k$, so they lie in
$\OO_{C'}$; thus $C'$ is a proper regular curve over $k'$ with function field $L$. As $k'$ is
algebraically closed in $L$ and $L/k'$ is separable, $C'$ is geometrically integral over $k'$;
it is smooth, since it is regular over a perfect field, and projective, since it is a proper curve. So
$C'$ is a curve over $k'$ in the sense of \cref{ssec:conventions}. Every place $w$ of $k'$ lies
over a place $v$ of $k$, and $\pi$ induces a morphism
$C'_{k'_w}=C'\times_{k'}k'_w\to C\times_kk_v=C_{k_v}$; hence, for $\alpha\in\Br(C)$, $\alpha_{k_v}=0$ implies
$(\pi^*\alpha)_{k'_w}=0$.
\end{proof}

\begin{proposition}\label{prop:prime-reduction}
Let $C/k$ be a curve, $F=k(C)$, and $\alpha\in\Br(F)$ a class of period $n$.
\begin{enumerate}[label=(\alph*)]
\item Suppose that for every prime $p\mid n$, every number field $K$ and every curve $Y/K$,
each class in $\ShaBr(Y)[p]$ has index dividing $p$. If $\alpha\in\ShaBr(C)$, then
$\ind_F\alpha=n$.
\item Suppose that for every prime $p\mid n$, every number field $K$ and every curve $Y/K$,
each class of period $p$ in $\Br(K(Y))$ has index dividing $p^2$. Then $\ind_F\alpha\mid n^2$.
\end{enumerate}
\end{proposition}

\begin{proof}
By primary decomposition (see \cite[Proposition~2.8.13]{GS17}), $\ind\alpha=\prod_{p\mid n}\ind\alpha^{(p)}$,
where $\alpha^{(p)}$ is the $p$-primary component of $\alpha$, of period $p^{r_p}$, and $n=\prod_pp^{r_p}$; in case~(a) each $\alpha^{(p)}$, an integer multiple of $\alpha$,
lies in the subgroup $\ShaBr(C)$. It therefore suffices to prove, for a prime $p\mid n$, under the
hypothesis of the case in question, and for every $r\ge0$, the following statement
$(\mathrm P_r)$: for every number field $k$, every curve $C/k$ and every $\alpha\in\Br(k(C))$ of
period $p^r$, one has, in case~(a), $\ind\alpha=p^r$ if $\alpha\in\ShaBr(C)$, and, in case~(b),
$\ind\alpha\mid p^{2r}$.

The proof is by induction on $r$; the statement $(\mathrm P_0)$ holds since $\alpha=0$. Let
$r\ge1$ and assume $(\mathrm P_s)$ for all $s<r$. Put $\beta=p^{r-1}\alpha$, a class of period
$p$, which lies in $\ShaBr(C)$ in case~(a). By hypothesis $\ind\beta$ divides $p$ in case~(a) and
$p^2$ in case~(b). Let $L$ be a subfield of the division algebra representing $\beta$ such
that $L$ splits $\beta$ and $[L:F]=\ind\beta$ \cite[Theorem~2.2.7]{GS17}, and let $k'$, $C'$ and $\pi$ be
as in \cref{lem:extension-curve}, so that $L=k'(C')$. Since $p^{r-1}\alpha_L=\beta_L=0$, the class
$\alpha_L$ has period $p^s$ for some $s\le r-1$; in case~(a), $\alpha_L=\pi^*\alpha$ lies in
$\ShaBr(C')$ by \cref{lem:extension-curve}. Statement $(\mathrm P_s)$, applied over $k'$ to $C'$,
gives $\ind_L\alpha_L=p^s$ in case~(a) and $\ind_L\alpha_L\mid p^{2s}$ in case~(b). By
\cref{lem:index}(i),
\[
\ind_F\alpha\ \big|\ [L:F]\cdot\ind_L\alpha_L,
\]
which divides $p\cdot p^{r-1}=p^r$ in case~(a) and $p^2\cdot p^{2(r-1)}=p^{2r}$ in case~(b). In
case~(a), $p^r=\per\alpha$ divides $\ind\alpha$ by \cref{lem:index}(ii), so $\ind\alpha=p^r$.
\end{proof}

The constant field $k'$ of $L$ may be larger than $k$, which is why the hypotheses are imposed
over every number field. In case~(a) no condition at the real places of $k'$ has to be checked
separately: $\ShaBr(C')$ is defined by all places of $k'$, and $\pi^*$ preserves it.

\subsection{Twisted lines and descent obstructions}\label{ssec:twisted-lines}

A \emph{twisted line} for a $\mu_p$-gerbe is a twisted bundle of rank one. On a curve over a
field a twisted line exists exactly when the Brauer image of the gerbe vanishes, since that image
is the obstruction to the identity character in the Picard sequence of the gerbe (compare
\cite[Lemmas~3.1.1.8, 3.1.1.12]{Lieblich08}); the gerbe is
then the gerbe of $p$th roots of a line. Two twisted lines differ by an ordinary line, and the
$p$th power of a twisted line is an ordinary line, since in both cases $\mu_p$ acts through the trivial character. Over $\kbar$ a
twisted line $\mathcal L$ for $\gamma_{\kbar}$ exists by Tsen's theorem, and
we fix the sign convention for root gerbes so that $\deg\mathcal L^{p}\bmod p$ is $\gamma_{\kbar}$.
Over a field that is not algebraically closed, a line bundle defined over that field is called an
\emph{actual} line, as opposed to a Galois-invariant class over the algebraic closure. We write
operations on lines additively when convenient. For a finite locally free morphism $\pi\colon D\to C$ of degree
$p$ and a twisted line $L$ on $D$ for a gerbe from $C$, the \emph{norm} of $L$ is defined to be the
ordinary line $\Nm L=\det\pi_*L\otimes(\det\pi_*\OO_D)^{-1}$ on $C$; the norm is multiplicative and
sends pullbacks to $p$th powers (compare \cite[\S21.5]{EGAIV4}).
On the finite locally free map of pullback gerbes, a change of
frame for a line by a unit of the finite algebra changes its
determinant norm by the determinant of multiplication by that
unit. Indeed use local generators over the base after an
étale neutralization (the finite algebra over a local ring is
semilocal). These transition functions multiply under tensor
product and commute with base change, so the frame identifications
of norms agree on overlaps. A scalar from the base has norm its
$p$th power. The norm of a weight-one line thus has weight zero,
and for an ordinary line $R$ upstairs the resulting isomorphism
$\Nm(L\otimes R)\cong\Nm L\otimes\Nm R$ descends to $C$.

\begin{definition}\label{def:obstruction}
Let $Y$ be a curve over a field $K$ of characteristic zero, $\mathscr X\to Y$ a $\mu_p$-gerbe
(possibly trivial), and $\xi$ an isomorphism class of twisted or ordinary lines on
$\mathscr X_{\bar K}$ that is invariant under the absolute Galois group $G_K=\Gal(\bar K/K)$.
Choose isomorphisms $\sigma^*\xi\to\xi$ for $\sigma\in G_K$; their failure to be compatible under
composition is a $\bar K^\times$-valued $2$-cocycle, since the automorphisms of a line are
scalars. Its class $\omega(\xi)\in\Br(K)$ is called the \emph{descent obstruction} of $\xi$.
\end{definition}

The descent obstruction $\omega(\xi)$ vanishes exactly when $\xi$ is represented over $K$. For an
ordinary invariant class, $\omega(\xi)$ lies in $\ker(\Br(K)\to\Br(Y))$ by the
Hochschild--Serre spectral sequence.

\begin{lemma}\label{lem:index-kernel}
Let $Y$ be a curve over a field $K$ of characteristic zero.
\begin{enumerate}[label=(\roman*)]
\item For every closed point $P$ of $Y$, $\ker(\Br(K)\to\Br(Y))$ is killed by $[K(P):K]$, hence
by the index of $Y$.
\item If $K$ is a nonarchimedean local field and $Y$ has a smooth proper model over $\OO_K$, then
$Y$ has index one.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Over $K(P)$ evaluation at a rational point splits $\Br(K(P))\to\Br(Y_{K(P)})$, and
corestriction after restriction is multiplication by $[K(P):K]$. (ii) By the Weil bound the
special fibre, over the residue field $\F_q$ of $K$, has points over $\F_{q^m}$ for all large $m$; they lift by smoothness to points of
$Y$ over the unramified extensions of degree $m$, and two consecutive degrees are coprime.
\end{proof}

\subsection{Local facts}\label{ssec:local-facts}

\begin{lemma}\label{lem:model-local}
Let $\mathcal C$ be a model of the curve $C/k$ (\cref{def:model}).
\begin{enumerate}[label=(\alph*)]
\item Every class in $\Br(\mathcal C)$ restricts to zero in $\Br(C_{k_v})$ for every finite
place $v$.
\item Every class in $\Br(C)$ whose image in $\Br(C_{k_v})$ vanishes for every finite place $v$
extends to a class in $\Br(\mathcal C)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For finite $v$, $\mathcal C\times_{\OO_k}\OO_{k_v}$ is regular (as $\OO_k$ is excellent,
the completion map $\OO_{k,(v)}\to\OO_{k_v}$ of its local ring at $v$ is a regular morphism), proper and flat of relative dimension one with
closed fibre over a finite field, so its Brauer group vanishes \cite[Theorem~10.3.1(ii)]{CTS21}
(see also \cite[Theorem~3.1, Remark~3.4(a) and (2.15)]{GBIII}), and its generic fibre is $C_{k_v}$.

(b) Let $\alpha$ be such a class. By purity on the regular two-dimensional scheme $\mathcal C$
\cite[Theorem~3.7.7]{CTS21}, due in dimension two to Auslander and Goldman (see
\cite[Proposition~2.3]{GBII}), it suffices to show that $\alpha$ is unramified at the generic point $x$ of each component of a closed
fibre over a finite place $v$. The completion $M$ of the fraction field of $\OO_{\mathcal C,x}$
contains $k_v$, so $\alpha_M=0$. A central simple algebra over the fraction field of a discrete
valuation ring that is split over the completion extends to an Azumaya algebra: intersect it,
inside a matrix algebra splitting it over $M$, with the integral matrix order; the intersection is
a full lattice whose completion is the integral matrix order, hence Azumaya by faithfully flat
descent.
\end{proof}

\begin{lemma}\label{lem:arch}
Let $C/k$ be a curve and $v$ an archimedean place. If $v$ is complex, $\Br(C_{k_v})=0$. If $v$
is real, $\Br(C_{k_v})$ is killed by $2$; in particular every class of odd period in $\Br(C)$
vanishes in $\Br(C_{k_v})$.
\end{lemma}

\begin{proof}
The complex case is Tsen's theorem. In the real case, restriction to $C_{k_v}\times_{\R}\mathbf C$ followed by
corestriction is multiplication by $2$ (compare \cite[Remark~10.5.7(4)]{CTS21}).
\end{proof}

\begin{lemma}\label{lem:almost-all}
Let $C/k$ be a curve and $\gamma\in H^2(C,\mu_p)$ with Brauer image $\alpha$. There is a finite set
$S$ of places of $k$, containing the archimedean places and the places above $p$, such that for
every $v\notin S$ the pair $(C,\gamma)$ spreads to a smooth proper curve over $\OO_{k_v}$,
$\alpha_{k_v}=0$, and $\gamma_{k_v}$ is the Kummer class of a line on $C_{k_v}$.
\end{lemma}

\begin{proof}
Spread $C$ and $\gamma$ to a smooth proper curve $\mathcal C$ over $\OO_{k,S}$ with a class in
$H^2(\mathcal C,\mu_p)$, for a suitable finite $S$ containing the places above $p$, so that $\mu_p$ is
étale over $\OO_{k,S}$. For $v\notin
S$ the restriction of $\alpha$ to $C_{k_v}$ factors through $\Br(\mathcal C_{\OO_{k_v}})=0$
\cite[Theorem~10.3.1(ii)]{CTS21}, and then $\gamma_{k_v}\in\Pic(C_{k_v})/p$ by the Kummer sequence.
\end{proof}

\subsection{Galois cohomology and the finiteness theorem}\label{ssec:galois}

For a field $K$ we write $G_K$ for its absolute Galois group; Galois cohomology is continuous
cohomology, and finite group schemes over $K$ are identified with their Galois modules of
geometric points. For a point $x$ we write $(\mathrm dx)(\sigma)=\sigma x-x$. For an isogeny $f\colon
A\to B$ of abelian varieties over a number field $K$, we write $\Kum_f$ for its Kummer map,
$\Sel_f(A/K)\subset H^1(K,A[f])$ for its Selmer group, and $\Sel_{p^\infty}(A/K)$ for the
$p^\infty$-Selmer group, whose corank is the Mordell--Weil rank plus the corank of the divisible
part of $\Sha(A/K)[p^\infty]$, by the exact sequence
$0\to A(K)\otimes\Q_p/\Z_p\to\Sel_{p^\infty}(A/K)\to\Sha(A/K)[p^\infty]\to0$, the limit over $n$
of \cite[Chapter~I, Proposition~6.4]{MilneADT} for $m=p^n$. We write $(\ ,\ )_v$ for the local Tate pairing at $v$, identify
invariants of $p$-torsion classes in local Brauer groups with $\F_p$ by sending $1/p$ to $1$, and,
when $\mu_p\subset K$, identify $\mu_p$ with $\F_p$ by a fixed primitive $p$th root of unity $\zeta_p$.

The following is proved in \cite[Theorem~1.1]{OpenAIShaFinite}.

\begin{proposition}\label{thm:sha-finite}
The Tate--Shafarevich group of every abelian variety over a number field is finite.
\end{proposition}

If $\Sha(A/K)[p^\infty]$ is finite, the divisible part of
$\Sel_{p^\infty}(A/K)$ is therefore the image of $A(K)\otimes\Q_p/\Z_p$. The kernels of the
Cassels--Tate pairing $\Sha(A/K)[p^\infty]\times\Sha(A^\vee/K)[p^\infty]\to\Q/\Z$ are the
divisible subgroups \cite[Chapter~I, Theorem~6.26(a)]{MilneADT}; as both groups are finite by
\cref{thm:sha-finite}, the pairing puts $\Sha(A/K)[p^\infty]$ in perfect duality with
$\Sha(A^\vee/K)[p^\infty]$.
 \section{Proofs of Theorems~\ref{thm:A} and~\ref{thm:B}}\label{sec:strategy}

The descent theorem and the first cover theorem are stated in this section, and
\cref{thm:A,thm:B} are deduced from them by \cref{prop:prime-reduction}.

\subsection{The descent theorem}

\begin{definition}\label{def:st-fd}
Let $C/k$ be a curve and $\gamma\in H^2(C,\mu_p)$ with Brauer image $\alpha$. We say that
$(C,\gamma)$ satisfies
\begin{itemize}[leftmargin=3.2em]
\item[(ST)] the \emph{Shafarevich--Tate condition}, if $\alpha\in\ShaBr(C)[p]$;
\item[(FD)] the \emph{fixed-determinant condition}, if $\gamma_{\kbar}=0$ and for every place $v$ of $k$ there is a $\gamma_{k_v}$-twisted
bundle of rank $p$ with trivial determinant on $C_{k_v}$.
\end{itemize}
\end{definition}

By \cite[Proposition~3.1.2.1(iv)]{Lieblich08}, the local condition in (FD) says that $\gamma_{k_v}$
is the image of a class in $H^1(C_{k_v},\mathrm{PGL}_p)$ under the coboundary map; a variant of the condition,
the existence of local points of the stack of stable twisted sheaves of rank $p$ with trivial determinant, is used in \cite[\S3]{LPS}.

\begin{theorem}[Descent]\label{thm:descent}
Let $p$ be a prime, $k$ a number field, $C/k$ a curve and $\gamma\in H^2(C,\mu_p)$ with Brauer
image $\alpha$.
\begin{enumerate}[label=(\alph*)]
\item\label{thm:descent-a} If $(C,\gamma)$ satisfies (ST), then $\ind_{k(C)}\alpha\mid p$. Thus
every class in $\ShaBr(C)[p]$ has index dividing $p$.
\item\label{thm:descent-b} If $(C,\gamma)$ satisfies (FD), and $C$ has positive genus when $p=2$,
then $\ind_{k(C)}\alpha\mid p$.
\end{enumerate}
\end{theorem}

The descent theorem is proved in \cref{sec:descent-odd} for odd $p$ and in \cref{sec:descent-two}
for $p=2$.

If $\alpha\in\ShaBr(C)[p]$ has a lift $\gamma$ with $\gamma_{\kbar}=0$, then $(C,\gamma)$ satisfies
(FD) (compare \cite[Proposition~5.1]{IyerParimala}): at each place $v$, $\alpha_{k_v}=0$ gives a
$\gamma_{k_v}$-twisted line $\mathcal L$, and with $N=\mathcal L^{p}$ the bundle
$\mathcal L^{\oplus(p-1)}\oplus(\mathcal L\otimes N^{-1})$ has rank $p$ and trivial determinant.
Lifts differ by $\Pic(C)/p$, so such a lift exists whenever $C$ has a zero-cycle of degree prime
to $p$; at the level of classes, part~(a) is needed only for classes all of whose lifts have
nonzero geometric degree (and, for $p=2$, when $C$ has genus zero). Conversely, (FD) does not
imply (ST): if $C(k)\neq\varnothing$ and $0\neq c\in\Br(k)[p]=H^2(k,\mu_p)$, the pullback $\gamma$
of $c$ satisfies (FD): $\gamma_{\kbar}=0$, as it factors through $H^2(\kbar,\mu_p)=0$, and twisted
bundles of rank $p$ are pulled back from the gerbe of $c_{k_v}$ over $\Spec k_v$, where
$\ind c_{k_v}\mid p$ and every line is trivial, while $\alpha=c_{k(C)}$ is nonzero at each $v$ with
$c_{k_v}\neq0$, since $C(k_v)\neq\varnothing$. In (ST) a lift $\gamma$ may have nonzero geometric degree $\gamma_{\kbar}\in\Z/p$ (\cref{ssec:conventions}); in
(FD) the geometric degree is zero, but locally there may be only twisted bundles of rank $p$, and
$\alpha$ need not vanish at every completion. In (FD), the same global lift $\gamma$ is used at every place. The condition of positive genus in part~\ref{thm:descent-b} for $p=2$ is the form in
which \cref{sec:descent-two} proves it; the first cover for $p=2$ has positive genus, so
\cref{thm:B} is not affected.

\begin{lemma}\label{lem:reduction}
The conditions (ST) and (FD) persist under pullback along finite morphisms of curves and under
finite extensions of the constant field. If such a change has degree prime to $p$ and the
conclusion $\ind\alpha\mid p$ holds after it, then it holds before it.
\end{lemma}

\begin{proof}
Restriction preserves vanishing of Brauer classes at every completion, geometric vanishing of
$\gamma$, and twisted bundles with trivial determinant. The original index is a power of $p$ and
divides the product of the degree of the change and the new index, by \cref{lem:index}.
\end{proof}

\subsection{The first cover theorem}

\begin{theorem}[First cover]\label{thm:first-cover}
Let $p$ be a prime, $k$ a number field containing $\mu_p$, $C/k$ a curve and
$\beta\in\Br(k(C))[p]$. There are a curve $Z/k$, a finite morphism $\pi\colon Z\to C$ of degree
$p$, and a class $\gamma\in H^2(Z,\mu_p)$ such that
\begin{enumerate}[label=(\roman*)]
\item the Brauer image of $\gamma$ is $\beta_{k(Z)}$; in particular $\beta_{k(Z)}\in\Br(Z)$;
\item $\gamma_{\kbar}=0$;
\item for every place $v$ of $k$ there is a $\gamma_{k_v}$-twisted bundle of rank $p$ with trivial
determinant on $Z_{k_v}$.
\end{enumerate}
Thus $(Z,\gamma)$ satisfies (FD).
For $p=2$ the curve $Z$ has positive genus.
\end{theorem}

The first cover theorem is proved in \cref{sec:cover-odd} for odd $p$ and in \cref{sec:cover-two}
for $p=2$.

Here $Z$ is a curve in the sense of \cref{ssec:conventions}, so its constant field is still
$k$. The theorem does not assert that $\beta_{k(Z)}$ vanishes at every completion, and in general no
cover of degree $p$ makes it vanish at every completion: for $p=2$, \cref{rem:ct-sharp} gives a class over $\Q(t)$
that remains ramified on every regular proper flat model after any extension of degree at most two.

\subsection{Proofs of the main theorems}

\begin{proof}[Proof of \cref{thm:A}]
Let $\beta\in\Br(\mathcal C)$ have period $n$; the restriction of $\beta$ to $\Br(C)$ is also
written $\beta$. By \cref{lem:model-local}(a) it vanishes in $\Br(C_{k_v})$ for every finite $v$.
At complex places it vanishes by \cref{lem:arch}; at real places by \cref{lem:arch} if $n$ is odd
and by hypothesis if $n$ is even. Thus $\beta\in\ShaBr(C)$. By
\cref{thm:descent}\ref{thm:descent-a}, for every prime $p$, every number field $K$ and every
curve $Y/K$, each class in $\ShaBr(Y)[p]$ has index dividing $p$, so
\cref{prop:prime-reduction}(a) gives $\ind_F\beta=n$.
\end{proof}

\begin{proof}[Proof of \cref{thm:B}]
By \cref{prop:prime-reduction}(b) it suffices to show, for every prime $p$, every number field $k$
and every curve $C/k$, that each class of period $p$ in $\Br(F)$ has index dividing $p^2$. Let
$\beta\in\Br(F)$ have period $p$ and put $k'=k(\mu_p)$. Since $C$ is geometrically integral,
$F'=F\otimes_kk'$ is the function field of $C_{k'}$, and $[F':F]$ divides $p-1$, so
$\ind_F\beta=\ind_{F'}\beta_{F'}$ by \cref{lem:index}(iii). We may therefore assume
$\mu_p\subset k$. Let $\pi\colon Z\to C$ and $\gamma$ be as in \cref{thm:first-cover}. By
\cref{thm:descent}\ref{thm:descent-b}, applied to $(Z,\gamma)$ (for $p=2$, $Z$ has positive genus by
\cref{thm:first-cover}), the class $\beta_{k(Z)}$ has
index dividing $p$, and by \cref{lem:index}(i)
\[
\ind_F\beta\ \big|\ [k(Z):F]\cdot\ind_{k(Z)}\beta_{k(Z)}\ \big|\ p\cdot p .
\qedhere
\]
\end{proof}

The bound of \cref{thm:B} is attained for $p=2$ by the following class.

\begin{proposition}\label{rem:ct-sharp}
Let $\beta=(7,t)+(3,t-1)$ over $F=\Q(t)$. Then $\ind\beta=4$, and for no $F'/F$ of degree at most
two does $\beta_{F'}$ extend over a regular proper flat model of the curve of $F'$ over the
integers of its constant field.
\end{proposition}

\begin{proof}
Over the completion $\widehat F$ at the $7$-adic Gauss valuation, with residue field
$\kappa=\F_7(t)$, $\beta$ has residue $t$ and unramified part $(3,t-1)$, nonzero over
$\kappa(\sqrt t)$ ($t=1$ splits there and $3$ is not a square mod $7$). An unramified quadratic
extension splitting $\beta$ would induce $\kappa(\sqrt t)$ and leave $(3,t-1)$; a ramified one,
with $7=u\varpi^2$, would give $(\bar u,t)+(3,t-1)=0$ over $\kappa$, false over
$\kappa(\sqrt t)$. So $\ind_{\widehat F}\beta=4=\ind_F\beta$: both indices
divide $4$, since $\beta$ is the class of $(7,t)\otimes(3,t-1)$; $\beta_{\widehat F}\ne0$, and a
quaternion division algebra is split by its maximal subfields, which are quadratic; and
$\ind_{\widehat F}\beta\mid\ind_F\beta$, as an algebra of degree $\ind_F\beta$ representing $\beta$
still represents $\beta$ over $\widehat F$. If $[F':F]\le2$, each factor
$\widehat F'$ of $F'\otimes_F\widehat F$ is of degree $\le2$ over $\widehat F$ and contains
$k'_w$ for a finite place $w$ of the constant field $k'$ of $F'$, so an extending class would
vanish over $\widehat F'$ by \cref{lem:model-local}(a).
\end{proof}

Over $\Q_7(t)$ the class $\beta$ is the construction of the first author's appendix to Lieblich's
paper \cite[\S A.2]{Lieblich11}, with $p=2$ and $q=7$ in the notation there; the equality
$\ind\beta=4$ also follows from \cite[Theorem~5.1]{RST}.

\subsection{The condition at the real places}

For classes of period two the condition at the real places in \cref{thm:A} cannot be omitted, as
the following example shows.

\begin{proposition}\label{rem:real-example}
Let $k=\Q(\sqrt{577})$, $\varepsilon=24+\sqrt{577}$, $E\colon y^2=x^3-x$ and
$\alpha=(-1,-7)+(\varepsilon,x+1)\in\Br(k(E))[2]$. Then $\alpha$ is trivial at every finite place of
$k$, extends over every regular proper flat model of $E$ over $\OO_k$, and has index four.
\end{proposition}

\begin{proof}
At odd finite places away from $7$, both entries of $(-1,-7)$
are units, so the symbol
is zero (units are norms from an unramified quadratic extension).
At $7$ the extension $k/\Q$ is inert since $577\equiv3\bmod 7$;
$-1$ is a square in $\F_{49}$ and hence in the completion. At $2$,
$-7\equiv1\bmod 8$ is a square in $\Q_2$. Thus $(-1,-7)$ has nonzero
invariant precisely at the two real places, where both entries are negative.

Put $f=x+1$, $T=(-1,0)$ and let $O$ be the origin.
As $\divisor(f)=2(T-O)$, multiplication by $f$ trivializes
$\OO_E(T-O)^{\otimes2}$. Cupping the Kummer class of this pair with
the class of $\varepsilon$ gives a Brauer class on $E$ restricting
to $(\varepsilon,f)$. At each odd finite $v$ the equation $y^2=x^3-x$
has good reduction and $\varepsilon$ is a unit (norm $-1$).
The pair extends over the smooth proper model over $\OO_{k_v}$:
$f$ has order zero at the generic point of the special fibre.
Thus the cup product extends on this model, whose Brauer group vanishes
by \cite[Theorem~10.3.1(ii)]{CTS21}, as in \cref{lem:model-local}(a).

At each dyadic place $k_v=\Q_2$ and $\sqrt{577}\equiv\pm1\bmod8$
since $577\equiv1\bmod64$. Hence $\varepsilon$ is a square or
the negative of one, as also at either real place. But
\[
 (x+1)^2+y^2=(x+1)(x^2+1)
\]
expresses $f$ as a quotient of norms from adjoining a square root
of $-1$. Thus $(-1,f)=0$, proving local vanishing also at these
places (the Brauer group of the smooth curve injects into that of
its function field). Consequently $(\varepsilon,f)\in\ShaBr(E)$,
and $\alpha$ is trivial at all finite places and extends over
every such model by \cref{lem:model-local}(b).

The class $\alpha$ is that of the biquaternion algebra $(-1,-7)\otimes(\varepsilon,x+1)$ of degree four,
and by Albert's theorem \cite[\S16.A]{KMRT98} its index is at most two exactly when its Albert
form is isotropic over $k(E)$; up to sign this form is
$\langle \varepsilon,\,x+1,\,-\varepsilon(x+1),\,1,\,7,\,7\rangle$, where the last three entries are the form $b\mapsto-b^2$ on
the pure quaternions $b$ of $B=(-1,-7)$.

First, $E(k)=E[2](\Q)$. Let $\sigma$ generate $\Gal(k/\Q)$ and $P\in E(k)$. Then $P+\sigma P\in
E(\Q)$, and $P-\sigma P$, which $\sigma$ sends to its negative, gives a rational point of the twist
$y^2=x^3-577^2x$. For $j=1$ and $j=577$ the numbers $c_j$ and $c'_j$ of integral solutions of
$r^2+2s^2+8t^2=j$ and of $r^2+2s^2+32t^2=j$ are $(c_1,c'_1)=(2,2)$ and
$(c_{577},c'_{577})=(32,24)$; as $c_j\neq2c'_j$, the necessary direction of Tunnell's theorem
\cite[p.~323, Theorem~(a); p.~325]{Tunnell83} shows that $y^2=x^3-j^2x$ has rank zero over
$\Q$. Hence $P\pm\sigma P$, and with them $2P$ and $P$, are torsion. Reduction at a prime of
good reduction is injective on torsion of order prime to its residue characteristic \cite[Proposition~VII.3.1(b)]{Silverman09}. The prime $3$ splits in $k$ and
$\#E(\F_3)=4$, so the part of $E(k)$ of order prime to $3$ has order at most four; the prime $5$
is inert and $\#E(\F_{25})=32$, so $E(k)$ has no $3$-torsion. Hence $E(k)=E[2](\Q)$. Since $\Pic^0(E)\cong E(k)$ via $R\mapsto[R-O]$, every line bundle on $E$ is
isomorphic to $\OO_E(D)$ with $D=(m-1)O+R$ for some $m\in\Z$ and $R\in E(\Q)$.

Under either real place of $k$ the real locus of $E$ has two components, $K_0$ where
$-1\le x\le0$, containing $T=(-1,0)$, and $K_1$ where $x\ge1$, containing $O$. For a line bundle
$N$ on $E$ and a real place $v$ write $N(\R)$ for the real line bundle it defines over
$E(k_v)$. The bundle $\OO_E(D)(\R)$ is trivial on $K_0$ exactly when $D$ has even degree on
$K_0$: in a local trivialization the section $1$ changes sign at $z\in K_0$ exactly when $D$ has
odd multiplicity at $z$, and a real line bundle on a circle is trivial exactly when a continuous
section with finitely many zeros changes sign at an even number of them.
Since the divisors $D$ above are supported on rational points, whether $N(\R)$ is trivial on $K_0$
does not depend on $v$.

Let $L=\OO_E(T-O)$. As $\divisor(x+1)=2T-2O$, multiplication by $x+1$ is an isomorphism
$L^{\otimes2}\to\OO_E$, and $u\mapsto(x+1)u^2$ is a quadratic form on $L$ with values in $\OO_E$,
nondegenerate at every point and positive at every real point: off $T$ and $O$ it is $x+1>0$ on
the generator $1$, and on the local generators $1/y$ at $T$ and $x/y$ at $O$ it takes the values
$1/(x(x-1))|_T=1/2$ and $x/(x-1)|_O=1$. With $B_0$ the trace-zero part of $B$, the form
\[
q(u_0,u_1,u_2,b)=\varepsilon u_0^2+(x+1)u_1^2-\varepsilon(x+1)u_2^2-b^2
\]
on $W=\OO_E\oplus L\oplus L\oplus(B_0\otimes\OO_E)$ is nondegenerate at every point, and its generic fibre is the Albert form above. Suppose
$\ind\alpha\le2$. An isotropic vector over $k(E)$ spans a line whose saturation $M\subset W$ is a
line subbundle, since $E$ is a smooth curve, and $q|_M=0$, since it vanishes generically. So
$M(w)$ is a nonzero isotropic line of $q(w)$ at every point $w$. At both real places $-b^2$ is
positive definite. Since $\Nm_{k/\Q}(\varepsilon)=-1$, $\varepsilon$ is positive at one real place $v_+$ and negative
at the other, $v_-$. At $v_+$ the only negative summand of $q$ at a real point is the second copy
of $L$, so the projection $M\to L$ onto it is nonzero at every real point and $M(\R)\cong
L(\R)$, which is nontrivial on $K_0$ because $T-O$ has degree one there. At $v_-$ the only
negative summand is $\OO_E$, so the projection $M\to\OO_E$ shows that $M(\R)$ is trivial. This
contradicts the fact, shown above, that whether $M(\R)$ is trivial on $K_0$ does not depend on $v$;
so $\ind\alpha=4$.
\end{proof}

By \cref{thm:B}, four is therefore the correct bound for model classes of period two over
$\Q(\sqrt{577})$.
 \section{The descent theorem for odd primes}\label{sec:descent-odd}

Throughout, $p$ is odd; we prove \cref{thm:descent}(a),~(b) for
$\gamma$ with Brauer image $\alpha$ satisfying (ST) or (FD)
(\cref{def:st-fd}).

\subsection{Reductions, local norms, and coordinates}\label{sec:do-reductions}

We make
changes of degree prime to $p$ freely (\cref{lem:reduction}),
renaming the data. First adjoin $\mu_p$ and fix $\zeta_p$; for nonzero $f,g$ in a field containing $k$,
write $(f,g)_p=(f)\cup(g)$, read in the $p$-torsion of its Brauer group by means of $\zeta_p$. Then $k$ is
totally imaginary, and $\alpha_{k_v}=0$ for almost all $v$
(\cref{lem:almost-all}).

\begin{lemma}\label{lem:do-persistence}
Let $K_\ell/\Q_\ell$ be finite and $\mathcal X\to S$ a smooth proper
family of curves over a $K_\ell$-variety, with a $\mu_p$-gerbe. A twisted
line on the fibre over $s_0\in S(K_\ell)$ extends over a pointed étale
neighbourhood of $s_0$, hence to fibres over all $K_\ell$-points in an
$\ell$-adic neighbourhood of $s_0$.
\end{lemma}

\begin{proof}
Pass to the henselization at $s_0$. Ordinary lines on the fibre
lift: represent by divisors, lift the residue extension of each
closed point to a finite étale extension of the henselian base
\cite[Tag~04GK]{Stacks}, then lift the point to a section by
smoothness and Hensel's lemma. Take the norm of its divisor line
back to the family, with the prescribed multiplicity. This gives
the required restriction since norm commutes with base change.

Lift in this way the ordinary $p$th power of the given twisted line.
Its Kummer class equals the gerbe class: they agree on the fibre
and restriction on $H^2(-,\mu_p)$ is an isomorphism by proper base
change and henselian comparison on the terms of Leray
\cite[Tags~095T, 09ZI]{Stacks}. Over a pointed étale
neighbourhood the ordinary lift exists by finite presentation
\cite[Tag~0B8W]{Stacks}, and after
shrinking the neighbourhood in the étale topology the equality
of classes holds by continuity
\cite[Tag~09YQ]{Stacks}. The limit is taken over affine
pointed neighbourhoods, with affine transition maps on the
pulled-back families. Identify the gerbe there with the root gerbe.
Its tautological line may differ on the fibre from the given one
by an ordinary line; lift and descend that difference as above
and tensor to obtain the given line. Nearby $K_\ell$-points lift
to the pointed neighbourhood by the inverse function theorem
(applied to a local étale presentation).
\end{proof}

\begin{lemma}\label{prop:do-prepare-fd}
If $(C,\gamma)$ satisfies (FD) (\cref{def:st-fd}), then after a change of degree prime to $p$ (\cref{lem:reduction}) some cyclic étale
$T_0\to C$ of degree $p$ (possibly split) splits $\alpha$ in every
$\Br(T_{0,k_v})$.
\end{lemma}

\begin{proof}
Let $\Sigma$ be the finite set of $v$ with $\alpha_{k_v}\ne0$; these are finite places
(\cref{lem:arch}), and for $v\in\Sigma$, with $\mathcal E_v$ the bundle of (FD) on $C_{k_v}$, $\operatorname{End}(\mathcal E_v)\otimes k_v(C)$ is a division
algebra of prime degree $p$. If $\Sigma=\varnothing$, the split cover $T_0=\coprod_{i=1}^pC$ of the
original curve will do; assume $\Sigma\neq\varnothing$. Let $\mathcal H$ be a sufficiently positive line bundle on $C$, chosen below. No global twisted bundle or global spectral realization is assumed or used, so the global curve is
taken in the space $\mathbb A=\prod_{i=1}^pH^0(C,\mathcal H^i)$ of characteristic polynomials:
for $a\in\mathbb A$ let $S_a\subset\operatorname{Tot}(\mathcal H)$ be the curve
$\lambda^p+a_1\lambda^{p-1}+\dots+a_p=0$, finite and flat over $C$ with
$\pi_*\OO_{S_a}=\bigoplus_{i<p}\mathcal H^{-i}$; thus $H^0(S_a,\OO)=k$ and $S_a$ is geometrically
connected. Let $U\subset\mathbb A$ be the open set where $S_a$ is smooth and the discriminant
$\operatorname{disc}(a)\in H^0(C,\mathcal H^{p(p-1)})$ has simple zeros. For $a\in U$, $S_a$ is
geometrically integral, and as $\OO_{S_a}$ is locally $\OO_C[\lambda]/(\lambda^p+\dots+a_p)$, the
order of $\operatorname{disc}(a)$ at $x$ is $\sum(e_i-1)$ over the points above $x$: over each of
its zeros, which exist by degree, there is one ramification point, of index two.

For $v\in\Sigma$ let $\chi\colon H^0(C_{k_v},\operatorname{End}(\mathcal E_v)\otimes\mathcal H)\to\mathbb
A_{k_v}$ be the reduced characteristic polynomial; $\chi^{-1}(U)$ is nonempty, which may be checked
over $\kbar_v$. Take $\mathcal H$ so positive that $\operatorname{End}(\mathcal E_v)\otimes\mathcal H$ has
surjective $1$-jets at every point, for each $v\in\Sigma$. At $x$, with a local coordinate $t$, the
$1$-jet $A+tB$ of a section is then an arbitrary element of $M_p\times M_p$, and the spectral curve
is singular at $(x,\lambda_0)$ iff $\chi_A(\lambda_0)=\chi_A'(\lambda_0)=0$ and
$\operatorname{tr}(\operatorname{adj}(\lambda_0-A)B)=0$. Conjugacy classes in $M_p$ have dimension
at most $p^2-p$, so the preimage under $A\mapsto\chi_A$ of a set of polynomials of codimension $c$
has codimension at least $c$. If $\lambda_0-A$ has rank $p-1$, then $\operatorname{adj}(\lambda_0-A)
\ne0$ and the conditions have codimension $2+1$; if its rank is at most $p-2$, codimension $4$. As
$(x,\lambda_0)$ moves in a surface, a general section has a smooth spectral curve; and since a
triple root or two double roots of $\chi_A$ cost two conditions on $A$, at a moving point $x$ they
do not occur in general. So a general section $\phi_v\in H^0(C_{k_v},\operatorname{End}(\mathcal E_v)\otimes\mathcal H)$ has $\chi(\phi_v)\in U(k_v)$; it is noncentral, so
$k_v(C)(\phi_v)=k_v(S_{\chi(\phi_v)})$ is a maximal subfield and $\alpha$ vanishes on
$S_{\chi(\phi_v)}$, whose gerbe then carries a twisted line. Weak approximation on $\mathbb A$
gives $a\in U(k)$ close to $\chi(\phi_v)$ for all $v\in\Sigma$, and
\cref{lem:do-persistence}, for the family over $U_{k_v}$ with the gerbe pulled back from $C$,
gives a twisted line on $S_{a,k_v}$. No realization of $S_a$ as the spectral curve of a global section is used.

Let $\hat C$ be the Galois closure of $S_a\to C$. Its geometric monodromy group is transitive of
prime degree, hence primitive, and contains a generator of an inertia group above a zero of
$\operatorname{disc}(a)$, which is a transposition; so it is $S_p$ (Jordan; \cite[Theorem~3.3A]{DM96}). The arithmetic monodromy is then $S_p$ as well, and $\hat C$
is geometrically integral. Inertia groups of $\hat C\to C$ are trivial or generated by a
transposition, so they meet $\langle c\rangle$ trivially for a $p$-cycle $c$, and $\hat C\to
C'=\hat C/\langle c\rangle$ is cyclic étale of degree $p$, with $[k(C'):k(C)]=(p-1)!$. The composite $\hat C\to C'\to C$ also factors
through $S_a\to C$, so $\alpha$ vanishes in $\Br(\hat C_{k_v})$ for every $v$, and (FD) passes to $C'$
(\cref{lem:reduction}).
\end{proof}

Let $K_\ell\supset\mu_p$ be finite over $\Q_\ell$,
$C/K_\ell$ a curve, $J=J_C$, and $m_0$ the degree of a positive divisor on
$C$. Every element of $m_0J(K_\ell)$ is an actual line (a closed point
kills descent obstructions over its residue field; corestrict), and
$m_0J(K_\ell)$, $pm_0J(K_\ell)$ are open. For a cyclic cover $\pi\colon D\to
C$ of degree $p$ and a twisted line $L$ on $D$ for a gerbe from $C$, the
norm $\Nm L$ is the ordinary line of \cref{ssec:twisted-lines}.

\begin{lemma}\label{prop:do-local-norm}
Suppose $C$ carries a twisted bundle of rank $p$ with trivial determinant
for $\gamma$, and a cyclic étale $g\colon T_0\to C$ of degree $p$ splits
$\alpha$. Let $M_0$ be ample, $X_B$ an actual line of degree zero which
is a $p$th power of an actual line, and $\mathcal B=M_0^{pn}X_B$, $n$
large. Then a nonempty open set of pairs $(h_1,h_2)\in H^0(C,\mathcal B)^2$ with simple
disjoint zeros gives covers $y^p=h_1/h_2$ with an actual twisted line of
trivial norm.
\end{lemma}

\begin{proof}
Since $J(K_\ell)$ is compact and $pm_0J(K_\ell)$ is open and
contained in $p\Pic^0(C)$ (actual lines), $\Pic(C)/p$ is finite
by the degree map. Choose finitely many closed points $x$ with
$\alpha(x)=0$ generating the subgroup $\mathcal S_\alpha$ of
$\Pic(C)/p$ generated by all such points; call them the test points.

First suppose a pair splits $\alpha$ on $D$ and has ratio one at
the test points. The pulled-back gerbe is then a root gerbe by
Kummer, so take a twisted line $L$ on $D$. Identify the
generic twisted spaces of $\pi_*L$ and the given bundle by Morita
theory and compare their lattices with the intersection at each
point of discrepancy. The ranks of the successive residual twisted
spaces of the two finite-length quotients compute, with opposite
signs, the determinant discrepancy, as one sees on an étale
splitting chart. Where $\alpha(x)\ne0$ these ranks are multiples
of the index $p$. Thus $\det\pi_*L$ belongs to $\mathcal S_\alpha$
modulo $p$. In the basis $1,y,\ldots,y^{p-1}$ each nonconstant
eigensheaf has coefficient ideal $\OO_C(-\divisor h_2)$: at a
simple pole the coefficient must vanish once, and at a simple
zero no pole is allowed. Hence
$\det\pi_*\OO_D=\mathcal B^{-(p-1)}\in p\Pic(C)$, so the same
conclusion holds for $\Nm L$. Above each test point $y=1$ gives a
point of the same residue field, and pullbacks have norm the
$p$th power. Tensoring $L$ by an ordinary line therefore makes
its norm trivial.

If $\alpha\ne0$, write $T_0$ generically by $a'$ and
$\alpha=(a',b')_p$ by the cyclic relative Brauer group.
At an inert point $a'$ is locally a unit up to a $p$th
power with nontrivial residual class, so $p\mid\ord b'$ there
by unramifiedness of $\alpha$. Thus take $D_0$ on $T_0$ with
$g_*D_0=-\divisor b'$. At the test points only, choose the
coefficients of $D_0$ above $x$ to be the orders of an invertible element
$f_x$ in the generic fibre algebra of $T_0$ over the completed
trait satisfying
$b'\Nm_g f_x=1$: indeed $\alpha(x)=0$ gives $\gamma(x)=0$
by Kummer over $\kappa(x)$, so $\gamma$ vanishes on the completed
trait by \cite[Tag~09ZI]{Stacks}. Apply the cyclic norm criterion
over its fraction field, also for the split algebra.

Put $\mathcal M=g^*(M_0^nX_B^{1/p})$. Take sections of
$\mathcal M(-D_0)$ and $\mathcal M$ with divisors $U,V_0$,
and form their quotient $f$ as rational sections of $\mathcal M$.
Then
\[
 \divisor f=D_0+U-V_0,\qquad
 \divisor(b'\Nm_g f)=g_*U-g_*V_0 .
\]
Both images belong to $|\mathcal B|$ by the norm formula.
Above the test points prescribe nonzero fibre values of the two
sections matching the leading terms of $f_x$ in the quotient;
then $b'\Nm_g f$ has value one there. For large $n$ these values
can be interpolated, leaving free evaluations on schemes of
length two away from them by Riemann--Roch on the geometric
components. A double zero costs two conditions, as do two
distinct zeros in one geometric fibre of $g$, or zeros of both
sections in one fibre (even at the same point). The base point
varies in dimension one, with finitely many choices above it.
Thus over the infinite field choose sections with reduced,
disjoint images. Take $h_1,h_2$ with these divisors, scaling
to have ratio $b'\Nm_g f$. This leaves the symbol unchanged in
the second entry, so the cover splits $\alpha$ generically
and hence on $D$. If $\alpha=0$, instead prescribe equal nonzero
values for $h_1,h_2$ at the test points on $C$ and apply the
same jet and incidence argument directly.

Over the open of simple disjoint pairs the covers form a smooth
proper family (use $y$ and $y^{-1}$ off the respective poles).
Extend the corrected twisted line over a pointed étale
neighbourhood by \cref{lem:do-persistence}. Its determinant norm
is an ordinary line on the product of $C$ with this neighbourhood,
by finite flat base change and weight zero. It therefore gives
a morphism to the Picard scheme, landing in $J$ near the base
point, with value zero there. Along the local analytic section of the
étale neighbourhood the norm varies continuously, hence lies
in $pm_0J(K_\ell)$ nearby. On each such fibre tensor by
$\pi^*R^{-1}$ with $R$ an actual line such that $R^p\cong\Nm L$.
\end{proof}

\begin{construction}\label{con:do-data}
If $C$ has genus zero, replace it by a ramified double cover of positive
genus. Then replace $C$ by a double cover of large genus, given by a
section with simple zeros of the square of an ample line and twisted by
a quadratic character disjoint from the $p^2$-torsion field of the
Jacobian of the untwisted double cover; let $J$ be the Jacobian of the twisted cover, and put $V=J[p]$. Only the (nonzero) minus summand of $J[p^2]$
for this double cover is twisted, so the Galois image contains an
involution $\iota$ with nonzero $(-1)$-eigenspace on $V$. In detail, let $\pi_0\colon C\to C_0$ be
this double cover, $g_0\ge1$ the genus of $C_0$, $n_0>0$ the degree of the ample line and $\tau$ the deck involution.
Since $p$ is odd, $J[p^2]$ is the sum of its $\tau$-eigenspaces. The plus part is the pullback of
$J_{C_0}[p^2]$, as $2x=\pi_0^*\pi_{0*}x$ for $\tau x=x$, and the pullback is injective on it, its
kernel being killed by $2$. The cover is branched at the $2n_0$ zeros of the section, so by Riemann--Hurwitz
its genus is $g=2g_0-1+n_0$, and $g>g_0$, $g\ge2$. Hence the minus part of $V$ has dimension
$2(g-g_0)>0$, and $d=\dim V=2g\ge4$. Twisting by the quadratic character multiplies the Galois
action on the minus part by that character and leaves the plus part unchanged. An element of $G_k$
trivial on the $p^2$-torsion field of the untwisted Jacobian and nontrivial for the character, which
exists by disjointness, therefore acts on $V$ as $\tau$ does, by $+1$ on the plus part and by $-1$
on the nonzero minus part; this is $\iota$. Put $G=\Gal(k(V)/k)$, $\nu=\dim V(k)$,
$d_\phi=\dim V^\phi$ for $\phi\in G$, $r=\dim H^1(G,V)$.

Let $e\in\{0,1\}$ be the geometric degree of $\gamma$, after scaling
$\gamma$ by a unit (only (ST) can give $e=1$). Where $\alpha$ vanishes
locally every lift has the bundles of (FD) (modify one of $p$ copies of a
twisted line by the inverse determinant). The places where $\alpha\ne0$ or above $2p$ are called
\emph{protected}, and after each change of constants so are the places above protected places;
the set of protected places is enlarged as the construction proceeds, and every later quadratic
change of constants or twist is required to be split at the protected places, where the local data
are kept. Choose a quadratic $E/k$, with character $\eta$ and
involution $x\mapsto\bar x$, split at the protected places and disjoint
from $k(J[p^2])$; superscripts $\pm$ denote unchanged and $\eta$-twisted
objects.

If $e=0$ choose a geometric twisted line $\mathcal L$ with
$\mathcal L^p\cong\OO$ (divisibility of $J(\kbar)$) and put
$a=\mathrm d[\mathcal L]\in Z^1(k,V)$. Adding to $\gamma$ the root gerbe
of an actual line $X$ of degree zero changes $a$ by minus the Kummer
cocycle of $X$; it does not change $\alpha$, and it does not change $\gamma$ at a place where $X$ is a
$p$th power. This change of gerbe is made in \cref{prop:do-coordinates}, with the modifying
line $X$ of that proposition, which lies in $pm_0J(k_v)$, and so is the $p$th power of an actual line,
at every protected $v$; we keep the notation $\gamma$, $a$ for the changed class and cocycle. We need independent
$y_1,\dots,y_r\in Z^1(k,V^-)$, Kummer cocycles of points of $J^-(k)$
given over $E$ by differences of conjugate actual lines, such that
$(a,y_1,\dots,y_r)$ ($a$ omitted if $e=1$) maps $G_{k(J[p^2],E)}$ onto
$V^{1-e+r}$. The cocycles $a$ (if $e=0$) and $y_1,\dots,y_r$ are called the \emph{coordinates}.
\end{construction}

\begin{lemma}\label{lem:do-characters}
With $G$ and $d_\phi$ as in \cref{con:do-data}, every nonzero homomorphism
$\chi\colon G\to\F_p$ has some $\phi\in G$ with $\chi(\phi)\ne0$ and $d_\phi\ge2$.
\end{lemma}

\begin{proof}
Raise $g\in G$ with $\chi(g)\ne0$ to the prime-to-$p$ part of
its order. The two summands here are the eigenspaces of the deck
involution of the last double cover on $V$. The plus part is the
pullback from the positive-genus quotient (use trace and $p\ne2$);
the minus part is nonzero by the genus increase. Both are
Galois-stable, and a $p$-element is unipotent on each, so fixes
a nonzero vector in each.
\end{proof}

\begin{proposition}\label{prop:do-coordinates}
After constant extensions of degree prime to $p$, disjoint from any
given finite Galois extension, coordinates as in \cref{con:do-data} exist, with the modifying line $X$ (if $e=0$)
and the conjugate differences defining the $y_j$ in $pm_0J(k_v)$ at protected $v$;
this persists under further
disjoint changes.
\end{proposition}

\begin{proof}
Let $g$ be the genus of $C$, and let $D_0$ be a rational effective divisor of degree $m_0\ge2g-1$, a multiple of a closed point, and
$y_0=D_0\in C^{(m_0)}(k)$. Over $\kbar$ the Abel map $C^{(m_0)}\to J$, $D\mapsto[D-D_0]$,
is a projective bundle. Thus the pullback $T\to C^{(m_0)}$ of $[p]$, a $V$-torsor, is
geometrically connected, also after a torsor twist by a cocycle
pulled back from $k$. For $e=0$ twist $T$ by the torsor of $a$, which changes nothing over $\kbar$, so that a
point giving the line $X$ has fibre on which Galois acts through $a$ minus the Kummer cocycle of
$X$, the cocycle $a$ after the change of gerbe by $X$ in \cref{con:do-data}. For the difference map from $R_{E/k}C^{(m_0)}_E$ to the
quadratic twist $J^-$, $D\mapsto[D-\bar D]$, based at $y_0$, the geometric map is
$(D_1,D_2)\mapsto[D_1-D_2]$. The pullback is now a product
of two projective bundles over $J\times J$: the two base
coordinates can be taken to be $[D_2-D_0]$ and a $p$-division
point of $[D_1-D_2]$. Cut the
base, embedded projectively, by general hyperplanes through $y_0$ down to a curve $Y\ni y_0$: by
Bertini $Y$ and its preimage $T_Y$ in the étale cover are smooth, and $T_Y$ is connected because at
each stage the preimage of an ample divisor is ample on a smooth projective variety of dimension at
least two, hence connected \cite[Chapter~III, Corollary~7.9]{Hartshorne77}. By
Riemann--Roch some $f\in k(Y)$ has $y_0$ as its only pole, of order $n$, for every $n\ge2g_Y$; take
$p\nmid n$. Let $L'$ be the compositum of the given extension, $E$, $k(J[p^2])$ and the fields cut
out by the coordinates already constructed, and $N$ the Galois closure of $k(T_Y)L'$ over $k(f)$.
As $Y$ and $T_{Y,L'}$ are geometrically integral, $k(Y)$ is linearly disjoint from $L'(f)$ over
$k(f)$ and $\Gal(k(T_Y)L'/k(Y)L')=V$. For $t$ in a Hilbert subset of $k$ the specialization of $N$
at $t$ has the full group $\Gal(N/k(f))$, so every intermediate field specializes to a field of the
same degree: $f^{-1}(t)$ is one closed point $y$ with $[\kappa(y):k]=n$, $\kappa(y)$ is linearly
disjoint from $L'$, and the fibre of $T_Y$ over $y$ has group $V$ over $\kappa(y)L'$, that is, the
new coordinate maps $G_{\kappa(y)L'}$ onto $V$. Hilbert subsets of $k$ are dense in
$\prod_{v\in S}k_v$ for finite $S$ \cite[\S3.5, Theorem~3.5.3]{SerreTopics}, so $1/t$ may be
taken small at the protected places, where the points over $t$ are then close to $y_0$ and the line
close to $0$. Replacing $k$ by $\kappa(y)$, the earlier coordinates stay jointly surjective, since
$\kappa(y)$ is disjoint from the field they cut out, and the new one is surjective on
$G_{\kappa(y)L'}$, where the earlier ones vanish; so the joint image is the full product. Doing
this for $a$ (if $e=0$) and then for $y_1,\dots,y_r$ gives a tower of degree prime to $p$, disjoint
from the given extension at each stage, and a further change disjoint from the fields cut out keeps
the restriction surjective.
For this fixed $f$ take $t$ sufficiently close to infinity at
each protected $v$. Every point over $t$ is then as close to
$y_0$ as desired at every place above $v$: the local extensions
have degree at most $n$, hence only finitely many isomorphism
types, and over each use compactness of the local points of $Y$
and uniqueness of the pole. The Abel classes thus lie in the open
subgroups $pm_0J$ there; at split places take the difference of
the two such classes. Here $m_0$ is the degree of the same global
$D_0$ throughout.
\end{proof}

\begin{construction}\label{con:do-field}
Let $K_1$ be the Galois closure over $k$ of the compositum of $E(V)$ and the fields cut out by the coordinates. Then
\begin{equation}\label{eq:do-K1}
  \Gal(K_1/k)=\bigl(V^{1-e}\oplus(V^-)^{r}\bigr)\rtimes(G\times C_2).
\end{equation}
Indeed, by the cocycle relations,
$g\mapsto\bigl((a(g),y_1(g),\dots,y_r(g)),g|_{E(V)}\bigr)$ ($a$ omitted if $e=1$) is a homomorphism
from $G_k$ to the semidirect product of $V^{1-e}\oplus(V^-)^r$ by $\Gal(E(V)/k)$, which acts on $V$
through $G$ and on $V^-$ through $G$ and $\eta$; its kernel is $G_{K_1}$, so $\Gal(K_1/k)$ embeds in
this semidirect product. The quotient $\Gal(E(V)/k)$ is $G\times C_2$, since $E$ is disjoint from
$k(J[p^2])\supset k(V)$. The image of $G_{E(V)}$ lies in the kernel $V^{1-e}\oplus(V^-)^r$ and is all
of it, since the coordinates map even $G_{k(J[p^2],E)}$ onto $V^{1-e+r}$ (\cref{prop:do-coordinates}).
So the embedding is onto, which is~\eqref{eq:do-K1}.
Fix a finite Galois $M\supset K_1k(J[p^2])$ through which primitives
factor for the combinations of $y_j\cup x$ ($x$ from $H^1(G,V)$ or
$x=a$; coefficients $\F_p(\eta)$, the group $\F_p$ with Galois acting through $\eta$) vanishing in $H^2(k,-)$, a condition
stable under changes of degree prime to $p$. After fixing $M$, repeat the positive construction in
\cref{prop:do-coordinates} with the \emph{untwisted} pullback
of $[p]$ and the prescribed field $M$. Thus the closed point
$y$ of the cut curve has field $k'$ of degree prime to $p$
disjoint from $M$, and the division fibre over $k'M$ is
connected. Put $X_B=\OO(D_y-D_0)$ for the divisor represented
by $y$. Since $V$ is constant over $k'M$, transitivity gives
all translations by $V$, unchanged on negating the cocycle.
At each protected completion $X_B$ lies in $pm_0J$ and hence is
a $p$th power of an actual line. Rename $k'$ and $k'M$ as $k$
and $M$, respectively.
Put $\mathcal B=M_0^{pn}X_B$, $M_0$ very ample, $n$ large and even, so
$2p\mid m=\deg\mathcal B$, and $a_B=-\mathrm d[\mathcal B^{1/p}]\in
Z^1(k,V)$, dividing via $M_0^n$.
\end{construction}

\subsection{Dihedral covers, isogenies, and branch blocks}\label{sec:do-covers}

For $h\in H^0(C_E,\mathcal B)$ with simple zeros disjoint from their
conjugates, let $\pi\colon D\to C$ be the smooth projective model of
$y^p=h/\bar h$, descended by $\bar y=y^{-1}$; it is geometrically
integral. Over $E$ let $\sigma(y)=\zeta_py$, acting by transport on divisors; conjugation inverts
$\sigma$. Twists of $D$ by powers of $\sigma$ are identified over $\kbar$
by scaling. Put $i=\pi^*\colon J\to J_D$, $A=\ker(\Nm\colon J_D\to J)$,
$B=J_D/iJ=A^\vee$, $\delta=\sigma-\sigma^{-1}$, and for $s=\pm$ let
$\lambda_s\colon A^s\to B^s$ be the restricted polarization and
$\mu_s\colon B^s\to A^{-s}$ be induced by $\delta$. This gives a cycle
$f_i\colon X_i\to X_{i+1}$ (indices modulo $4$) with
$(X_i)=(A^+,B^+,A^-,B^-)$ and $(f_i)=(\lambda_+,\mu_+,\lambda_-,\mu_-)$,
whose two-step composites we all write $\delta$. Put $W=\ker\mu_+$, $R_s=A^s[\delta]$,
$T_s=B^s[\delta]$, and $S_s=\Sel_{\lambda_s}(A^s)$,
$U_s=\Sel_{\mu_s}(B^s)$, $s_s=\dim S_s$, $u_s=\dim U_s$.

\begin{lemma}\label{lem:do-isogenies}
The map $i$ is injective, $A$ is connected, $\mu_s\lambda_s=\delta=
\lambda_{-s}\mu_s$, $\lambda_s^\vee=\lambda_s$, $\mu_s^\vee=-\mu_{-s}$,
and over $E$, $\delta^{p-1}$ is $p$ times a unit of $\Z[\zeta_p]$. The
kernel $\ker\lambda_s=iV^s$ carries minus the Weil pairing, and there are
exact sequences, Cartier dual up to sign,
\begin{equation}\label{eq:do-kernel-seqs}
  0\to V^s\xrightarrow{i}R_s\xrightarrow{\lambda_s}W^s\to0,\quad
  0\to W^{-s}\to T_{-s}\xrightarrow{\mu_{-s}}V^s\to0,
\end{equation}
of modules killed by $p$ and fixed by $\sigma$, hence unchanged by twists.
\end{lemma}

\begin{proof}
Since $\Nm i=p$, a nonzero geometric kernel point of $i$ would
give a connected étale cyclic cover of degree $p$ to which $D$
lifts (Kummer theory), impossible for a ramified cover of that
degree. Under the principal polarizations $i$ is dual to $\Nm$:
the based Abel maps intertwine $\pi$ with $\Nm$, and Abel pullback
after the theta polarization is $-1$ on each Jacobian, with the
convention $\varphi_{\mathcal N}(a)=t_a^*\mathcal N\otimes\mathcal N^{-1}$
(compare \cite[\S1, pp.~327--328]{Mum74}). Thus $\Nm$ is onto with connected
kernel, by dualizing the isogeny after quotient by the identity
component of its kernel. Write $j\colon A\to J_D$ for inclusion,
$q=j^\vee\colon J_D\to B$ for the quotient. Then
$\lambda_+=qj$, $j\mu_+q=\delta$ over $E$, since $\delta$ kills
$iJ$ and has norm zero. This gives both compositions. Conjugation
negates $\delta$; thus the composites map between opposite
twists, each represented over $E$ by the same geometric
$\delta$. Rosati inverts $\sigma$ as it preserves the principal
polarization; dualizing gives $\lambda_s^\vee=\lambda_s$ and
$\mu_s^\vee=-\mu_{-s}$ (cancel $j$ and $q$).

On $A,B$ the sum of deck powers vanishes since it is $i\Nm$ on
$J_D$. Thus $\Z[\zeta_p]$ acts over $E$, and
$\delta=\sigma^{-1}(\sigma-1)(\sigma+1)$ has $(p-1)$st power
$p$ times a unit: $1+\zeta_p$ is a unit and the $1-\zeta_p^a$,
$1\le a<p$, are associates of product $p$. In particular these
maps are isogenies. The kernel of $\lambda$ is $A\cap iJ=iV$.
Addition $J\times A\to J_D$ pulls back the polarization to
$p\lambda_J\times\lambda$ (the cross term is $\Nm j=0$).
The kernel of addition, the graph of $-i$ on $V$, is isotropic since the
line is pulled back: translations in this kernel commute on it.
Hence the Weil pairing on $V$ plus the transported kernel pairing
for $\lambda$ is zero. Twisting both arguments by the sign does
not change this equality.

Each sequence is the kernel sequence of a composite of
surjective isogenies (suppress $i$ in the second projection).
Dualizing reverses the factors: for $gf$, the character on
$\ker(gf)$ attached to $y\in\ker(f^\vee g^\vee)$ restricts
to that for $g^\vee y$ on $\ker f$, by writing the trivialized
pullback as $f^*g^*\mathcal P_y$; when $g^\vee y=0$ it factors
through the character on $\ker g$. This gives the claimed
Cartier duality up to the displayed minus sign for the dual of
$\mu_s$. On the kernels $\delta=0$, so $p=0$ and $\sigma^2=1$;
$\sigma^p=1$ gives trivial deck action, hence twist invariance.
\end{proof}

The zeros of $h$ and of $\bar h$ form two sets of branch points, called the
\emph{blocks}; we write $Q_1,\dots,Q_{2m}$ for the branch points, with $Q_1$ in the first block, and
$\tilde Q_i$ for the ramification point over $Q_i$. If $e=1$ choose a geometric twisted line $\mathcal L$ with
$\mathcal L^p=\OO(Q_1)$. Put $\mathcal F=\pi^*\mathcal L(-e\tilde Q_1)$
and $b=\mathrm d[\mathcal F]\in Z^1(k,R_+)$. A point $P_v\in A(\bar k_v)$ with $\mathrm dP_v=b$ over
$k_v$ is called a \emph{local solution} at $v$.

\begin{lemma}\label{lem:do-target}
(i) $\mathcal F$ is deck invariant with trivial $p$th power and norm, so
$b$ is the same on all twists, and $b=ia$ if $e=0$. Some
$P\in A(\kbar)$ has $\mathrm dP=b$ iff $[b]\in\operatorname{im}
\Kum_\delta$ ($\delta\colon A^+\to A^-$); for $e=0$, iff
$[a]\in\operatorname{im}\Kum_{\lambda_+}$.
(ii) For such $P$, the descent obstruction $\omega(P)\in\Br(k)$ of
$[\mathcal F]-P$ (\cref{def:obstruction}) is killed by $p$, and
likewise locally. An actual local twisted line of trivial norm gives a
local solution with $\omega_v=0$. Where $\alpha_{k_v}=0$, every local
solution has $\omega_v=0$ if $D_{k_v}$ has a zero-cycle of degree prime
to $p$.
\end{lemma}

\begin{proof}
(i) Deck powers fix pullbacks and each ramification point, so
$[\mathcal F]$ is fixed. Its $p$th power and norm are trivial by
$p\tilde Q_1=\pi^*Q_1$ and $\mathcal L^p=\OO(eQ_1)$.
Its conjugate differences therefore belong to $A$, and are killed
by $\delta$ by deck invariance. The twisted Galois action adds only
deck powers, so these are the same cocycles on all twists, equal
to $ia$ when $e=0$.

If $\mathrm dP=b$, then $\delta P$ is rational with boundary
$[b]$. Conversely lift a rational point with that boundary and
adjust by an element of $R_+$ to get equality of cocycles.
For $e=0$ one can use $\lambda_+$ instead: $b$ takes values
in $iV$, so $\lambda_+P$ is rational with boundary $[a]$;
conversely adjust such a lift by an element of $iV$.

(ii) The class $[\mathcal F]-P$ is invariant with trivial norm.
Automorphisms are scalars. Taking norms raises the defect of
the chosen descent comparisons to its $p$th power, a coboundary
since the norm class is trivial. Thus $p\omega(P)=0$.
The same holds locally. For an actual local twisted line of
trivial norm, subtract its class from $[\mathcal F]$ to get an
ordinary class of norm zero, hence degree zero, giving $P_v$
with $\mathrm dP_v=b$ and $\omega_v(P_v)=0$.
Where $\alpha_{k_v}=0$, subtract from $[\mathcal F]-P_v$ for
any solution the pullback of an actual twisted line downstairs.
The remaining ordinary invariant class has the same obstruction,
killed by the index by \cref{lem:index-kernel}(i); a prime-to-$p$
zero-cycle therefore suffices.
\end{proof}

Let $\mathfrak S=S_m\times S_m$ act on the blocks. Write $e_i$ for the basis vector of
$\F_p^{2m}$ corresponding to $Q_i$, and $\mathbf 1_1,\mathbf 1_2\in\F_p^{2m}$ for the indicator
vectors of the two blocks. A permutation in $\mathfrak S$ is called \emph{ordinary} if each block has at least two cycles of length prime
to $p$.

\begin{lemma}\label{lem:do-branch-module}
(i) $W=\ker(\Sigma\colon\F_p^{2m}\to\F_p)/\langle\mathbf 1_1-\mathbf
1_2\rangle$; with $t=[\mathbf 1_1]=[\mathbf 1_2]$ and
$\ell\colon W\to\F_p(\eta)$ the first block sum, the boundary of $t$
in~\eqref{eq:do-kernel-seqs} is $a_B$ (\cref{con:do-field}), and for $e=1$ the projection of
$b$ to $W$ is $-c$, $c(g)=[ge_1-e_1]$.
(ii) $W^{\mathfrak S}=\langle t\rangle$, the coinvariants are given by
$\ell$, every nonzero submodule contains $t$, every vector with
$\ell\ne0$ generates, and for the kernel pairing $W\times W^-\to\F_p$,
after split identification, pairing with $t$ in either slot is a nonzero
multiple of $\ell$ whenever the permutation image
of $G_E$ on the branch points is $\mathfrak S$;
$\operatorname{End}_{\mathfrak S}(W)=\langle1,t\ell\rangle$,
$H^1(\mathfrak S,W)=\F_p\,c$, and the block exchange fixes $[c]$ and
negates $t\ell$.
(iii) Let $\tau\in\mathfrak S$, and let $\#\tau$ be its number of cycles on the $2m$ branch points, fixed points included. If some cycle length of $\tau$ is prime to $p$, then
$\dim W^\tau=\#\tau-2$ and $[c(\tau)]=0$ in $W_\tau$; if all are
divisible by $p$, then $\dim W^\tau=\#\tau$ and $[c(\tau)]\ne0$. If
$\tau$ is ordinary, $\ell(W^\tau)\ne0$. For sufficiently large $m$ and cycle counts in any fixed bounded
range one can realize every count at least $4$ by ordinary
permutations, every count at least $3$ with some length prime
to $p$, and every count at least $2$ with all lengths divisible by $p$.
\end{lemma}

\begin{proof}
(i) Lift an augmented vector to an integral degree-zero
ramification divisor. Subtract the pullback of a geometric
$p$-division of its norm; this gives an element of $R_+$ modulo
$iV$, independent of the choices since $p\tilde Q_i=\pi^*Q_i$.
The construction is equivariant. If this is zero the divisor is
a pullback modulo a principal divisor with invariant divisor,
so the function is a deck eigenfunction, a base function times
a power of $y$. This gives exactly the relation
$\mathbf 1_1-\mathbf 1_2$ from $\divisor y$
(compare \cite[Proposition~6.2]{PoonenSchaefer}).
Riemann--Hurwitz gives $\dim A=(p-1)(g_C-1+m)$, with $g_C$ the genus of $C$,
hence $\dim_{\F_p} R_+=2(g_C-1+m)$ by the power of $\delta$ in
\cref{lem:do-isogenies}, and $\dim W=2m-2$ as required.
Lift $t$ by the first block sum of ramification points minus
the pullback of $\mathcal B^{1/p}$; the two sums are linearly
equivalent by $\divisor y$. Thus the boundary is
$-\mathrm d[\mathcal B^{1/p}]=a_B$. When $e=1$, the difference
$g\mathcal L-\mathcal L$ is a $p$-division of $gQ_1-Q_1$,
so $b(g)$ projects to $-c(g)$.

(ii) A transposition on a nonconstant block gives, by subtraction,
a nonzero multiple of a pair difference. Its conjugates span that
block's augmentation, which contains $t$. Blockwise constants
modulo the relation give just $\langle t\rangle$. This proves the
invariants and the submodule assertion; all differences together
span precisely $\ker\ell$. A vector with $\ell\ne0$ is nonconstant
on both blocks and thus generates. When the full permutation
group acts over $E$, the perfect kernel pairing is invariant under
it, so pairing with $t$ in either slot induces a nonzero functional
on the one-dimensional coinvariants, as asserted.

In the total sum sequence for the permutation module, invariant
vectors sum to zero and the first cohomology of the module
vanishes by Shapiro (stabilizers have no additive characters).
So the augmentation has first cohomology generated freely over
$\F_p$ by the boundary of $1$, represented by $ge_1-e_1$.
Quotient by the block relation preserves this: $H^1,H^2$ of
$\mathfrak S$ with trivial $\F_p$ coefficients vanish. Indeed in
a central extension lift each adjacent transposition uniquely to
an involution. Each prescribed power of a product of two lifts
is central and conjugate to its inverse, hence trivial, giving
all Coxeter relations, also between blocks. Block exchange fixes
$[c]$ (the cocycle extends) and negates $t\ell$.
For the endomorphisms,
let $A_i$ be the augmentation module of block $i$ and $W_0=\ker\ell$, the image of $A_1\oplus A_2$.
Then $W_0/\langle t\rangle=D_1\oplus D_2$ with $D_i=A_i/\langle\mathbf 1_i\rangle$, which, as
$p\mid m$, is irreducible of dimension $m-2$ for the $i$th factor, since a vector of $A_i$ not
constant on the block generates $A_i$ by the transposition differences above (it is $D^{(m-1,1)}$;
compare \cite[Theorem~4.9, Example~5.1]{James78}), and trivial for the other; so $D_1\not\cong D_2$, both nontrivial.
Put $\overline W=W/\langle t\rangle$. A vector of $\overline W$ outside $W_0/\langle t\rangle$ lifts to one with
$\ell\ne0$, which generates $W$; so the submodules of $\overline W$ are $0$, $D_1$, $D_2$, $D_1\oplus D_2$
and $\overline W$, and the quotients $\overline W$, $\overline W/D_1$, $\overline W/D_2$ have socles $D_1\oplus D_2$, $D_2$, $D_1$, hence
no nonzero fixed vector. For $\varphi\in\operatorname{End}_{\mathfrak S}(W)$, $\varphi t=\varrho t$ with
$\varrho\in\F_p$, as $W^{\mathfrak S}=\langle t\rangle$, and $\varphi-\varrho$ factors through $\overline W$; if it is nonzero, its image
contains $t$ and is a quotient of $\overline W$, hence is $\langle t\rangle\cong \overline W/(D_1\oplus D_2)$, and
$\varphi-\varrho$ vanishes on $W_0$. So $\varphi-\varrho\in\F_p\,t\ell$.
(iii) Write $q=\#\tau$. To be fixed modulo the relation one must
solve $(\tau-1)x=\lambda(\mathbf 1_1-\mathbf 1_2)$. A length prime to
$p$ forces $\lambda=0$, giving $q$ constants subject to one total sum
condition, modulo one relation (compare \cite[Lemma~12.9]{PoonenSchaefer}). If all lengths are divisible by
$p$, any $\lambda$ works by arithmetic progressions on the cycles;
all such sums are zero since $p$ is odd. This gives $q+1-1=q$.
Vanishing of $[c(\tau)]$ in $W_\tau$ asks for such a solution of
total sum one before imposing augmentation, possible precisely
in the first case. For an ordinary element choose constants with
block sums $1,-1$. To realize a prescribed number of cycles
at least two in a block use lengths $1,p-1$ and further
multiples of $p$, increasing a length by multiples of $p$
to fill $m$. One can leave the other block a single $m$-cycle
if ordinariness is not needed. For the all-divisible case
partition each $m$ into the desired positive number of multiples
of $p$.
\end{proof}

\begin{proposition}\label{prop:do-translation}
Suppose the permutation image on the branch points over the field
$M(\mathcal B^{1/p})$ cut out by $a_B$ (\cref{con:do-field}) is $\mathfrak S$, let $K$ be
generated by $V$, $E$, the branch points and $R_+$, and let $K_0=k(V)E(Q_1,\dots,Q_{2m})$. Then
$\Gal(KM/M)$ is an extension of $\mathfrak S$ by $\Lambda=\operatorname{Hom}(W,V)$,
$\Gal(M/k)$ acts on the blocks through $\eta$, $K\cap M=k(V)E$, $\Gal(K/K_0)=\Lambda$,
$\Gal(K_0/k(V)E)=\mathfrak S$, and
$\Gal(K/k(V)E)$ has maximal elementary abelian $p$-quotient $V$, via
evaluation on $t$. A branch element means $\varpi\in\Gal(K/k(V)E)$,
including its action on $R_+$; $a_B(\varpi)$ is its translation
component evaluated on $t$ in the splitting below. A tuple field is the
extension of $k(V)E$ cut out by the restrictions of finitely many
cocycles $u_j\in Z^1(k,V^\pm)$ (sign allowed to vary). There exists
$g\in G_{k(V)E}$ with $g|_K=\varpi$ and $u_j(g)=\theta_j$ for every $j$
if and only if $(\theta_j)_j$ and $a_B(\varpi)$ occur together as the
values of $((u_j)_j,a_B)$ on some element of $G_{k(V)E}$.
If $e=1$ and $N$ is $M$ or any such tuple field, then
$b(G_{KN})=iV$.
\end{proposition}

\begin{proof}
Use a vector-space splitting $R_+\simeq V\oplus W$ lifting $t$
as in \cref{lem:do-branch-module}(i). Over $k(V)E$ the joint action
embeds in $\Lambda\rtimes\mathfrak S$, where translations
$n\in\Lambda$ send $x$ to $x+n(\lambda_+x)$.
The translation component evaluated at $t$ equals $a_B$ since
$t$ is fixed. The image over $M$ surjects on $\mathfrak S$ even
after fixing the division of $\mathcal B$. Thus over $M$ and
the branch points the translation subgroup evaluates onto $V$ at $t$:
start with an element of $G_M$ giving any value by
\cref{con:do-field}, then cancel its permutation by an element
fixing the division. The subgroup is an $\mathfrak S$-submodule.
Every simple quotient of $\Lambda$ is trivial: dually every
simple submodule of $W\otimes V^\vee$ has a nonzero projection
to one copy of $W$, hence is isomorphic to $\langle t\rangle$.
A proper translation subgroup would then be killed by a nonzero
invariant linear form; every such form factors through evaluation
on $t$ by $W^{\mathfrak S}=\langle t\rangle$. This is impossible.
Hence the image over $M$ fills the upper bound, which also makes
available pure permutations with respect to this splitting.
For the claims on $K$, an element of $\Gal(K/K_0)$ fixes $V$ and the branch points,
hence $W$, so it acts on $R_+$ by $x\mapsto x+n(\lambda_+x)$ with $n\in\Lambda$; as $K$ is
generated over $K_0$ by $R_+$, this embeds $\Gal(K/K_0)$ in $\Lambda$. Over $E$ the blocks are
stable, so $\Gal(K_0/k(V)E)$ embeds in $\mathfrak S$, and $[K:k(V)E]\le|\Lambda||\mathfrak S|$. As
$k(V)E\subset K_1\subset M$, restriction identifies $\Gal(KM/M)$ with $\Gal(K/K\cap M)$, of
order $|\Lambda||\mathfrak S|$ by the first claim, and $[K:K\cap M]\le[K:k(V)E]$; hence $K\cap
M=k(V)E$, restriction $\Gal(KM/M)\to\Gal(K/k(V)E)$ is an isomorphism, and, comparing orders, the
embeddings of $\Gal(K/K_0)$ in $\Lambda$ and of $\Gal(K_0/k(V)E)$ in $\mathfrak S$ are bijective. Over $k(V)E$ the module $V$ is trivial, so evaluation on $t$ identifies
$\Lambda_{\mathfrak S}$ with $V$, as $W^{\mathfrak S}=\langle t\rangle$
(\cref{lem:do-branch-module}(ii)); and $H_1(\mathfrak S,\F_p)=H_2(\mathfrak S,\F_p)=0$, since the
first two integral homology groups of $S_m\times S_m$ are $2$-groups. The five-term sequence of
$1\to\Lambda\to\Gal(K/k(V)E)\to\mathfrak S\to1$ with coefficients $\F_p$ then identifies the
maximal elementary abelian $p$-quotient of $\Gal(K/k(V)E)$ with $\Lambda_{\mathfrak S}\cong V$.
Adjoin $a_B$ to the tuple. Its enlarged field is elementary
abelian over $k(V)E$, so intersects $K$ exactly in the field of
$a_B$, by the maximal quotient just computed. The fibre product
description of the Galois group of the compositum gives the
claimed equivalence.

For $e=1$ write $iV_b=b(G_{KN})\subset iV$, since the branch
points are fixed there. This is a subspace and $b$ on $G_N$
modulo $iV_b$ factors through its branch image. For $N=M$ this
image is the full group over $k(V)E$; for a tuple field it contains
$\Lambda_0\rtimes\mathfrak S$ by the intersection calculation,
where $\Lambda_0=\operatorname{Hom}(W/\langle t\rangle,V)$.
On $\Lambda_0$ the resulting cocycle takes values in $V/V_b$ and
is linear, say $f$, since translations have $c=0$ and fix $V$.
For $s\in\mathfrak S$ and $n\in\Lambda_0$, evaluating on
$sn=(sns^{-1})s$ and using the projection $-c$ gives
\[
 f(sns^{-1})-f(n)=(sns^{-1})(c(s))\pmod{V_b} .
\]
If $v_0\notin V_b$, take $n=v_0\otimes l$ and apply a functional on
$V/V_b$ taking $v_0$ to $1$. The resulting functional of $l$ from
$f$ is evaluation at some $\bar x\in W/\langle t\rangle$,
so $c(s)=\bar x-s\bar x$ in this quotient. This contradicts
\cref{lem:do-branch-module}(ii) since
$H^1(\mathfrak S,\langle t\rangle)=0$.
\end{proof}

\subsection{Local conditions and two global covers}\label{sec:do-local}

\emph{Split} and \emph{nonsplit} refer to $E/k$. Local conditions are
unramified at good places away from $p$; polarization conditions are self-annihilating, for
a symmetric local pairing independent of the cover, and the two
$\mu$-conditions are exact annihilators. Both follow from \cite[Proposition~6.1]{MS21}, by which
the local conditions of an isogeny and of its dual are exact annihilators under the Weil pairing,
since $\lambda_s^\vee=\lambda_s$ and $\mu_s^\vee=-\mu_{-s}$ (\cref{lem:do-isogenies}). Let $N_s\colon J_D^s\to J^s$ be the
twisted norm, $n_s=\log_p[J^s(k_v):N_sJ_D^s(k_v)]$,
$c_v(f)=\#\operatorname{coker}/\#\ker$ of $f$ on $k_v$-points, and
$\operatorname{cg}_v(X)$ the $p$-adic valuation of the number of rational
components of the Néron fibre of $X$.

\begin{lemma}\label{lem:do-norm-condition}
At every place $v$, the $\lambda_s$-condition meets the $[p]$-condition of
$J^s$ in $\Kum_pN_sJ_D^s(k_v)$, of codimension $n_s$
in either condition (compare \cite[Proposition~5.2]{MR07}).
For finite $v\nmid p$ and an isogeny $f\colon X\to Y$ of $p$-power
degree, $\log_pc_v(f)=\operatorname{cg}_v(Y)-\operatorname{cg}_v(X)$.
If moreover both $J^+$ and $J^-$ have good reduction, then
$\log_pc_v(\mu_+)=\operatorname{cg}_v(J_D^-)
-\operatorname{cg}_v(J_D^+)+n_--n_+$.
\end{lemma}

\begin{proof}
For $x\in J^s(k_v)$ choose $pz=x$ geometrically. Since $N_si(z)=x$,
the boundary of $x$ for the norm sequence is the image of $\Kum_p x$
under $H^1(k_v,V^s)\to H^1(k_v,A^s)$ induced by $i$. The kernel of
this map is the $\lambda_s$-condition. Hence the intersection is
$\Kum_p N_sJ_D^s(k_v)$, of codimension $n_s$ in either condition:
$N_si=p$ and the two conditions have equal dimension by local duality.

At finite $v\nmid p$, a $p$-power isogeny $f\colon X\to Y$ and an
inverse up to a power of $p$ extend to the N\'eron models. Their
differentials are invertible, so $f$ induces an isomorphism on formal
groups and an isogeny with finite \'etale kernel on the connected
special fibres. These have equal point counts by Lang's theorem:
Frobenius minus one on that kernel has kernel and cokernel of equal
order. Reduction is onto by smoothness, and projection to rational
components is onto by Lang. Hence
$\log_p c_v(f)=\operatorname{cg}_v(Y)-\operatorname{cg}_v(X)$.
For $\lambda_+$ the log is zero: the Kummer image has half the
dimension of $H^1(k_v,V)$, namely $\dim V(k_v)$ by the local Euler
formula and duality.

The addition isogeny $J^s\times A^s\to J_D^s$ has kernel
$\{(z,-i(z)):z\in V^s\}$ and cokernel on points identified by $N_s$
with $N_sJ_D^s(k_v)/pJ^s(k_v)$. Applying the ratio also to $[p]$
on $J^s$ gives $\#V^s(k_v)=\#(J^s(k_v)/p)$. Thus
\[
 \operatorname{cg}_v(J_D^s)-\operatorname{cg}_v(J^s)
       -\operatorname{cg}_v(A^s)=-n_s .
\]
When both $J^s$ have good reduction, subtraction and
$\operatorname{cg}_v(B^+)=\operatorname{cg}_v(A^+)$ give
$\log_p c_v(\mu_+)=\operatorname{cg}_v(J_D^-)
 -\operatorname{cg}_v(J_D^+)+n_--n_+$.
\end{proof}

Fix a large inert good place $v\nmid 2p$, residue field $\F_q$,
and $P_0\in C_0(\F_q)$. Write $\varpi$ for a uniformizer of $k_v$,
and use a subscript $0$ for reduction. Over $\F_Q$ ($Q=q,q^2$), pull back
$\mathrm{Fr}_Q-1$ on $J_0$ along the Abel map based at $P_0$.
This Lang cover is geometrically connected: otherwise quotienting by
geometric monodromy gives a lift of the Abel map through a nontrivial
\'etale isogeny onto $J_0$, contradicting the pointed universal
property. Telescoping gives the arithmetic Frobenius at a prime $x$
as $[x-\deg(x)P_0]$. Thus by finite-field Chebotarev each class of
degree $j$ contains asymptotically $Q^j/(j\#J_0(\F_Q))$ primes as
$j\to\infty$. For $Q=q^2$ only $O(q^j)$ primes are fixed by the bar:
such a $q^2$-orbit is already a single $q$-orbit of length $j$. The reduction is called
\emph{simple} if the reduced ratio has a simple zero or pole after
cancellation; then every point of $J^s(k_v)$ and every line class is a
norm of an actual line, also after finite local extensions and at split
places, so $n_\pm=0$.

To prove this, let $k'_v\supset E_v$ be finite over $k_v$ ($k'_v\supset k_v$ at split places), with residue field
$\F$, smooth model $\mathcal C$, and $h$ primitive, so that $f=h/\bar h$ restricts to the reduced
ratio $f_0$ on $C_0$. Off the zeros of $h$ and $\bar h$, on $\mathcal U\subset\mathcal C$, $f$ is a
unit and $y^p=f$ is finite étale over $\mathcal U$, so smooth over $\OO_{k'_v}$; its special fibre is an
open of the normalization $D_0'$ of $C_0$ in $\F(C_0)(f_0^{1/p})$, which is geometrically integral
and totally ramified over the zero or pole of order one of $f_0$. Hence $\pi_0^*\colon J_0\to
J_{D_0'}$ is injective (its kernel is étale, and a nonzero point would give an étale cyclic cover
dominated by $\pi_0$), so the norm $\Nm_0$, dual to $\pi_0^*$ under the principal polarizations (as in the proof of
\cref{lem:do-isogenies}; compare \cite[\S1, p.~328]{Mum74} for double covers), has connected kernel, smooth as $\Nm_0\pi_0^*=p$; by Lang's theorem $\Nm_0$ is onto on
$\F$-points. For $x\in J(k'_v)$ with reduction $x_0$ write $x_0=\Nm_0[\sum n_j\mathfrak q_j]$ with closed points
$\mathfrak q_j$ over $\mathcal U_0$ (over a finite field a class is an actual line, with a section invertible
at any finite set). By Hensel $\mathfrak q_j$ lifts to a closed point $\tilde{\mathfrak q}_j$ of $D_{k'_v}$ of the same
degree, and $\pi_*\tilde{\mathfrak q}_j$ specializes to $\pi_{0*}\mathfrak q_j$; so $x-\Nm[\sum n_j\tilde{\mathfrak q}_j]$ lies in
the kernel of reduction, a profinite group of order a power of the residue characteristic, which
is prime to $p$, and equals $pw=\Nm(iw)$ for some $w$
there. Thus $\Nm\colon J_D(k'_v)\to J(k'_v)$ is onto. Lifting points of $D_0'$ over $\mathcal U_0$ rational
over $\F$-extensions of all large degrees gives $C_{k'_v}$ and $D_{k'_v}$ index one, so all these points are
actual lines (\cref{def:obstruction}, \cref{lem:index-kernel}), and a divisor of
degree one on $D_{k'_v}$ gives line classes of every degree. Over $k_v$, for $x\in J^s(k_v)=\{x\in
J(E_v):\bar x=sx\}$ write $x=\Nm z$ over $E_v$; then $z+s\bar z\in J^s_D(k_v)$ has norm $2x$, and the
cokernel of $N_s$ is killed by the odd prime $p$ as $N_si=p$, so $x$ is a norm. Likewise a line
class $c$ on $C_{k_v}$ is $\Nm\mathcal M$ over $E_v$, the norm of $\mathcal M$ from $E_v$ is an
actual line with norm $2c$, and $pc=\Nm(\pi^*c)$. Finite extensions of $k_v$ are treated the same way.

In \emph{the case without a collision} take $\divisor h_0$ a prime of degree $m$
over $\F_{q^2}$ in the class of $\mathcal B_0$, not fixed by the bar. For an \emph{ordinary collision} take
one $\F_q$-point and a nonfixed prime of degree $m-1$ in the
compensating class; separate the two conjugate roots at that point
to valuation one, by prescribing the first displacement outside
$\F_q$ modulo $\varpi^2$.

For a \emph{special collision} Frobenius squared fixes $J_0[p^2]$, so any
nonzero minus vector $x_-\in J_0[p]$ is divisible by $p$ over
$\F_{q^2}$. Choose $a_1$ odd with $a_1$ and $m-pa_1$ both large.
Take a prime $Q_1'$ of class $a_1P_0+x_-$ over $\F_{q^2}$ and
a prime $Q_2'$ of class $\mathcal B_0-pa_1P_0$ over $\F_q$.
The former differs from its conjugate by class; the latter stays
prime over $\F_{q^2}$ since $m-pa_1$ is odd. Avoid $P_0$ and impose
$\divisor h_0=pQ_1'+Q_2'$, $h_0(P_0)=1$ in a base frame, possible
since $px_-=0$.

In an integral frame and parameter $x$ at an unramified lift of $Q_1'$,
require $\varpi^{-p}h(\varpi X)$ integral with separable reduction
of degree $p$. At $Q_2'$ separate the conjugate roots to valuation
one. Starting with a lift, at stages $1\le j\le p$ add $\varpi^j$
times an integral section. For $j<p$ kill the coefficients of $x^a$,
$a<p-j$, modulo $\varpi^{j+1}$. At $j=1$ also choose the first
displacement at $Q_2'$ outside $\kappa(Q_2')$ in its
quadratic residue extension, using a base parameter. At $j=p$ vary the scaled constant to
avoid the at most $p-1$ critical values (residue characteristic
different from $p$). The largest evaluation length is
$(p-1)a_1+\deg Q_2'=m-a_1$; Riemann--Roch gives surjectivity
and vanishing of $H^1$ lifts sections. These finite congruences
give opens with simple disjoint generic branch divisors.

\begin{lemma}\label{prop:do-collisions}
At a large inert prime $v$ of good reduction, open conditions on $h$ (large $m$) give, over $k_v$ and after
any totally ramified quadratic change,
\[
\begin{array}{l|ccc}
 & n_+ & n_- & \log_pc_v(\mu_+)\\ \hline
 \text{ordinary collision} & 0 & 0 & -1\\
 \text{special collision} & 0 & 1 & 0\\
 \text{case without a collision} & 0 & 0 & 0
\end{array}
\]
the special collision requiring Frobenius on $J[p^2]$ conjugate to
$\iota$.
\end{lemma}

\begin{proof}
The good and ordinary cases are simple after cancellation.
In the special case $\divisor f_0=p(Q_1'-\bar Q_1')$ for
$f_0=h_0/\bar h_0$. Since $[Q_1'-\bar Q_1']=2x_-\ne0$, the
central normalization is geometrically connected and \'etale.
The point $y=1$ above $P_0$ descends and lifts on the smooth
open, so divisors represent the Jacobian points in question.

Over $\F_{q^2}$ this pointed cover comes from a nonzero character
$\xi$ of $J_0(\F_{q^2})/p$ by the Abel--Lang construction:
the characters inject into geometric $H^1(C_{0,\bar\F_q},\F_p)$
by geometric connectedness of the Lang cover, and both dimensions
are $2g$ since $J_0[p]$ is rational there. Splitting at $P_0$
fixes the constant ambiguity. Conjugation negates $\xi$ by the
ratio equation since $\mu_p\subset\F_q$. After translation by
degree times $P_0$, $\xi$ kills $Q_1'$ and $\bar Q_1'$ by
$p$-divisibility of $x_-$, and $Q_2'$ by invariance.

Thus $\Nm J_D(E_v)$ is the inverse image of $\ker\xi$ under reduction.
Indeed, for a closed point $z$ of $D_{E_v}$ with field $L$ and residue
field $l$ of $L$, let $x$ be the specialization of its image on
the proper base model. The specialization of $\pi_*[z]$ there is
$e(L/E_v)[l:\kappa(x)][x]$, by pushing forward the special fibre of
$\operatorname{Spec}\OO_L$. Off the centres the ratio equation gives
an $l$-point of the central cover over $x$, so $[l:\kappa(x)]$ kills
its Frobenius character; at the centres use the preceding vanishing. Conversely represent a degree-zero
class in the kernel by a large prime away from the centres minus
a multiple of $P_0$. The prime splits in the central cover and lifts
by Hensel. Correct the error in the base reduction kernel by
pullback since $\Nm i=p$ is invertible there.
Restriction and signed trace identify the two norm quotients over
$k_v$ with the two eigenspaces of the quotient over $E_v$: the
quotients are killed by $p$ and the composites are $2$ on the
corresponding signs. This gives $n_+=0$, $n_-=1$.
The same proof applies after any totally ramified quadratic change:
the residue fields and the smooth open on the special fibre are
unchanged.

Blow up the smooth base model at the common rational point in
the ordinary case, and at all geometric points of $Q_1'$,
$\bar Q_1'$ and $Q_2'$ in the special case, taking conjugate
sets together; normalize in the cover. Over the unramified quadratic field each exceptional
line gives one geometrically connected tail: the ratio there, up
to constants and $p$th powers, is a ratio of distinct linear
factors at a simple collision, and the separable scaled polynomial
or its reciprocal at $Q_1',\bar Q_1'$. Away from nodes, after
removing vertical $p$th powers the cover is \'etale off simple
disjoint branch sections and smooth along them by the parameter
equation. At the node $xw=\varpi$ at $Q_1'$ the jets give $h=x^p$
times a unit: a term $x^a$, $a<p$, has coefficient divisible by
$\varpi^{p-a}$. At $\bar Q_1'$ use the reciprocal, and at a simple
collision cancel the two factors of $x$. Thus there are $p$
separate copies of each node strictly locally. This gives regular
proper flat semistable models by unramified descent. In the good
case the cover has good reduction with no blowups.

After a totally ramified quadratic change each node has thickness
two. Resolve it by blowing up the node, inserting one rational
component in each geometric edge. Apply Raynaud's description of the component group, in the form of
\cite[Theorem~1.1]{BL99}, to the regular models (geometrically
integral generic fibre, finite residue field). All multiplicities
are one, so the geometric component group is the degree-zero
vertex divisors modulo the graph Laplacian, equivariantly for
Frobenius; take invariants for rational components.
At thickness one the generators tail minus centre have precisely
the relations $p$ times each generator, from the $p$ edges per
tail. At thickness two eliminate each inserted vertex over
$\Z_{(p)}$ by its relation making it the half-sum of its neighbours.
This divides the old Laplacian by two, a unit, equivariantly even
when Frobenius permutes the attaching edges.

Thus the $p$-part is one $\F_p$ per geometric tail, permuted by
Frobenius. The twist negates Frobenius, so each odd orbit
contributes $-1$ and each even orbit zero to
$\operatorname{cg}_v(J_D^-)-\operatorname{cg}_v(J_D^+)$.
There is one fixed tail in the ordinary case, orbits of lengths
$2a_1$ and $m-pa_1$ in the special case, and none in the good
case. With the norm indices just computed,
\cref{lem:do-norm-condition} gives the table.
\end{proof}

\begin{lemma}\label{prop:do-two-covers}
After one more quadratic change of constants there are two covers, with
the same $M$, $X_B$, $E$ (\cref{con:do-data,con:do-field}), satisfying the hypothesis of
\cref{prop:do-translation}, with $E/k$ unramified at finite
places and all nonsplit places good except $1+\nu-e$ inert ordinary
collisions and one inert place at which one cover is in the case without a collision
and the other has the special collision; with local zero-cycles of
degree prime to $p$ everywhere if $e=1$ (almost everywhere for any $e$);
and
\begin{equation}\label{eq:do-local-sol}
\begin{gathered}
 \text{for every }v\text{ some }P_v\in A(\bar k_v)
 \text{ has }\mathrm dP_{v}=b,\ \omega_{v}(P_{v})=0;\\
 [b]\in\Sel_{\delta}(A^+),\quad
 [a]\in S_+\ (e=0),\quad [y_j]\in S_-\ (j\le r).
\end{gathered}
\end{equation}
\end{lemma}

\begin{proof}
Fix a finite set of initial exceptions: protected places, ramification of
$E$, bad reduction, failures of spreading. At protected places with
$e=0$ apply \cref{prop:do-local-norm}, with (FD) and
\cref{prop:do-prepare-fd} where $\alpha_{k_v}\ne0$ and the
split torsor elsewhere ($h,\bar h$ are independent as $E$ splits). At the
other exceptions, and at all if $e=1$, $\alpha$ is split; take $h$ near
one so that the ratio splits on divisors of $L_0^p$ ($L_0$ a local twisted
line) and of the actual lines over $E$, taken over $E\otimes k_v$, whose conjugate differences have the Kummer
cocycles $y_j$ (\cref{prop:do-coordinates}), which gives norm preimages, hence an
actual twisted line of trivial norm. \cref{lem:do-target}(ii)
and~\cref{lem:do-norm-condition} give~\eqref{eq:do-local-sol} there.

At \emph{fresh} places, that is, places outside the initial exceptions, we impose $1+\nu-e$ inert ordinary collisions and, at one
further inert fresh place with Frobenius conjugate to $\iota$ and the $y_j$ locally zero
(Chebotarev), the case without a collision or the special collision. Indeed lift $(\iota,\text{conjugation})$ on $k(J[p^2])E$, then multiply
on the left by an element of $G_{k(J[p^2],E)}$ cancelling the
values of the $y_j$, using \cref{con:do-data,prop:do-coordinates}.
Chebotarev in the finite Galois quotient recording these data
gives the required places: the cocycles are unramified there and
vanish on the chosen Frobenius, hence are locally zero as classes,
also for a conjugate Frobenius. The permutation hypothesis is
forced at three primes split in $M(\mathcal B^{1/p})$, fixed before $n$, with
Frobenius types $(m),(m-1,1),(m-3,2,1)$ on the first block and
$(m),(m),(m-1,1)$ on the second. Let $\mathfrak G\subset\mathfrak S$ be the image. The power $(m-1)(m-3)$, which is odd, of the third
Frobenius is $(\tau,1)$ with $\tau$ a transposition. The first projection of $\mathfrak G$ contains an
$m$-cycle and an $(m-1)$-cycle, so it is $2$-transitive, hence primitive, and with $\tau$ it is
$S_m$ (Jordan; \cite[Theorem~3.3A]{DM96}); conjugating $(\tau,1)$
within $\mathfrak G$ then gives $S_m\times1\subset \mathfrak G$. The listed types do not determine the second
projection (for $m-1$ prime, $\mathrm{PGL}_2(\F_{m-1})$ contains both cycle types), but the field
$M(\mathcal B^{1/p})$ cut out by $a_B$ over $M$ is Galois over $k$: for $g\in G_k$ and $u\in G_M$ with
$a_B(u)=0$, $a_B(gug^{-1})=a_B(g)+g\,a_B(g^{-1})=0$, as $G_M$ fixes $V$. So $\mathfrak G$ is normalized by
the image of an element with $\eta=-1$, which exchanges the blocks; hence $1\times S_m\subset
\mathfrak G$, and $\mathfrak G=\mathfrak S$.
At all other primes require a
simple reduction, by a pencil $h=h_*+zh'$ through a good direction $h_*$, with $z\in\OO_k$ near one at the
prescribed places.
Over an algebraically closed field over $\OO_k$
the integral sections $h$ become pairs $(h_1,h_2)$ through the two embeddings of $\OO_E$, equal to
$(h_0,\bar h_0)$ at inert primes, and the bad locus $\mathcal Z$ is the constructible set where $h_1h_2=0$
or $\divisor h_1-\divisor h_2$ has no coefficient $\pm1$. Off $h_1h_2=0$, each point of
$\divisor h_1+\divisor h_2$ then has multiplicity at least two (if the orders $o_1,o_2$ differ,
$|o_1-o_2|\ge2$), so this divisor of degree $2m$ has at most $m$ points and $\dim \mathcal Z\le m+2$, against
$2(m-g+1)$ for the space of pairs, in every characteristic: codimension at least two for $m\ge
2g+2$; and for large $m$ a section with a simple zero at a point not fixed by conjugation shows that
every residue field has good residues. Let $\Sigma_*$ be the finite set of primes where $h_*$ is
bad, and take $h'$, by additive approximation, with the line $h_*+zh'$ missing $\mathcal Z$ in characteristic zero, $h_*+h'$ meeting the
prescribed local conditions, and $h_*+h'$ good at the primes of $\Sigma_*$ not prescribed. The line
meets $\mathcal Z$ only over a finite set $F$ of primes (Chevalley), and $z$ is taken $\equiv1$ at the primes
of $F\cap\Sigma_*$ and $\equiv0$ at those of $F\smallsetminus\Sigma_*$, prescribed places excepted.
Finally a
quadratic change of constants, disjoint from the fields in use, totally
ramified at the collisions and locally $E$ at the other bad places, makes
the remaining nonsplit places good.

We now treat the local zero-cycles.
Let $v\nmid p$ be a finite unprotected place of good reduction for $C$ at which the reduced ratio
$f_0=h_0/\bar h_0$ ($h$ primitive) is not a constant times a $p$th power over $\bar\F_v$: this holds
where the reduction is simple, and at the special collision, where $\divisor f_0=p(Q_1'-\bar Q_1')$ and it is
$[(\divisor f_0)/p]=2x_-\ne0$ that excludes a geometric $p$th power. Off the zeros of $h$ and $\bar h$, $y^p=h/\bar h$ with $\bar y=y^{-1}$ is a
smooth model over $\OO_{k_v}$ (an étale cover of the smooth model of $C$, descended along the
unramified extension $E_v/k_v$), whose special fibre is a dense open in the normalization of $C_0$
in $\bar\F_v(C_0)(f_0^{1/p})$, a geometrically integral curve. As in
\cref{lem:index-kernel}(ii), $D_{k_v}$ has index one. Every place outside the initial
exceptions is complex or of this kind: the ordinary collisions and the case without a collision are simple,
at the three split primes the two blocks are given distinct reductions (an open condition), and all
other primes are simple by construction. If $e=1$, at each exception the ratio splits on the
points of a divisor $\Delta$ of $L_0^p$, an actual line of degree $\equiv e=1\pmod p$, and the
points of $D_{k_v}$ above them with the same residue fields form a zero-cycle of degree
$\deg\Delta$. Restriction to the final change of constants keeps these degrees.

We now treat the remaining places.
By the proof of \cref{lem:do-target}(i), valid over $k_v$, a local solution $P_v$ exists iff
$[b]_v\in\operatorname{im}\Kum_\delta$, and for $e=0$ iff $[a]_v\in\operatorname{im}
\Kum_{\lambda_+}$; so~\eqref{eq:do-local-sol} at $v$ follows from (A) a local solution with
$\omega_v=0$, which \cref{lem:do-target}(ii) gives from an actual twisted line of trivial
norm, and (B) $[y_j]_v$ in the $\lambda_-$-condition. At the exceptions above, the lines
representing the $y_j$ are norms of classes in $J_D^-(k_v)$, so (B) holds by
\cref{lem:do-norm-condition}, and at protected places $[y_j]_v=0$. At complex places all
groups involved vanish. At every other place $\alpha_{k_v}=0$, so there is an actual twisted line
$L_0$ on $C_{k_v}$, and if $L_0^p=\Nm\mathcal M$ with $\mathcal M$ actual, then
$\pi^*L_0\otimes\mathcal M^{-1}$ is an actual twisted line of trivial norm. Where the reduction is
simple, every line class is such a norm, and $n_-=0$ makes the $\lambda_-$-condition the
$[p]$-condition of $J^-$ (\cref{lem:do-norm-condition}), which contains $[y_j]_v$. At the
special collision $n_+=0$, and $C_{k_v}$, $D_{k_v}$ have index one (above), so all points of
$J(k_v)$ and $J_D(k_v)$ are actual lines and, with a divisor $\Delta_1$ of degree one on $D_{k_v}$,
$L_0^p-(\deg L_0^p)\Nm\Delta_1\in J(k_v)=\Nm J_D(k_v)$, so $L_0^p$ is the norm of an actual line; and the $y_j$ are locally zero. Both conditions
survive restriction to the final change of constants.
\end{proof}

\begin{lemma}\label{lem:do-gw}
For dual local conditions $\mathfrak L$, $\mathfrak L^\perp$ on a finite
$p$-primary module $N$ and its Cartier dual, one has \cite[Theorem~1.8]{SmithCRM} (see also \cite[Theorem~2.19]{DDT})
\[
\#\Sel_{\mathfrak L}(N)/\#\Sel_{\mathfrak L^\perp}(N^*)=
\frac{\#H^0(k,N)}{\#H^0(k,N^*)}\prod_v\frac{\#\mathfrak L_v}{\#H^0(k_v,N)}
\]
and the images of the Selmer groups relaxed
at a finite set $\Sigma$ in $\bigoplus_{v\in\Sigma}H^1(k_v,-)$ are exact
annihilators. If $N$ has
an
alternating perfect pairing to $\mu_p$
(so that the induced local pairings on $H^1(k_v,N)$ are symmetric) and $\mathfrak L,\mathfrak L'$ are
self-annihilating, the two Selmer dimensions differ modulo two by
$\sum_v\dim\mathfrak L_v/(\mathfrak L_v\cap\mathfrak L'_v)$.
\end{lemma}

\begin{proof}
For the exact annihilators, compare the full and the zero conditions at $\Sigma$. The parity
statement is \cite[Theorem~1.4]{MR07}; the following argument changes one
hyperplane at a time. With a common hyperplane $I$, the relaxed image
induces an isotropic line in the split plane $I^\perp/I$, whose two
isotropic lines come from $\mathfrak L$, $\mathfrak L'$ ($p$ odd).
\end{proof}

\begin{lemma}\label{prop:do-parity}
For both covers of \cref{prop:do-two-covers}, $u_+-u_-=1-(1+\nu-e)=e-\nu$, and the two values of
$s_++s_-$ have opposite parities.
\end{lemma}

\begin{proof}
Apply \cref{lem:do-gw} to $U_\pm$: the global term is $p$, since $\mathfrak S$ acts in full over $E$ by
\cref{prop:do-two-covers,prop:do-translation}, the invariants
there are $\langle t\rangle$ by \cref{lem:do-branch-module}(ii),
and block exchange fixes $t$ on $W$ but negates it on $W^-$;
thus $W(k)=\langle t\rangle$ and $W^-(k)=0$; the
local terms $c_v(\mu_+)$ are one at finite split places away from $p$ and at good
nonsplit places, cancel between places above $p$ and complex places, and
are given at collisions by \cref{prop:do-collisions}.
For the cancellation,
$c_v$ is multiplicative under composition, so $c_v(\delta)=c_v(\lambda_+)c_v(\mu_+)$ for
$\delta=\mu_+\lambda_+$. At $v\mid p$, protected, $E$ splits, $\delta$ is the endomorphism
$\sigma-\sigma^{-1}$ of $A_{k_v}$, and $c_v(\delta)=|\det d\delta|_v^{-1}$ on Lie algebras
(\cite[Lemma~3.8]{Schaefer96}; the
Tamagawa ratio is one). The eigenvalues of $d\sigma$ are primitive $p$th roots $\zeta^j$, as
$1+\sigma+\dots+\sigma^{p-1}=0$ on $A$, so those of $d\delta$ are $\zeta^j-\zeta^{-j}$, of
valuation $1/(p-1)$, and $\prod_{v\mid p}c_v(\delta)=p^{[k:\Q]\dim A/(p-1)}$. At each of the
$[k:\Q]/2$ complex places $c_v(\delta)=1/\deg\delta=p^{-2\dim A/(p-1)}$, since
$\delta^{p-1}\in p\,\Z[\zeta_p]^\times$. So $\prod_{v\mid p\infty}c_v(\delta)=1$. For $\lambda_+$,
\cref{lem:do-gw} with $N=\ker\lambda_+\cong N^*$ and the self-annihilating
$\lambda_+$-conditions gives $\prod_vc_v(\lambda_+)=1$ over all places, and $c_v(\lambda_+)=1$ at
finite $v\nmid p$ (by the proof of \cref{lem:do-norm-condition}, which gives
$\operatorname{cg}_v(B^+)=\operatorname{cg}_v(A^+)$); so $\prod_{v\mid p\infty}c_v(\lambda_+)=1$,
and hence $\prod_{v\mid p\infty}c_v(\mu_+)=1$.
For the parity, compare $S_s$ with $\Sel_p(J^s)$ through \cref{lem:do-gw}, as in
\cite[Corollary~4.6]{MR07}: the codimensions at split places are
equal for both signs, and at nonsplit places the conditions agree
(\cref{lem:do-norm-condition}) except for the minus sign at the
special collision, where the codimension against the good condition is exactly one:
$\Kum_p$ has kernel $pJ^-(k_v)\subset N_-J_D^-(k_v)$,
so \cref{lem:do-norm-condition} gives codimension $n_-=1$.
\end{proof}

From now on the cover with $s_++s_-\equiv e\pmod 2$ is retained.

\subsection{Deck twists and Selmer groups}\label{sec:do-cuts}\label{sec:do-switch}

The retained cover is changed by \emph{deck twists}, that is, twists by powers of $\sigma$.
They are ramified at \emph{fresh} primes, that is, primes outside the protected set, taken split
in $E$; they are trivial at the protected places and unramified elsewhere. The protected set is
enlarged to contain the infinite places, the places above $2p$, the prescribed places, the bad
places, the ramification of the data in use and the previous twists. Include also places of bad branch reduction and of nonzero local
$\alpha$. At protected places the local scaling isomorphism respects
the kernel modules and $[\mathcal F]$ by
\cref{lem:do-isogenies,lem:do-target}, hence preserves the local
solutions with zero obstruction. Elsewhere, except at the new
ramified primes, an unramified twist retains good reduction:
descend the smooth proper model with its deck action along the
unramified splitting extension. The Kummer conditions for the four
isogenies and their two-step composites are unramified on the same
modules. Local solutions then exist since $b$ is unramified;
their obstructions vanish by good reduction,
\cref{lem:index-kernel}(ii) and \cref{lem:do-target}(ii). Twists of this kind are used for Selmer ranks of
cyclic covers in \cite[\S4]{Yu16}; compare \cite[Proposition~4.9]{SW}. At a fresh
prime, with a prime of $E$ above it identifying the signs, and Frobenius
$\phi$, write $N_\phi=N/(\phi-1)N=H^1_{\mathrm{ur}}(N)$. The first
sequence of~\eqref{eq:do-kernel-seqs} and its dual give
$\Delta\colon W^\phi\to V_\phi$ and $\Delta'\colon V^\phi\to W_\phi$,
adjoint up to sign (pair Frobenius differences of lifts with
fixed points in the dual sequence). For fixed actions on $V$
and the branch points, postcomposing Frobenius with a translation
$n$ changes $\Delta$ by $W^\phi\hookrightarrow W\xrightarrow{n}
V\to V_\phi$. Every such map lifts and extends linearly, and all
$n$ occur by \cref{prop:do-translation}. Always
$\Delta t=[a_B(\phi)]$. For an accompanying tuple prescription
fix the required value on $t$ before extending: lift the desired
change there by the actual difference of the two $a_B$ values,
and use the compatibility criterion over $k(V)E$ (first take
one lift of the prescribed action on $V$ over $E$). Put $w=\dim W^\phi$. The change of the local
conditions at such a prime is called a \emph{switch}; it is called \emph{neutral}, a
\emph{$\mu$-switch} or a \emph{$\lambda$-switch} according as $w=d_\phi$, $w=d_\phi+1$ or
$w=d_\phi-1$, and \emph{ordinary} if $\phi$ acts on the branch points by an ordinary
permutation. The names neutral, $\mu$-switch and $\lambda$-switch also require that $\Delta$
be an isomorphism, surjective or injective, respectively.

\begin{lemma}\label{lem:do-local-switch}
If inertia acts by $\sigma^u$, $p\nmid u$, the new conditions for
$\lambda_+$, $\mu_+$ have the old dimensions and meet the old ones in
$\operatorname{im}\Delta$, $\operatorname{im}\Delta'$, of codimensions $d_\phi-\rk\Delta$ and $w-\rk\Delta$, respectively,
in either corresponding condition, where $w=\dim W^\phi$.
In particular the following choices give the indicated codimensions:
\begin{equation}\label{eq:do-switch-table}
\begin{array}{c|c|cc}
 & \Delta & \lambda & \mu\\ \hline
 w=d_\phi\ (\text{neutral}) & \text{isomorphism} & 0 & 0\\
 w=d_\phi+1 & \text{onto} & 0 & 1\\
 w=d_\phi-1 & \text{injective} & 1 & 0
\end{array}
\end{equation}
\end{lemma}

\begin{proof}
Choose the prime over the fresh split place to identify signs,
and a tame generator normalized by $\zeta_p$. Over the totally
ramified degree-$p$ extension trivializing this local twist, a
twisted target point reduces on the old good model to a deck-fixed
point, thus a $\delta$-kernel point, fixed by Frobenius since
deck powers act trivially there. Indeed $\sigma+1$ is a unit.
It lifts uniquely in the old $\delta$-kernel by finite étaleness,
and this lift is rational also on the twist. The remaining
formal subgroup is uniquely $p$-divisible even on twisted
invariants, so contributes no boundary for these isogenies
or their composites.

For $\lambda_+$ one can thus take $x\in T_+^\phi$ as representative,
with $\lambda_+y=x$. Then $\delta^2 y=0$, old inertia fixes $y$,
and twisted inertia gives
\[
 (\sigma^u-1)y=(u/2)\delta y=(u/2)\mu_+ x.
\]
Indeed $\delta\equiv2(\sigma-1)$ modulo $(\sigma-1)^2$,
and $\delta^2$-torsion is killed by $p$, also for $p=3$.
This vanishes precisely when $x\in W^\phi$; then $y\in R_+$
and the unramified boundary is $\Delta x$.
The inertia image is $\ker\Delta'$ by the second sequence of
\eqref{eq:do-kernel-seqs} in split identification. Likewise for
$\mu_+$ take $x\in R_-^\phi$ and $\mu_+ y=x$; inertia gives
$(u/2)\lambda_- x$, ranging over $\ker\Delta$. It vanishes
precisely for $x\in iV^\phi$, when the boundary is $\Delta' x$.
These unramified images are exactly the intersections with the
old conditions. By adjointness $\rk\Delta'=\rk\Delta$, so adding
the respective inertia dimensions to these ranks gives
$d_\phi,w$, the old unramified dimensions. The table follows
and the same argument applies to the other signs.
\end{proof}

So old $\mu$-classes persist at a $\mu$-switch with $\ker\Delta=\langle
x\rangle$ iff their Frobenius values pair to zero with $x$, and old $\lambda$-classes at a
$\lambda$-switch iff they lie in $\operatorname{im}\Delta$; an old class that does not persist is
called a \emph{witness} for the switch. If $\Delta$ is onto and some cycle has length prime to $p$, then
$[b(\phi)]$ projects to zero in $W_\phi$: immediately for $e=0$
since $b=ia$, and by \cref{lem:do-branch-module}(iii) for $e=1$.
But $V_\phi\to(R_+)_\phi$ is zero by surjectivity of $\Delta$,
so $b$ is locally zero in cohomology (it is unramified on the
unchanged kernel), hence locally Kummer for the new composite.
That cycle gives a prime-to-$p$ zero-cycle upstairs, even after
twisting. Since $\alpha$ vanishes locally at this fresh prime, \cref{lem:do-target}(ii) gives a
local zero-obstruction solution. This preserves the solution and
$b$ clauses of \eqref{eq:do-local-sol}; the $\lambda$-conditions
are unchanged by surjectivity, so the retained coordinates persist.
For $e=0$ local triviality of $b$ under this surjectivity does
not need any condition on cycle lengths; the zero-obstruction
assertion at an all-divisible prime (one whose Frobenius has all its cycle lengths on the branch points divisible by $p$) needs a separate argument. An \emph{anti character} of $\Gal(N/E)$, for $N/k$ finite Galois
containing $E$, is an additive character to $\F_p$ negated by
conjugation by a lift of the involution of $E/k$.

\begin{lemma}\label{lem:do-global-twist}
If $N\supset E$ is finite Galois over $k$ and $\phi_1,\phi_2\in\Gal(N/E)$
agree on all anti characters, they are Frobenius elements at two fresh
places of a twist ramified exactly there (among unprotected places), with
opposite prescribed nonzero tame exponents, using chosen primes above the split places. In particular any switch can be
paired with a neutral ordinary one, since $\Gal(K/E)$ has no nonzero anti
character.
\end{lemma}

\begin{proof}
Use a conjugation-stable ray modulus of $E$ supported over all
finite protected places, deep enough that congruence to one
implies a local $p$th power there. Let $L/E$ be the class field
of the minus quotient of the exponent-$p$ ray class group.
It is Galois over $k$ by stability; $L\cap N$ is anti over $E$,
so the two elements agree there. Extend them to $NL$ with equal
restriction to $L$ and apply Chebotarev over $k$, choosing primes
above the two distinct fresh primes to give those representatives.
They split in $E$. If $I$ is the quotient of the two chosen
prime ideals of $E$, its ray class modulo $p$ has zero minus part.
Thus $I/\bar I$ is trivial in the full ray group modulo $p$;
after multiplication by a $p$th power ideal prime to the modulus
it has a generator $z$ congruent to one there.

The multiplier $z/\bar z$ has norm one and valuations $2,-2$
modulo $p$ at the chosen ideals. Raise it to a power realizing
the desired exponents: using a geometric $p$th root for the
scaling identifies the change of action with the local Kummer
deck power in both orientations, up to the same overall sign.
The twist is trivial at protected places by the local power
condition and injectivity of restriction through degree at most
two on $H^1(-,\F_p(\eta))$. Elsewhere away from the chosen
places the valuations are multiples of $p$ and the residue
characteristic is not $p$, so the twist is unramified as $E/k$
is unramified there.

An anti character on $\Gal(K/E)$ restricts on
$\Gal(K/k(V)E)$ through evaluation on $t$ by
\cref{prop:do-translation}; a lift of conjugation fixing $V$
acts trivially on this quotient since $a_B$ has plus sign.
Thus the restriction vanishes. On the remaining quotient
$G$ conjugation by that lift again acts trivially, so the
character is zero. Consequently $K\cap L=E$. For a single
prescribed first switch with extra data one can thus match its
ray value at a second prime while prescribing on $K$ an ordinary
neutral element with trivial action on $V$ (\cref{prop:do-translation},
$w=d$, $\Delta$ invertible); no arbitrary second prescription
on the extra data is asserted.
\end{proof}

The two fresh places of a twist as in \cref{lem:do-global-twist} are called a \emph{matched pair}.
Put $\mathcal T=\Kum_{\mu_-}iV(k)\subset H^1(k,W^-)$, and write $I_\pm\subset H^1(k,W^\pm)$ for
the classes inflated from $K$; if $e=0$, write $k(a)$ for the field cut out by $a$, and put
$\Omega=Kk(a)$.

\begin{lemma}\label{lem:do-rational}
On every twist $R_+(k)=iV(k)$, $T_+(k)=W(k)=\langle t\rangle$,
$R_-(k)=T_-(k)=W^-(k)=0$; so $\mathcal T$ is
a $\nu$-dimensional subspace of $U_-$, $[a_B]\in S_+$ (\cref{con:do-field}) is a rational
boundary, and, on every twist on
which~\eqref{eq:do-local-sol} holds, $[c]\in U_+$ if
$e=1$. One has $I_+=\langle c\rangle+t\,H^1(\Gal(K/k),\F_p)$ and
$I_-=\mathcal T$; for $e=0$ the classes of $H^1(k,W)$ inflated from $\Omega$ form
$\langle c\rangle+t\,H^1(\Gal(\Omega/k),\F_p)$, and $\Omega$ has no anti character over $E$. For $K'=K$, and for $K'=\Omega$ if $e=0$, a class of $H^1(k,W^\pm)$ not inflated from
$K'$ restricts on $G_{K'}$ to a homomorphism whose image contains $t$.
\end{lemma}

\begin{proof}
By \cref{lem:do-isogenies} the modules $V^\pm$, $W^\pm$, $R_\pm$,
$T_\pm$, the maps between them, and $K$ do not depend on the twist; only
the local conditions do. Let $(\,,\,)\colon R_+\times T_-\to\mu_p=\F_p$
be the Cartier pairing of~\eqref{eq:do-kernel-seqs}; it is
$G_k$-equivariant, $V$ and $W^-$ annihilate each other, and it induces
perfect pairings $(\,,\,)$ of $W=R_+/V$ with $W^-$ and $(\,,\,)_V$ of $V$
with $T_-/W^-=V$.

\emph{The group.} Put $\Gamma=\Gal(K/k)$. By
\cref{prop:do-translation}, with $K_0$ as there, $\Gal(K/K_0)=\Lambda$, $\Gal(K_0/k(V)E)=\mathfrak S$ and
$K\cap M=k(V)E$; here $n\in\Lambda$ acts on $R_+$ by $x\mapsto x+n(\lambda_+x)$, and conjugation by
$g\in \Gamma$ becomes $n\mapsto gng^{-1}$. As $E$ is disjoint from $k(V)$,
$\Gal(k(V)E/k)=G\times C_2$, and some $\tau\in \Gamma$ is trivial on $V$
with $\eta(\tau)=-1$.

\emph{Rational points.} The group $W(k)$ lies in $W^{\mathfrak S}=\langle t\rangle$
and $t$ is rational, so $W(k)=\langle t\rangle$. On $W^-$,
$\mathfrak S\subset\Gal(K/E)$ acts as on $W$ while $\tau$ acts on $t$ by
$-1$, so $W^-(k)=0$; $\tau$ acts on $V^-$ by $-1$, so $V^-(k)=0$. Hence
$R_-(k)=0$ and, from $0\to W\to T_+\to V^-\to0$, $T_+(k)=W(k)$. Let
$n\in\Lambda$, $x\in R_+$ and $\tilde\theta\in T_-$ over $\theta\in V$. Since
$(nx,n\tilde\theta)=(x,\tilde\theta)$, $nx=x+n(\lambda_+x)$, $n\tilde\theta-\tilde\theta\in W^-$ and $V\perp W^-$,
\[
  (\lambda_+x,\,n\tilde\theta-\tilde\theta)=-(n(\lambda_+x),\theta)_V .
\]
If $\tilde\theta$ is rational the left side vanishes for all $n$ and $x$;
as the values $n(\lambda_+x)$ fill $V$, $\theta=0$. So $T_-(k)\to V(k)$ is
zero and $T_-(k)=W^-(k)=0$. Likewise a rational lift $\tilde t\in R_+$
of $t$ would give $n(t)=n\tilde t-\tilde t=0$ for all $n$; so
$R_+(k)=iV(k)$, and the boundary $a_B$ of $t$
(\cref{lem:do-branch-module}(i)) satisfies $a_B(n)=n(t)$ on
$\Lambda$.

As $T_-=\mu_-^{-1}(iV)$ and $R_+=\lambda_+^{-1}(W)$, $\Kum_{\mu_-}$
on $iV(k)\subset A^+(k)$ is the boundary of $0\to W^-\to T_-\to V\to0$,
injective on $V(k)$ since $T_-(k)=0$, and $[a_B]=\Kum_{\lambda_+}(t)$
with $t\in B^+(k)$. Kummer images of rational points lie in the Selmer
groups; so $\mathcal T\subset U_-$ has dimension $\nu$ and
$[a_B]\in S_+$. Let $e=1$, on a twist on which~\eqref{eq:do-local-sol}
holds. For each $v$, $[b]_v=\Kum_\delta(Y_v)$ with
$Y_v\in A^-(k_v)$; mapping the Kummer sequence of $\delta=\mu_+\lambda_+$
to that of $\mu_+$ by $\lambda_+$ gives
$\lambda_{+*}[b]_v=\Kum_{\mu_+}(Y_v)$, and $\lambda_+b=-c$
(\cref{lem:do-branch-module}(i)); so $[c]\in U_+$.

\emph{Equivariant maps on $\Lambda$.} Let $\varrho_-\colon W^\vee\to W^-$
be the $\Gamma$-isomorphism with $(w,\varrho_-\xi)=\xi(w)$, and
$\varrho_+\colon W^\vee\to W$ the same linear map, so that
$\varrho_+(g\xi)=\eta(g)\,g\,\varrho_+(\xi)$. Both are
$\mathfrak S$-isomorphisms, so by
$\operatorname{End}_{\mathfrak S}(W)=\langle1,t\ell\rangle$
(\cref{lem:do-branch-module}(ii)) the space
$\operatorname{Hom}_{\mathfrak S}(W^\vee,W^\pm)$ is spanned by
$\varrho_\pm$ and the rank-one map $\xi\mapsto\xi(t)\,t$. As $\mathfrak S$
is trivial on $V$, every $\mathfrak S$-map $\Lambda\to W^\pm$ is, for
unique $\psi,\chi\in V^\vee$,
\[
  f_{\psi,\chi}(n)=\psi(n(t))\,t+\varrho_\pm(\chi\circ n).
\]
For $g\in \Gamma$ the map $n\mapsto g\,f_{\psi,\chi}(g^{-1}ng)$ is
$f_{\psi\circ g^{-1},\,\eta(g)\chi\circ g^{-1}}$ for $W$ and
$f_{\eta(g)\psi\circ g^{-1},\,\chi\circ g^{-1}}$ for $W^-$. Applying
$\tau$, the $\Gamma$-maps are $f_{\psi,0}$ for $W$ and $f_{0,\chi}$ for
$W^-$, with $\psi,\chi\in(V^\vee)^G$. All occur: $t\,(\psi\circ
a_B)$ restricts to $f_{\psi,0}$, and for $\theta\in V(k)$ the display shows
that $\Kum_{\mu_-}(\theta)$, $n\mapsto n\tilde\theta-\tilde\theta$, restricts to
$f_{0,\chi}$ with $\chi=-(\,\cdot\,,\theta)_V$; these $\chi$ fill
$(V^\vee)^G$.

\emph{Inflation.} As $G_K$ is trivial on $W^\pm$, inflation identifies
$H^1(\Gamma,W^\pm)$ with the classes inflated from $K$. Let
$z\in H^1(\Gamma,W^\pm)$. Since $z(gng^{-1})=g\,z(n)$ for $n\in\Lambda$, its
restriction to $\Lambda$ is a $\Gamma$-map; after subtracting some
$t\,(\psi\circ a_B)$, resp.\ an element of $\mathcal T$, $z|_\Lambda=0$
and $z$ is inflated from $\Gal(K_0/k)$. There $c$ is a cocycle, and
$H^1(\mathfrak S,W)=\F_p\,c$ (\cref{lem:do-branch-module}(ii)).
For $W$, subtracting a multiple of $c$ gives $z|_{\mathfrak S}=0$, so $z$
is inflated from $H^1(G\times C_2,W^{\mathfrak S})=t\,H^1(G
\times C_2,\F_p)$; thus $z\in I_+$, and $I_+\subset H^1(\Gamma,W)$, since $c$ is a cocycle and $t$ is rational.
For $W^-$, $z|_{\mathfrak S}=\varepsilon c$ in
$H^1(\mathfrak S,W^-)=H^1(\mathfrak S,W)$. Conjugation by $\tau$ fixes
restrictions of classes on $\Gal(K_0/k)$; for the coefficients $W$ it
therefore fixes $c|_{\mathfrak S}$, so for $W^-$ it multiplies it by
$\eta(\tau)=-1$. Hence $\varepsilon=0$, and $z$ is inflated from
$H^1(G\times C_2,(W^-)^{\mathfrak S})=t\,H^1(G\times
C_2,\F_p(\eta))$, which is $0$ since $C_2=\Gal(k(V)E/k(V))$ has order
prime to $p$ and no invariants on $\F_p(\eta)$. So $I_-=\mathcal T$.

\emph{The field $\Omega$ ($e=0$).} The field $k(a)$ lies
in $K_1\subset M$. As $G_K$ maps onto $\Gal(M/K\cap M)=\Gal(M/k(V)E)$,
$a(G_K)=a(G_{k(V)E})\supset a(G_{k(J[p^2],E)})=V$
(\cref{prop:do-coordinates}), so $a$ identifies
$\Gal(\Omega/K)$ with $V$, equivariantly. For
$z\in H^1(\Gal(\Omega/k),W)$, $z|_{\Gal(\Omega/K)}=\varphi\circ a$ with
$\varphi\colon V\to W$ equivariant; $G_M$ is trivial on $V$ and acts on
$W$ through $\mathfrak S$, so $\varphi=\psi(\,\cdot\,)\,t$ with
$\psi\in(V^\vee)^G$, and $z-t\,(\psi\circ a)$ is inflated from $\Gamma$.
This gives the description of the classes inflated from $\Omega$. A character of
$\Gal(\Omega/k(V)E)$ is $\psi_1\circ a+\psi_2\circ a_B$
($\psi_i\in V^\vee$): it is $\psi_1\circ a$ on $\Gal(\Omega/K)$, and
characters of $\Gal(K/k(V)E)$ factor through its maximal elementary abelian
$p$-quotient, which is $V$ via evaluation on $t$ (\cref{prop:do-translation}); on $\Lambda$ this is
$n\mapsto n(t)=a_B(n)$. Conjugation by a lift of $\tau$ fixes
the values of $a$ and $a_B$ there, so an anti character of
$\Gal(\Omega/E)$ vanishes on $\Gal(\Omega/k(V)E)$; it then factors
through $\Gal(k(V)E/E)$, on which $\tau$ acts trivially, so it is $0$.

\emph{Restrictions.} Let $K'\supset K$ be finite Galois over $k$ (here
$K'=K$ or $\Omega$). By inflation--restriction a class $z$ not inflated
from $K'$ has nonzero restriction to $G_{K'}$, a homomorphism with
$z(gxg^{-1})=g\,z(x)$; its image is a nonzero $G_k$-submodule of
$W^\pm$, hence an $\mathfrak S$-submodule (through $G_M$), which
contains $t$ by \cref{lem:do-branch-module}(ii).
\end{proof}

\begin{lemma}\label{prop:do-complementary}
After finitely many deck twists of the cover retained after \cref{prop:do-parity}, $U_+=\langle ec\rangle$ and
$U_-=\mathcal T$, with $S_\pm$, \eqref{eq:do-local-sol} and, for $e=1$,
the zero-cycles unchanged.
\end{lemma}

\begin{proof}
Each \emph{step} below is a twist of \cref{lem:do-global-twist} at
two fresh primes: a switch at the first, $v$, with Frobenius
$\phi$ prescribed below, and a neutral ordinary switch at the second. By that lemma $\phi$ may be prescribed on any finite Galois
$N\supset K$: as $\Gal(K/E)$ has no anti character, the field cut out by
the anti characters of $\Gal(N/E)$ meets $K$ in $E$, so the second
Frobenius can be neutral ordinary on $K$ and agree with $\phi$ on that
field;
we protect the ramification of the cocycles used. Both switches have
$w\in\{d_\phi,d_\phi+1\}$, so $\Delta$ is onto and the $\lambda$-entry
of~\eqref{eq:do-switch-table} is $0$. A fresh prime splits in $E$; over
its completion the chosen prime of $E$ identifies $A^-$, $B^-$,
$\lambda_-$, $\mu_-$, $W^-$ with $A^+$, $B^+$, $\lambda_+$, $\mu_+$, $W$
($\delta$ is defined over $E$), so \cref{lem:do-local-switch}
applies to both signs. Equal dimensions and codimension $0$ give equal
conditions; so the $\lambda_\pm$-conditions are unchanged, and so are
the $\mu_\pm$-conditions except at $v$. Hence $S_\pm$ are unchanged,
$[a]\in S_+$ and $[y_j]\in S_-$ persist, $u_+-u_-=e-\nu$ persists
(\cref{lem:do-gw}), and, when the first switch is ordinary,
\eqref{eq:do-local-sol} and the zero-cycles persist by the paragraph
after \cref{lem:do-local-switch}; then $[c]\in U_+$ if $e=1$
(\cref{lem:do-rational}), and always $\mathcal T\subset U_-$.

\emph{The criterion at $v$.} Let $\mathcal U_{\rm o}\subset H^1(k_v,W)$ be the old
$\mu_+$-condition, the unramified classes $W_\phi$, and $\mathcal U_{\rm n}$ the new one;
the old and new $\mu_-$-conditions are $\mathcal U_{\rm o}^\perp$ and $\mathcal U_{\rm n}^\perp$, and
correspond to $\mathcal U_{\rm o}$ and $\mathcal U_{\rm n}$ under the identification. Pair $W_\phi$ with
$W^\phi$ by $(\,,\,)$, with $W^-=W$ over $E$; then
pairing with $t$ in either slot is a nonzero multiple of $\ell$
(\cref{lem:do-branch-module}(ii)). For a $\mu$-switch with
$\ker\Delta=\langle x\rangle$, $\mathcal U_{\rm o}\cap \mathcal U_{\rm n}=\operatorname{im}\Delta'$, which
is the annihilator of $x$, as $\Delta'$ is adjoint to $\Delta$ and
injective of rank $w-1$. So a class $z\in U_\pm$ satisfies the new
condition at $v$ iff $(z(\phi),x)=0$; otherwise $z$ is a witness.

\emph{Exact drops.} Suppose $U_+$ has a witness $z_+$ and $U_-$ a
witness $z_-$. Let $z$ lie in the new $U_+$. By global reciprocity
$\sum_{v'}\inv_{v'}(z\cup z_-)=0$, and at $v'\ne v$ the conditions are
unchanged and exact annihilators, so $(z\cup z_-)_v=0$. Here $z_v\in \mathcal U_{\rm n}$
and $z_{-,v}\in \mathcal U_{\rm o}^\perp\smallsetminus \mathcal U_{\rm n}^\perp$, while
$\mathcal U_{\rm o}^\perp\cap \mathcal U_{\rm n}^\perp=(\mathcal U_{\rm o}+\mathcal U_{\rm n})^\perp$ has codimension
$\dim(\mathcal U_{\rm o}+\mathcal U_{\rm n})-\dim \mathcal U_{\rm o}=1$ in $\mathcal U_{\rm o}^\perp$; so
$\mathcal U_{\rm o}^\perp=\langle z_{-,v}\rangle+(\mathcal U_{\rm o}^\perp\cap \mathcal U_{\rm n}^\perp)$; as $z_v\perp
z_{-,v}$ and $z_v\perp \mathcal U_{\rm n}^\perp$, $z_v\perp \mathcal U_{\rm o}^\perp$ and $z_v\in \mathcal U_{\rm o}$. Hence the new $U_+$ is
$\{z\in U_+:(z(\phi),x)=0\}$, of codimension exactly one in $U_+$
because of $z_+$. Exchanging the signs, with $z_+$ in place of $z_-$,
the new $U_-$ is $\{z\in U_-:(z(\phi),x)=0\}$, of codimension one (compare
\cite[Proposition~5.1(ii)]{MR10} and \cite[Proposition~9.10(ii)]{MRDS}).

\emph{Removing $c$ ($e=0$).} Suppose some class of $U_+\cap I_+$ has a
nonzero coefficient of $c$. Take $\phi$ trivial on $M$, with $d+1$
cycles, all of length divisible by $p$; so $w=d+1=d_\phi+1$ and
$[c(\phi)]\ne0$ in $W_\phi$ (\cref{lem:do-branch-module}(iii)).
Choose $x\in W^\phi$ with $(c(\phi),x)\ne0$ and $\Delta$ onto with kernel
$\langle x\rangle$ (as recalled before \cref{lem:do-local-switch}). If $(\phi-1)y=\lambda(\mathbf 1_1-\mathbf 1_2)$, the
entries of $y$ along a cycle of length $L$ form an arithmetic progression
with difference $\pm\lambda$, of sum $Ly_0\pm\lambda L(L-1)/2=0$ as
$p\mid L$; so $\ell(W^\phi)=0$ and $(t,x)=0$. A class $\varepsilon c+t\chi$ in
the new $U_+\cap I_+$ is unramified at $v$, so lies in $\mathcal U_{\rm o}\cap \mathcal U_{\rm n}$ there,
and $0=(\varepsilon c(\phi)+\chi(\phi)t,x)=\varepsilon(c(\phi),x)$ gives $\varepsilon=0$.
Later steps only shrink $U_+$, so from now on $U_+\cap I_+\subset
t\,H^1(\Gal(K/k),\F_p)$. At $v$, $a$ is zero as a cocycle ($\phi$ is
trivial on $M\supset k(a)$), so $[\mathcal L]$ is invariant over $k_v$;
as $\alpha_{k_v}=0$ and $C_{k_v}$, of good reduction, has a zero-cycle
of degree one, subtracting an actual twisted line shows that
$[\mathcal L]$ is an actual twisted line. So $P_v=0$ is a local solution
with $\omega_v=0$; as $b=ia$ and $a$ vanish at $v$,
\eqref{eq:do-local-sol} holds there, and we protect $v$.

\emph{Paired drops.} Suppose $U_+\ne\langle ec\rangle$. As
$\langle ec\rangle\subset U_+$, $\mathcal T\subset U_-$ and
$u_+-e=u_--\nu$, also $U_-\ne\mathcal T$. By
\cref{lem:do-rational} (and the previous paragraph if $e=0$),
$U_+\cap I_+=\langle ec\rangle+(U_+\cap t\,H^1(\Gal(K/k),\F_p))$ and
$U_-\cap I_-=\mathcal T$. Take the first switch ordinary with $d_\phi+3$
cycles (two lengths prime to $p$ in each block, e.g.\ $1,m-1$, or $1$,
$p-1$ and multiples of $p$; these exist for $m$ large, as
$d_\phi+3\ge4$ in each use below), so $w=d_\phi+1$, and
$\Delta$ onto with kernel $\langle x\rangle$, $\ell(x)\ne0$
(\cref{lem:do-branch-module}(iii)); then $(t,x)\ne0$, and
$x\notin\langle t\rangle$ as $\ell(t)=m=0$ in $\F_p$. First fix the
image $\bar\phi$ of $\phi$ in $\Gal(K/E)$ and a plus witness.
(a) If $t\chi\in U_+$ with $0\ne\chi\in H^1(\Gal(K/k),\F_p)$, then
$\chi=\psi\circ a_B$ on $\Gal(K/k(V)E)$ for some $\psi\in V^\vee$, as
in the proof of \cref{lem:do-rational}. If $\psi\ne0$, take
$\bar\phi$ trivial on $V$ and $E$ and $\Delta$ with $\psi(\Delta t)\ne0$
(possible as $t\notin\ker\Delta$); then
$\chi(\bar\phi)=\psi(a_B(\bar\phi))=\psi(\Delta t)\ne0$. If $\psi=0$,
$\chi$ is inflated from $G$; take $\bar\phi$ acting on $V$ as some
$g\in G$ with $\chi(g)\ne0$ and $\dim V^g\ge2$
(\cref{lem:do-characters}). Put $z_+=t\chi$; then
$(z_+(\phi),x)=\chi(\bar\phi)(t,x)\ne0$ for every lift $\phi$.
(b) Otherwise $U_+\cap I_+=\langle ec\rangle$; take $\bar\phi$ trivial on
$V$ and $E$, and $z_+\in U_+\smallsetminus\langle ec\rangle$, which is
not inflated from $K$.
In both cases take $z_-\in U_-\smallsetminus\mathcal T$, which is not
inflated from $K$. Such $\bar\phi$ exist with the prescribed permutation
and $\Delta$, as recalled before \cref{lem:do-local-switch}. Let
$N'$ be the compositum of $K$ and the fields cut out by $z_\pm$, fix a
lift $\tilde\phi\in\Gal(N'/E)$ of $\bar\phi$, and let
$\varpi\in\Gal(N'/K)$. Then $z(\tilde\phi\varpi)=z(\tilde\phi)+\tilde\phi\,z(\varpi)$
and $(\tilde\phi\,z(\varpi),x)=(z(\varpi),\tilde\phi^{-1}x)=(z(\varpi),x)$ as
$x\in W^\phi$, so
\[
  (z(\tilde\phi\varpi),x)=(z(\tilde\phi),x)+(z(\varpi),x).
\]
For $z=z_\pm$ not inflated from $K$, $\varpi\mapsto(z(\varpi),x)$ is a
homomorphism, nonzero because $z(G_K)$ contains $t$
(\cref{lem:do-rational}) and $(t,x)\ne0$; so the $\varpi$ with
$(z(\tilde\phi\varpi),x)=0$ form a coset of a subgroup of index $p$. Two
such cosets do not cover $\Gal(N'/K)$, as $p\ge3$; so some
$\phi=\tilde\phi\varpi$ makes both $z_+$ and $z_-$ witnesses. The step lowers
$u_+$ and $u_-$ by exactly one and keeps $\langle ec\rangle\subset U_+$
and $\mathcal T\subset U_-$. After finitely many steps
$U_+=\langle ec\rangle$ and $U_-=\mathcal T$, with $S_\pm$,
\eqref{eq:do-local-sol} and, for $e=1$, the zero-cycles unchanged.
\end{proof}

Let $S_+^G=S_+\cap H^1(G,V)$ by inflation and
$\mathfrak h=\dim S_+^G\le r=\dim H^1(G,V)$. Over $k(V)E$ the
restriction kernels on $H^1(k,V^\pm)$ are respectively the inflated
$H^1(G,V)$ and zero: use inflation--restriction for
$G\times C_2$ and take $C_2$-invariants, since $p$ is odd and
the second factor acts by the indicated sign. Set
\[
 P_-=\langle y_1,\ldots,y_{\mathfrak h}\rangle,\qquad
 P_+=S_+^G\oplus\langle a_B\rangle\oplus
 \begin{cases}\langle a\rangle & e=0,\\0&e=1.\end{cases}
\]
These are subspaces of $S_\pm$ by \cref{prop:do-complementary,lem:do-rational}.
The displayed moving coordinates (those outside $S_+^G$) jointly
surject onto their copies of $V$ on $G_{k(V)E}$ by
\eqref{eq:do-K1} and the choice of $a_B$ on $G_M$; this proves
directness and independence. Thus the total excess
$s_++s_--(2\mathfrak h+2-e)$ is even by the choice following
\cref{prop:do-parity} and the preservation in \cref{prop:do-complementary}.

\begin{lemma}\label{prop:do-polarization}
After finitely many further twists $S_\pm=P_\pm$, still with
$U_+=\langle ec\rangle$, $U_-=\mathcal T$,
\eqref{eq:do-local-sol} with $j\le r$ replaced by
$1\le j\le\mathfrak h$ in its last clause and,
for $e=1$, the local zero-cycles of degree prime to $p$.
\end{lemma}

\begin{proof}
At each step use a fresh ordinary $\lambda$-switch and a fresh
ordinary neutral compensation by \cref{lem:do-global-twist}, as
in \cref{prop:do-complementary}. Take both Frobenius elements
trivial on $V$ and $E$, with $w=d-1,d$ respectively and $\Delta$
injective: use $d+1,d+2$ cycles, possible since $d\ge4$ and $m$
is large (use two in one block, the rest in the other, all but
the last in each block fixed points). At the first prescribe
$\operatorname{im}\Delta=V_0=\ker\psi$ for a nonzero
$\psi\in V^\vee$, with $0\ne a_B(\phi)\in V_0$.

The local conditions for both $U$'s are unchanged, by
\eqref{eq:do-switch-table} at split places. So is the inflated
intersection $S_+^G$, since the inflated classes localize to zero
at both primes. On either $S_s$ only the first prime changes the
condition, in codimension one. An old class persists exactly when
its value at $\phi$ lies in $V_0$. The common subgroup has
codimension one on the old side if some class fails this test,
zero otherwise; on the new side it likewise has codimension at
most one. For each sign the old and new Selmer
dimensions have opposite parities by \cref{lem:do-gw}.
Thus the change is $-1$ if there is a failure, $+1$ otherwise
(compare \cite[Proposition~7.1(ii)]{KMR}).

The choices are as follows. Restrict a tuple of representatives for the
current classes to $G_{k(V)E}$. They are homomorphisms there;
their joint image is stable under conjugation by a lift of the
nontrivial element over $k(V)$ in $\Gal(k(V)E/k(V))$, acting by
$(1,-1)$. Projection by the two idempotents shows the images of
the two signs can be prescribed independently.

For $f\in S_s\smallsetminus P_s$ write $D_s$ for the tuple of
moving coordinates of $P_s$. It can be arranged that $\psi D_s=0$
coordinatewise but $\psi f\ne0$ at the desired element.
If $f$ is nonzero on $\ker D_s$, choose $\psi$ nonzero on that
image. Otherwise $f$ is a sum of linear maps of the coordinates;
one is nonscalar, since scalar maps alone would put $f$ in $P_s$
up to the inflation already accounted for. Choose $\psi$ not a
left eigenvector of that map, so its composite does not vanish
on $\ker\psi$. In either case one may also demand $\psi(z)\ne0$
for one given nonzero $z\in V$. Indeed the union of the
eigenspaces of a nonscalar map has at most $p^{d-1}+p-1$
elements (distinct eigenspaces sum directly), and even adding
a hyperplane gives fewer than $p^d$; in the first case just avoid
two hyperplanes. On the plus side one can simultaneously demand
$a_B(\phi)\ne0$: after the protected linear conditions,
$a_B=0$ and, if imposed, $\psi f=0$ are proper subspaces and
cannot cover; use surjectivity of $D_+$ and $V_0\ne0$.

Realize the tuple with the chosen permutation by extending
$t\mapsto a_B(\phi)$ to an isomorphism $W^\phi\to V_0$ and
using \cref{prop:do-translation} for $\Delta$ and this tuple.
If $e=0$, $a(\phi)\in V_0$ implies $[b(\phi)]=0$ in $(R_+)_\phi$
by the coinvariant sequence. If $e=1$, $[c(\phi)]=0$ in $W_\phi$
by ordinariness, so $[b(\phi)]$ comes from $V_\phi$; make it
zero by the last assertion of \cref{prop:do-translation}, fixing
the tuple and branch action. At the compensation prime the same
vanishing is automatic since $\Delta$ is onto. The cocycle is
unramified there and at the first prime in the unchanged kernel,
so local triviality gives the new Kummer conditions. At both,
an ordinary cycle gives a prime-to-$p$ zero-cycle upstairs,
hence the zero-obstruction solutions by \cref{lem:do-target}
since $\alpha$ vanishes there. Elsewhere use the protected or
unramified identifications as in \cref{sec:do-switch}.

While $S_+\ne P_+$ make one such plus class fail, taking all
current minus values zero. Plus drops and minus gains one.
Once $S_+=P_+$, the remaining minus excess is even.
If positive, make a minus class fail while keeping $P_\pm$.
Minus drops and plus gains a class $f'$ whose inertia value
$z$ on some inertia element at this first prime is nonzero:
otherwise it would already meet the old unramified condition.
All protected plus classes vanish on that inertia. For another
minus class outside $P_-$ choose the next test with $\psi(z)\ne0$.
To the protected plus prescription add a multiple of the former
inertia tuple on the plus side, so that $\psi f'\ne0$, and leave
the minus prescription unchanged. This uses independence of signs
and only the tuple values, at a new prime. Both groups drop by one,
returning plus to $P_+$. Iteration removes the minus excess.
\end{proof}

\subsection{The Cassels--Tate pairing and the rational boundary}\label{sec:do-pairing}

For isogenies $f\colon X\to Y$, $g\colon Y\to Y'$ use
$0\to X[f]\to X[gf]\xrightarrow{f}Y[g]\to0$ with the Kummer
conditions. Locally a $g$-boundary lifts to the composite boundary
of the same point. A class in $H^1(k_v,X[f])$ satisfies the
$f$-condition exactly when its image satisfies the composite one:
both test vanishing of the same class in $H^1(k_v,X)$. Thus
$\Sel_f(X)\to\Sel_{gf}(X)\to\Sel_g(Y)$ is exact at the middle.
The obstruction pairing on
$\Sel_g(Y)\times\Sel_{f^\vee}(Y^\vee)$ is induced by Cassels--Tate
on $\Sha(Y)\times\Sha(Y^\vee)$ and has left kernel the image
from $\Sel_{gf}(X)$ \cite[Theorem~1.3 and \S6.1,
including Proposition~6.1]{MS21}.

\begin{proposition}\label{prop:do-composite-selmer}
(i) $S_+\to\Sel_\delta(A^+)$ has kernel $\langle a_B\rangle$, and
$\Sel_\delta(A^+)=iS_+^G\oplus\langle[b]\rangle$.
(ii) $\mu_+\colon\Sel_\delta(B^+)\to S_-$ is onto with kernel
the image of $U_+$. For $1\le j\le\mathfrak h$ there are cocycles
$\widetilde y_j\in Z^1(k,T_+)$ of Selmer classes projecting to
$y_j$ as cocycles.
(iii) If $e=0$, $\mu_-\colon\Sel_\delta(B^-)\to S_+$ is an
isomorphism. In particular a Selmer cocycle
$\widetilde a\in Z^1(k,T_-)$ can be chosen projecting exactly to $a$.
\end{proposition}

\begin{proof}
(i) For $f=\lambda_+$, $g=\mu_+$ the kernel on $H^1$ is
the boundary of $W(k)=\langle t\rangle$, namely
$\langle a_B\rangle$ by \cref{lem:do-branch-module,lem:do-rational};
it already lies in $S_+$. Use \cref{prop:do-polarization}.
If $e=0$, $U_+=0$ and $ia=b$, giving the direct sum.
If $e=1$, the image of $S_+$ is $iS_+^G$, and $[b]$ is Selmer
and projects to $-c$, generating $U_+=\langle c\rangle$.
Here $[c]\ne0$ by restriction over $k(V)E$ and inflation of
the nonzero class for $\mathfrak S$.

(ii) Take $f=\mu_+$, $g=\lambda_-$. Since
$\mu_+^\vee=-\mu_-$ the other argument of the obstruction
pairing is $U_-=\mathcal T$, consisting of rational boundaries
and hence zero in $\Sha((A^-)^\vee)=\Sha(B^-)$. Thus the projection is
onto, and middle exactness gives the kernel. If a representative
projects to $y_j+\mathrm dx$, lift the geometric $x\in V^-$ to
$Y\in T_+$ and subtract $\mathrm dY$; this changes no Selmer class.

(iii) For $f=\mu_-$, $g=\lambda_+$ the other argument is
$U_+=0$, giving surjectivity. The kernel is the image of $U_-$,
but $\mathcal T$ consists exactly of the boundaries of $iV(k)$
in the second sequence of \eqref{eq:do-kernel-seqs} for $s=+$,
so maps to zero. The same representative adjustment gives a
Selmer lift projecting exactly to $a$.
\end{proof}

The pairing for $0\to T_-\to B^-[\delta^2]\xrightarrow{\delta}T_+\to0$,
with $T_-^\vee=R_+$, pairs $\Sel_\delta(B^+)$ with $\Sel_\delta(A^+)$ via
the Cassels--Tate pairing on $\Sha(B^+)\times\Sha(A^+)$. With the lifts
$\widetilde y_j$ it gives an $\mathfrak h\times(\mathfrak h+1)$ matrix
$\Psi\colon S_-\times\Sel_\delta(A^+)\to\F_p$, with columns a basis of
$iS_+^G$ and $[b]$. It is independent of the lifts. The entries depend only on the classes of the
$\widetilde y_j$ in $\Sel_\delta(B^+)$, and two lifts of $y_j$ differ by an element of
$\ker\mu_+$, the image of $U_+$ (\cref{prop:do-composite-selmer}(ii)). If $e=0$, then $U_+=0$ (proof
of \cref{prop:do-composite-selmer}(i)), and the class of the lift is unique. If $e=1$, then
$U_+=\langle c\rangle$ with $c=-\lambda_+[b]$ (same proof), so changing the lift of $y_j$ adds to
the $j$th row a multiple of the pairing with the image $-\lambda_+\bar b$ of $c$ in $\Sha(B^+)$, where
$\bar b$ is the image of $[b]$ in $\Sha(A^+)$. This pairing vanishes on both kinds of columns. For a
column $z\in iS_+^G$, with image $\bar z$ in $\Sha(A^+)$, functoriality of the Cassels--Tate pairing
for the polarization $\lambda_+$ gives $\langle\lambda_+\bar b,\bar z\rangle=\pm\langle\bar
b,\lambda_+\bar z\rangle$, and $\lambda_+\bar z=0$, as $z$ comes from $S_+=\Sel_{\lambda_+}(A^+)$. For
the column $[b]$, $\langle\lambda_+\bar b,\bar b\rangle=0$ by alternation at odd $p$
\cite[Corollary~6]{PS99}. We make
the $iS_+^G$-columns the identity and the last column zero, using matched
pairs of fresh primes with ordinary permutations, trivial action on
$K_1$, $w=d$, $\Delta$ an isomorphism; they are neutral and keep the
$\widetilde y_j$ (and a specified lift $\widetilde a$ in
\cref{prop:do-composite-selmer}(iii)), since
$(T_+)_\phi\cong(V^-)_\phi$. For a row $\widetilde y$ and a column
cocycle $z$ choose a normalized cochain $\rho$ (a cochain is \emph{normalized} if it vanishes
whenever one of its arguments is $1$) with $\mathrm
d\rho=\widetilde y\cup z$. Here the pairing on $T_+\times R_+$, written row first
(transpose the notation of \cref{prop:do-last-column}), is
the twist of the
one on $T_-\times R_+$, with values in $\F_p(\eta)$.
Such a primitive exists: over $E$ the signs identify, and the
two local composite Kummer conditions are exact annihilators by
\cref{lem:do-isogenies} and \cite[Proposition~6.1]{MS21}
(the dual composite is the opposite one up to sign). The row
and column restrict into these local conditions, so the cup is
locally zero over $E$. It is zero over $E$ by Brauer localization
there, using $\zeta_p$, then over $k$ by restriction and
corestriction, since $2$ is prime to $p$. For $z=ix$,
$x$ a basis cocycle of $S_+^G$ or $x=a$ if $e=0$, the cup cocycle
is $\pm y_j\cup x$ by \eqref{eq:do-kernel-seqs} and the exact
projection of $\widetilde y_j$, with one fixed sign. For these
entries take $\rho$ through $M$ by \cref{con:do-field}.

\begin{lemma}\label{lem:do-pairing-change}
Protect the ramification of all old data and finite cochains
in the proof before choosing the primes. Let the deck twist $\kappa\in Z^1(k,\F_p(\eta))$ be locally
trivial at the protected places and ramified elsewhere precisely
at a matched pair as in the preceding paragraph (ordinary, fixing
$K_1$, with $\Delta$ invertible), with Frobenius $\phi_1,\phi_2$
and tame exponents $u,-u$. For $z=ix$ as above, the entry $\Psi(\widetilde y,ix)$ changes by
$\pm(u/2)(\rho(\phi_1)-\rho(\phi_2))$, with the same sign for all
entries.
\end{lemma}

\begin{proof}
On $B^-[\delta^2]$ one has $(\sigma-1)^2=0$ since $\sigma+1$
is a unit, so $\delta=2(\sigma-1)$ there; also $p=0$.
Use a cochain $f$ lifting $\widetilde y$ in this module and
$\mathrm d\epsilon=\mathrm df\cup z$ in $\bar k^\times$,
written additively. By \cite[Definition~3.2]{MS21} the entry is
the sum of the local invariants of
$(f-f_v)\cup z-\epsilon$, for local Kummer cocycles $f_v$
lifting the row exactly (adjust by coboundaries).
With the same geometric $f$ the new action
$\sigma^{\kappa(g)}g$ gives
\[
 \mathrm d^{\mathrm{new}}f-\mathrm df
 =\tfrac12\kappa\cup\widetilde y,\qquad
 \epsilon^{\mathrm{new}}=\epsilon-\tfrac12\kappa\cup\rho .
\]
Indeed only the first term of the differential changes, by
$\tfrac12\kappa(g)\delta(g f(h))$ on $(g,h)$, and the second
formula follows by the cup differential rule. Here the sign
twists cancel in $\kappa\cup\rho$, and the identification
$\F_p(\eta)\otimes T_+\simeq T_-$ is used in
$\kappa\cup\widetilde y$.

At a protected place write $\kappa=\mathrm d\vartheta$ locally,
not necessarily zero as a cocycle. Transport $f_v$ by
$\sigma^{-\vartheta}$, which intertwines the actions.
The change of local cochain is
$\tfrac12(\vartheta\cup\widetilde y\cup z+
\mathrm d\vartheta\cup\rho)=\tfrac12\mathrm d(\vartheta\cup\rho)$.
At other unchanged good places use unramified lifts:
the difference is unramified with values in $\mu_p$ and
contributes zero. At each fresh prime $z=ix=0$ locally as
a cocycle since Frobenius fixes $K_1$. Thus $\rho$ is locally
an unramified character and only $\tfrac12\kappa\cup\rho$
contributes. The tame--unramified cup formula gives the claimed
difference with one sign throughout (fixed $\zeta_p$, ordering
and oriented primes as in \cref{lem:do-global-twist}). For quadratic twists and $p=2$, compare
\cite[Proposition~3.3]{Morgan23}.
\end{proof}

\begin{lemma}\label{lem:do-independence}
(i) The classes $y_j\cup x$, for $x$ in a basis of $H^1(G,V)$ and, if $e=0$, for $x=a$,
are independent in $H^2$ of~\eqref{eq:do-K1}.
(ii) If $N_1/N_0$ are finite Galois over $k$, $N_0\supset E$, and $\rho_i$ are normalized $\F_p(\eta)$-valued cochains on
$\Gal(N_1/k)$ whose differentials are inflations of normalized
two-cocycles with independent classes on $\Gal(N_0/k)$, then
the $\rho_i$ can be prescribed jointly on an element of
$\Gal(N_1/N_0)$ killed by every anti character of $\Gal(N_1/E)$.
\end{lemma}

\begin{proof}
Write $\langle\ ,\ \rangle\colon V^-\times V\to\F_p(\eta)$ for the Weil
pairing through which the cups $y_j\cup x$ are formed; it is perfect, and
$\langle gv,gw\rangle=\eta(g)\langle v,w\rangle$ as $\mu_p\subset k$.

(i) Write the elements of~\eqref{eq:do-K1} as $(n,g)$ with
$n=(n_0,n_1,\dots,n_r)\in V^{1-e}\oplus(V^-)^r$ ($n_0$ absent if $e=1$)
and $g\in G\times C_2$, identified with $(0,g)$; then $a(n,g)=n_0$,
$y_j(n,g)=n_j$, classes from $G$ are inflated by cocycles vanishing
on the translations $n$ (the normal vector subgroup
$V^{1-e}\oplus(V^-)^r$ of \eqref{eq:do-K1}), and the translations act trivially on $V$,
$V^-$, $\F_p(\eta)$. Suppose
\[
  \textstyle\sum_jy_j\cup x_j+\sum_j\lambda_j\,y_j\cup a=\mathrm df_0,
  \qquad x_j\in Z^1(G,V),\ \lambda_j\in\F_p ,
\]
where the second sum is absent if $e=1$.
On pairs of translations the left side is the bilinear form
$Q(n,n')=\sum_j\lambda_j\langle n_j,n'_0\rangle$, while the
coboundary of a function on an abelian group with trivial action is
symmetric. For $n$ with only $n_j=v$ and $n'$ with only $n'_0=w$ nonzero,
$\lambda_j\langle v,w\rangle=Q(n,n')-Q(n',n)=0$; so every
$\lambda_j=0$. Now $\sum_jy_j\cup x_j$ vanishes on pairs of
translations, so $f_0$ is a homomorphism on them; write
$f_0(n)=\langle n_j,w_j\rangle$ ($w_j\in V$) for $n$ supported in the
$j$th minus coordinate. For such $n$ and $g\in G\times C_2$,
the left side vanishes at $(g,n)$ as $y_{j'}(g)=0$, and takes the value
$\langle gn_j,x_j(g)\rangle$ at $(gng^{-1},g)$; as $gng^{-1}$ acts
trivially, $\mathrm df_0(gng^{-1},g)-\mathrm df_0(g,n)=f_0(gng^{-1})-gf_0(n)$.
Hence
\[
  \langle gn_j,x_j(g)\rangle=\langle gn_j,w_j\rangle-\eta(g)\langle n_j,w_j\rangle
  =\langle gn_j,w_j-gw_j\rangle
\]
for all $n_j$, so $x_j(g)=(1-g)w_j$ and $x_j$ is a coboundary. Taking the
$x_j$ as combinations of a basis of $H^1(G,V)$ gives (i).

(ii) Let $\xi_1,\dots,\xi_s$ be normalized cocycles on $\Gal(N_0/k)$ with
independent classes, and $\rho_i$ cochains on $\Gamma_1=\Gal(N_1/k)$ with
$\mathrm d\rho_i=\xi_i$. Put $\Pi=\Gal(N_1/N_0)$ and let $\Pi^\circ$ be the
elements of $\Pi$ killed by all anti characters of $\Gal(N_1/E)$. For
$g\in \Gamma_1$ and $q\in\Pi$, $\mathrm d\rho_i(g,q)=0$ gives
$\rho_i(gq)=g\rho_i(q)+\rho_i(g)$; in particular $\rho_i$ is a
homomorphism on $\Pi$. If $q\mapsto(\rho_i(q))_i$ does not map
$\Pi^\circ$ onto $\F_p^s$, some nonzero $\rho=\sum_i\lambda_i\rho_i$
vanishes on $\Pi^\circ$. As $\Pi^\circ$ is the kernel of the evaluation
of $\Pi$ on the finite-dimensional space of anti characters, some anti
character $\chi$ agrees with $\rho$ on $\Pi$. Since
$[\Gamma_1:\Gal(N_1/E)]=2$ is prime to $p$, restriction maps
$H^1(\Gamma_1,\F_p(\eta))$ onto the characters of $\Gal(N_1/E)$ fixed by the
twisted conjugation action, that is, onto the anti characters, and
coboundaries vanish on $\Gal(N_1/E)$; so $\chi$ is the restriction of
some $\tilde\chi\in Z^1(\Gamma_1,\F_p(\eta))$. Then $\rho'=\rho-\tilde\chi$ has
$\mathrm d\rho'=\sum_i\lambda_i\xi_i$ and vanishes on $\Pi$, so
$\rho'(gq)=\rho'(g)$: it factors through $\Gal(N_0/k)$, and
$\sum_i\lambda_i[\xi_i]=0$, a contradiction. Two primitives differ by an
element of $Z^1(\Gamma_1,\F_p(\eta))$, which vanishes on $\Pi^\circ$; so the
prescribed values do not depend on the primitives chosen.
\end{proof}

\begin{lemma}\label{prop:do-matrix}
After finitely many neutral twists at matched pairs the $iS_+^G$-columns of $\Psi$
are the identity and, for $e=0$, the column of $ia=b$ is zero.
\end{lemma}

\begin{proof}
If $\mathfrak h=0$ there is nothing to do. Otherwise use the
entries against a basis of $iS_+^G$ and, for $e=0$, against $ia$.
Take an ordinary $\phi_1\in\Gal(KM/M)$ with $d+2$ cycles and
$\Delta$ invertible by \cref{prop:do-translation}. Fix a nonzero
first exponent $u$. By \cref{lem:do-independence} for
$M/K_1$, choose $\tau\in\Gal(M/K_1)$ killed by all anti
characters over $E$ and with all the values of the corresponding
$\rho$ prescribed as below. This uses independence on
$\Gal(K_1/k)$, not in absolute cohomology.
Take $\phi_2$ agreeing with $\phi_1$ on $K$ and restricting
to $\tau$ on $M$; possible since $K\cap M=k(V)E$.

Every anti character of $\Gal(KM/E)$ factors through $M$:
on $\Gal(KM/M)$ it factors through the elementary quotient
given by $a_B$ by \cref{prop:do-translation}, on which a lift
of block exchange fixing $V$ acts trivially, whereas the
character is negated. Thus $\phi_1,\phi_2$ agree on all such
characters; apply \cref{lem:do-global-twist}.

Both switches are neutral by \eqref{eq:do-switch-table}, so
$S_\pm,U_\pm$ are unchanged. At the new primes,
$\mu_\pm\colon(T_\pm)_\phi\to(V^\mp)_\phi$ are isomorphisms
by invertibility of $\Delta'$; the old unramified row lifts
and any specified $\widetilde a$ are locally zero since their
projections vanish on $G_{K_1}$. Thus they stay Selmer.
The solution and cycle assertions in force persist at these
ordinary primes by surjectivity of $\Delta$ and the branch
cycles. Elsewhere use protection and good reduction as in
\cref{sec:do-switch}. In the repeated application in degree zero
only the matching places $\Sigma$ of \cref{prop:do-descent} need their zero-obstruction
solutions, not the extra all-divisible prime.

For each entry $\rho(\phi_1)=0$ by normalization and
$\rho(\phi_2)=\rho(\tau)$ since $\rho$ factors through $M$.
Thus \cref{lem:do-pairing-change} changes the entry by a common
nonzero scalar $c_*$ times $\rho(\tau)$. Prescribe
$\rho(\tau)=(\text{target}-\text{old entry})/c_*$
for every entry at once.
\end{proof}

\begin{lemma}\label{prop:do-last-column}
If $e=1$, one more neutral twist at a matched pair makes the last column zero.
\end{lemma}

\begin{proof}
Let $\langle\ ,\ \rangle\colon R_+\times T_+\to\F_p(\eta)$ be
the pairing through which the cups $\widetilde y\cup z$ are formed. By
the Cartier duality of~\eqref{eq:do-kernel-seqs}, $W\subset T_+$
annihilates $iV$, $iV$ is in perfect duality with $T_+/W\cong V^-$ (via
$\mu_+$), and $R_+/iV\cong W$ is in perfect duality with $W$, by the pairing of
\cref{lem:do-branch-module}(ii); so, for a lift $t'\in R_+$ of $t$ and $w\in W$,
$\langle t',w\rangle$ is a nonzero multiple of $\ell(w)$, since the coinvariants are given by
$\ell$.

Recall that $R_+$, $T_+$ are trivial over $K$, that $a_B$ vanishes on
$G_K$ and $a_B(G_M)=V$, that the $y_j$ vanish on $G_M$, and that
$b(G_{KM})=iV$ (\cref{prop:do-translation}).

\emph{Joint image.} On $G_{KM}$ the $\widetilde y_j$ are homomorphisms
into $W$ with $\widetilde y_j(gqg^{-1})=g\widetilde y_j(q)$, so their
joint image $Y\subset W^{\mathfrak h}$ is an $\mathfrak S$-module. If
$Y\ne W^{\mathfrak h}$, its annihilator in $(W^-)^{\mathfrak h}$ is a
nonzero submodule, and contains a nonzero invariant vector: if it meets
the first $\mathfrak h-1$ factors, induct on $\mathfrak h$; otherwise its
projection to the last factor is injective, the image contains the
invariant line (\cref{lem:do-branch-module}(ii)), and its preimage is
invariant. So $\sum_j\lambda_j\ell\circ\widetilde y_j=0$ on $G_{KM}$ for
some $\lambda\ne0$. Put $\widetilde y=\sum_j\lambda_j\widetilde y_j$ and
$y=\sum_j\lambda_jy_j\ne0$, its image modulo $W$; then
$\upsilon=t'\cup\widetilde y$ vanishes on $G_{KM}$ and
$\mathrm d\upsilon=ia_B\cup\widetilde y$. As $a_B$ and $y$ vanish on
$G_{KM}$, $\mathrm d\upsilon(g,q)=\mathrm d\upsilon(q,g)=0$ for $q\in
G_{KM}$, so $\upsilon(gq)=\upsilon(g)=\upsilon(qg)$ and $\upsilon$ is
inflated from $\Gal(KM/k)$. For $s\in G_M$ and $n\in G_K$ the images in
$\Gal(KM/k)$ commute, so $\mathrm d\upsilon(s,n)=\mathrm d\upsilon(n,s)$;
here $\mathrm d\upsilon(n,s)=0$ as $a_B(n)=0$, while $\mathrm
d\upsilon(s,n)=\langle ia_B(s),s\widetilde y(n)\rangle$ is the perfect
pairing of $a_B(s)\in V$ with $y(n)\in V^-$. Hence $y$ vanishes on $G_K$.
Then on $G_{k(V)E}$ it factors through the maximal elementary abelian
$p$-quotient of $\Gal(K/k(V)E)$, which is given by $a_B$
(\cref{prop:do-translation}), so $y=L\circ a_B$ there; as $y=0$ on
$G_M$, where $a_B$ is onto, $L=0$, contradicting joint surjectivity of
the coordinates. So $Y=W^{\mathfrak h}$.

\emph{The fields.} Let $M_1$ be the field cut out over $KM$ by the $\widetilde y_j$. Then
$(\widetilde y_j)\colon\Gal(M_1/KM)\cong W^{\mathfrak h}$, conjugation corresponding to the diagonal action, and
the $\widetilde y_j$ are inflated from $\Gal(M_1/k)$. The image $V_1$ of
$G_{M_1}$ under $b$ is a submodule of $iV$; if $V_1\ne iV$, $b$ induces a
nonzero equivariant map $W^{\mathfrak h}\to iV/V_1$, which factors through
the $\mathfrak S$-coinvariants $\F_p(\eta)^{\mathfrak h}$ (via $\ell$). An
element of $G_k$ trivial on $k(V)$ and nontrivial on $E$ acts on these by
$-1$ and on $iV/V_1$ trivially, so the map vanishes; hence
$b(G_{M_1})=iV$; for the field $M_2$ cut out by $b$ over $M_1$,
$b\colon\Gal(M_2/M_1)\cong iV$ and $b$ is inflated from $\Gal(M_2/k)$.

\emph{Independence.} Suppose
$\sum_j\lambda_j\widetilde y_j\cup b=\mathrm dF+\xi$ on $\Gal(M_2/k)$ with
$\xi$ normalized and inflated from $\Gal(M_1/k)$, $\lambda\ne0$, and
$\widetilde y$, $y$ as above. For $x\in\Gal(M_2/M_1)$ and
$g\in\Gal(M_2/k(V)E)$, $b(gxg^{-1})=gb(x)=b(x)$, so $x$ and $g$ commute;
then $\mathrm dF(g,x)=\mathrm dF(x,g)$, $\xi(g,x)=\xi(x,g)=0$,
$(\widetilde y\cup b)(x,g)=0$ as $\widetilde y(x)=0$, and
$(\widetilde y\cup b)(g,x)=\langle b(x),\widetilde y(g)\rangle$. So
$y(g)$ pairs to zero with $V$, i.e.\ $y=0$ on $G_{k(V)E}$, a
contradiction. Thus no nonzero combination of the $[\widetilde y_j\cup b]$
is inflated from $\Gal(M_1/k)$; in particular they are independent in
$H^2(\Gal(M_2/k),\F_p(\eta))$.

\emph{The twist.} Take normalized primitives $\rho_j$ of
$\widetilde y_j\cup b$ through a finite Galois $N_1\supset M_2$, and
$\tau\in\Gal(N_1/M_2)$ as in \cref{lem:do-independence}(ii); let
$\phi\in\Gal(N_1/E)$ be trivial on $M$, with ordinary permutation, $w=d$
and $\Delta$ an isomorphism. Then $\phi\tau$ has the same restriction to
$KM$ and agrees with $\phi$ on anti characters, and
\cref{lem:do-global-twist} (with $N=N_1$, whose ramification is
protected) gives the twist $\kappa$, with exponents $\pm u$ at fresh
places $v_1,v_2$ split in $E$. The $iS_+^G$-entries do not move by
\cref{lem:do-pairing-change}, as their $\rho$ factor through $M$.
For the entry $\Psi(\widetilde y_j,b)$ the global terms change as in the
proof of \cref{lem:do-pairing-change}, with $\rho_j$ for $\rho$. At a
protected place, transporting the local lift by $\sigma^{-\vartheta}$,
which carries the old module onto the new one, changes the local term by
$\tfrac12\mathrm d(\vartheta\cup\rho_j)$; at the other places but
$v_1,v_2$ all data are unramified, and so is the change. At $v_i$:
$y_j(\phi)=0$ and $(T_+)_\phi\cong(V^-)_\phi$ give $P_j\in T_+$ with
$\widetilde y_j=\mathrm dP_j$ on the decomposition group, the same $P_j$
for $\phi\tau$, since $\widetilde y_j(\tau)=0$ and $\tau$ is trivial on
$T_+$. With $\widehat P_j\in B^-[\delta^2]$, $\delta\widehat P_j=P_j$, the local lifts are
$\mathrm d\widehat P_j$ and $\mathrm d^{\mathrm{new}}\widehat P_j=\mathrm
d\widehat P_j+\tfrac12\kappa\cup P_j$, so the local term changes by the invariant
of $\tfrac12\kappa\cup\chi_j$, $\chi_j=\rho_j-P_j\cup b$, an unramified
local homomorphism as $\mathrm d\chi_j=\widetilde y_j\cup b-\mathrm
dP_j\cup b=0$. The tame cup, normalized as in \cref{lem:do-pairing-change}, gives
$\inv(\kappa\cup\chi_j)=\pm\kappa(\text{inertia})\chi_j(\mathrm{Frob})$,
with the same sign at $v_1$ and $v_2$; so the entry changes by
$\pm\tfrac12u(\chi_j(\phi)-\chi_j(\phi\tau))$. As $b(\tau)=0$,
$b(\phi\tau)=b(\phi)$ and
$\rho_j(\phi\tau)=\rho_j(\phi)+\rho_j(\tau)$; so the change is
$\mp\tfrac12u\,\rho_j(\tau)$, with the same sign for every $j$, and
prescribing $\rho_j(\tau)=\pm2\Psi(\widetilde y_j,b)/u$ makes the last
column zero.
\end{proof}

With $\mathfrak s_i=\dim\Sel_{f_i}(X_i)$ and $q_i=\dim X_i[f_i](k)$, we have
$(\mathfrak s_i)=(\mathfrak h+2-e,e,\mathfrak h,\nu)$ and $(q_i)=(\nu,1,0,0)$
(\cref{prop:do-complementary,prop:do-polarization,lem:do-rational}). By \cref{thm:sha-finite} applied to
$A^+$, $B^+$, $A^-$, $B^-$ over $k$, the groups
$\Sha_i=\Sha(X_i/k)[p^\infty]$ are finite. Put
$c_i=\log_p\#\ker(f_i|_{\Sha_i})$ and $\mathfrak r=2\rk X_0(k)/(p-1)$.

\begin{lemma}\label{prop:do-corank}
We have $c_0+c_1\ge\mathfrak h$, $c_2\ge\mathfrak h$, $\sum_ic_i$ even,
and $\mathfrak r+\sum_ic_i=\sum_i(\mathfrak s_i-q_i)=2\mathfrak h+1$; hence
$\sum_ic_i=2\mathfrak h$ and $c_0+c_1=\mathfrak h$.
\end{lemma}

\begin{proof}
By the Kummer sequence $\mathfrak s_i-q_i-c_i=\log_p(\#\operatorname{coker}/\#\ker)$
of $f_i$ on $X_i(k)$; around the cycle the composite $\delta^2$ is a
uniformizer of norm $p$ in $\Z[\zeta_p+\zeta_p^{-1}]$, so the product of
the ratios is $p^{\mathfrak r}$. The pairings on $\Sha_0$, $\Sha_2$ are alternating \cite[Corollary~6]{PS99},
with radicals the polarization kernels. For alternation, $f_0=\lambda_+$ and $f_2=\lambda_-$ are polarizations defined over $k$, and antisymmetry is alternation as $p$ is odd. The radical of $(a,b)\mapsto\langle a,f_ib\rangle$, with $\langle\ ,\ \rangle$ the Cassels--Tate pairing of $X_i$ and $X_{i+1}=X_i^\vee$, is $\ker(f_i|_{\Sha_i})$, because the Cassels--Tate pairing is perfect on these finite groups (\cref{thm:sha-finite} and \cref{ssec:galois}). A nondegenerate alternating pairing on a finite abelian $p$-group forces square order, so
$c_0\equiv\log_p\#\Sha_0$, $c_2\equiv\log_p\#\Sha_2$; Cassels--Tate
duality (\cref{ssec:galois}) gives $\#\Sha_0=\#\Sha_1$, and
$\mu_+^\vee=-\mu_-$ gives $c_1-c_3=\log_p\#\Sha_0-\log_p\#\Sha_2$. As
$\Psi$ has rank $\mathfrak h$ (\cref{prop:do-matrix}), its columns span a subgroup of
$\ker(f_1f_0|_{\Sha_0})$ of order at least $p^{\mathfrak h}$, and its rows, projected
by $f_1$ into $\ker(f_2|_{\Sha_2})$, another such subgroup; the pairing factors through
this projection, as a row projecting to zero comes from $U_+$.
\end{proof}

\begin{lemma}\label{thm:do-invariant}
Some $P\in A^+(\kbar)$ has $\mathrm dP=b$, so $[\mathcal F]-P$ is a
Galois-invariant twisted line class on $D$.
\end{lemma}

\begin{proof}
The group $\Sel_\delta(A^+)$,
of dimension $\mathfrak h+1$, maps to $\ker(\delta|_{\Sha_0})$, of order at
most $p^{c_0+c_1}=p^{\mathfrak h}$, so it contains a nonzero rational
boundary, which lies in the right kernel $\langle[b]\rangle$ of $\Psi$
(\cref{prop:do-matrix,prop:do-last-column});
apply \cref{lem:do-target}. Compare the end of the proof of
\cite[Theorem~2.3]{HS16}.
\end{proof}

\subsection{Matching and removing the descent obstruction}\label{sec:do-descent}

Let $e=0$ and $\mathrm dP=ia$ (\cref{thm:do-invariant}), and fix
a finite set $\Sigma$ of protected places. Take $\Sigma$ to contain the current protected set, all earlier
twist primes, all bad or exceptional places for the cover and branch and coordinate data,
and all places where $\alpha_{k_v}\ne0$. For
$v'\in\Sigma$ choose $P_{v'}$ with $\mathrm dP_{v'}=ia$,
$\omega_{v'}(P_{v'})=0$, and put
$\theta_{v'}=\Kum_{\mu_-}(P_{v'}-P)$, in the local condition of
$U_-$. We seek a twist trivial on $\Sigma$ and $P'$ with
$\mathrm dP'=ia$ and $\Kum_{\mu_-}(P'-P)=\theta_{v'}$ for
$v'\in\Sigma$; this last condition is called \emph{matching}.

\begin{lemma}\label{lem:do-match}
Under matching, $\omega_{v'}(P')=0$ for $v'\in\Sigma$.
\end{lemma}

\begin{proof}
Identify the two covers locally by scaling at $v'\in\Sigma$.
By matching, $P'-P_{v'}\in A^+(k_{v'})$ has a preimage in
$B^-(k_{v'})$ under $\mu_-$. Over a field factor $F$ of
$E\otimes_k k_{v'}$, of degree one or two, this is a rational
point of $J_D/iJ$. Represent it geometrically by a degree-zero
line $L$ on $D$. For $g\in G_F$ choose a degree-zero line $N_g$
on the geometric base curve and an isomorphism
$gL\simeq L\otimes\pi^*N_g$.
By injectivity of $i$, $N_{gh}\simeq N_g\otimes gN_h$.
After making such identifications downstairs, the two comparisons
for $gh$ differ by a scalar, also pulled back from the base.
All choices may be taken continuous, working over a finite Galois
extension for $L$ and enlarging for the finitely many comparisons.

Since $\sigma$ is defined over $F$, the two translates
$\sigma L$ and $\sigma^{-1}L$ acquire identical pulled-back
factors and identical scalar defects. In their quotient both
cancel. Thus $\delta[L]=P'-P_{v'}$ is represented by a line
over $F$. Over $k_{v'}$ the scalar obstruction of $P'-P_{v'}$,
which vanishes after restriction to $F$, is
$\omega_{v'}(P_{v'})-\omega_{v'}(P')$, by tensoring the
comparisons for the two twisted classes. This difference is
killed by $p$ by \cref{lem:do-target}(ii), and is killed by
$[F:k_{v'}]$ by restriction and corestriction. Since $p$ is
odd and $\omega_{v'}(P_{v'})=0$, the assertion follows.
\end{proof}

Let $\mathcal R\subset H^1(k,W)$ be $U_+$ relaxed at $\Sigma$,
i.e.\ with the original $\mu_+$-condition at every $v\notin\Sigma$
and unrestricted local conditions at every $v\in\Sigma$,
$\Theta(z)=\sum_{v'\in\Sigma}(\theta_{v'},z_{v'})_{v'}$, and for neutral
$\phi\in\Gal(N/E)$ ($N\supset M\Omega$ finite Galois over $k$, realizing all of $\mathcal R$, which is finite since relaxing at finitely many places adds at most the finite sum of local cohomology groups) put $x_\phi=\Delta^{-1}[a(\phi)]\in W^\phi$ and
$\mathscr L_\phi(z)=(x_\phi,[z(\phi)])$.

\begin{lemma}\label{prop:do-tests}
With the data of \cref{con:do-data,con:do-field}, differences $\mathscr L_{\phi_1}-\mathscr L_{\phi_2}$, with $\phi_1,\phi_2$
ordinary and agreeing on anti characters, span the annihilator of $c$ in
$\mathcal R^*$; one more, with $\phi_1$ having all cycle lengths divisible
by $p$, gives $\mathcal R^*$.
Here in each pair both elements are neutral with $\Delta$ an
isomorphism and agree on anti characters; in the extra pair
$\phi_2$ is ordinary. If $c\notin\mathcal R$ the annihilator
means all of $\mathcal R^*$ and the extra pair is unnecessary.
\end{lemma}

\begin{proof}
Let $\Gal(N/E)^\circ$ be the common kernel of the anti
characters, $\Xi^\circ=\Xi\cap\Gal(N/E)^\circ$ for a subgroup $\Xi$, and $\varpi\in\Gal(N/k)$
trivial on $k(V)$ and nontrivial on $E$. The pairing in
$\mathscr L_\phi$ is perfect and $\phi$-invariant on $W$, so
$W^\phi\times W_\phi\to\F_p$ is perfect, and pairing with $t$ in either
slot is a nonzero multiple of $\ell$
(\cref{lem:do-branch-module}(ii)); also $\ell(t)=m=0$.

If $\Xi\subset\Gal(N/E)$ is normal in $\Gal(N/k)$, then $\Xi/\Xi^\circ$ is an
elementary abelian $p$-group on which $\varpi$ acts by $-1$, as
$\varpi g\varpi^{-1}g\in\Xi^\circ$ for $g\in\Xi$.

\emph{Surjectivity.} The group $\Gal(N/k(V)E)^\circ$ maps onto
$\Gal(\Omega/k(V)E)$. Indeed $K\cap k(a)E(V)$ has group over $k(V)E$ a
common quotient of $V$ (via $a$) and of $\Gal(K/k(V)E)$, whose maximal
elementary abelian $p$-quotient is given by $a_B$
(\cref{prop:do-translation}); as $a$ vanishes on $G_M$, where
$a_B$ is onto, this common quotient is trivial. So
$\Gal(\Omega/k(V)E)=\Gal(K/k(V)E)\times V$ (the second factor via $a$),
with maximal elementary abelian $p$-quotient $V\oplus V$ via $(a,a_B)$,
on which $\varpi$ acts trivially. The cokernel of
$\Gal(N/k(V)E)^\circ\to\Gal(\Omega/k(V)E)$ is a quotient of this one, and of
$\Xi/\Xi^\circ$ for $\Xi=\Gal(N/k(V)E)$, on which $\varpi$ acts by $-1$;
hence it is trivial.

\emph{The elements $\phi_1$.} Given $g_0\in G$ with
$d_{g_0}\ge2$ and $v_0\in V$ with $[v_0]\ne0$ in $V_{g_0}$, there is
$\phi\in\Gal(N/E)$ over $g_0$ with $a(\phi)=v_0$, ordinary with
$d_{g_0}+2$ cycles (so $w=d_\phi$), $\Delta$ an isomorphism and
$\ell(x_\phi)\ne0$, with $\Delta t$ any vector independent of $[v_0]$: lift
$g_0$, correct $a$ on $\Gal(N/k(V)E)$, and then use $\Gal(N/M)$,
which fixes $a$, to choose the permutation and $\Delta$
(\cref{lem:do-branch-module}(iii) and \cref{sec:do-cuts});
pick $x\in W^\phi$ with $\ell(x)\ne0$, independent of $t$ as $\ell(t)=0$,
and let $\Delta x=[v_0]$.

\emph{Joint kernel.} Ordinary differences vanish on $c$, as $[c(\phi)]=0$.
Let $z\in\mathcal R$ be killed by all of them. If $z$ is not inflated
from $\Omega$, its restriction to $\Gal(N/\Omega)$ is a nonzero
equivariant homomorphism to $W$; its image on $\Gal(N/\Omega)^\circ$ is
nonzero (otherwise $\varpi$ would act by $-1$ on the whole image, which
contains $t$), hence contains $t$. With $q\in\Gal(N/\Omega)^\circ$,
$z(q)=t$, and $\phi_1$ as above ($g_0=1$), $\phi_2=\phi_1q$ has the
same restriction to $\Omega$, so is ordinary and neutral with
$x_{\phi_2}=x_{\phi_1}$, agrees with $\phi_1$ on anti characters, and
$(\mathscr L_{\phi_2}-\mathscr L_{\phi_1})(z)=(x_{\phi_1},t)\ne0$. So $z$
is inflated from $\Omega$, $z=\lambda c+t\chi$ with $\chi$ a character of
$\Gal(\Omega/k)$ (\cref{lem:do-rational}), and
$\mathscr L_\phi(z)=\chi(\phi)(x_\phi,t)$ for ordinary $\phi$. Suppose
$\chi\ne0$. For ordinary neutral $\phi_1$ choose, by surjectivity,
$q\in\Gal(N/k(V)E)^\circ$ trivial on $K$ with $a(\phi_1q)=0$; then
$\phi_2=\phi_1q$ is ordinary and neutral with $x_{\phi_2}=0$, and the
difference takes the value $\chi(\phi_1)(x_{\phi_1},t)$ on $z$. If $\chi$
is nonzero on $\Gal(\Omega/k(V)E)$, it equals $f\circ a+f_B\circ a_B$
there with $(f,f_B)\ne0$; take $g_0=1$, and $v_0$, $\Delta t=a_B(\phi_1)$
independent with $f(v_0)+f_B(a_B(\phi_1))\ne0$ (as $d\ge4$, fewer than
$p^{2d}$ pairs are excluded). Otherwise $\chi$ is a nonzero character of
$G$, and \cref{lem:do-characters} gives $g_0$ with
$\chi(g_0)\ne0$ and $d_{g_0}\ge2$. In both cases
$\chi(\phi_1)(x_{\phi_1},t)\ne0$; so $\chi=0$ and $z=\lambda c$. As the
spaces are finite, the ordinary differences span the annihilator of
$\mathcal R\cap\langle c\rangle$ (the annihilator of $c$ in the statement;
all of $\mathcal R^*$ if $c\notin\mathcal R$).

\emph{All-divisible test.} If $c\in\mathcal R$, take
$\phi_1\in\Gal(N/k(V)E)$ with all cycle lengths divisible by $p$ (such elements are
called \emph{all-divisible}) and with $d$ cycles, so $w=d$ and $[c(\phi_1)]\ne0$; pick $x\in W^{\phi_1}$ with
$(x,[c(\phi_1)])\ne0$, independent of $t$ as $\ell(c(\phi_1))=0$, and
arrange $a(\phi_1)\ne0$ and $\Delta x=[a(\phi_1)]$ as above, so
$\mathscr L_{\phi_1}(c)\ne0$. By surjectivity some
$q\in\Gal(N/k(V)E)^\circ$ makes $\phi_2=\phi_1q$ ordinary with $d+2$
cycles and $\Delta$ an isomorphism; then $\mathscr L_{\phi_2}(c)=0$, and
this difference is nonzero on $c$.
\end{proof}

\begin{lemma}\label{prop:do-descent}
After further twists, the cover retained after \cref{prop:do-parity} carries a twisted line for the
pullback of $\gamma$, so $\alpha$ vanishes on $D$.
\end{lemma}

\begin{proof}
If $e=1$, local zero-cycles, \cref{lem:do-target}(ii) and
injectivity of $\Br(k)\to\bigoplus_v\Br(k_v)$ give $\omega(P)=0$.

Let $e=0$. Choose $\mu_-Q=P$. Then $\delta Q=\lambda_+P$
is rational, so $\mathrm dQ$ is a composite Selmer cocycle in
$T_-$ projecting exactly to $a$ (identify $iV$ with $V$).
By \cref{prop:do-tests} express $-\Theta$ as a combination of
the neutral differences there, using the extra difference at most
once. Realize these by \cref{lem:do-global-twist} at disjoint fresh
pairs outside $\Sigma$, avoiding ramification of $N$ and
$\mathrm dQ$; use the same protected set and multiply the twists.
Omit zero coefficients and take opposite exponents within each
pair, scaled as below. Cross effects at these primes are unramified.

All four individual local conditions for $\lambda_\pm,\mu_\pm$
are unchanged by neutrality at the split primes, scaling at
$\Sigma$ and good reduction elsewhere. Hence $S_\pm=P_\pm$,
$U_+=0$, $U_-=\mathcal T$ still hold, and $[b]=i[a]$ is composite
Selmer by $[a]\in S_+$. Even at the possible new all-divisible
prime, $[ia(\phi)]=0$ in $(R_+)_\phi$ since $\Delta$ is onto.
No zero-obstruction solution is required at that prime.
The modules and maps of \eqref{eq:do-kernel-seqs}
and the coordinate and branch fields are
unchanged by deck twists. Thus \cref{prop:do-composite-selmer}
applies anew, using for $e=0$ just these groups and classes.

Choose on this modified cover a Selmer lift $\widehat a_0$
projecting exactly to $a$. Then
$z_0=\widehat a_0-\mathrm dQ\in Z^1(k,W^-)$ satisfies the
$U_-$-conditions away from the new ramification: both composite
conditions there agree by protection or good reduction, so use
the local inverse-image property in \cref{sec:do-pairing}.
At a new prime with exponent $u$ and Frobenius $\phi$, the
inertia value of $z_0$ is $(u/2)x_\phi$. Indeed, by the reduction
argument of \cref{lem:do-local-switch}, a target point
of $\delta=\lambda_+\mu_-$ is represented, modulo the uniquely $p$-divisible
formal part, by old torsion in $T_+^\phi=W^\phi$ (since $\Delta'$
is invertible). Its $\lambda_+$-boundary is $\Delta$ of that
representative, necessarily $[a(\phi)]$, hence the representative
is $x_\phi$. Lift it under $\delta$ in $B^-[\delta^2]$: old
inertia is trivial and new inertia acts by $1+(u/2)\delta$ in
the split identification. Coboundaries in $T_-$ and the old
lift have zero inertia.

Against $z\in\mathcal R$ this contributes
$\pm(u/2)\mathscr L_\phi(z)$ by the tame--unramified cup formula
with the same choice of sign and tame generator convention as in
\cref{lem:do-pairing-change}. Choose exponents absorbing this
fixed nonzero factor so that the sum is $-\Theta(z)$ for all $z$.
Thus $([z_{0,v'}]-\theta_{v'})_{v'\in\Sigma}$ annihilates the
localization of $\mathcal R$ by reciprocity and local duality
elsewhere. By \cref{lem:do-gw} it is realized by a relaxed minus
class; as every component meets its original condition this is a
class of $U_-$. Subtract a representative $\varsigma$ from
$\widehat a_0$; the result $\widehat a$ is still a composite Selmer lift,
now with
\[
 [\widehat a-\mathrm dQ]_{v'}=\theta_{v'}
 \quad\text{in }H^1(k_{v'},W^-)\qquad(v'\in\Sigma).
\]
This equality is needed before mapping into cohomology of $T_-$.

Repeat \cref{sec:do-pairing} in degree zero. Protect $\Sigma$,
all correction primes and the ramification of the data now used.
Take new row lifts by \cref{prop:do-composite-selmer}(ii) and
specify this corrected $\widehat a$ for preservation.
At the ordinary neutral pairs of \cref{prop:do-matrix} the
Frobenius elements fix $K_1$; $\mu_\pm$ induce isomorphisms
$(T_\pm)_\phi\to(V^\mp)_\phi$ since $\Delta'$ is onto. Thus
the old unramified values of the row lifts and $\widehat a$
are locally zero, as they project to $y_j$ and $a$.
They remain Selmer on the twist. The individual groups remain
unchanged, and no degree-one column procedure is needed.
Consequently the same primitive fields and variation argument
give the identity block and zero last column (automatic for
$\mathfrak h=0$). The dimensions $(\mathfrak s_i),(q_i)$ are unchanged;
\cref{prop:do-corank,thm:do-invariant} apply with
\cref{thm:sha-finite} for $A^\pm,B^\pm$ of the final cover over
$k$. Neither the pairing computation nor this dimension argument
uses a local zero-obstruction solution at the extra prime.

Obtain $\mathrm dP'=ia$ and choose $\mu_-Q'=P'$. As before
$\mathrm dQ'$ is a composite Selmer lift of $a$, hence
$\mathrm dQ'-\widehat a=\mathrm dY$ for some $Y\in T_-$ by
\cref{prop:do-composite-selmer}(iii). The exact projections give
$\mu_-Y\in iV(k)$. Replace $(Q',P')$ by
$(Q'-Y,P'-\mu_-Y)$; then $\mathrm dP'=ia$ and
$\mathrm dQ'=\widehat a$ exactly.
Comparing locally via scaling on $\Sigma$,
$\Kum_{\mu_-}(P'-P)=[\mathrm dQ'-\mathrm dQ]=\theta_{v'}$.
Thus \cref{lem:do-match} gives vanishing on $\Sigma$. Elsewhere
$\alpha_{k_v}=0$ and good reduction or an ordinary branch orbit
gives a prime-to-$p$ cycle except possibly at the single new
all-divisible prime. Use \cref{lem:do-target}(ii), reciprocity
at that last prime, and global injectivity. Thus
$\omega(P')=0$ and the invariant twisted line class descends.
\end{proof}

\subsection{Proof of the descent theorem for odd primes}\label{sec:do-proof}

\begin{proof}[Proof of \cref{thm:descent} for odd $p$]
Parts (a) and (b) are the cases (ST) and (FD), respectively. All changes of curve and constants made
have degree prime to $p$ ($T_0$ enters only the local constructions at protected places in \cref{prop:do-two-covers}, and the Kummer change
of the lift changes no Brauer class), and a cover of degree $p$ of the
prepared curve splits $\alpha$ (\cref{prop:do-descent}); so
$\ind_{k(C)}\alpha\mid p$ by \cref{lem:reduction}.
\end{proof}

\begin{remark}\label{rem:do-uses}
\cref{thm:sha-finite} is applied to $A^\pm,B^\pm$ over $k$ in
\cref{prop:do-corank,thm:do-invariant}: for the retained cover and, if
$e=0$, for the final one.
\end{remark}

 \section{The descent theorem for \texorpdfstring{$p=2$}{p = 2}}\label{sec:descent-two}

Here $p=2$ and we prove \cref{thm:descent}; genus zero is treated directly in \cref{ssec:dt-proof}. For positive genus, over an extension $k'/k$ of odd degree, a ramified double cover
$\pi\colon D\to C$ splits $\alpha$; the decisive step is that, after scalar twists of $D$, finiteness of the Tate--Shafarevich
group of the Prym variety (\cref{thm:sha-finite}) makes the Prym cocycle a rational Kummer
class (\cref{prop:dt-kummer}).

The argument runs parallel to that of \cref{sec:descent-odd} but is written separately, since the
cover, the isogenies and the twists differ. The coordinates and fields of \cref{prop:dt-coordinates}
and \cref{con:dt-fields} correspond to those of \cref{prop:do-coordinates} and \cref{con:do-field};
the Prym variety $R$ with $\lambda$ and $\mu$ to $A^\pm$, $B^\pm$ with the isogenies of
\cref{sec:do-covers}; the scalar twists of \cref{ssec:dt-twists} to the deck twists of
\cref{sec:do-cuts}; the pairing values $\Phi$ of \cref{ssec:dt-pairing} to the matrix $\Psi$ of
\cref{sec:do-pairing}; \cref{prop:dt-kummer} to \cref{thm:do-invariant}; and
\cref{ssec:dt-descent} to \cref{sec:do-descent}.

\subsection{The Prym cocycle}\label{ssec:dt-cocycle}

From now on $C$ has genus $g>0$, and we write $J=J_C$, $V=J[2]$, and $G=\Gal(k(V)/k)$. Let $\gamma\in
H^2(C,\mu_2)$, represented by a gerbe $\mathscr G\to C$, have Brauer image $\alpha\ne0$ and satisfy
(ST) (\emph{case~(a)}) or (FD) (\emph{case~(b)}) of \cref{def:st-fd}. The set $\Sigma_0$
of \emph{protected places} is defined to be empty in case~(a), and in case~(b) to be a finite set of
places as in \cref{lem:almost-all}; so $\alpha_{k_v}=0$ for $v\notin\Sigma_0$. Over a finite extension $k'/k$ the protected
places are the places above $\Sigma_0$, and (ST) and (FD) persist (\cref{lem:reduction}). See \cref{ssec:galois}
for conventions and \cref{def:obstruction} for $\omega$. Let
$\mathcal L$ be a twisted line on $\mathscr G_{\kbar}$ and $e\in\{0,1\}$ the class
$\gamma_{\kbar}=\deg\mathcal L^2\bmod 2$ (\cref{ssec:twisted-lines}); in case~(b), $e=0$. For
$v\notin\Sigma_0$ there are twisted lines $\mathcal L_v$ on $\mathscr G_{k_v}$, and $A_v=\mathcal
L_v^2$ has degree $\equiv e$.

\begin{construction}\label{con:dt-cover-data}
Let $\mathcal B$ be a line bundle on $C$ of even degree, $s\in H^0(C,\mathcal B^{2})$ with
simple geometric zeros $Q_1,\dots,Q_m$; so $m=2\deg\mathcal B\equiv0\pmod 4$, and we take $m>4g+12$. Let
$\pi\colon D\to C$ be the cover $y^2=s$, $r_j$ the ramification point over $Q_j$, $\iota$ the deck
involution, $B=J_D$, $i=\pi^*$, $N=\Nm_\pi$, $R=\ker N$ and $q\colon B\to B/iJ$. A nonzero point of
$\ker i$ would be killed by $Ni=2$ and give an étale double cover through which $\pi$ factors; so
$i$ is injective and dually $R$ is connected with $R^\vee=B/iJ$. The polarization $\lambda=q|_R$
has kernel $R\cap iJ=iV$, which we identify with $V$ through $i$, and $1-\iota=2-iN$ induces $\mu\colon R^\vee\to R$ with
$\lambda\mu=\mu\lambda=2$. Let $W=R^\vee[\mu]$. The covers $y^2=cs$, $c\in k^\times$, are called
\emph{scalar twists}. We normalize $\mathcal L$ so that $\mathcal L^{2}=\OO(eQ_1)$ (before choosing the cover if $e=0$), and
on $\mathscr H=D\times_C\mathscr G$ we define $\mathcal F=\pi^*\mathcal L-e\,r_1$ and $b=\mathrm d[\mathcal F]$. Norms of twisted lines on $\mathscr H$ are taken along $\pi$, as
in \cref{ssec:twisted-lines}.
\end{construction}

\begin{lemma}\label{lem:dt-cocycle}
(i) $\mathcal F$ has trivial square and norm, and $b\in Z^1(k,R[2])$. (ii) Scalar twists twist $R$
and $R^\vee$ through $[-1]$ and fix $\mathcal F$, $b$, and the two-torsion modules and maps of the two
exact sequences of \cref{lem:dt-branch}(i), with their identified kernels and quotients. (iii) If
$e=0$, then $b=ia$ with $a=\mathrm d[\mathcal L]\in Z^1(k,V)$; for a degree-zero line $x$ on $C$ with
geometric half $x'$, adding to $\gamma$ the gerbe of square roots of $x$ and replacing $\mathcal L$
by its product with the tautological root minus $x'$ keeps $\alpha$, $e=0$ and $\mathcal L^2=\OO$,
and adds $\Kum_2x$ to $a$. (iv) If $b=\mathrm d\theta$ with $\theta\in R(\kbar)$, then $\mathcal F-\theta$
is Galois invariant, and its obstruction $\omega(\theta)\in\Br(k)$ is killed by $2$ and maps to
$\pm\pi^*\alpha$ in $\Br(D)$; so $\omega(\theta)=0$ implies $\pi^*\alpha=0$. The same holds over
each completion $k_v$, with $\omega_v$ in place of $\omega$.
\end{lemma}

\begin{proof}
(i) $2\mathcal F=\pi^*(eQ_1)-e\pi^*Q_1=0$ and $N\mathcal F=0$, so $\sigma\mathcal F-\mathcal F\in
R[2]$. (ii) Over $k(\sqrt c)$ the twist is identified with $D$ up to $\iota$, which is $-1$ on $R$
(as $1+\iota=iN$) and fixes $\pi^*\mathcal L$ and $r_1$; as $[-1]$ is the identity on two-torsion,
$V$, $R[2]$, $W$, $R^\vee[2]$ and the maps $i,\lambda,\mu$ are unchanged. (iii) The product is a twisted line for the
sum of the gerbes, of Brauer image $\alpha$; the cocycle $a$ changes by $\sigma x'-x'$ (compare the change of gerbe in \cref{con:do-data}). (iv) The
$\mathbf G_m$-gerbe of lines in the class $\mathcal F-\theta$, pulled back to $D$, carries on
its product with $\mathscr H$ a line of character one on both bands, so its class $\pm\omega(\theta)$
cancels $\pi^*\alpha$. The norm along $\mathscr H\to\mathscr G$ squares scalars and sends
$\mathcal F-\theta$ to the trivial class.
\end{proof}

\begin{lemma}\label{lem:dt-local-solution}
(i) If $v\notin\Sigma_0$ and $A_v=NE'_v$ for a line $E'_v$ on $D_{k_v}$, then $\theta_v=\pi^*(\mathcal
L-\mathcal L_v)-e\,r_1+E'_v$ satisfies $\mathrm d\theta_v=b|_v$ and $\omega_v(\theta_v)=0$. (ii) In case~(b),
if $v\in\Sigma_0$ and $\mathscr H_{k_v}$ carries a twisted line $L'_v$ of trivial norm, then
$\theta_v=\mathcal F-L'_v$ does. In both cases $b|_v$ is a local $[2]$-Kummer class, and if $e=0$,
$a|_v$ is a local $\lambda$-Kummer class. (iii) For any $v$, if a degree-zero line $x$ on $C_{k_v}$
is a norm from $D_{k_v}$, then $\Kum_2x$ is a local $\lambda$-Kummer class.
\end{lemma}

\begin{proof}
In (i) $N\theta_v=0$ and $\mathcal F-\theta_v=\pi^*\mathcal L_v-E'_v$ is defined over $k_v$; in (ii)
$\theta_v$ has trivial norm, so lies in $R$. Then $2\theta_v$ is rational, and if $e=0$,
$\mathrm d\theta_v\in iV=\ker\lambda$. In (iii), if $x=NE'$, $2x'=x$, then $\pi^*x'-E'\in R$ has
coboundary $i\,\Kum_2x$ and rational $\lambda$-image.
\end{proof}

\subsection{Coordinates and the cover}\label{ssec:dt-cover}

\begin{proposition}\label{prop:dt-coordinates}
Let $l=\dim H^1(G,V)+1$. There are an extension $k'/k$ of odd degree, linearly disjoint from
$k(V)$, and degree-zero lines $x_1,\dots,x_l$, and $x_0$ if $e=0$, on $C_{k'}$ such that, with
$a_j=\Kum_2x_j$ ($j\ge1$) and $a_0=a+\Kum_2x_0$, computed from chosen geometric halves and called the \emph{coordinates}:
(i) the $a_j$ jointly give a surjection $G_{k'(V)}\to V^{l+1-e}$; (ii) in case~(b), each $x_j$, including $x_0$ if $e=0$, is
twice an actual line on $C_{k'_w}$ for every $w$ above $\Sigma_0$.
\end{proposition}

\begin{proof}
Let $\mathfrak d_0$ be a reduced effective divisor on $C$ of large degree $N_0$, with $N_0\ge2g-1$
and $N_0\ge2$. Over $\kbar$ the map $C^{(N_0)}\to J$, $\mathfrak d\mapsto[\mathfrak d-\mathfrak d_0]$,
is a projective bundle, so the pullback $\widehat C\to C^{(N_0)}$ of $[2]$ is a projective bundle
over $J$, hence smooth, projective, and connected of dimension $N_0$. Cut out a smooth
geometrically integral curve $\Xi\ni\mathfrak d_0$ in $C^{(N_0)}$ by successive ample hypersurfaces
(Bertini; compare \cite{Jouanolou}), and let $\widehat\Xi$ be its preimage; it
is geometrically integral, as follows. Over $\kbar$, let
$C^{(N_0)}=\Xi_0\supset\Xi_1\supset\dots\supset\Xi_{N_0-1}=\Xi$ be the successive hypersurface
sections, $\Xi_{i+1}$ the section
of $\Xi_i$ by a general hypersurface of degree $\ge2$ through $\mathfrak d_0$ in a fixed embedding
(smooth also at $\mathfrak d_0$; such hypersurfaces exist over $k$, as $k$ is infinite), and
$\widehat\Xi_i$ the preimages. Each $\widehat\Xi_i\to\Xi_i$ is finite étale, so $\widehat\Xi_i$ is
smooth, and $\widehat\Xi_{i+1}$ is an effective divisor on $\widehat\Xi_i$ whose line bundle is the
pullback of an ample one by a finite map, hence ample. If $\widehat\Xi_i$ is connected of dimension
$\ge2$, it is integral, so $\widehat\Xi_{i+1}$ is connected \cite[Chapter~III, Corollary~7.9]{Hartshorne77} and, as it is smooth, integral. Induction gives $\widehat\Xi$ smooth and
geometrically integral.
For $\Xi\to\mathbf P^1$ of large odd degree $N_1$ with sole pole $\mathfrak d_0$ and finite Galois
$E\supset k(V)$, Hilbert irreducibility for $\widehat\Xi_E\to\mathbf P^1_k$ \cite[\S3.5]{SerreTopics} gives $z\in\Xi$ of
degree $N_1$, $k(z)$ disjoint from $E$, with the halves of $x=[z-\mathfrak d_0]$ one
$G_{Ek(z)}$-orbit; so $\Kum_2x(G_{Ek(z)})=V$. Iterate: at the step producing $z_j$, with $k_{j-1}$ generated by the earlier points, take
$E=E_j$ Galois over $k$ and containing $k(V)$, the earlier $k(z_i)$, the field cut out by $a$, and
the field cut out over $k_{j-1}(V)$ by the earlier coordinates. For $k\subset K'\subset E_j$,
$N_1=[E_j(z_j):E_j]\le[K'(z_j):K']\le N_1$; so $[k_j:k_{j-1}]=[k_j(V):k_{j-1}(V)]=N_1$, $k_j(V)$ is
linearly disjoint from $E_j$ over $k_{j-1}(V)$, and in the end $[k':k]=[k'(V):k(V)]$ is a power of
$N_1$, odd. By induction the earlier coordinates are jointly onto on $G_{k_{j-1}(V)}$, hence, by
this disjointness, on $G_{k_j(V)}$; on $G_{E_jk(z_j)}$ they vanish and the new one is onto $V$ (for
$a_0$, $a$ vanishes there too). So the image of $G_{k_j(V)}$ projects onto the earlier factors and
contains the new factor $V$, so it is the whole product of the factors.
In case~(b) let $d_0>0$ be the degree of an effective divisor on $C$. The degree $N_1$ of each
specialization is fixed in advance, so for $v\in\Sigma_0$ there are, up to isomorphism, finitely
many extensions $F/k_v$ of degree at most $N_1$. In each, $[2d_0]$ is étale on $J$, so its image in
$J(F)$ contains a neighbourhood $U_F$ of $0$. At each step take the parameter given by Hilbert
irreducibility also close to $\infty$ at every $v\in\Sigma_0$; the parameters it allows meet every
such neighbourhood \cite[\S3.5]{SerreTopics}. As $\Xi\to\mathbf P^1$ is proper and $\mathfrak d_0$ is
the only point over $\infty$, for parameters close enough to $\infty$ every point of $\Xi$ over the
parameter is close to $\mathfrak d_0$; so at each place $w$ of $k(z)$ above $v\in\Sigma_0$,
$x=[z-\mathfrak d_0]$ lies in $U_{k(z)_w}$. Then $x=2d_0y$ with $y\in J(k(z)_w)$, whose obstruction
is killed by $d_0$ (\cref{lem:index-kernel}(i)); so $d_0y$ is an actual line with $2(d_0y)=x$, and
this persists over $k'_w$.
\end{proof}

\begin{construction}\label{con:dt-fields}
We replace $k$ by $k'$; the class $\alpha$ stays nonzero, as $[k':k]$ is odd. If $e=0$, we
change $\gamma$ and $\mathcal L$ as in \cref{lem:dt-cocycle}(iii) with $x=x_0$; in case~(b) (FD) persists, since above $\Sigma_0$ the added
gerbe is neutral (\cref{prop:dt-coordinates}(ii)), and elsewhere $\alpha_{k_v}=0$ and, for a twisted line $\mathcal L_v$ over $k_v$ for the moved gerbe,
$\mathcal L_v\oplus\mathcal L_v^{-1}$ is a twisted bundle with trivial determinant. Now $\mathrm d[\mathcal L]=a_0$, and $b=ia_0$ as cocycles if $e=0$.
Let $L$ be the field cut out by $V$ and the $a_j$, so $\Gal(L/k)=V^{l+1-e}\rtimes G$. Fix cocycle
representatives depending linearly on the class, for the span of the $a_j$ and of $H^1(G,V)$. Let
$M\supset L$ be a finite Galois extension through which factor cochains $\kappa_{uu'}$ with
$\mathrm d\kappa_{uu'}=u\cup u'$ (Weil pairing), for all pairs in this span with $u\cup u'=0$ in
$H^2(k,\mu_2)$.
\end{construction}

\begin{lemma}\label{lem:dt-branch}
(i) The sequences $0\to V\xrightarrow{i}R[2]\xrightarrow{\lambda}W\to0$ and $0\to W\to
R^\vee[2]\xrightarrow{\mu}V\to0$ are dual, $y\in R^\vee[2]$ pairing with $iv$ by $(\mu y,v)_V$.
(ii) Compatibly with Galois, $W\cong\{x\in\F_2^m:\sum x_j=0\}/\langle\mathbf 1\rangle$, and
$\lambda\circ b=e\,c_W$ with $c_W(\sigma)=\sigma\mathbf e_1-\mathbf e_1$. (iii) $W$ is a faithful
simple $S_m$-module, $\operatorname{End}_{S_m}W=\F_2$, $H^1(S_m,W)=\langle c_W\rangle$, and if the Galois
image on the branch points is $S_m$, the kernel pairing of $\mu$ is the dot product. (iv) If $\mathrm{Fr}\in S_m$ has
$r$ cycles, then $w=\dim W^{\mathrm{Fr}}$ is $r-2$ if some cycle is odd and $r$ otherwise, so
$\operatorname{sgn}\mathrm{Fr}=(-1)^w$, and $c_W(\mathrm{Fr})\in W_{\mathrm{Fr}}$ is $0$ iff a cycle is odd.
\end{lemma}

\begin{proof}
(i) Both sequences are exact by the two factorizations of $[2]$.
The addition $J\times R\to B$ pulls the principal polarization back
to $2\lambda_J\times\lambda$ and has isotropic kernel the graph of
$-i$ on $V$ \cite[\S\S2--3]{Mum74}. Hence the kernel pairing for
$\lambda$ on $iV$ is the Weil pairing on $V$ (inversion is trivial).
For $y\in R^\vee[2]$ the character on $R[2]$ is obtained by translating
a trivialization of $[2]^*\mathcal P_y$, where $\mathcal P_y$ is the
corresponding line on $R$. On $iV$ this is exactly the character for
$\lambda$ attached to $\mu y$: write
$[2]^*\mathcal P_y=\lambda^*\mu^*\mathcal P_y$ and use
$\mu^\vee=\mu$. For $y\in W$ the character instead factors through
$\lambda\colon R[2]\to W$, since a trivialization of
$\mu^*\mathcal P_y$ pulls back to one for $[2]$; the resulting
character on $W$ is the kernel pairing for $\mu$. This proves (i).
(ii) An even set
$T$ gives $\sum_Tr_j$ minus the pullback of a half of $\sum_TQ_j$, in $R[2]/iV$; if this is a
pullback, the witnessing function is $\iota$-(anti)invariant, so $T$ is empty or total. By Riemann--Hurwitz $\dim W=m-2$. Also $\sigma\mathcal F-\mathcal F=\pi^*(\sigma\mathcal
L-\mathcal L)-e(r_{\sigma(1)}-r_1)$. (iii) $(ij)-1$ has image $\langle\mathbf e_i+\mathbf
e_j\rangle$, every nonzero vector is moved by a transposition, pair vectors generate, and an
endomorphism preserving each pair line is scalar. For $H^1$, let $Z_0\subset\F_2^m$ be the even vectors, so $W=Z_0/\langle\mathbf 1\rangle$, and let
$S_{m-1}$ fix $\mathbf e_1$. By Shapiro's lemma (restrict to $S_{m-1}$, take the
$\mathbf e_1$-coordinate) $H^1(S_m,\F_2^m)\cong\operatorname{Hom}(S_{m-1},\F_2)$, generated by
$\operatorname{sgn}\cdot\mathbf 1$. In $0\to Z_0\to\F_2^m\xrightarrow{\Sigma}\F_2\to0$,
$\Sigma\mathbf 1=m=0$, so the connecting map embeds $\F_2$ in $H^1(S_m,Z_0)$, with image spanned by
$\sigma\mapsto\sigma\mathbf e_1-\mathbf e_1$; and $\operatorname{sgn}\cdot\mathbf 1$ has values in
$Z_0$. So $H^1(S_m,Z_0)$ has basis these two classes. In $0\to\langle\mathbf 1\rangle\to Z_0\to
W\to0$, with $W^{S_m}=0$, $\operatorname{sgn}$ maps to $\operatorname{sgn}\cdot\mathbf 1$, so the
image of $H^1(S_m,Z_0)$ in $H^1(S_m,W)$ is $\langle c_W\rangle\ne0$, with cokernel inside the kernel
of $H^2(S_m,\F_2)\to H^2(S_m,Z_0)$. The composite of this map with $H^2(S_m,Z_0)\to H^2(S_m,\F_2^m)$ and the Shapiro isomorphism is
restriction to $S_{m-1}$, an isomorphism on $H^2(-,\F_2)$ for $m-1\ge4$ by Nakaoka's
stability theorem \cite[Introduction, pp.~17--18]{Nakaoka60}. So $H^1(S_m,W)=\langle c_W\rangle$.
As $4\mid m$ the dot product is perfect (compare \cite[Lemma~2.1]{LSTX}), and invariant pairings form
$\operatorname{End}W$. (iv) Invariants are vectors constant on cycles, plus the alternating one if
all cycles are even (compare \cite[Theorem~1.4]{Cornelissen}, as corrected in its erratum); the element $c_W(\mathrm{Fr})$ vanishes in $W_{\mathrm{Fr}}$ if and only if
$\mathrm{Fr}$ leaves invariant a subset of $\{1,\dots,m\}$ of odd size.
Indeed, an invariant set $T$ of odd size gives the even vector $x=\mathbf 1_T+\mathbf e_1$ with
$(\mathrm{Fr}-1)x=\mathrm{Fr}\,\mathbf e_1-\mathbf e_1$. Conversely, if $c_W(\mathrm{Fr})=
(\mathrm{Fr}-1)x$ in $W$, lift $x$ to an even vector $\tilde x$; then $y=\tilde x+\mathbf e_1$ has
odd weight and $(\mathrm{Fr}-1)y\in\{0,\mathbf 1\}$. If it is $0$, $y$ is an invariant set of odd
size. If it is $\mathbf 1$, $y$ alternates along every cycle, so all cycles are even and $y$ has
weight $m/2$, which is even as $4\mid m$ (\cref{con:dt-cover-data}): impossible.
\end{proof}

\begin{proposition}\label{prop:dt-image}
Fix a very ample $B_0$, three auxiliary primes and one additional
prime $\mathfrak p_z$ for each member $z$ of a fixed basis of $V$,
all distinct, sufficiently large, odd, of good reduction for
$C,B_0$, and split completely in $M$. Choose places above them to
identify $V$ with the reduced two-torsion. Let $\mathcal B$ be a
sufficiently large even power of $B_0$, with $m$
as in \cref{con:dt-cover-data}. The following prescriptions for
the reduced zero divisors of $s$ are possible:
\begin{itemize}
\item at the first three primes, types $(m),(m-1,1),(m-3,2,1)$;
\item at the prime for $z$, four closed points of distinct
sufficiently large odd degrees summing to $m$. For a rational
point $P$ of the reduction their classes, each centered by
subtracting its degree times $P$, are respectively
\[
 x,\quad -x,\quad 0,\quad 2[\mathcal B-(\deg\mathcal B)P],
 \qquad x\in J(\F_q),\quad \Kum_2 x(F_q)=z,
\]
where $F_q$ is arithmetic Frobenius over the residue field $\F_q$.
\end{itemize}
Let $s$ satisfy these prescriptions. After a vector-space
splitting of the first sequence of \cref{lem:dt-branch}(i),
\[
\Gal(Mk(R[2])/k)=\operatorname{Hom}(W,V)\rtimes(S_m\times\Gal(M/k)).
\]
\end{proposition}

\begin{proof}
Under this splitting, the action on $V$ factors through $\Gal(M/k)$ and that on
$W$ detects the permutation of the zeros. Recording these diagonal
actions (retaining the full restriction to $M$) and the upper
unipotent factor gives an injection into the asserted group.

At a fixed such prime choose $P$ rational on that special fibre
(Weil bound).
Pull the Lang isogeny $F_q-1$ of $J$ back by $Q\mapsto[Q-P]$.
The resulting $J(\F_q)$-cover is geometrically connected:
otherwise quotienting by its geometric monodromy gives a lift of
the geometric Abel map to a nontrivial isogeny onto $J$. Based at
zero, this gives a section by the universal property of the
Jacobian, impossible for an isogeny of degree greater than one.
For a closed point of degree $r$ the Frobenius translation is
its centered class, by summing the defining equation over the
$r$ conjugates. Finite-field Chebotarev for this geometrically
connected cover gives a point of every sufficiently large degree
with any prescribed centered class, uniformly since the group is
finite. A divisor so obtained in $[\mathcal B^2]$ is cut out by a
section over the residue field.

Prescribe the cycle types $(m)$, $(m-1,1)$, $(m-3,2,1)$ at three primes. For large $q$ the reduction has a rational point $P$ and a closed point $P_2$ of degree
$2$ (Weil bound), and the classes of degrees $m$, $m-1$, $m-3$ obtained from $[\mathcal B^2]$ by
subtracting nothing, $P$, $P+P_2$ contain closed points; this prescribes the three cycle types. The
zero scheme of $s$ over the local ring at such a prime $\mathfrak p$ is finite flat with reduced,
hence étale, special fibre, so it is étale, and $\mathfrak p$ is unramified in the field of the $Q_j$ and a Frobenius permutes the $Q_j$ as it
permutes the geometric zeros of the reduction; as $\mathfrak p$ splits in $M$, these Frobenius
elements lie in the image $H\subset S_m$ of $G_M$. The $m$-cycle makes $H$ transitive; the element
of type $(m-1,1)$ is transitive on the complement of its fixed point, so $H$ is $2$-transitive, hence
primitive; since $m-3$ is odd, the $(m-3)$rd power of the third element is a transposition. A primitive
group containing a transposition is symmetric (Jordan; \cite[Theorem~3.3A]{DM96}); so $H=S_m$.

For the other primes $F_q$ fixes $V$. Given $z$, solve
$(F_q-1)A=z$ on the geometric Jacobian by Lang; $x=2A$ is rational
and has the required Kummer value. Fix the first three odd degrees
large and distinct; the fourth is then odd, large and different for
$m$ large. The prescribed centered classes sum to that of
$\mathcal B^2$, so the preceding construction applies.

Lift $P$ locally by smoothness and let $\mathrm{Fr}$ be a Frobenius lift.
As above the branch points are unramified and specialize
equivariantly. Choose halves $2A_j=[Q_j-P]$ on $J$.
They too are unramified and specialize compatibly: division by two
on the good model of $J$ is finite étale. For a block of length $r$,
\[
 (\mathrm{Fr}^r-1)A_j=(\mathrm{Fr}-1)\sum_{a=0}^{r-1}\mathrm{Fr}^a A_j
\]
is in $V$ and specializes to the Kummer value of the centered
block class, since the sum on the right before applying $\mathrm{Fr}-1$
halves that class on reduction. With $h$ the l.c.m.\ of the four
odd lengths, $\mathrm{Fr}$ fixes $V$ and $h/r$ is odd. Hence
$(\mathrm{Fr}^h-1)A_j$ has values $z,z,0,0$ on the successive blocks.

The element $\mathrm{Fr}^h$ fixes $M$ and every branch point $Q_j$.
For the pair vector $\mathbf e_i+\mathbf e_j$ a lift in $R[2]$ is
$[r_j-r_i]-\pi^*(A_j-A_i)$ (its norm and double vanish).
Applying $\mathrm{Fr}^h-1$ to these lifts, which suffice since pairs
generate $W$, gives the pure translation
\[
 W\longrightarrow V,\qquad
 u\longmapsto(\mathbf 1_{\mathcal T}\cdot u)z,
\]
with $\mathcal T$ the first two blocks together. The indicator is
even and nonconstant, so the functional is well-defined and
nonzero. Conjugating by lifts in $G_M$ of $S_m$ acts on these maps
by precomposition with inverse permutations, regardless of the
translation part of the lifts. Simplicity of $W^*$ gives
$z\otimes W^*$, and the basis gives all of $\operatorname{Hom}(W,V)$.
Thus over $M$ the image is the whole kernel of projection to $\Gal(M/k)$;
that projection is onto, as required.
\end{proof}

\begin{lemma}\label{lem:dt-norm-good}
Let $v$ be an odd place, good for $C$, where $\mathcal B$ extends and the reduction of $s$ is nonzero
with a zero of odd multiplicity. Then for $D$ and its twists unramified at $v$, every line on
$C_{k_v}$ is a norm from $D_{k_v}$, and $D_{k_v}$ has index one.
\end{lemma}

\begin{proof}
The normalized reduced cover is connected and ramified, so its norm is onto in every degree (Lang).
The model $y^2=s$ (for a twist unramified at $v$, replace $s$ by $cs$ with $c$ a unit) is étale over the smooth model of $C$, hence smooth, at the points of the special
fibre off the zeros of the reduction $\bar s$, and these are identified with the points of the
normalized reduced cover off the finite set $T$ above the zeros of $\bar s$. Given a line on
$C_{k_v}$, write its reduction as the norm of a divisor $\bar E$ on the normalized reduced cover and,
adding the divisor of a function with prescribed orders at $T$ (approximation theorem), take $\bar
E$ supported off $T$. Each point of $\bar E$ then lies in the smooth locus and lifts by Hensel to a
closed point of $D_{k_v}$ of the same degree; the lifted divisor has norm with the same reduction.
Likewise points of every large degree off $T$ (Weil bound) lift, so $D_{k_v}$ has index one.
The difference between the given line and the norm of the lifted divisor lies in the uniquely
$2$-divisible reduction kernel, and it is removed via $Ni=2$, since its half is actual
(\cref{lem:index-kernel}(ii)).
\end{proof}

\begin{lemma}\label{prop:dt-cover}
There are a finite set $\Sigma_1\supset\Sigma_0$ of places, containing the archimedean and dyadic ones, an
odd prime $\mathfrak p_0\notin\Sigma_1$, and $s$ as in \cref{prop:dt-image} such that:
the reduction of $s$ at $\mathfrak p_0$ has a rational
double zero, at a lift of which $s$ has valuation one, and one prime divisor of degree $m-2$;
\cref{lem:dt-norm-good} applies at every $v\notin\Sigma_1$; and for every $v$ there is
$\theta_v$ with $\mathrm d\theta_v=b|_v$ and $\omega_v(\theta_v)=0$, every $x_j$ is a norm from $D_{k_v}$,
and if $e=1$ then $D_{k_v}$ has odd index.
\end{lemma}

\begin{proof}
Fix $\Sigma_1$ as in the statement, large enough that $C$ and
the very ample $B_0$ spread out with good reduction, and a
fixed nonempty reduced effective divisor $\mathfrak d_1$ extends
to a finite étale divisor with both $B_0$ and the conormal
trivial along it. Fix outside $\Sigma_1$ the distinct primes of
\cref{prop:dt-image} and a further odd prime $\mathfrak p_0$
with a rational point $P$ on the reduction of $C$ (Weil bound).
Only now take $\mathcal B=B_0^{2N}$, $N\gg0$.

At $\mathfrak p_0$ prescribe $2P+Q$ with $Q$ prime in the class
of $\mathcal B^2(-2P)$, available by the prime-in-class argument
of \cref{prop:dt-image}. Lift the corresponding section and
$P$ locally; add a uniformizer times a section with suitable
value at $P$ so that the value at the lift has valuation exactly
one. These prescriptions modulo the square of the prime, and
those of \cref{prop:dt-image} modulo their primes, are possible
by vanishing and base change. At the latter primes the reduced
zeros are simple, hence the geometric generic zeros are simple
as well (the zero divisor is finite étale there).

At $v\in\Sigma_1\smallsetminus\Sigma_0$ require $s$ to be
a nonzero square at the supports of divisors representing $A_v$ and the $x_j$; interpolation at the fixed finite supports is possible for large
$N$. Each support point splits, so choose one lift of it, with
the original multiplicity. This gives norm preimages of the
chosen divisors of the same degrees, in particular one of odd
degree for $A_v$ if $e=1$. Thus \cref{lem:dt-local-solution}(i)
applies. At $v\in\Sigma_0$ (case~(b)), \cref{lem:ct-norm-line}(a),
for the moved gerbe, gives an open set of sections whose covers carry a twisted line of trivial
norm;
\cref{lem:dt-local-solution}(ii) applies, and the $x_j$ are norms by
\cref{prop:dt-coordinates}(ii). Outside $\Sigma_1$, \cref{lem:dt-norm-good} applies as soon as the reduction of $s$ has a zero of
odd multiplicity. Choose $s_0$ integral outside $\Sigma_1$ with a prescribed unit
first derivative and vanishing value along $\mathfrak d_1$ by
relative Serre vanishing on its double. It has a simple zero in
every remaining fibre. Include zero in the locus of sections
whose zero multiplicities are all even. This is closed on the
relative space of sections: projectively use the preimage of
the proper image of doubling effective divisors, then take the
cone. Geometrically over $k$ the projective locus is a finite
union of images of the systems of square roots of $\mathcal B^2$
by squaring sections. By Riemann--Roch each system has
dimension $m/2-g$, against $m-g$ for the ambient system.
Thus a general projective line through $[s_0]$ misses the
locus, by projection from $[s_0]$.

Take $s_1$ integral outside $\Sigma_1$ with that generality,
$s_0+s_1$ meeting the finite prescriptions and $s_1$ in the
archimedean open cones (positive scaling gives isomorphic
covers). Use weak approximation, avoiding the closed set of
directions at an infinite place. Clear any remaining denominators
by multiplying $s_1$ by a totally positive integral element
close enough to one at the finite prescribed places (Chinese
remainder, then add a large positive integer in the modulus).
Indeed the prescribed sums, hence $s_1$, are already integral at
the prescribed places outside $\Sigma_1$.

Outside $\Sigma_1$ and the prescribed primes, only finitely
many further primes can have dependent reductions of $s_0,s_1$
or a pencil meeting the even locus: remove the rank drops and
apply properness to the incidence on the projective line,
with empty generic fibre. Take $\varsigma_*\in\OO_k$ congruent
to zero at those further primes and sufficiently close to one
at the finite prescribed places. Let $N_*>0$ be an integer in
the resulting modulus. Then
\[
  s=s_0+(\varsigma_*+jN_*)s_1,\qquad j\gg0,
\]
has the required finite behaviour, including a zero of odd
multiplicity everywhere outside $\Sigma_1$ (use $s_0$ at the
further primes), and $s/(jN_*)$ tends to $s_1$ at infinity.
\end{proof}

\subsection{Scalar twists and Selmer groups}\label{ssec:dt-twists}

From now on only the scalar varies (\cref{lem:dt-cocycle}(ii)). Let $K=k(R[2])$, $\Gamma=\Gal(K/k)=\Lambda\rtimes(S_m\times G)$ with
$\Lambda=\operatorname{Hom}(W,V)$, $S=\Sel_\lambda(R)$ and $S'=\Sel_\mu(R^\vee)$. By local Tate
duality each isogeny's local conditions are self-annihilating and those of $\Sel_2(R)$,
$\Sel_2(R^\vee)$ annihilate each other \cite[Proposition~6.1]{MS21}, since $\lambda^\vee=\lambda$,
$\mu^\vee=\mu$ and the dual of $[2]$ on $R$ is $[2]$ on $R^\vee$. 
\begin{definition}\label{def:dt-standing}
The \emph{standing conditions} on a scalar twist are:
(T1) at each $v$ there is $\theta_v\in R(\kbar_v)$ with
$\mathrm d\theta_v=b|_v$ and $\omega_v(\theta_v)=0$;
(T2) if $e=1$, each $D_{k_v}$ has odd index;
(T3) $a_j\in S$ for the retained coordinates, initially all
of them. The list shrinks only in \cref{prop:dt-first}.
The \emph{exceptional set} is any finite set containing
$\Sigma_1,\mathfrak p_0$, the ramification of earlier twists,
the bad places (including any failure of smooth reduction of
the current cover with étale branch over the good base curve),
and all places ramified in $KM$ or in the cocycle or cochain
data in use. Other primes are \emph{fresh}.
\end{definition}
These conditions hold initially by \cref{prop:dt-cover,lem:dt-local-solution}.
A character trivial at $v$ keeps (T1)--(T2) at $v$, since $\iota$
fixes $\mathcal F$; all twisting characters chosen below are trivial on $\Sigma_1$.
At $v\notin\Sigma_1$ where the accumulated twist is unramified, in particular at $\mathfrak p_0$ and
at fresh primes where the character is unramified, (T1)--(T2) persist whether or not the character
is trivial at $v$: \cref{lem:dt-norm-good}, which applies at $v$ by
\cref{prop:dt-cover}, makes $A_v$ a norm from the twisted cover over $k_v$ and gives it
index one, and \cref{lem:dt-local-solution}(i) for the twisted cover ($\mathcal F$ and $b$ are
unchanged, \cref{lem:dt-cocycle}(ii)) gives $\theta_v$ with $\mathrm d\theta_v=b|_v$ and
$\omega_v(\theta_v)=0$. At fresh primes where the character ramifies, (T1)--(T2) come from
\cref{lem:dt-fresh}(ii), since each cut (\cref{lem:dt-cut}) is chosen so that $b$ meets the new $[2]$-condition, or, for the
cut with all cycles even, from the proof of \cref{prop:dt-complementary}.

\begin{lemma}\label{lem:dt-node-local}
At $\mathfrak p_0$, $D$ and its unramified twists have a regular semistable model with one
nonseparating node, inertia acts on $W$ by a transposition, and $B,R,R^\vee$ have toric rank one
and odd component number. At $\mathfrak p_0$ and at good odd places, the Kummer images of
$\lambda,\mu,[2]$ are the unramified subspaces.
\end{lemma}

\begin{proof}
The simple zeros give smooth points. At the rational double
zero the equation gives an ordinary node with smoothing term
of valuation one, hence a regular total space. The normalization
is geometrically connected by ramification at the other zeros,
so the node is nonseparating. The two colliding zeros are
interchanged by inertia (preparation gives an Eisenstein
quadratic); all others are unramified. Multiplying by a unit
does not affect this argument.

Thus $B$ is semistable of toric rank one by the description
of the Jacobian of a nodal curve (one loop in the dual graph).
Since $J$ is good, $B\sim J\times R$ and $R\sim R^\vee$,
the same holds for the two Pryms, by isogeny invariance of
semistability and toric rank (or the rational Tate module).
For each $X=B,R,R^\vee$ inertia acts nontrivially on $X[2]$:
$W$ is a subquotient by \cref{lem:dt-branch} and $R\subset B$,
and the transposition acts faithfully.

Over the maximal unramified extension the points reducing to
the identity component are $2$-divisible, with $2$-torsion of
dimension $2\dim X-1$: the reduction kernel is uniquely
$2$-divisible and the semiabelian fibre has one torus dimension.
A geometric component of order two would lift by smoothness,
and subtracting half the double of such a lift would supply
another inertia-fixed two-torsion point, a contradiction
(compare the proof of \cite[Corollary~2.4]{HS16}).
Hence the component number is odd and all points over the
maximal unramified extension are $2$-divisible.

This divisibility holds also at good odd primes, and gives
unramified Kummer images for $[2]$ on $B,R,R^\vee$ and for
$\lambda,\mu$ by the two factorizations of doubling.
For kernel $U$ the unramified dimension is
$\dim(U^I)_{\mathrm{Fr}}=\dim U^{G_v}$. For doubling the
index on local points equals the kernel size by the open
pro-odd subgroup. For each self-dual isogeny $\lambda,\mu$
the Kummer dimension is half the local cohomology dimension
by \cite[Proposition~6.1]{MS21}, hence again $\dim U^{G_v}$
by the local Euler characteristic formula and duality.
This proves equality in all cases.
\end{proof}

\begin{lemma}\label{lem:dt-fresh}
Let $\mathfrak q$ be a fresh prime with Frobenius $\mathrm{Fr}\in\Gal(KM/k)$ trivial on $V$, let
$w=\dim W^{\mathrm{Fr}}$, and let $\Delta\colon W^{\mathrm{Fr}}\to V$ and
$\Delta'\colon V\to W_{\mathrm{Fr}}$ be the connecting maps of \cref{lem:dt-branch}(i); they
are adjoint, and, by \cref{prop:dt-image}, the map $\Delta$ can be prescribed arbitrarily for a
given action of $\mathrm{Fr}$ on $M$ and on $W$. Twist by a character ramified at $\mathfrak q$. (i) The new local conditions at $\mathfrak q$ meet
the old ones in $\operatorname{im}\Delta$ for $\lambda$, $\operatorname{im}\Delta'$ for $\mu$, and
have the same dimensions. So if $w=2g$, $\Delta$ invertible, both are fixed; if $w=2g+1$, $\Delta$
onto, only that of $\mu$ changes, in a hyperplane; if $w=2g-1$, $\Delta$ injective, only that of
$\lambda$ does; in these two cases $\mathfrak q$ is said to be \emph{of hyperplane type}. Each case admits $\mathrm{Fr}$ with an odd cycle, and $w=2g+1$ one with all cycles
even. (ii) If $\mathrm{Fr}$ has an odd cycle and $b$ meets the new $[2]$-condition, (T1)--(T2) of \cref{def:dt-standing} hold
at $\mathfrak q$. (iii) If $\mathrm{Fr}$ has an odd cycle and $\Delta$ is onto, $b|_{\mathfrak q}$
is zero.
\end{lemma}

\begin{proof}
(i) Let $X$ be $R$ or $R^\vee$, of good reduction at $\mathfrak q$, $F/k_{\mathfrak q}$ the
ramified quadratic extension cut out by the character, and $\sigma$ its generator. A point of the
twist of $X$ over $k_{\mathfrak q}$ is a point $P\in X(F)$ with $\sigma P=-P$. The residue field of
$F$ is that of $k_{\mathfrak q}$ and $\sigma$ acts trivially on it, so the reduction of $P$ is a
rational two-torsion point; as $X[2]$ is finite étale ($\mathfrak q$ is odd), it lifts to
$T\in X[2]^{\mathrm{Fr}}$. Then $P-T$ lies in the reduction kernel, on which doubling is bijective
as the residue characteristic is odd, and its unique half $Q$ is again anti-invariant. So $P=T+2Q$
with $Q$ a point of the twist. Hence new points modulo $2$ come from $x\in R^\vee[2]^{\mathrm{Fr}}$; with $\lambda y=x$, $y\in R[4]$,
the new coboundary at negative inertia is $-\mu x$, so the class is unramified iff $x\in
W^{\mathrm{Fr}}$, with value $\Delta x$; symmetrically for $\mu$. The old conditions have dimensions
$2g$, $w$ (\cref{lem:dt-node-local}); cycle types exist as $m>4g+12$
(\cref{lem:dt-branch}(iv)). (ii) A branch point in an odd cycle, and the point above it, are defined
over an odd extension; so the obstruction of an adjusted half of a local point with class
$b|_{\mathfrak q}$ is killed by $2$ and, as $\alpha_{k_{\mathfrak q}}=0$, by an odd number (\cref{lem:dt-cocycle}(iv), \cref{lem:index-kernel}(i)). (iii) $\lambda b=e\,c_W$ vanishes in
$W_{\mathrm{Fr}}$, and $R[2]_{\mathrm{Fr}}\to W_{\mathrm{Fr}}$ is injective when $\Delta$ is onto.
\end{proof}

\begin{lemma}\label{lem:dt-cut}
For a fresh prime $\mathfrak q$ of hyperplane type (\cref{lem:dt-fresh}(i)) there is a quadratic $\chi$, ramified at $\mathfrak q$,
nontrivial unramified at $\mathfrak p_0$, trivial on the rest of the exceptional set, otherwise
ramified only at fresh primes with $\mathrm{Fr}$ trivial on $V$, $w=2g$, an odd cycle and $\Delta$
invertible. The twist by $\chi$, called a \emph{cut} at $\mathfrak q$, (i) keeps the unaffected Selmer group and cuts the changed Selmer group by a hyperplane, with no new classes, if an
old class fails the new condition; (ii) flips the parity of the
$2^\infty$-Selmer corank of $R$.
\end{lemma}

\begin{proof}
Apply \cite[Proposition~5.2]{Morgan23} to $K/k$, with the
exceptional set enlarged by $\mathfrak q$ (so containing all
archimedean and dyadic places and the ramification of $K$).
Prescribe any ramified character at $\mathfrak q$, the
nontrivial unramified one at $\mathfrak p_0$ and zero elsewhere
in that set. Allow further ramification in a conjugacy class of
the indicated auxiliary type, nonempty by
\cref{prop:dt-image,lem:dt-fresh}. Check the sum of local
cup invariants against every quadratic character of $\Gamma$
trivial on the class. In fact all quadratic characters are
trivial there: $\Lambda$ has zero $S_m$-coinvariants since
$W^{S_m}=0$, so they are sums of characters of $G$ and the
permutation sign, which is even at the auxiliary type.
A character of $G$ vanishes at $\mathfrak q$ and is unramified
at $\mathfrak p_0$ because $J$ is good. Its contribution is
zero. The sign is nontrivial unramified at $\mathfrak q$
($w$ odd) and ramified at $\mathfrak p_0$ by the transposition.
At each prime, therefore, a ramified character pairs with a
nonzero unramified one, giving $1$ in $\F_2$, and these cancel.

(i) All local conditions for $S,S'$ outside $\mathfrak q$
are unchanged by \cref{lem:dt-node-local,lem:dt-fresh} and
triviality at the other exceptional places. The unchanged
group stays fixed. For the changed condition, the two local
lines modulo intersection pair perfectly, since the conditions
are self-annihilating for the same pairing. The witness spans
the old line. By global reciprocity any new Selmer class pairs
with it to zero at $\mathfrak q$, as it does everywhere else.
Thus the new localization is in the intersection; the new
group is exactly the kernel on the old group of the nonzero
localization to the old line.

(ii) Apply \cite[Theorem~6.2 and Proposition~6.3]{Morgan23}
to the principally polarized Jacobians $B,J$ of the current
step. Only archimedean, dyadic and bad places enter the parity
formula, so no fresh prime contributes. Only $B$ at
$\mathfrak p_0$ remains: semistable of conductor exponent
one (toric rank one), odd component number by
\cref{lem:dt-node-local}, and the character there is nontrivial
unramified. Hence the parity changes are $1,0$, respectively.
Subtract, using isogeny invariance and additivity of corank in
$B\sim J\times R$ and $B^\chi\sim J^\chi\times R^\chi$.
Here $B^\chi$ is the $[-1]$-twist, not in general the Jacobian
of the new cover; $R^\chi$ is its new Prym.
\end{proof}

\begin{lemma}\label{lem:dt-matched}
If $\mathrm{Fr}_1,\mathrm{Fr}_2$ in $\Gal(M'/k)$ for a finite Galois extension $M'/k$ agree on quadratic characters, there is a
character ramified exactly at two fresh primes with these Frobenius elements and trivial on the
exceptional set; it keeps the corank parity, and if $M'$ contains $K$ and both are trivial on $V$ with $w=2g$, $\Delta$
invertible and an odd cycle, it keeps $S$, $S'$, $b\in\Sel_2(R)$ and (T1)--(T3) of \cref{def:dt-standing}.
\end{lemma}

\begin{proof}
Let $\Omega/k$ be the exponent-two quotient field of the ray class
field for a modulus supported on the exceptional set, including
real signs and congruences deep enough to force local squares
at its finite places. Since $\Omega\cap M'$ is elementary abelian
over $k$, the two elements agree there. Lift their common
restriction to $\Gal(\Omega/k)$; hence both lift to $\Gal(\Omega M'/k)$
with the same restriction to $\Omega$. By Chebotarev choose distinct
fresh primes, and places above them, realizing these lifts.
The product of the primes is a square in the ray class group.
Dividing that product by a square of an ideal prime to the
modulus gives a principal ideal with generator congruent to
one and positive as prescribed. Its square class supplies
$\chi$, ramified exactly at the two primes.

By \cite[Theorem~6.2]{Morgan23} the $[-1]$-twists of the
current $B,J$ both preserve corank parity, since $\chi$ is
trivial at every archimedean, dyadic and bad place. Subtract
as in \cref{lem:dt-cut} to get the assertion for $R$. Under
the additional hypotheses \cref{lem:dt-fresh}(i),(iii),(ii)
in that order give preservation at the two primes (zero local
class of $b$); at other places use triviality on the exceptional
set and the unramified comparison at good primes. This keeps
all the indicated groups and conditions.
\end{proof}

\begin{lemma}\label{prop:dt-complementary}
After finitely many cuts, $S$ is unchanged, $S'=\Kum_\mu V(k)\oplus\langle
e\,c_W\rangle$, $b\in\Sel_2(R)$ and (T1)--(T3) of \cref{def:dt-standing} hold; the group $\Kum_\mu V(k)$, the image of $iV(k)$, has
dimension $\dim V(k)$ and does not depend on the twist.
\end{lemma}

\begin{proof}
Since $\Gamma$ contains all of $\Lambda$ (\cref{prop:dt-image}), we have $R[2](k)=iV(k)$, $R^\vee[2](k)=0$ and, with \cref{lem:dt-branch}(iii),
$H^1(\Gal(KM/k),W)=\Kum_\mu V(k)\oplus\langle c_W\rangle$. For a class of $S'$ outside this sum, which maps $G_K$ onto $W$, take $\mathrm{Fr}$ trivial on $V$ with $w=2g+1$, $\Delta$ onto, an odd cycle, and the
class outside $\operatorname{im}\Delta'$ at $\mathrm{Fr}$; the cut at a Chebotarev prime removes it,
keeping $S$, $b$, (T1)--(T3) (\cref{lem:dt-fresh}). If $e=1$, $c_W=\lambda b\in S'$. If $e=0$ and
$c_W\in S'$, cut with $w=2g+1$, all cycles even, $\mathrm{Fr}$ trivial on $M$ and $\ker\Delta$ not
orthogonal to $c_W(\mathrm{Fr})\ne0$; there $a_0$ vanishes as a cocycle, so the class of $\mathcal
L$ descends to $C_{k_{\mathfrak q}}$, of index one, and (T1) holds with $\theta_{\mathfrak q}=0$.
\end{proof}

\begin{lemma}\label{lem:dt-odd-target}
If $e=1$, then $b(G_{KE})=iV$ for $E=M$ or $E$ cut out over $k(V)$ by finitely many $V$-valued
cocycles.
\end{lemma}

\begin{proof}
The cocycle $\lambda b=c_W$ vanishes on $G_K$, and the image of $G_E$ in $\Gamma$ contains $\Lambda\rtimes A_m$.
If $V_1=b(G_{KE})\ne V$, then $b$ modulo $V_1$ is linear on $\Lambda$ with
$f(sus^{-1})=f(u)+(sus^{-1})c_W(s)$; testing $u=z\otimes\ell$ with $z\notin V_1$ fixed and $\ell$ ranging over $W^*$ gives $x$ with
$c_W(s)=sx-x$ on $A_m$.
Lift $x$ to an even vector $\tilde x\in\F_2^m$ and put $y=\tilde x+\mathbf e_1$, of odd
weight. Then $sy-y\in\langle\mathbf 1\rangle$ for $s\in A_m$, and as $A_m$ fixes $\mathbf 1$,
$s\mapsto sy-y$ is a homomorphism $A_m\to\F_2$, trivial on the $3$-cycles, which generate $A_m$. So $y$ is
$A_m$-invariant, hence $0$ or $\mathbf 1$ by transitivity, of even weight as $m$ is even: a
contradiction.
\end{proof}

\begin{lemma}\label{prop:dt-first}
After further cuts, with $S^G=S\cap H^1(G,V)$, $\mathfrak h=\dim S^G$, $t\in\{\mathfrak h,\mathfrak h+1\}$ and coordinates
$a_1,\dots,a_t$ spanning $Y$: $S=S^G\oplus Y\oplus\langle a_0\rangle$ ($e=0$) or $S=S^G\oplus Y$
($e=1$), the rest of \cref{prop:dt-complementary} holds, with (T3) as in \cref{def:dt-standing} for $a_0$ (if $e=0$) and $a_1,\dots,a_t$,
and the $2^\infty$-Selmer
corank of $R$ is odd.
\end{lemma}

\begin{proof}
Let $f\in S$ lie outside the span of the coordinates and $H^1(G,V)$. We choose $\mathrm{Fr}$ over $k(V)$ whose coordinate values lie in a hyperplane not containing
$f(\mathrm{Fr})$. By \cref{prop:dt-coordinates,prop:dt-image},
$\Gal(KL/k(V))=\Lambda\rtimes(S_m\times V^{l+1-e})$, the last factor read by the coordinates. On
$G_{k(V)}$, $f$ is a homomorphism; with $V_1=f(G_{KL})$, the $f$-values over an element of
$\Gal(KL/k(V))$ form a coset of $V_1$, given by a homomorphism $\phi$ to $V/V_1$. Elements of the
$S_m$-factor fix $k(V)$, and $f(g\tau g^{-1})=f(\tau)$ for $g,\tau$ trivial on $V$; so $\phi$ is
$S_m$-invariant on $\Lambda$, a sum of copies of $W^*$, which has no nonzero coinvariants. Hence
$\phi=\operatorname{sgn}\cdot\varepsilon+\sum_j\varphi_j\circ a_j$ with $\varepsilon\in V/V_1$ and
$\varphi_j$ linear. If for every $y\in V^{l+1-e}$ the coset $\varepsilon+\sum_j\varphi_j(y_j)$ lay
in $\langle y_j\rangle$, then $y=0$ would give $V_1=0$ and $\varepsilon=0$, and $y$ with one nonzero
entry would make every $\varphi_j$ preserve all lines, hence scalar; then $f-\sum_j\varphi_ja_j$
would vanish on $G_{k(V)}$ and be inflated from $G$, which it is not. So some $y$ and some $v$ in
that coset have $v\notin\langle y_j\rangle$; take a hyperplane containing the $y_j$ but not $v$, an
$S_m$-component with $w=2g-1$ and an odd cycle (so of odd sign, \cref{lem:dt-branch}(iv)), and
the $\Lambda$-component making $\Delta$ injective onto that hyperplane; an element with these
components and $f$-value $v$ exists. If $e=1$, \cref{lem:dt-odd-target} for the field $E$ cut
out by the coordinates and $f$ lets us change $b(\mathrm{Fr})$ by any element of $iV$ and keep the
rest unchanged, and $b(\mathrm{Fr})\in\lambda^{-1}((\mathrm{Fr}-1)W)=(\mathrm{Fr}-1)R[2]+iV$, as
$c_W(\mathrm{Fr})$ vanishes in $W_{\mathrm{Fr}}$; so we may take $b(\mathrm{Fr})=0$ in
$R[2]_{\mathrm{Fr}}$. For $e=0$ the value $a_0(\mathrm{Fr})$ belongs to the
prescribed hyperplane $\operatorname{im}\Delta$. Hence
$b(\mathrm{Fr})=ia_0(\mathrm{Fr})$ vanishes in
$R[2]_{\mathrm{Fr}}$ by the connecting sequence.
Thus in both cases $b$ is locally zero at a fresh Chebotarev
prime realizing the prescriptions (use a common finite Galois
quotient including $b$). In particular it satisfies the new
$[2]$-condition. By \cref{lem:dt-fresh,lem:dt-cut} the cut
removes $f$, keeps $S'$, the coordinates and the inflated
survivors (the latter evaluate to zero), and preserves
$b\in\Sel_2(R)$ and (T1)--(T3). At auxiliary ramification
use \cref{lem:dt-fresh}(iii),(ii). Repeating gives precisely
the direct sum of the coordinates and $S^G$, by
\cref{prop:dt-coordinates}(i).

To remove an auxiliary coordinate $a_j$, $j\ge1$, instead
prescribe its value nonzero, all other coordinates zero, by
\cref{prop:dt-coordinates,prop:dt-image}. Choose again
$w=2g-1$, an odd cycle and $\Delta$ injective onto a hyperplane
missing that value, possible independently over $k(V)$.
For $e=1$ repeat the adjustment of $b$ by
\cref{lem:dt-odd-target} with $E=L$; for $e=0$ retain $a_0$
and use its zero value. Thus $b$ is again locally zero and the
same checks apply with $a_j$ as witness: the other summands,
$S'$ and the standing conditions for the retained list survive.
There are initially $l=\dim H^1(G,V)+1\ge\mathfrak h+1$ auxiliary
coordinates, excluding $a_0$. Leave $\mathfrak h+1$ and, if the corank
is then even, remove one more to reverse parity by
\cref{lem:dt-cut}(ii). Relabel the survivors. This includes
$\mathfrak h=0$, when the final auxiliary list can be empty. The fields
$L,M$ still use all the original coordinates.
\end{proof}

\subsection{The Cassels--Tate pairing and the Kummer point}\label{ssec:dt-pairing}

Assume \cref{prop:dt-first}. The two fresh primes at which a character as in \cref{lem:dt-matched} is
ramified are called a \emph{matched pair}, as in \cref{sec:descent-odd}; the twist by that character is the
twist at the matched pair. From now on a twist is called \emph{allowed} if it is the twist at a matched pair of primes whose Frobenius fixes $L$, with an odd cycle, $w=2g$ and
$\Delta$ invertible. For the current Prym $R$ over $k$, by \cref{thm:sha-finite} the
groups $T=\Sha(R/k)[2^\infty]$ and $U=\Sha(R^\vee/k)[2^\infty]$ are finite; so the Cassels--Tate pairing
$U\times T\to\Q/\Z$ is perfect, and the $2^\infty$-Selmer corank $\rho$ of $R$ is $\rk R(k)$. Bars
denote images in $\Sha$. For a polarization $\varphi\colon A\to A^\vee$, the class $c_\varphi\in
H^1(k,A^\vee)$ of line classes inducing $\varphi$ is locally trivial and $\langle x,\varphi
x\rangle=\langle x,c_\varphi\rangle$ \cite[Corollary~2, Theorem~5]{PS99}. Let $c_\Theta\in H^1(G,V)$ be the class of
symmetric theta lines on $J$ \cite[\S2.2]{Morgan23}.

\begin{lemma}\label{lem:dt-char}
The class $c_\lambda$ is zero, and $c_\mu$ is the image of $ic_\Theta$; so the $\lambda$-pairing
alternates, and $c_\Theta\in S^G$.
\end{lemma}

\begin{proof}
By Riemann--Hurwitz $g_D-1=2g-2+m/2$ is even since $4\mid m$.
Choose a geometric line $A'$ on $C$ of degree
$(g_D-1)/2=g-1+m/4$. Pull the canonical theta line on
$\Pic^{g_D-1}D$ back by $B\to\Pic^{g_D-1}D$, $y\mapsto y+\pi^*A'$.
The conjugate differences of the resulting class on $B$ belong,
under its principal polarization, to $iJ$ (the translation
differences come from $\pi^*(\sigma A'-A')$). Restriction to $R$
kills them since the dual of the inclusion is $q$. This gives an
invariant class representing $\lambda$, hence $c_\lambda=0$. For $\mu$,
identify $J$ and $B$ with their duals by the principal polarizations and write $\mathcal P_x$ for
the algebraically trivial line attached to a point $x$; so $t_x^*\mathcal N\cong\mathcal
N\otimes\mathcal P_{\varphi_{\mathcal N}(x)}$, $f^*\mathcal P_x=\mathcal P_{f^\vee x}$, and $N$, $i$
are dual \cite[\S1, pp.~327--328]{Mum74}. Let $\Theta$ be a symmetric theta line on $J_{\kbar}$, $\Theta_B$ one on $B_{\kbar}$,
and $L_B$ the class of $\Theta_B^{2}$. Two symmetric theta lines on $B$ differ by $\mathcal
P_\varepsilon$ with $\varepsilon\in B[2]$, and $\mathcal P_\varepsilon^{2}$ is trivial; so $L_B$ is
a Galois-invariant class inducing $2$, which is all that enters $c_\mu$. Let $\mathcal Y=L_B\otimes
N^*\Theta^{-1}$; it induces $2-iN=1-\iota$. (a) $i^*\Theta_B$ is symmetric and induces $Ni=2$, so it
is $\Theta^2\otimes\mathcal P_\eta$ with $\eta\in J[2]$, and $i^*L_B\cong\Theta^4\cong[2]^*\Theta$
($\Theta$ symmetric; \cite[\S6]{MumfordAV}); hence $i^*\mathcal
Y\cong\OO_J$. (b) For $x\in B$, $\mathcal Y$ on $x+iJ$, pulled back by $y\mapsto x+iy$, is
$i^*t_x^*\mathcal Y\cong i^*\mathcal Y\otimes\mathcal P_{N(1-\iota)x}\cong\OO_J$, as $N\iota=N$.
(c) So $\mathcal Y$ is trivial on every fibre of the smooth proper map $q$, whose fibres are
$iJ$-torsors; as $h^0=1$ on every fibre, $\mathcal Y'=q_*\mathcal Y$ is invertible and commutes
with base change \cite[Chapter~III, Corollary~12.9]{Hartshorne77}, so $q^*\mathcal
Y'\to\mathcal Y$, nonzero on every fibre, is an isomorphism. The dual of $q$ is the
inclusion $R\subset B$, so $q^\vee\varphi_{\mathcal Y'}q=1-\iota=q^\vee\mu q$ gives
$\varphi_{\mathcal Y'}=\mu$. (d) With $\sigma\Theta=\Theta\otimes\mathcal P_{c_\Theta(\sigma)}$,
$q^*(\sigma\mathcal Y'-\mathcal Y')=\sigma\mathcal Y-\mathcal Y=-N^*\mathcal
P_{c_\Theta(\sigma)}=\mathcal P_{-ic_\Theta(\sigma)}$, and $q^*$ is injective on $\Pic^0$; so the Galois
differences of $\mathcal Y'$ are $-ic_\Theta(\sigma)$, and $c_\mu$ is the image of $ic_\Theta$. As $c_\mu$
depends only on $\mu$, this does not depend on the choice of $L_B$; the choice is what makes the
descent in (c) possible.
So $c_\Theta\in S$, as $c_\mu$ is locally trivial.
\end{proof}

Let $\xi=\lambda\bar b\in U$ ($0$ if $e=0$) and $\delta_0=\dim V(k)$. For $u,u'\in S$ and a lift
$\tilde u\in\Sel_2(R^\vee)$ of $u$, put $\Phi(u,u')=\langle\overline{\tilde u},\overline{iu'}\rangle$
and $\ell_b(u)=\langle\overline{\tilde u},\bar b\rangle$ in $\F_2$.

\begin{lemma}\label{lem:dt-full-selmer}
The class $\xi$ generates $U[\mu]$; the image in $U$ of the
kernel of $\mu\colon\Sel_2(R^\vee)\to S$ is $\langle\xi\rangle$;
and $\xi$ annihilates $T[2]=\overline{iS}+\langle\bar b\rangle$. The
values $\Phi(u,u')$ and $\ell_b(u)$ do not depend on the lift, and $\Phi$ is symmetric with
$\Phi(u,u)=\Phi(u,c_\Theta)$. (i) There are exact sequences $0\to S\to\Sel_2(R)\to
S'\to0$ and $0\to S'/\Kum_\mu V(k)\to\Sel_2(R^\vee)\to S\to0$, and
$\dim\Sel_2(R)=\dim S+\delta_0+e$, $\dim\Sel_2(R^\vee)=\dim S+e$, $\dim T[2]=\dim U[2]=\dim S+e-\rho$. (ii)
$\Phi(c_\Theta,c_\Theta)\equiv\dim S+e-\rho\equiv \mathfrak h+t\pmod2$.
\end{lemma}

\begin{proof}
(i) Use the two sequences of \cref{lem:dt-branch}(i).
For example on $R^\vee$, a local doubling class of $P$
projects under $\mu$ to $\Kum_\lambda P$. If this vanishes,
write $P=\lambda r$ locally; its doubling class then comes
from $\Kum_\mu r$. Other preimages in $H^1(k_v,W)$
differ by boundaries from $iV(k_v)$, also Kummer. Conversely
a $\mu$-Kummer class maps to a doubling class. Interchange
$\lambda,\mu$ for $R$. This proves middle exactness globally,
and the left kernels before quotienting are the boundaries
from $W(k)=0$ and $iV(k)$, respectively.

The first projection is onto: the doubling classes of $iV(k)$
map to $\Kum_\mu V(k)$, and $b$ maps to $e\,c_W$.
By \cref{prop:dt-complementary,prop:dt-first} this gives
$\dim\Sel_2(R)=\dim S+\delta_0+e$. The rational part has
dimension $\rho+\delta_0$ since $R[2](k)=iV(k)$ and
$\rk R(k)=\rho$. Thus the Kummer sequence and perfect duality
give
\[
  \dim U[2]=\dim T[2]=\dim S+e-\rho .
\]
Since $R^\vee[2](k)=0$ and $R^\vee$ is isogenous to $R$,
$\dim\Sel_2(R^\vee)=\dim S+e$; its projection has kernel
of dimension $e$, proving the second surjection.

The image of $S'$ in $U$ is $U[\mu]$ by Kummer theory,
and equals the image of that second kernel by compatibility.
The $\Kum_\mu V(k)$ term dies, so the image is
$\langle\lambda\bar b\rangle=\langle\xi\rangle$.
The first sequence gives $T[2]=\overline{iS}+\langle\bar b\rangle$,
since the chosen lifts of $\Kum_\mu V(k)$ are rational
Kummer classes. Now $\xi$ annihilates $\overline{iS}$ by
functoriality ($\lambda iV=0$), and $\bar b$ by alternation
for $\lambda$ (\cref{lem:dt-char}). This proves independence
of both values from the lift and hence their linearity in $u$.

(ii) Write $\Psi(x,y)=\langle x,\mu y\rangle$ on $U$.
It is skew by \cite[Corollary~6]{PS99}, and
$\mu\overline{\tilde u}=\overline{iu}$. Thus $\Phi$ is
symmetric, as the values have order dividing two.
By \cref{lem:dt-char} and \cite[Theorem~5]{PS99},
\[
 \Psi(x,x)=\langle x,c_\mu\rangle=\Psi(x,\overline{\tilde c_\Theta})
 \qquad(x\in U),
\]
giving $\Phi(u,u)=\Phi(u,c_\Theta)$. Perfect duality gives
$\operatorname{rad}\Psi=U[\mu]=\langle\xi\rangle\subset 2U$,
the inclusion since $2U$ is the annihilator of $T[2]$.
Thus $U/\langle\xi\rangle$ has a perfect skew pairing with
characteristic element represented by $\overline{\tilde c_\Theta}$
and the same $2$-rank as $U$ (reduce modulo two).

For a perfect skew pairing on a finite abelian $2$-group,
the characteristic self-pairing in $\F_2$ equals the $2$-rank
modulo two. Indeed at exponent $2^j>2$ take an element of
maximal order and a partner with pairing of that order.
In units of $2^{-j}$ the two-by-two matrix is invertible
modulo two (even diagonal), so they span a free pair over
$\Z/2^j$ splitting off orthogonally. Its characteristic
element is killed by two, hence a double with zero
self-pairing. Repeat, then at exponent two split off
nonisotropic lines until alternating. Each such line contributes
one, and the alternating remainder has even dimension and
zero characteristic element. Applying this calculation yields
$\Phi(c_\Theta,c_\Theta)\equiv\dim S+e-\rho\equiv\mathfrak h+t$, since
$\dim S+e=\mathfrak h+t+1$ and $\rho$ is odd. For a parity identity of the
same kind, compare \cite[Lemma~5.7]{Morgan23}.
\end{proof}

\begin{lemma}\label{lem:dt-vary}
Fix a basis of $S$ of coordinates (with $a_0$ if $e=0$) and of $S^G$, and cocycle lifts
$\tilde u\in\Sel_2(R^\vee)$ projecting exactly to them (possible by \cref{lem:dt-full-selmer}(i), correcting
by coboundaries). (i) The $\tilde u$ stay lifts under allowed
twists. (ii) For an allowed twist $\chi$, $\Phi^\chi(u,u')-\Phi(u,u')=\sum_{\mathfrak q\in\operatorname{Ram}\chi}
\kappa_{uu'}(\mathrm{Fr}_{\mathfrak q})$. (iii) Allowed twists can prescribe independently the entry $\Phi(u,u')$ for each unordered
pair $\{u,u'\}$ of distinct basis vectors at least one of which is a coordinate, and keep the entries on
$S^G\times S^G$ fixed.
The diagonal is then prescribed by $\Phi(u,u)=\Phi(u,c_\Theta)$;
it is not independently variable.
\end{lemma}

\begin{proof}
The steps correspond to those of \cref{lem:do-pairing-change,prop:do-matrix} for odd $p$.
(i) Include in the exceptional set the ramification of all
the old finite data used below, in particular the chosen lifts.
At either new ramified prime with Frobenius $\mathrm{Fr}$, the projection
$R^\vee[2]_{\mathrm{Fr}}\to V$ is bijective by invertibility of $\Delta'$.
The old lift is unramified with projection zero on the
decomposition group since $\mathrm{Fr}$ fixes $L$. Its local class
is therefore zero. Elsewhere the doubling conditions are
unchanged by triviality at the exceptional set and good
unramified twisting. This proves persistence.

(ii) The class $u\cup u'$ is zero by local isotropy and Brauer
localization (compare \cite[\S4]{PR12}). Use $\kappa_{uu'}$ through $M$ as in
\cref{con:dt-fields}, with $\mathrm d\kappa_{uu'}=u\cup u'$.
Set $z=iu'$. By \cref{lem:dt-branch}(i),
$\tilde u\cup z=u\cup u'$ as cocycles. Use
\cite[Example~1.4 and Definition~3.2]{MS21} for
$0\to R^\vee[2]\to R^\vee[4]\xrightarrow{2}R^\vee[2]\to0$:
lift $\tilde u$ to a cochain $f$ in the middle module and
choose $\epsilon$ with $\mathrm d\epsilon=\mathrm df\cup z$ in $\kbar^\times$,
written additively. The entry is the sum of local invariants of
$(f-\phi_v)\cup z-\epsilon$ with $\phi_v$ a local $[4]$-Kummer
cocycle lifting $\tilde u$ exactly (lift the local point and
adjust by a coboundary).

Use the same geometric $f$ on twisting. Negation changes an
element of $R^\vee[4]$ by its double, so
$\mathrm d^\chi f-\mathrm df=\chi\cup\tilde u$. One may take
$\epsilon^\chi=\epsilon+\chi\cup\kappa_{uu'}$ by the cup
differential rule. Thus the local difference is represented by
\[
  (\phi_v^\chi-\phi_v)\cup z+\chi\cup\kappa_{uu'}
\]
(up to signs immaterial on two-torsion). At exceptional places
use identical lifts; at other unramified places take unramified
lifts, possible by good odd reduction for both fourth-division
problems. The difference there is an unramified two-cocycle
and hence zero in cohomology. At the two ramified primes $z$
vanishes as a cocycle and $\kappa_{uu'}$ is an unramified
character on decomposition. Pairing with the ramified $\chi$
therefore gives exactly its Frobenius value.

(iii) In $\Gal(L/k)=X\rtimes G$, $X=V^{l+1-e}$, take
$a_i\cup a_j$ ($i<j$) and $a_i\cup u$ ($u$ in the chosen
basis of $S^G$), using the retained coordinates. These are
independent in $H^2(\Gal(L/k),\F_2)$ modulo inflation from $G$.
Indeed restrict a relation to $X\times X$ and add its transpose.
A coboundary is symmetric there, and evaluations on vectors
supported at $i,j$ with pairing one detect each coefficient
of the first kind. If
$\sum_i a_i\cup u_i=\mathrm df+\operatorname{inf}z_0$, with
$u_i\in S^G$ and $z_0$ normalized on $G$, then $f|_X$ is linear,
say $f(x)=\sum_i(x_i,p_i)_V$. Compare the relation on
$(\sigma,x)$ and $(\sigma x\sigma^{-1},\sigma)$:
\[
 \sum_i(\sigma x_i,u_i(\sigma))_V
 = f(\sigma x\sigma^{-1})+f(x).
\]
By nondegeneracy $u_i(\sigma)=\sigma p_i-p_i$ for all $\sigma$;
thus all remaining coefficients vanish.

On $\Gal(M/L)$ the primitives are homomorphisms. In the
common kernel there of the quadratic characters of $\Gal(M/k)$
and the primitives for $S^G\times S^G$, choose $\tau$ with arbitrary
values on the displayed moving entries. Otherwise some nonzero
combination of those homomorphisms would equal a combination of
the others on $\Gal(M/L)$ by linear algebra. Subtract the latter
combination of cochains and characters on $\Gal(M/k)$. The
result vanishes on $\Gal(M/L)$ with differential inflated from
$\Gal(L/k)$, so is constant on its cosets (evaluate the
differential on $(g,n)$ with $n\in\Gal(M/L)$). Descent of the
cochain contradicts the independence just proved, as the
$S^G\times S^G$ products inflate from $G$.

By \cref{prop:dt-image}, take $\mathrm{Fr}$ on $KM$ fixing $M$ with
$w=2g$, an odd cycle and $\Delta$ invertible. Lift $\tau$ via
the $\Gal(M/k)$-factor, fixing $K$ since $\tau$ fixes $k(V)$.
Every quadratic character restricts on that factor to a quadratic
character or zero. Thus $\mathrm{Fr},\mathrm{Fr}\tau$ match for \cref{lem:dt-matched},
and both fix $L$ with the required action on $K$. In (ii) the
two values sum to $\kappa_{uu'}(\tau)$, since the primitives
are normalized. This gives the simultaneous prescription.
Compare \cite[Proposition~3.3]{Morgan23} for~(ii) and
\cite[Proposition~4.5]{Morgan23} for the cup products in~(iii).
\end{proof}

\begin{lemma}\label{lem:dt-vary-odd}
If $e=1$, further allowed twists make $\ell_b=0$ and leave $\Phi$ unchanged.
\end{lemma}

\begin{proof}
The $\tilde u$ cut out $M_1\supset KM$ with group a sum of copies of $W$, and $b$ cuts out
$M_2/M_1$ with group $V$: by \cref{lem:dt-odd-target} with $E=M$, $b$ maps $G_{KM}$ onto $iV$, and on $G_{KM}$ the
$\tilde u$ and $b$ are $\Gal(KM/k)$-equivariant homomorphisms; so the field cut out by $b$ over $KM$
meets $M_1$ in an extension whose group is a quotient both of a sum of copies of the simple
$S_m$-module $W$ and of $iV$, on which $S_m$ acts trivially. So this extension is trivial, and $b(G_{M_1})=iV$. No
nonzero combination $\tilde u'=\sum a_u\tilde u$, with $u'=\mu\tilde u'$, has $\tilde u'\cup
b=\mathrm d\kappa$ with $\kappa$ vanishing on $G_{M_2}$: otherwise $\kappa(\varpi)=(z,v_\varpi)_V$ on $G_{M_1}$, where
$b(\varpi)=iv_\varpi$, and for $\sigma\in G_k$, $\varpi\in G_{M_1}$, $\mathrm d\kappa(\varpi,\sigma)=0$ gives
$\mathrm d\kappa(\sigma,\varpi)=\kappa(\varpi)+\kappa(\sigma \varpi\sigma^{-1})$; with \cref{lem:dt-branch}(i) this
reads $(u'(\sigma),\sigma v)_V=(z+\sigma z,\sigma v)_V$ for all $v\in V$, so $u'=\mathrm dz$, which is
impossible as $u'$ is a nonzero class of $S$. The classes $\tilde u\cup b$ are locally trivial
($b\in\Sel_2(R)$ and $\tilde u\in\Sel_2(R^\vee)$, whose local conditions annihilate each other),
hence zero in $H^2(k,\mu_2)$ (Brauer--Hasse--Noether); choose $\kappa_u$ with $\mathrm d\kappa_u=\tilde u\cup b$, factoring through a finite Galois
$M_3\supset M_2$. On $\Gal(M_3/M_2)$ the $\kappa_u$ are homomorphisms, and no nonzero combination
of them is the restriction of a quadratic character $\psi$, since $\sum a_u\kappa_u-\psi$ would
contradict the above. So some $\tau\in\Gal(M_3/M_2)$ has prescribed $\kappa_u(\tau)$ and is killed by
the quadratic characters of $\Gal(M_3/k)$; twist (\cref{lem:dt-matched}) at
$\mathrm{Fr},\mathrm{Fr}\tau$, both fixing $M$, so $\Phi$ is unchanged. At both primes $\tilde
u=\mathrm dP$ with the same $P$; with lifts $\mathrm dQ$, $\mathrm d^\chi Q$ ($2Q=P$) the change of $\ell_b(u)$ is the sum
of the Frobenius values of the unramified character $P\cup b+\kappa_u$, namely $\kappa_u(\tau)$.
\end{proof}

\begin{proposition}\label{prop:dt-kummer}
Let $\Sigma$ be a finite set of places containing the exceptional set. After allowed twists trivial on $\Sigma$, the
$2^\infty$-Selmer corank of $R$ is one, the $\tilde u$ remain lifts, (T1)--(T2) of \cref{def:dt-standing} hold, and there is
$\theta\in R(\kbar)$ with $\mathrm d\theta=b$ as cocycles.
\end{proposition}

\begin{proof}
By allowed twists (\cref{lem:dt-vary}(iii)) we make $\Phi$ nonsingular on $S^G\oplus Y$ and, if $e=0$,
make $a_0$ orthogonal to the other basis vectors; write $D_{S^G}$ for the block of $\Phi$ on $S^G$, which
these twists keep fixed. If $t=\mathfrak h$, then $D_{S^G}(c_\Theta,c_\Theta)=0$ (\cref{lem:dt-full-selmer}(ii)); take a basis of
$S^G$ starting with $c_\Theta$ if $c_\Theta\ne0$ ($c_\Theta\in S^G$ by \cref{lem:dt-char}), cross block $I_{\mathfrak h}$, and $Y$-block diagonal with only the first entry
$1$ if $c_\Theta\ne0$; a kernel vector $(x,y)$ has $y=D_{S^G}x$ and $x$ supported on $c_\Theta$ with value
$D_{S^G}(c_\Theta,c_\Theta)x_{c_\Theta}=0$. If $t=\mathfrak h+1$, then $D_{S^G}(c_\Theta,c_\Theta)=1$; split off $\langle c_\Theta\rangle$, pair its $D_{S^G}$-orthogonal complement in $S^G$ with
$\mathfrak h-1$ vectors of $Y$ by the identity, pair $c_\Theta$ trivially with $Y$, and make the last two a hyperbolic plane. If $e=1$, apply
\cref{lem:dt-vary-odd} last. Then, modulo the image of $iV(k)$,
$\Sel_2(R)=i(S^G\oplus Y)\oplus\langle b\rangle$, with radical $\langle b\rangle$ for the pairing with
$\Sel_2(R^\vee)$ (by the choices of $\Phi$, $\ell_b$ and since $\xi$ annihilates $T[2]$). The image
of $R(k)$ lies in the radical with dimension $\rk R(k)=\rho$ modulo torsion
(by \cref{thm:sha-finite} for the current $R$ over $k$), so $\rho\le1$, and $\rho=1$ as $\rho$ is
odd. So $b$ is the Kummer class of a point of $R(k)$, and $\theta$ is a half of it moved by $R[2]$.
Compare \cite[Corollary~7.7]{Morgan23}.
\end{proof}

\subsection{Removing the descent obstruction}\label{ssec:dt-descent}

Let $\theta$ be as in \cref{prop:dt-kummer}.

\begin{lemma}\label{lem:dt-obstruction-formula}
Let $e=0$ (as in case~(b)), so $b=ia_0$. Let the cover be that of \cref{prop:dt-kummer}, possibly followed
by further twists at matched pairs as in \cref{lem:dt-matched}. In both
stages use twists trivial on $\Sigma$ at matched pairs whose two Frobenius
permutations each have an odd cycle (automatic for the allowed
twists of \cref{prop:dt-kummer}). Let $\theta\in R(\kbar)$ satisfy
$\mathrm d\theta=b$ for this cover; so $\lambda\theta$ is rational. Then $\omega_v(\theta)=0$ for $v\notin\Sigma$, where $D_{k_v}$ has odd
index (\cref{lem:dt-norm-good,lem:dt-fresh}(ii)) and $\alpha_{k_v}=0$. For $v\in\Sigma$ let $\theta_v$ be as in (T1), so $\theta-\theta_v\in R(k_v)$, and
put $d_v=\Kum_\mu(\theta-\theta_v)\in H^1(k_v,W)$. Then
$\inv_v\omega(\theta)=(d_v,c_W)_v$, also where $\alpha_{k_v}\ne0$.
\end{lemma}

\begin{proof}
For $v\notin\Sigma$, $\alpha_{k_v}=0$, so $\omega_v(\theta)\in\ker(\Br(k_v)\to\Br(D_{k_v}))$
(\cref{lem:dt-cocycle}(iv)) is killed by $2$ and by the index of $D_{k_v}$
(\cref{lem:index-kernel}(i)). The twists made before $\Sigma$ was fixed are unramified outside $\Sigma$.
If the accumulated twist is unramified at $v$, \cref{lem:dt-norm-good} gives index one.
Otherwise $v$ is a prime of a matched pair chosen after $\Sigma$ was fixed (in
\cref{prop:dt-kummer}, or one of those in the statement), whose Frobenius has an odd cycle; a branch point in that cycle, and
the ramification point above it, are defined over an unramified extension of odd degree on every
scalar twist, so the index is odd, as in \cref{lem:dt-fresh}(ii). Either way
$\omega_v(\theta)=0$.

Now let $v\in\Sigma$, $x=\theta-\theta_v\in R(k_v)$, and write
$\mathcal P_x$ for the rigidified line on $R^\vee$ attached to $x$.
Over $\bar k_v$ put $j(z)=q[z-r_1]$. With the convention
$\varphi_{\mathcal N}(a)=t_a^*\mathcal N\otimes\mathcal N^{-1}$, the Abel pullback composed
with the theta polarization is $-1$ \cite[\S1, pp.~327--328]{Mum74}.
Since $q^\vee$ is the inclusion of $R$ into $B$ under that
polarization, $j^*\mathcal P_x$ represents $-x$ on $D$. Also
${}^\sigma\! j=t_{c_W(\sigma)}j$, with $t_w$ translation by $w$:
$q[r_{\sigma(1)}-r_1]$ is the branch pair by
\cref{lem:dt-branch}(ii) and $-1$ acts trivially on $W$.

Choose $\tilde x\in R^\vee(\bar k_v)$ with $\mu\tilde x=x$. A $W$-linearization
$\ell_{\tilde x}(w)\colon t_w^*\mathcal P_x\to\mathcal P_x$ is descent
along the $W$-torsor $\mu$. Indeed the descended line $\mathcal N$ on $R$
must be algebraically trivial, since
$\mu^\vee\varphi_{\mathcal N}\mu=\varphi_{\mathcal P_x}=0$ and $\mu$ is an
isogeny. Rigidify at zero. The possible $\mathcal N$ correspond precisely
to such $\tilde x$, since $\mu^\vee=\mu$ and the rigidified pullback
isomorphism is unique. Thus ${}^\sigma\ell_{\tilde x}=\ell_{\sigma\tilde x}$;
replacing $\tilde x$ by $\tilde x+u$, $u\in W$, multiplies $\ell_{\tilde x}(w)$ by the
character $(u,w)_W$ of the dual kernel (the isogeny pairing). Here the kernel
pairing is written multiplicatively in $\mu_2$; it corresponds to the dot
product in \cref{lem:dt-branch}(iii).

Use $a_\sigma=j^*\ell_{\tilde x}(c_W(\sigma))$ to compare the conjugate
of $j^*\mathcal P_x$ with itself. For $\sigma,\tau\in G_{k_v}$,
put $w=c_W(\sigma)$ and $w'=\sigma c_W(\tau)$. The descent defect is
\[
 a_\sigma\,{}^\sigma a_\tau\,a_{\sigma\tau}^{-1}
 = j^*\!\left(\ell_{\tilde x}(w)\,t_w^*\ell_{\sigma\tilde x}(w')\,
              \ell_{\tilde x}(w+w')^{-1}\right)
 =(\sigma\tilde x-\tilde x,\sigma c_W(\tau))_W .
\]
Indeed with $\ell_{\tilde x}$ in both factors the linearization law gives
one. This is the cup cocycle for $(\Kum_\mu x,c_W)$; inversion
of a kernel character makes no difference at two. Finally
$(\mathcal F-\theta)-(\mathcal F-\theta_v)=-x$ is ordinary on $D$.
Tensoring comparisons multiplies their defects, so its obstruction
is $\omega_v(\theta)-\omega_v(\theta_v)$, even when
$\alpha_{k_v}\ne0$. The second term is zero by (T1). Taking the
local invariant proves the formula.
\end{proof}

\begin{lemma}\label{lem:dt-change-lift}
Let $e=0$. A twist at a matched pair, trivial on $\Sigma$, with $\mathrm{Fr}$ trivial on $V$, $a_0(\mathrm{Fr})\ne0$, an odd
cycle, $w=2g$ and $\Delta$ invertible, can be chosen so that for the old lift $\mathrm d\tilde\theta$ ($\mu\tilde\theta=\theta$)
and a new lift $\tilde a_0$ of $a_0$ to $\Sel_2(R^\vee)$, the cocycle $z_0=\tilde a_0-\mathrm d\tilde\theta$ has $(z_{0,v}-d_v)_{v\in\Sigma}\in\operatorname{loc}_\Sigma\Kum_\mu
V(k)$.
\end{lemma}

\begin{proof}
Let $\mathscr R\subset H^1(k,W)$ be the $\mu$-Selmer group relaxed at $\Sigma$, and
$\mathscr D(z)=\sum_{v\in\Sigma}(d_v,z_v)_v$. It kills the classes inflated from $KM$, namely
$\Kum_\mu V(k)$ (the local $\mu$-Kummer images are isotropic) and $c_W$ (\cref{lem:dt-obstruction-formula}, reciprocity for
$\omega(\theta)$); a complement restricts jointly onto a product of copies of $W$ on $G_{KM}$. With $\mathrm{Fr}$ as stated and $x=\Delta^{-1}a_0(\mathrm{Fr})$,
choose lifts $\mathrm{Fr}_1,\mathrm{Fr}_2$ with $(x,z(\mathrm{Fr}_1)-z(\mathrm{Fr}_2))_W=\mathscr
D(z)$ on $\mathscr R$; they agree on quadratic characters ($W$ has no invariant functional); apply
\cref{lem:dt-matched}. The lift of $a_0$ is unique as a class (\cref{lem:dt-full-selmer});
for $v\in\Sigma$ we have $z_{0,v}\in\Kum_\mu R(k_v)$, $z_0$ is unramified elsewhere except at the two primes,
and there the new local class comes from $y\in W^{\mathrm{Fr}}$ with $\Delta y=a_0(\mathrm{Fr})$, so
$z_0$ has inertia value $x$ and pairs with $z$ to $(x,z(\mathrm{Fr}_j))_W$. By reciprocity
$(z_{0,v}-d_v)_{v\in\Sigma}$ annihilates $\mathscr R$: for $z\in\mathscr R$ the
terms of $\sum_v(z_{0,v},z_v)_v=0$ outside $\Sigma$ and the two primes vanish, since both classes are
unramified there (\cref{lem:dt-node-local}, and \cref{lem:dt-fresh}(i) at the primes of earlier allowed twists), and the two primes contribute $\mathscr D(z)$, so
by Poitou--Tate \cite[(3.7)]{MS21} for $W$ with the conditions strict, respectively relaxed, at $\Sigma$, which are dual to each other
as the $\mu$-conditions elsewhere are self-annihilating, $\operatorname{loc}_\Sigma\mathscr R$ is its
own exact annihilator in $\bigoplus_{v\in\Sigma}H^1(k_v,W)$. So $(z_{0,v}-d_v)_{v\in\Sigma}
=\operatorname{loc}_\Sigma \zeta$ with $\zeta\in\mathscr R$; as $z_{0,v},d_v\in\Kum_\mu R(k_v)$ on
$\Sigma$, $\zeta$ meets the $\mu$-conditions there too, so $\zeta\in S'=\Kum_\mu V(k)$
(\cref{prop:dt-complementary}).
\end{proof}

\begin{lemma}\label{prop:dt-restore}
If $e=1$, then the $\theta$ of \cref{prop:dt-kummer} has $\omega(\theta)=0$. If $e=0$, further twists give $\theta'$ with $\mathrm d\theta'=ia_0$
and $\omega(\theta')=0$.
\end{lemma}

\begin{proof}
If $e=1$, then $\Sigma_0=\varnothing$, so each
$\omega_v(\theta)$ lies in $\ker(\Br(k_v)\to\Br(D_{k_v}))$ (\cref{lem:dt-cocycle}(iv)), killed by
$2$ and the odd index of $D_{k_v}$ ((T2), \cref{lem:index-kernel}(i)); so $\omega(\theta)=0$
(Brauer--Hasse--Noether).
If $e=0$, after \cref{lem:dt-change-lift}, apply \cref{prop:dt-kummer} (which applies
\cref{thm:sha-finite} to the Prym of the final cover over $k$) with twists trivial on $\Sigma$ and the
two primes (hypotheses kept by \cref{lem:dt-matched}), and $\tilde a_0$ as lift
(\cref{lem:dt-vary}(i)). The new lift $\mathrm d\tilde\theta'$ differs from
$\tilde a_0$ by $\mathrm dQ$, $\mu Q\in iV(k)$; translating $\theta'$ by $iV(k)$,
\cref{lem:dt-change-lift} gives $[\mathrm d\tilde\theta'-\mathrm d\tilde\theta]_v=d_v$ on $\Sigma$, where all twists were trivial,
so $\Kum_\mu(\theta'-\theta_v)=0$ and $\omega_v(\theta')=0$
(\cref{lem:dt-obstruction-formula}). Outside $\Sigma$, $\alpha_{k_v}=0$ and $D_{k_v}$ has odd
index (\cref{lem:dt-fresh}(ii), \cref{lem:dt-norm-good}); use Brauer--Hasse--Noether.
\end{proof}

\subsection{Proof of the descent theorem for \texorpdfstring{$p=2$}{p = 2}}\label{ssec:dt-proof}

\begin{proof}[Proof of \cref{thm:descent} for $p=2$]
Let $\alpha\ne0$ satisfy (ST), or (FD) with $g>0$. If $g=0$, Hochschild--Serre ($\Pic(C_{\kbar})=\Z$, $\Br(C_{\kbar})=0$) lifts $\alpha$ to $c\in\Br(k)$; moreover $c_{k_v}$ lies in
$\ker(\Br(k_v)\to\Br(C_{k_v}))$, as $\alpha_{k_v}=0$ by (ST), and this kernel is generated by the
conic $C_{k_v}$, so $2c_{k_v}=0$ and $2c=0$ (Brauer--Hasse--Noether), and
$\ind\alpha\mid\ind c$, as a central simple algebra over $k$ of degree $\ind c$ represents $\alpha$ after scalar extension, and $\ind c=\per c\mid2$, as period equals index for Brauer classes over a number field (Albert--Brauer--Hasse--Noether). If $g>0$, \crefrange{ssec:dt-cover}{ssec:dt-descent}, ending with
\cref{prop:dt-kummer,prop:dt-restore}, give, over an odd
extension $k'$, a double cover $\pi\colon D\to C_{k'}$ and $\theta$ with $\mathrm d\theta=b$,
$\omega(\theta)=0$; so $k'(D)$, of degree $2[k':k]$ over
$k(C)$, splits $\alpha$ (\cref{lem:dt-cocycle}(iv)), and $\ind\alpha\mid2$
(\cref{lem:index}).
\end{proof}
 \section{The first cover theorem for odd primes}\label{sec:cover-odd}

In this section we prove \cref{thm:first-cover} for odd $p$. The cover $Z$ extracts the $p$th root
of a section chosen by approximation, and $\gamma$ is pulled back from a normalized lift of $\beta$
on a root stack.

Throughout this section, fields have characteristic zero unless said otherwise, and a fixed
$\zeta\in\mu_p(k)$ identifies $\mu_p^{\otimes i}$ with $\Z/p$. We write $k_0=\Q(\mu_p)$ and $(f,g)_p=(f)\cup(g)$. We use $H^3(F,\mu_p^{\otimes2})=H^3(F,\Q/\Z(2))[p]$ (a consequence of \cite[Theorem~11.5]{MS82}) and Kato's
logarithmic coefficients in characteristic $p$ \cite[\S1]{Kato86}. Twisted bundles are as in
\cref{def:twisted} and \cref{rem:det}; a twisted bundle over a field is called a \emph{twisted space}. An \emph{orientation} of a twisted bundle of rank divisible
by $p$ is a generator of its descended determinant (a section, not a class modulo $p$th powers).

\subsection{Oriented invariants and normalized lifts}\label{sec:co-oriented}

Let $N=p^2$ and $G=\mathrm{SL}_N/\mu_p$. An oriented twisted space $(W,d)$ of rank $N$ for
$a\in H^2(F,\mu_p)$ gives a $G$-torsor, and conversely; here the boundary of a $G$-torsor is, by
convention, the class of its gerbe of liftings to $\mathrm{SL}_N$, as made explicit below (compare
\cite[Proposition~4.2]{BR14}).
On the gerbe $\mathscr G$ of $(W,d)$ the frames $e_1,\dots,e_N$ of $W$ with
$e_1\wedge\dots\wedge e_N=d$ form an $\mathrm{SL}_N$-torsor $P$, on which inertia acts through the
central $\mu_p\subset\mathrm{SL}_N$ (scalars preserve the condition, as $\zeta^N=1$); so $P/\mu_p$
descends to a $G$-torsor $Q$ over $F$. Conversely, for a $G$-torsor $Q$ let $\mathscr G_Q$ be the
$\mu_p$-gerbe of liftings of $Q$ to $\mathrm{SL}_N$. The universal lift is an $\mathrm{SL}_N$-torsor
$\tilde P$ on $\mathscr G_Q$ with inertia acting through the central $\mu_p$, so the associated
bundle $W$ (standard representation) is twisted of rank $N$, and the trivialization of $\det W$
given by the $\mathrm{SL}_N$-structure has weight zero and descends to an orientation $d$. Starting
from $(W,d)$, the frame torsor $P$ is a lift of $Q$, that is, a morphism of $\mu_p$-gerbes
$\mathscr G\to\mathscr G_Q$ pulling $\tilde P$ back to $P$; it is an equivalence, as is every
morphism of gerbes inducing the identity on the band. Starting from $Q$, the frame torsor of the associated
$(W,d)$ is $\tilde P$. So the constructions are inverse on isomorphism classes. \emph{Boundary convention}: the boundary
of $Q$ for $1\to\mu_p\to\mathrm{SL}_N\to G\to1$ is defined to be the class of $\mathscr G_Q$ in
$H^2(F,\mu_p)$; this fixes the sign of the boundary map throughout. The equivalence identifies this
class with the class $a$ of $\mathscr G$; since $\mathrm{SL}_N\subset\mathrm{GL}_N$
is a map of central extensions inducing the identity on $\mu_p$, it is also the boundary of the
$\mathrm{GL}_N/\mu_p$-torsor of all frames of $W$ modulo $\mu_p$.

An \emph{invariant} of $G$ over $k_0$ with values in a functor $\mathcal H$ on fields containing
$k_0$ assigns to every $G$-torsor over such a field $F$ an element of $\mathcal H(F)$, compatibly
with field extensions; it is \emph{normalized} if it vanishes on the trivial torsor. Degree-three
invariants take values in $H^3(-,\mu_p^{\otimes2})$ or $H^3(-,\Q/\Z(2))$, and Brauer invariants in
$H^2(-,\Q/\Z(1))$. A normalized degree-three invariant is \emph{decomposable} if it is a sum of cups
$b\cup(c)$ of normalized Brauer invariants $b$ with constants $c\in k_0^\times$; the
\emph{indecomposable quotient} is the group of normalized degree-three invariants modulo the
decomposable ones. The same terms apply to the functors of algebras and of pairs of algebras in the
proof below. Through the correspondence above, invariants of $G$ are evaluated on oriented twisted
spaces of rank $N$.

\begin{proposition}\label{prop:co-rho}
There is a normalized invariant $\rho$ of $G$ over $k_0$ with values in
$H^3(-,\mu_p^{\otimes2})$ such that $\rho(W,td)-\rho(W,d)=a\cup(t)$ for $t\in F^\times$, and
$\rho(U\otimes U',d_U^{\otimes p}\otimes d_{U'}^{\otimes p})=0$ for twisted spaces $U,U'$ of rank
$p$ (the left side does not depend on the choice of $d_U,d_{U'}$).
\end{proposition}

\begin{proof}
In this proof degree-three invariants take values in $H^3(-,\Q/\Z(2))$ and Brauer invariants in
$H^2(-,\Q/\Z(1))$, as in the references below; classes $a\cup(t)$ with $\mu_p^{\otimes2}$-coefficients
are identified with their images, since $H^3(-,\mu_p^{\otimes2})\to H^3(-,\Q/\Z(2))$ is injective with
image the $p$-torsion (a consequence of \cite[Theorem~11.5]{MS82}).
Indeed the norm-residue isomorphisms give $H^2(F,\Q_p/\Z_p(2))=K_2^M(F)\otimes\Q_p/\Z_p$ by passage
to the direct limit (Tate transitions, multiplication by $p$ on $K_2^M(F)/p^n$). This group is
divisible; the sequence for multiplication by $p$ gives the asserted identification in degree three.
We use: (I1) normalized degree-three invariants of $G$ modulo decomposable ones have order $p$ \cite[Theorem~4.1, $s=2$, $r=1$]{BR14}; (I2) normalized Brauer invariants of $G$ are the
multiples of $a$, and decomposable degree-three invariants their cups with $k_0^\times$
\cite[p.~511, Theorem~5.1 and the preceding paragraph]{LM} (for the generator $a$, see \cite[Proposition~2.8 and the opening of \S3]{MerkJEMS}); (I3) normalized degree-three invariants of
algebras of degree $N$ killed by $p$, resp.\ of pairs of algebras of degree $p$, are the $a\cup(c)$,
resp.\ $a_1\cup(c_1)+a_2\cup(c_2)$.
For (I3), use \cite[Theorem~7.1]{MerkCSA} with the single degree $p^2$ and relation group
$p\Z/p^2\Z$, respectively with degrees $p,p$ and no relations. All degrees are odd, so the index set
$J$ of that theorem is empty: this proves vanishing of the indecomposable quotient. The
functors are $H^1(-,\mathrm{GL}_N/\mu_p)$ and $H^1(-,\mathrm{PGL}_p\times\mathrm{PGL}_p)$. Indeed the
former maps injectively to $H^1(-,\mathrm{PGL}_N)$ by Hilbert 90 for the central $\mathbf G_m/\mu_p$,
and the obstruction to lifting is $p$ times the Brauer class, since quotienting the usual central
extension pushes it out by the $p$th power map. For these split reductive groups the kernels of the
simply connected covers of the derived groups are $\mu_p$ and $\mu_p\times\mu_p$.
Thus by \cite[p.~511, Theorem~5.1 and the preceding paragraph]{LM} the normalized Brauer
invariants are generated by $a$, respectively $a_1,a_2$: the indicated classes are nonzero and, for
pairs, independent, by testing a nonsplit degree-$p$ symbol in one slot with the other split. The
cup description there gives exactly (I3).

Let $r$ represent a generator in~(I1), and let $T$ be the coordinate of $\mathbf G_m$ over $F$. At a
closed point of $\mathbf G_m$ with coordinate $\tau$, $T/\tau$ is an $N$th power in
$F(\tau)((T-\tau))$. Scaling a frame by $u$ scales the determinant by $u^N$, so $r(W,Td)-r(W,d)$
there comes from $F(\tau)$. Subtract $\Lambda(W,d)\cup(T)$, where $\Lambda$ is the residue at zero
(parameter last). All finite residues now vanish; by homotopy invariance the remainder is constant,
and it is zero by the same computation at $1$ and injectivity on constants in Laurent series. At
$t\in F^\times$ one gets $r(W,td)-r(W,d)=\Lambda(W,d)\cup(t)$. The residue is natural and normalized,
hence $\Lambda=ma$ by~(I2). If $m=0$, $r$ factors through the algebra: the determinant sequence with
kernel $G$ on $\mathrm{GL}_N/\mu_p$ gives all such algebras and transitivity of orientation scaling
over each one. This contradicts~(I3), since decomposables pull back to decomposables. Rescale $r$ by
an integer inverse to $m$ modulo $p$. The tensor orientation comes from
$\mathrm{PGL}_p\times\mathrm{PGL}_p\to G$: tensoring on $\mathrm{SL}_p\times\mathrm{SL}_p$ kills both
centres after quotienting. Hence (I3) gives on tensors $r=a_1\cup(c_1)+a_2\cup(c_2)$. The flip
preserves the oriented torsor (correct its permutation matrix by a sign, since $N$ is odd). Taking
one factor split gives $a_1\cup(c_1/c_2)=0$ for every degree-$p$ algebra. In particular take
$(X,Y)_p$ over $k_0(X,Y)$; residues at $X=0$ and then $Y=0$ give $c_1=c_2$ in
$k_0^\times/k_0^{\times p}$. Since $a=a_1+a_2$, $\rho=r-a\cup(c_1)$ vanishes on tensors and retains
the variation $a\cup(t)$, as the subtracted term does not depend on the orientation. Finally $p\rho=a\cup(c)$
(it factors through the algebra, as $p\,(a\cup(t))=0$), and vanishing on $(X,Y)_p$ tensored with a split algebra over
$k_0(X,Y)$ gives $c\in k_0^{\times p}$ (double residue); so $p\rho=a\cup(c)=0$ and $\rho$ takes values in
$H^3(-,\Q/\Z(2))[p]=H^3(-,\mu_p^{\otimes2})$.
\end{proof}

Up to a unit of $\F_p$, $\rho$ corresponds to the invariant $\Delta_{p^2,p}$ of
Merkurjev--Neshitov--Zainoulline \cite[\S4.2]{MNZ}, which they characterize by its class modulo
decomposable invariants and its vanishing on the image of $\mathrm{PGL}_p$. Equation~(8) of
\cite{MNZ} controls the change of their torsor invariant under rescaling by a cup product with the
Brauer class. Their Proposition~4.3 gives vanishing for tensor products in the quotient by these
cups, which defines their invariant of the algebra; the exact identities of \cref{prop:co-rho} for
the specified orientations are proved above.

\begin{construction}\label{con:co-shift}
For characters $\chi,\psi\in H^1(Y,\Z/p)$ on a base $Y$, the formulas
$\sigma v_i=\zeta^{-\psi(\sigma)i}v_{i+\chi(\sigma)}$ ($i\in\F_p$) on the fibre product of the two
torsors define a projective descent datum with multiplier $\zeta^{-\psi(\sigma)\chi(\tau)}$,
representing $\chi\cup\psi$: a twisted bundle $U_{\chi,\psi}$ of rank $p$. For odd $p$ the
diagonal and permutation matrices have determinant one, so $\bigwedge_iv_i$ trivializes
$\det U_{\chi,\psi}$. Over the $\chi$-torsor, $\langle v_0\rangle$ is a twisted line with generator
$v_0^{\otimes p}$ of its $p$th power, and $U_{\chi,\psi}$ is its restriction of scalars.
\end{construction}

For $E=F(\sqrt[p]f)$ of degree $p$, a twisted space $V$ of rank $p$ over $E$ for $a_E$, and an
orientation $d$, put
$h(V,d)=\rho(\operatorname{Res}_{E/F}V,\Nm_{E/F}d\otimes\theta^{\otimes p})$, with $\rho$ as in \cref{prop:co-rho}, $\theta$ a
generator of $\det_FE$, and the isomorphism $\det_F\operatorname{Res}V\cong\Nm\det_EV\otimes(\det_FE)^{\otimes p}$
defined next, called the \emph{norm determinant formula} (compare
\cite[Chapter~II, Lemma~5.28, Theorem~5.29]{LQ} and \cite[Proposition~4.2]{Xu}).
Over a field $L_1$, for a finite product of fields $E_1$ free of rank $p$ over $L_1$ with
basis $\theta_1,\dots,\theta_p$, $\theta=\bigwedge_i\theta_i$, and a frame $e$ of a twisted bundle $V$ of rank $p$ over $E_1$ (after
splitting the gerbe), the isomorphism sends $\Nm(e_1\wedge\dots\wedge e_p)\otimes\theta^{\otimes p}$ to
$\bigwedge_{j}\bigwedge_i\theta_ie_j$. It does not depend on $e$: for $\phi\in\mathrm{GL}_p(E_1)$ the
$L_1$-linear determinant of $\phi$ is $\Nm(\det_{E_1}\phi)$, as both sides are multiplicative and agree on
elementary matrices (unipotent over $L_1$) and on $\operatorname{diag}(u,1,\dots,1)$, which generate
(Gaussian elimination in each factor). Changing the $\theta_i$ by a matrix $B$ scales both sides by $(\det B)^p$. The formula is natural
for arbitrary frame changes since $\det_{L_1}(\operatorname{Res}\phi)=\Nm_{E_1/L_1}(\det_{E_1}\phi)$.
It therefore respects the descent isomorphisms on overlaps of neutralizations; inertia acts
trivially on the two determinant lines, of weights divisible by $p$. This gives the asserted
isomorphism on the base.

\begin{proposition}\label{prop:co-h}
(a) $h(V,d)$ is independent of $\theta$, compatible with extensions $F'/F$ for which $E\otimes_FF'$
is a field, and $h(V,td)-h(V,d)=\cores_{E/F}(a_E\cup(t))$. (b) If $a=(f,g)_p+a_0$ with
$\ind a_0\mid p$, some orientation $d_0$ has $h(V,d_0)=0$. (c) $h(U_E,d_U)=0$ for an oriented
twisted space $(U,d_U)$ of rank $p$ over $F$.
\end{proposition}

\begin{proof}
(a) Scaling $\theta$ by $u$, or $d$ by $t$, scales the orientation by $u^p$, or $\Nm t$; use the
projection formula. Compatibility with $F'/F$ follows from functoriality of $\rho$, since
restriction of scalars and norms commute with base change. (b) Let $U=U_{\chi,\psi}=\operatorname{Res}_{E/F}\mathcal T$ for the characters
of $(f),(g)$ ($v_i$ indexed by the embeddings of $E$), $U'$ of rank $p$ for $a_0$,
$V\cong\mathcal T\otimes U'_E$, $d_0=v_0^{\otimes p}\otimes d_{U'}$, and $\theta$ the ordered wedge of
the primitive idempotents; $\Nm d_0\otimes\theta^{\otimes p}$ is the tensor orientation of $U\otimes
U'$ up to a sign, a $p$th power. (c) $\operatorname{Res}U_E=U\otimes_FE$, tensor-oriented.
\end{proof}

\begin{lemma}\label{lem:co-lift-unique}
Let $\mathscr X$ extract $p$th roots at a finite set $M$ of points of a regular integral
one-dimensional $X$ with $p$ invertible, with chart characters $\chi_x$, and call $c\in
H^2(\mathscr X,\mu_p)$ \emph{normalized}, a \emph{normalized lift} of its Brauer image, as in
\cref{ssec:conventions} (compare \cite[\S5]{Lieblich15} and \cite[Proposition~6.11]{Achenjang}). (a) Two normalized lifts of one class differ by the Kummer class of a line on $X$. (b) Cups of
classes in $H^1(\mathscr X,\mu_p)$ are normalized. (c) On a henselian trait of equal characteristic
zero over $\mu_p$, with parameter $f$ and $M$ the closed point, a normalized lift is
$\chi_f\cup\chi_g+\gamma_0$, $g$ a unit, $\gamma_0\in H^2(X,\mu_p)$.
\end{lemma}

\begin{proof}
(a) Off $M$ the difference is the Kummer class of a line, which extends. Indeed on the ordinary
complement the Brauer class is determined generically, and a line extends by closure of a divisor on
the regular curve. The remaining degree-two support at a root gerbe is $H^0(B\mu_p,\Z/p)$ over the
residue field by purity, with generator the Kummer class of the root divisor. This purity can be
checked on the regular \'etale chart. The generator restricts to a generator of
$H^2(B\mu_p,\mu_p)$ geometrically (the character line and vanishing of the geometric Brauer group by
cyclic cohomology). Thus normalization kills every coefficient. (b) Characters are proportional on $B\mu_p$, and cup squares vanish for odd $p$. (c) Write
$\beta=(f,g)_p+a_0$, $a_0$ unramified, as in the proof of \cite[Proposition~3.2.1]{Lieblich11};
apply (b), (a).
\end{proof}

\begin{lemma}\label{lem:co-horizontal}
Let $O$ be a discrete valuation ring of equal characteristic zero over $k_0$, $O'$ a finite flat
cover of degree $p$ with generic fibre $E=L(\sqrt[p]f)$, $L=\operatorname{Frac}O$, and $V$ an
integral twisted bundle of rank $p$ on the pullback to $O'$ of the gerbe specified in each case,
with $\det V=O'd$.
(a) If the gerbe is defined over $O$, then $h(V_E,d)$ is unramified at $O$. (b) If
$O$ is complete with residue field finite over some $\Q_\ell$, $O'=O[z]/(z^p-f)$ with $f$ a
parameter, and the gerbe on $[\Spec O'/\mu_p]$ is that of $\chi_f\cup\chi_g+\gamma_0$ ($\chi_f$ the
chart character, $g\in O^\times$, $\gamma_0\in H^2(O,\mu_p)$), then $h(V_E,d)=0$.
\end{lemma}

\begin{proof}
(a) The finite pushforward of $V$ to the gerbe over $O$ is locally free of rank $p^2$. The same
frame rule works over $O$. After \'etale neutralization and passage to a strictly henselian local
base, $O'$ becomes a finite free algebra over that base, semilocal, and $V$ has a frame. For a frame
change the determinant identity above holds
by \cite[Chapter~II, Theorem~5.29]{LQ}, with no \'etaleness assumed for $O'/O$.
Thus the isomorphism descends as before. If $d$ generates $\det_{O'}V$ and $\theta$ generates
$\det_OO'$, then $\Nm d\otimes\theta^{\otimes p}$ generates the determinant of
$\operatorname{Res}_{O'/O}V$, including at branch points. The resulting $G$-torsor becomes constant
over a coefficient field after completion: this field contains $k_0$ by separable lifting, and the
residual isomorphism lifts by smoothness. Its invariant is thus unramified, and completion does not
change the residue. (b) $\gamma_0$ carries a
twisted bundle $U'$ with determinant generator over $O$ (period--index over the residue field). Over $O'$ the chart torsor has the diagonal
section (the sheet of $z$), so $\langle v_0\rangle$ and $v_0^{\otimes p}$ of
\cref{con:co-shift} for $(\chi_f,\chi_g)$ are defined over $O'$ (the multipliers
$-\psi\cup\chi$ and $\chi\cup\psi$ differ by the coboundary of $\chi\psi$, zero where $\chi=0$); so
$d_0$ of \cref{prop:co-h}(b) extends over $O'$; transported to $V$ over $O'$, it has
$h(V,d_0)=0$. For integral $d$ and $b$ the Brauer class upstairs,
$h(V,d)-h(V,d_0)=\cores(b\cup(d/d_0))$, and $b\cup(d/d_0)\in H^3(O',\mu_p^{\otimes2})$, which is zero
as the residue field has $p$-cohomological dimension two.
\end{proof}

\subsection{Residues, tests, and flags}\label{sec:co-kato}

Let $A$ be an excellent two-dimensional local domain with finite residue field $l$ and fraction
field $M\supset\mu_p$ of characteristic zero. Use Kato's complex \cite[\S1, pp.~148--151]{Kato86} with
$(q,i,n)=(1,0,p)$. For $u\in H^3(M,\mu_p^{\otimes2})$ the first arrow at a height-one prime
$\mathfrak q$ has indices $(2,1)$ and value in $\Br(\kappa(\mathfrak q))[p]$. The \emph{second
residue} on a branch is the $(1,0)$ boundary on this Brauer group at a point over the closed point
on the normalization of the closure of $\mathfrak q$, or, with the same result, on the completed
branch field $L$, with target $H^1(l',\Z/p)$ for its residue field $l'$. At each arrow take the sum
on the normalization of the source closure with residue-field corestrictions (including at the
first arrow if necessary). The \emph{last residue} $r_{\mathfrak q}(u)$ is the result via
$\mathfrak q$ evaluated on arithmetic Frobenius of $l$; corestriction on finite fields preserves
Frobenius evaluation by transfer. At a single flag use its individual contribution. In
\cref{prop:co-point-relation}(c) \emph{double residues} refers to the analogous composite from
$H^2(M,\mu_p)$ through $H^1(\kappa(\mathfrak q),\Z/p)$ to $H^0(l,\Z/p(-1))$.

\begin{proposition}\label{prop:co-point-relation}
(a) On the branches $L$ of one characteristic and one residue characteristic, Kato's second residue
at Frobenius is $\varepsilon\inv\colon\Br(L)[p]\to\F_p$ for one $\varepsilon\in\F_p^\times$ depending
only on these characteristics. (b) For $u\in H^3(M,\mu_p^{\otimes2})$, $r_{\mathfrak q}(u)=0$ for almost all
$\mathfrak q$ and $\sum_{\mathfrak q}r_{\mathfrak q}(u)=0$. (c) If $p$ is invertible on $A$, the
double residues of $x\in H^2(M,\mu_p)$ along the height-one primes sum to zero.
\end{proposition}

\begin{proof}
(a) Let $\chi$ be unramified with value one at Frobenius and $v$ a uniformizer, using
$\inv(\chi\cup(v))=1$ in $\F_p$. If $\operatorname{char}l'\ne p$, Kato's Milnor boundary puts the
uniformizer \emph{first} \cite[pp.~148--149, Lemma~1.4(1), Remark~1.5]{Kato86}. When $L$ contains
$\mu_p$, identify the twists and move
$v$ one slot: the second residue of $\chi\cup(v)$ has Frobenius value $-1$.
Otherwise pass to the unramified extension adjoining $\mu_p$: restriction multiplies both values by
its degree, prime to $p$. By contrast at a horizontal first arrow on $\beta_0\cup(t)$ for unramified
$\beta_0$ the value is $+\ord(t)\bar\beta_0$, by moving the parameter two slots in the three-entry
symbols.

For $\operatorname{char}l'=p$ use the clause $q=i+1$ of~(ii) after \cite[(1.3)]{Kato86}, $i=0$. In
the edge to $H^1(l',H^1(L^{\mathrm{nr}},\Z/p(1)))$, with $L^{\mathrm{nr}}$ the maximal unramified
extension of $L$, the product of the inflated character and $(v)$ gives $\sigma\mapsto\chi(\sigma)[v]$
up to the fixed degree sign, by multiplicativity (bidegrees $(1,0),(0,1)$). The inner $q=i=0$
boundary takes $[v]$ to $1$ by valuation, with Kummer or $d\log$ symbols as appropriate. The sign
conventions of the edge and logarithmic shift are fixed for each pair of characteristics. Thus the
value on this generator is nonzero and uniform for the given type. As $\chi\cup(v)$, the cyclic algebra of invariant one, generates $\Br(L)[p]$ and Kato's map is linear, this gives~(a).

(b), (c) Use \cite[Proposition~1.7]{Kato86} with $(q,i,n)=(1,0,p)$ and $(0,-1,p)$ respectively. For
(b) condition \cite[(1.1)]{Kato86} holds by perfectness of the finite closed residue field; at height
one use \cite[Lemma~1.6]{Kato86} for \cite[(1.3)]{Kato86}. For (c) $p$ is invertible. If $\zeta$
extends on the base, the choice $(0,0,p)$ serves equally after identifying twists.
\end{proof}

Let $K/\Q_\ell$ be finite, any $\ell$, with $\mu_p\subset K$, $Z/K$ a curve with function field
$E$, and $\gamma\in H^2(Z,\mu_p)$ with Brauer image $b$ of index dividing $p$ over $E$. A closed
point $x$ is called \emph{split} if $b(x)=0$; an element $\eta\in\Br(Z)[p]$ is called a \emph{test} if it vanishes at all
split points; for a rational section $d$ of a line bundle, we write
$\eta(\divisor d)=\sum_x\ord_x(d)\inv\eta(x)$.

\begin{proposition}\label{prop:co-test}
There is a $\gamma$-twisted bundle $V$ of rank $p$; if $d$ generates its generic determinant, one
with trivial determinant exists if and only if $\eta(\divisor d)=0$ for all tests $\eta$.
\end{proposition}

\begin{proof}
Extend a twisted space over $E$ by lattices. Lattices differ by lengths divisible by $p$ at nonsplit
points; elementary modifications at split points and twists by lines realize the coset of
$p\Pic Z+\langle[x]:x\text{ split}\rangle$. By Lichtenbaum duality \cite[Theorem~4]{Lichtenbaum69} (see also \cite[Corollary~10.5.5,
Remark~10.5.7(1)]{CTS21}) the linear forms on $\Pic(Z)/p$ are the $[x]\mapsto\inv\eta(x)$,
$\eta\in\Br(Z)[p]$; those vanishing on split points are the tests, and $\det V\cong\OO(\divisor d)$.
\end{proof}

On an excellent arithmetic surface over $\OO_K$ with function field $E$ (take the normalization for
the divisorial valuation), a vertical prime divisor
and a closed point of its normalization define a composite valuation; its henselization $B$ is called a
\emph{flag field}; it is algebraic over $E$, with coarser residue field $\kappa$ the henselized
component field. The \emph{completed flag field} is the fraction field of the completed DVR obtained by localizing
the completed point ring at the chosen vertical branch and completing; it is the field $F_\wp$ of
Harbater--Hartmann--K. \cite[Notation~3.3]{HHK09}. Its coarse residue field is the completion of
the component field at the chosen place. It receives $B$ by the universal property of henselization
for the composite valuation.

\begin{proposition}\label{prop:co-flag}
(a) $H^3(B,\mu_p^{\otimes2})\xrightarrow{\partial}\Br(\kappa)[p]\xrightarrow{\inv}\F_p$ are
isomorphisms, with composite a nonzero multiple of the last residue; on $\chi\cup(x)\cup(y)$, $\chi$ unramified, the
residue pairs the residual character with the Milnor boundary of $(x,y)$, up to a fixed sign.
(b) For a test $\eta$, $\eta_B=\lambda b_B$ with $\lambda\in\F_p$ (called the \emph{label} of $\eta$ at $B$; $\lambda=0$
if $b_B=0$), and this persists on the completed flag field, where a nonzero $b_B$ stays nonzero.
\end{proposition}

\begin{proof}
(a) For $\ell=p$ use \cite[pp.~149--150, Lemma~1.4(3)]{Kato86} ($i=1$, $\kappa$ of $p$-rank one),
for $\ell\neq p$ that $\operatorname{cd}_p\kappa=2$; local class field theory passes to $\kappa$.
One can first henselize at the divisor and lift the residual henselization by unramified
extensions, by the criterion for a composite valuation to be henselian. For $\ell=p$ use the
isomorphism in \cite[Lemma~1.4(3)]{Kato86} at the excellent coarse DVR, and at the finite
unramified stages, passing to the limit. The rule for a character inflated from $\kappa$ uses the
$i=1$ edge after \cite[(1.3)]{Kato86}, clause~(ii): its cup with two entries goes, up to a fixed
sign, to the character cupped with their Milnor boundary. The character need not be unramified at
the second step. This also compares the first residue over a completed component trait with its
localization at a completed flag. Indeed the residual Brauer group at $p$ is generated by
Artin--Schreier characters cupped with residual elements; lift these by the character, the coarse
uniformizer and a unit, in that order. The parameter stays a uniformizer on passage to the flag and
the same rule gives the restricted first residue. For $\ell\ne p$ use the tame sequence and the
same parameter calculation. Local field facts for $\kappa$ follow on passing to its completion: use
smooth approximation on Severi--Brauer varieties for injectivity, unramified characters and a
uniformizer for surjectivity, and persistence of characters and density for their detection.
(b) Every \emph{algebraic} extension of $E$ splitting $b$ splits $\eta$. Indeed a point of a
Severi--Brauer variety descends to a finite subextension. Normalize $Z$ in that finite extension:
this gives a smooth projective geometrically integral curve $Z'$ over the full constant field, which
is a finite extension of $K$. The pullback of $b$ is zero by generic injectivity. At $y$ over a
nonsplit $x$ the invariant formula therefore gives $p\mid[\kappa(y):\kappa(x)]$, killing $\eta(x)$
too; at split $x$ use the definition. Thus $\eta_{Z'}=0$ by \cite[Theorem~4]{Lichtenbaum69}.
This applies to $B$, and if $b_B\ne0$, to every maximal subfield of its division algebra of degree
$p$. This proves~(b) when $b_B=0$. The kernel of $b_B\cup-$ on $B^\times/B^{\times p}$ consists of
reduced norms \cite[Theorem~12.2]{MS82}, \cite[Example~1.1(1)]{HuWu}. Each is the norm of the
element of the algebra from a maximal subfield containing it. Hence the kernel lies in that of
$\eta_B\cup-$ by projection; the values lie in a line by~(a). It remains to see that $\delta\neq0$ in $\Br(B)[p]$ has some
$\delta\cup(x)\neq0$ (compare \cite[(2.7)(1)]{Saito86}). For $\ell\neq p$ write
$\delta=c_0+(\chi,\varpi)$ and test with units and with $\varpi$. For $\ell=p$ use \cite[\S2, (2.3),
Proposition~2.6, Lemmas~2.12--2.13, (2.10)]{BN-wild} for $B$ and its coarser valuation: at
filtration zero a unit detects the character part by~(a), and $\varpi$ the rest; at positive
conductor $n$ the refined conductor is $(0,\omega)$, $\omega\neq0$ ($\Omega^2_\kappa=0$). Specialize
\cite[(2.10)]{BN-wild} by $T\mapsto a$ from $\OO_B[T]$ to $\OO_B$. By \cite[Lemma~2.13]{BN-wild}
with identity on the base trait, $e=1$ and unchanged uniformizer, and \cite[Lemma~2.12]{BN-wild} on
the trait, the cup with $1+\varpi^n a$ is the image under $\lambda_\varpi$ of $(0,[\bar a\omega])$ in
the direct-limit notation. These symbols exhaust $\Br(\kappa)[p]$ by the one-dimensionality of
$\Omega^1_\kappa$ and the symbol surjection; injectivity of $\lambda_\varpi$ detects a nonzero cup
also before passage to the limit. Thus the two linear forms to a line are proportional by kernel
inclusion, and detection gives $\eta_B=\lambda b_B$.
Completion preserves the detecting cups: with $\pi_1$ a uniformizer of the coarser valuation of $B$, $\pi_2$
a unit whose residue is a uniformizer of $\kappa$, and $\chi$ unramified with value one on
Frobenius, (a) shows that $\chi\cup(\pi_1)\cup(\pi_2)$ generates $H^3(B,\mu_p^{\otimes2})$ (its residue is
$\pm\bar\chi\cup(\bar\pi_2)$, of invariant $\pm1$), and, as the proof of (a) applies to $\widehat B$ and
$\pi_1,\pi_2,\chi$ keep these properties there, its image in $H^3(\widehat B,\mu_p^{\otimes2})$ is
nonzero; so restriction is an isomorphism, $b_B\cup(x)\ne0$ stays nonzero, and $\eta=\lambda b$
persists by restriction.
\end{proof}

Let $R$ be the local ring, or its completion, at a closed point with finite residue field $l$ of a
regular arithmetic surface over a $p$-adic ring of integers containing $\mu_p$, with vertical
parameters $x,y$ and $p=\text{unit}\cdot x^iy^j$, $i,j>0$; put $E_R=\operatorname{Frac}(R)(z)$,
$z^p=xy$. Blow up the closed point, select a new crossing, and repeat. A property holds at \emph{late}
crossings, or at their flags, if it holds at all crossings from some stage of this sequence on. At a
crossing with
parameters $u,v$ write $x=u^{r_1}v^{s_1}$, $y=u^{r_2}v^{s_2}$; the rays $\mathbf r,\mathbf s$ start at the
coordinate vectors, and each step replaces $(\mathbf r,\mathbf s)$ by $(\mathbf r,\mathbf r+\mathbf s)$ or $(\mathbf r+\mathbf s,\mathbf s)$. The two composite
valuations, extended to $E_R$ and henselized, are called the \emph{flags}, ordering exponents by
$(\mathbf r\cdot-,\mathbf s\cdot-)$ and its reverse. Upstairs the value group is $\Lambda=\Z^2+\Z(\frac1p,\frac1p)$,
where the coordinates are exponents of $x,y$. Write $X^a=x^{a_1}z^{a_2}$ in the integral basis
$x,z$: the rays act on $(a_1+a_2/p,a_2/p)$, while determinants modulo $p$ use $(a_1,a_2)$. The final
residue field is $l$. A \emph{composite unit} has value zero at the first step and nonzero residue
of value zero at the second. Every element of $E_R$ is a
quotient of finite sums $\sum c_mX^m$ with distinct exponents and $c_m\in R^\times$, so each flag reads off a least exponent
and its residual coefficient. To see this, write $x^m=x^\alpha y^\beta$ for $m=(\alpha,\beta)\in\mathbf N^2$. In $\widehat R$ a nonzero $f$ is a
convergent sum $\sum\tau_mx^m$ with $\tau_m$ in a set of representatives of $l$ containing $0$
(successive approximation modulo powers of the maximal ideal). The minimal elements of the support
form a finite set $F$ of pairwise incomparable exponents (Dickson's lemma); grouping each exponent of
the support with an element of $F$ below it gives $f=\sum_{m\in F}\hat c_mx^m$ with $\hat c_m$ units.
For $f\in R$, faithful flatness gives $f=\sum_{m\in F}c_mx^m$ with $c_m\in R$, and $c_m-\hat c_m$
lies in the maximal ideal: for $m=(\alpha,\beta)$ the other monomials lie in
$J=(x^{\alpha+1},y^{\beta+1})$, and $x^\alpha y^\beta\notin J$, since
$x^\alpha y^\beta\in J$ would give, in the factorial ring $\widehat R$ with non-associate primes $x,y$, first $x^\alpha\in(x^{\alpha+1},y)$ (as $x\nmid y^\beta$) and then $x^\alpha\in(y)$ (as $1+x\widehat R$ consists of units). Comparing the two expressions of $f$ gives $c_m\equiv\hat c_m$, so
$c_m\in R^\times$. An element of $E_R$ is $g^{-1}\sum_{k<p}f_kz^k$ with $g,f_k\in R$, and
$x^\alpha y^\beta z^k=X^{(\alpha-\beta,\,p\beta+k)}$ with distinct exponents for distinct
$(\alpha,\beta,k)$. A flag is injective on exponents, since $\mathbf r,\mathbf s$ form a basis, and the $c_m$ have value
$0$; so the least value in such a sum is attained by one term, with residual coefficient $\bar c_m\in l$.

\begin{lemma}\label{prop:co-two-flags}
Fix $\delta\in\Br(E_R)[p]$. The normalized rays converge. (i) If the limit is rational, one ray is
eventually fixed, the flag taking it first (called \emph{persistent}) is eventually constant, and if
$\delta$ vanishes there it vanishes at both flags of every late crossing. (ii) If the limit is
irrational, at every late crossing $\delta$ vanishes at both flags or at neither. (iii) Hence if
$b,\eta\in\Br(E_R)[p]$ satisfy, at both flags of every crossing, $b\neq0$ and $\eta=\lambda b$, the
labels cannot differ at every crossing.
\end{lemma}

\begin{proof}[Proof of~(i)]
The interval of first coordinates has length the reciprocal of the product of coordinate sums. A
primitive vector on a rational limit has positive coordinates in the basis $\mathbf r,\mathbf s$ while interior,
with decreasing sum; so one ray is eventually fixed. Say $\mathbf r$ is fixed from stage $n_0$ on, so that later $\mathbf s=\mathbf s_n=\mathbf s_{n_0}+(n-n_0)\mathbf r$. If $\mathbf r\cdot m=0$ then
$\mathbf s_n\cdot m=\mathbf s_{n_0}\cdot m$, so the persistent flag is one valuation $v_\infty$ for $n\ge n_0$, with
valuation ring $\mathcal O_\infty$ on $E_R$ and henselization $B_\infty$; let $v'_n$ be the other flag
valuation, with henselization $B'_n$. For each $0\ne m\in\Lambda$, $X^m$ has the same sign for
$v_\infty$ and $v'_n$ when $n\gg0$: if $\mathbf r\cdot m\ne0$, $\mathbf s_n\cdot m$ has the sign of $\mathbf r\cdot m$ for
large $n$, and if $\mathbf r\cdot m=0$, $\mathbf s_n\cdot m=\mathbf s_{n_0}\cdot m\ne0$. Suppose $\delta_{B_\infty}=0$. As $\Br$
commutes with filtered colimits, $\delta$ vanishes on a finite subextension $E'\subset B_\infty$. The
henselization of $\mathcal O_\infty$ is the filtered colimit of local rings of étale algebras with
residue field $l$, which are locally standard étale \cite[Theorem~18.4.6(ii), (18.6.4)--(18.6.5)]{EGAIV4}; so the numerators and nonzero
denominators of finitely many field generators of $E'$ lie in the image of one $(\mathcal O_\infty[T]/(g))_{\mathfrak q}$ with $g$
monic, and translating $T$ by an element of $R$ we may take $\mathfrak q=(\mathfrak m_\infty,T)$, so that
$\bar g(0)=0\ne\bar g'(0)$ in $l$. With $\alpha$ the image of $T$, $E'\subset E_R(\alpha)$, so
$\delta_{E_R(\alpha)}=0$. The minimal polynomial $g_0$ of $\alpha$ is a monic factor of $g$, hence has
coefficients in the integrally closed ring $\mathcal O_\infty$; $\alpha$ reduces to $0$, which is a
simple root of $\bar g$, so $v_\infty(g_0(0))>0$ and $v_\infty(g_0'(0))=0$. Write the finitely many
coefficients of $g_0$ as quotients of sums $\sum c_mX^m$ as above. For $n\gg0$, $v'_n$ and $v_\infty$
order the exponents in each sum alike, so select the same least terms, and give each coefficient a
value of the same sign. So $g_0\in\mathcal O_{v'_n}[T]$ and its reduction for $v'_n$ has the simple
root $0$; since $B'_n$ is henselian, $g_0$ has a root in $B'_n$, which embeds $E_R(\alpha)$ in $B'_n$
over $E_R$. Hence $\delta_{B'_n}=0$, while the persistent flag field of stage $n$ is $B_\infty$.
\end{proof}

For~(ii) let $w$ be the (injective) linear weight of the limit ray on $\Lambda$; leading terms for
$w$ are those at both late flags. The \emph{depth} of $1+A$ is defined to be $w(A)$; put $\lambda_0=\zeta-1$,
$e=w(p)$, $\Theta=pe/(p-1)$, and write braces for symbols modulo $p$.

\begin{lemma}\label{lem:co-top-units}
Assume the limit irrational. (a) Principal units of depth $>\Theta$ are $p$th powers at late flags.
(b) $1+\lambda_0^pt$ of depth $\Theta$ has unramified Kummer character with Artin--Schreier parameter
$\bar t\in l$, and cups to zero with composite units. (c) Up to a nonzero factor depending on the flag, the
last residue of $\{1+\lambda_0^pt,X^a,X^b\}$ is $\operatorname{Tr}_{l/\F_p}(\bar t)\det(a,b)$.
(d) $\{1+A,1+B\}=\{1-AB,A(1+B)/(1+A)\}$. (e) At late flags
$\delta=m_\delta\{x,z\}+\sum\{1+cX^a,X^b\}$ with $0<w(a)\le \Theta$, $m_\delta\in\F_p$, and $c$ $p$th powers of units
of $R$.
\end{lemma}

\begin{proof}
(a), (b) $((1+\lambda_0Z)^p-1)/\lambda_0^p-t$ is integral, with linear coefficient $\equiv-1$ and
intermediate ones $\equiv0$ (Hensel); composite units are norms from the unramified extension associated to the final residue
character. Indeed the norm on finite residue fields is onto on units, and the norm on the
restriction of scalars of $\mathbf G_m$ for the finite \'etale algebra is smooth (split \'etale
locally), so lift over the henselian composite valuation ring. Hence the cup vanishes.
(c) Use \cref{prop:co-flag}(a) with successive uniformizers; $x,z$ is a basis of
$\Lambda$, and repeated entries vanish as $p$ is odd. (d) Apply the Steinberg relation to
$-A(1+B)/(1-AB)$ and use $\{-A,1+A\}=0=\{1-AB,-1\}$ ($p$ odd); compare \cite[\S5.2, p.~59]{Kurihara}. (e) Write $\delta$ as a sum of symbols
\cite[Theorem~11.5]{MS82}; factor each entry into a monomial, a $p$th power lift of its leading coefficient and
principal units, truncated at $\Theta$ by~(a). Here factor numerator and denominator separately after
taking out their least terms. Group equal exponents, and at each least positive depth remove a
factor $1+cX^a$ with $c$ a $p$th-power lift in $R^\times$ of the nonzero coefficient residue, or omit
the factor for zero residue. Coefficient errors are in $(x,y)R$ and give terms increased by $x$ or
$y$; inverses use a finite geometric expansion through $\Theta$. Only the semigroup generated by the
finitely many initial positive weight differences and $w(x),w(y)$ is involved, so only finitely
many weights occur up to $\Theta$. Reduce two-unit symbols by~(d): the new first depth is the sum
and the other depth is at least the smaller old depth for the remaining two-unit terms, so the
cutoff suffices.
\end{proof}

\begin{proof}[Proof of \cref{prop:co-two-flags}(ii), (iii)]
If $m_\delta\neq0$, a unit of depth $\Theta$ and trace one detects $\delta$ at both flags (compare
\cite[Propositions~6.1.3, 6.1.4]{Suzuki}). Otherwise take the
least depth $\sigma=w(a)$ and $\nu=\sum_j\bar c_jb_j\in l^2$ over the terms $\{1+c_jX^a,X^{b_j}\}$. If
$\sigma=\Theta$, then $a$ is the exponent of $\lambda_0^p$ ($w$ is injective), so $X^a/\lambda_0^p$
is a unit of $R[z]$; let $u_*\in l^\times$ be its residue, the same at both flags. Take the
coordinates $b_{j,1},b_{j,2}$ of $b_j$ in the basis $x,z$ in $[0,p)$ (exponents in $p\Lambda$ give
zero) and write $\nu=(\nu_1,\nu_2)$. By bilinearity the terms sum to $\{U_1,x\}+\{U_2,z\}$ with
$U_i=\prod_j(1+c_jX^a)^{b_{j,i}}=1+\lambda_0^pT_i+(\text{depth}>\Theta)$, where
$T_i=\sum_jb_{j,i}c_jX^a/\lambda_0^p$ has residue $u_*\nu_i$. By \cref{lem:co-top-units}(a), (b),
$U_i$ has at both late flags the unramified Kummer character with Artin--Schreier parameter
$u_*\nu_i$; as $l$ is finite, $U_i$ is a $p$th power there exactly when
$\operatorname{Tr}_{l/\F_p}(u_*\nu_i)=0$. If $\operatorname{Tr}(u_*\nu_1)\neq0$, cupping with $z$
gives at both flags a last residue that is a nonzero multiple of $\operatorname{Tr}(u_*\nu_1)$, by
\cref{lem:co-top-units}(c) and $\{U_2,z,z\}=0$; likewise $\operatorname{Tr}(u_*\nu_2)\neq0$ is
detected by cupping with $x$. If both traces vanish, $U_1$ and $U_2$ are $p$th powers, and the sum
of the terms vanishes at both flags. If $\sigma<\Theta$: when $a=pa'$, divide $1+C^pX^a$ by
$(1+CX^{a'})^p$, leaving errors of first depth $e+\sigma/p>\sigma$; when $a\not\equiv0$ and $\nu=ta$, the terms
give $\{1+cX^a,X^a\}=0$ up to higher depth (see the next paragraph); otherwise cup with $1+\lambda_0^puX^{-a}$, whose leading
contribution $-\sum_j\{1-\lambda_0^pc_ju,X^a,X^{b_j}\}$ has last residue
a nonzero multiple of $\operatorname{Tr}(\bar u\det(a,\nu))$, which is nonzero for suitable $\bar u$. This terminates: with
$\xi>0$ below $w(x),w(y),e$ and the least initial depth divided by $p$, every step raises
depths by at least $\xi$ except the first term of a division, of exponent $d_p+a/p$, with $d_p$ the exponent of $p$; as the
exponent $d_*$ of $\lambda_0^p$ has $(p-1)d_*=pd_p$, each such step divides $d_*-a$ by $p$. So the
tree of terms is finite, and one late stage serves all comparisons.

In the case $\nu=ta$, write $a=qa_0$ with $a_0$ primitive, so $p\nmid q$, choose $\tilde a_0$ with
$a_0,\tilde a_0$ a basis of $\Lambda$, and $b_j\equiv\alpha_ja_0+\beta_j\tilde a_0$ modulo $p\Lambda$ with
$0\le\alpha_j,\beta_j<p$. Then $\nu=ta$ says $\sum_j\beta_j\bar c_j=0$, and the terms are
$\{U_\alpha,X^{a_0}\}+\{U_\beta,X^{\tilde a_0}\}$ with $U_\gamma=\prod_j(1+c_jX^a)^{\gamma_j}=1+C_\gamma
X^a+(\text{depth}\ge2\sigma)$, $C_\gamma=\sum_j\gamma_jc_j$. As $\bar C_\beta=0$, $U_\beta$ has depth $>\sigma$.
Let $t'=c'^p$ with $c'\in R^\times$, $\bar c'^p=\bar C_\alpha$ (or $t'=0$ if $\bar C_\alpha=0$); then
$U_\alpha=(1+t'X^a)U'$ with $U'$ of depth $>\sigma$, and, for $t'\neq0$, by the Steinberg relation
$q\{1+t'X^a,X^{a_0}\}=\{1+t'X^a,X^a\}=-\{1+t'X^a,-t'\}=0$, as $-t'=(-c')^p$; for $t'=0$ the factor
$1+t'X^a$ is $1$ and is discarded. So the terms equal
$\{U',X^{a_0}\}+\{U_\beta,X^{\tilde a_0}\}$, of depth exceeding $\sigma$ by at least
$\min(w(x),w(y),\sigma)>\xi$, and are expanded again as in \cref{lem:co-top-units}(e).

For~(iii) apply~(i) to
$\eta-\lambda b$ ($\lambda$ the persistent label), or~(ii) to $\eta-tb$, $t\in\F_p$.
\end{proof}

\subsection{The local cover}\label{sec:co-local}

\begin{proposition}\label{thm:co-local-cover}
Let $K/\Q_\ell$ be finite, any $\ell$, with $\mu_p\subset K$, $C/K$ a curve, and $X$ a regular
integral projective flat scheme over $\OO_K$ with generic fibre $C$, on which the reduced special fibre $D$ (the special fibre with its reduced structure) is a strict normal crossings divisor. Let $s$ be a
section of the $p$th power of a line bundle on $X$ with divisor $D+H$, $H\neq\varnothing$ reduced
horizontal with disjoint regular components, transverse to $D$ and off its nodes. Let $T$ be a set
of closed points of $H_K$, $c$ normalized (\cref{ssec:conventions}) on the root stack $\mathscr C_K$ of $(C,T)$ with generic
class $\beta$, $\pi\colon Z\to C$ the cyclic cover extracting $\sqrt[p]s$, and $\gamma$ the pullback
of $c$ (via reduced preimages of $T$), with Brauer image $b$. Then $Z$ is a curve and $\gamma$
carries a twisted bundle of rank $p$ with trivial determinant.
\end{proposition}

For $\ell\neq p$ compare the local step in the proof of \cite[Theorem~7.2]{Lieblich11}.

The proof of \cref{thm:co-local-cover} takes the rest of this subsection: a setup common to both
residue characteristics, which reduces the proposition to three statements (1)--(3); the
horizontal points (\cref{lem:co-horizontal-points}), used in both cases; and then the cases
$\ell=p$ and $\ell\neq p$ separately.

\emph{Setup.} The cover $Z$ is a curve, since $s$ has simple zeros on $H_K\neq\varnothing$; a point of $T$ pulls back to $p$
times its reduced preimage. Put $F=K(C)$, $E=F(\sqrt[p]f)$ ($f$ the section $s$ in a frame), and
$X'$ the normal cover extracting $\sqrt[p]f$, with equation $z^p=x$ at a special point on one
component of $D+H$, $z^p=xy$ on two, with the local parameters scaled by units so that $f=x$,
respectively $f=xy$. Let $\varpi_K$ be a uniformizer of $K$. For a closed point $P$ of the special
fibre of $X$ put $R=\widehat\OO_{X,P}$, and let $S$ be the normal cover $z^p=x$ or $z^p=xy$ of $R$.

In both cases we show first that the index of $b$ divides $p$ (\cref{lem:co-index-p} for
$\ell=p$, \cref{lem:co-tame-local}(c) for $\ell\neq p$). Then let $V$, $d$, $\eta$ be as in
\cref{prop:co-test}, $h=h(V_E,d)$, and, for a vertical component $Y$ (of $X$ or of a blowup at
vertical nodes) and $P\in Y$, $r_{Y,P}$ the last residue and $\lambda_{Y,P}$ the label at the unique
flag upstairs. We show: (1) $\sum_{P\in Y}\lambda_{Y,P}r_{Y,P}(h)=0$ for every vertical component
$Y$ of $X$; (2) for each $P$ some orientation $d_P$ of $V$ over $\operatorname{Frac}S$ gives
$h_P=h(V,d_P)$ over $\operatorname{Frac}R$ with $\sum_{Y\ni P}\lambda_{Y,P}r_{Y,P}(h_P)=0$; (3) with
these $d_P$, summed over all $P$, the differences $\sum_{Y\ni P}\lambda_{Y,P}r_{Y,P}(h-h_P)$ add up
to $-\varepsilon\,\eta(\divisor d)$, where $\varepsilon\in\F_p^\times$ is the factor of
\cref{prop:co-point-relation}(a) on branch fields of characteristic zero and residue characteristic
$\ell$.

These give the proposition. By (3), then (2) and (1),
\[
 \varepsilon\,\eta(\divisor d)=-\sum_P\sum_{Y\ni P}\lambda_{Y,P}r_{Y,P}(h-h_P)
 =-\sum_Y\sum_{P\in Y}\lambda_{Y,P}r_{Y,P}(h)=0,
\]
the terms in $h_P$ cancelling pointwise. As $\varepsilon\neq0$, $\eta(\divisor d)=0$ for every
test $\eta$, so \cref{prop:co-test} gives a $\gamma$-twisted bundle of rank $p$ with trivial
determinant.

\begin{lemma}\label{lem:co-horizontal-points}
Let $P$ be a closed point of the special fibre of $X$, with $R$ and $S$ as above. (a) The
horizontal primes $\mathfrak q$ of $S$ correspond to the closed points $x_0$ of $Z$ specializing
over $P$, with unchanged orders and residue fields of the horizontal DVRs. (b) Suppose that the
index of $b$ divides $p$, let $V$, $d$, $\eta$ be as in \cref{prop:co-test}, let $d_P$ be an
orientation of $V$ over $\operatorname{Frac}S$, and let $n_{x_0}$ be its order relative to $\det V$
at $x_0$. In the point sum of \cref{prop:co-point-relation}(b) on $S$ for $\eta\cup(d/d_P)$ the
contribution of the horizontal prime corresponding to $x_0$ is
\[
 \varepsilon(\ord_{x_0}d-n_{x_0})\inv\eta(x_0),
\]
with $\varepsilon$ as in~(3).
\end{lemma}

\begin{proof}
(a) The quotient $S/\mathfrak q$ is finite over $\OO_K$: lift generators modulo $\varpi_K$ by
completeness, since the quotient modulo $\varpi_K$ has finite length. Hence it lies over a closed
point of the generic curve. Conversely the closure of such a point on $X'$ is proper and
quasi-finite, hence finite over $\OO_K$, local by henselianity and complete. Its ideal therefore
stays prime upon local completion, and localizing carries a generator at height one to a generator.
Normalizing this closure gives one local-field trait. The same argument applies downstairs.

(b) This is \cref{prop:co-point-relation}(a), since $\eta$ extends on $Z$ and the horizontal first
residue has parameter last in degree three. The branch fields here are those of (a), of
characteristic zero and residue characteristic $\ell$, so the factor is the same $\varepsilon$ for
all of them.
\end{proof}

\emph{The case $\ell=p$.}

\begin{lemma}\label{lem:co-index-p}
Let $\ell=p$. Then the index of $b$ divides $p$.
\end{lemma}

\begin{proof}
By the index formula of Harbater--Hartmann--K. \cite[Notation~3.1, Theorem~9.12]{HHK15} on $X'$ it
suffices to bound the index at the completed points of its special fibre. At a generic point the
residue field has $p$-rank one and the field upstairs contains $\sqrt[p]x$, so one more extension of
degree $p$ splits $\beta$ \cite[Theorem~2.4]{PS14}. At a closed point, $\beta$ is unramified off the
parameters $x,y$ (every vertical prime and every marking, that is, the closure in $X$ of a point of $T$,
through $P$ is one), so
$\sqrt[p]x,\sqrt[p]y$ split it \cite[Proposition~3.5]{PS14}, of degree at most $p$ over the field
upstairs, which contains $\sqrt[p]x$ or $\sqrt[p]{xy}$.
\end{proof}

\begin{lemma}\label{lem:co-component}
Let $\ell=p$, $Y$ a vertical component of $X$, of a blowup of $X$ at vertical nodes, or of a successive blowup at vertical nodes of a completed point model $\Spec\widehat\OO_{X,P_0}$, $P\in Y$,
and $E_Y=E\otimes_F\widehat F_Y$. For a model over a completed point $P_0$ take the base fraction
field to be $\operatorname{Frac}\widehat\OO_{X,P_0}$ and the upstairs field the corresponding radical
extension. In (c) and (d) there one may use any oriented rank-$p$ twisted space over this latter
field for the pulled-back class, and its associated $h$. The classes $b,\eta$ are always restricted
from $E$. On a completed point model, (d) concerns only exceptional components. (a) $E/F$ stays a field over $\widehat F_Y$ and every flag on $Y$,
totally ramified or purely inseparable on residue fields. (b) For the completed
two-step fields $\widehat B'/\widehat B$ at $(Y,P)$, $r_{\widehat B}(\cores u)=r_{\widehat B'}(u)$.
(c) Some orientation $d_Y$ of $V_{E_Y}$ has $h(V_{E_Y},d_Y)=0$, and
$\lambda_{Y,P}r_{Y,P}(h)=r_{Y',P'}(\eta\cup(d/d_Y))$ for the flag $(Y',P')$ upstairs; so
$r_{Y,P}(h)\neq0$ forces $b\neq0$ there. (d) If $Y$ is a component of $X$, or exceptional on a blowup
of $\Spec\widehat\OO_{X,P_0}$ at vertical nodes (with any oriented twisted space in place of $(V,d)$),
then $\sum_{P\in Y}\lambda_{Y,P}r_{Y,P}(h)=0$.
\end{lemma}

\begin{proof}
(a) On an original component the order of $f$ is $1\bmod p$. An order prime to $p$ gives total
ramification. Otherwise on a blowup over a vertical crossing write $f=xy$ in the original frame. The
two rays at a crossing are unimodular; hence if $p\mid\ord_Y f$, after division by a $p$th power
$f$ becomes a unit $g$ whose residue is a power prime to $p$ of a coordinate on the exceptional
line. It remains a $p$-basis element at every completion: the coordinate has nonzero differential
there (use the separable minimal polynomial at finite points, the reciprocal at infinity). This
gives ramification index one with purely inseparable residual degree $p$, again with one flag above
each flag.

(b) Both sides are linear on a line by \cref{prop:co-flag}(a). In the totally ramified case adjust
$f$ by a prime-to-$p$ power and a $p$th power to a uniformizer $g$. Test on
$\chi\cup(\sqrt[p]g)\cup(y_0)$ with $\chi$ unramified of final Frobenius value one and $y_0$ lifting
a second uniformizer from below. Projection replaces the radical by its norm $g$ since $p$ is odd.
The first residues, hence the last residues, are the same and nonzero.

In the other case let $\kappa'/\kappa$ be the first residue extension. By local duality choose
$\chi$ on $\kappa$ with $\chi\cup(\bar g)\ne0$ and inflate at the coarse step. Test on
$\chi\cup(\varpi)\cup(\sqrt[p]g)$ with $\varpi$ a first uniformizer from below. Projection again
replaces the radical by $g$. The first residues compare $\chi_{\kappa'}\cup(\sqrt[p]{\bar g})$ with
$\chi\cup(\bar g)$ up to the same sign. As $\kappa$ has $p$-rank one, $p$th power gives an
isomorphism $\kappa'\to\kappa$ which carries the former to the latter: on the restricted character
this is Frobenius on an Artin--Schreier class, hence the identity. Local invariants agree under the
isomorphism. This proves (b) since the factors of \cref{prop:co-point-relation}(a) agree and the
test again has nonzero last residue.

(c) The coarse residue field has $p$-rank one, also for an original branch over the completed
point. Apply \cite[Lemma~2.1, Proposition~2.2]{PS14}: for $n=1$ there is no preliminary extension
in the lemma; combine the uniformizer terms to obtain a symbol with a prescribed uniformizer and one
with a prescribed lift of a $p$-basis. By (a) take one of these entries to be the adjusted $f$,
absorbing the prime-to-$p$ power into the other slot. Thus $\beta=(f,g_Y)_p+\delta_Y$ with
$\ind\delta_Y\mid p$. By \cref{prop:co-h}(b), (a) choose $d_Y$ giving zero, so
\[
 h|_{\widehat F_Y}=\cores_{E_Y/\widehat F_Y}(b\cup(d/d_Y)).
\]
Apply (b) at the flag: the unweighted identity already implies that a nonzero last residue forces
$b\ne0$ there. Multiplying by the upstairs label and using \cref{prop:co-flag}(b) gives the asserted
equality.

(d) On the normalized residual curve $Y'$ upstairs, the right sides of (c) are $\varepsilon'$ times
the local invariants of a single Brauer class over its function field, the first residue of
$\eta\cup(d/d_Y)$, with one $\varepsilon'\in\F_p^\times$ along $Y'$ (\cref{prop:co-point-relation}(a);
all its branch fields are local fields of the characteristic of $Y'$). Use the localization
comparison in the proof of \cref{prop:co-flag}(a) and global reciprocity. Each exceptional component
downstairs is still a projective line over the finite field, with proper normalized residual curve
upstairs. The blowups at these nodes commute with flat base change to the completed point; their
exceptional lines, closed points and completed flags are the same as before completion. Thus the
labels of $b,\eta$ persist as required (\cref{prop:co-flag}(b)). There is no sum on the strict
transform of an original branch over the completed point.
\end{proof}

\begin{lemma}\label{lem:co-pic}
Let $\ell=p$, and let $P$, $R$, $S$ be as above. Then $\Pic(S[1/p])=0$; so $\det V$ has a generator
$d_P$ over $S[1/p]$.
\end{lemma}

\begin{proof}
For $z^p=x$, $S$ is regular; for $z^p=xy$, $W=R[u,v]/(u^p-x,v^p-y)$ is regular local, graded modulo
$p$ (weights $1,-1$) with degree-zero part $S$, and an fppf $\mu_p$-torsor over $S$ on punctured spectra.
A line bundle $L$ on $S[1/p]$ extends to $L'$ on the punctured spectrum
$U_S$ of $S$, which is regular; on the punctured spectrum $U_W$ of $W$, $\mathcal M=\Gamma(U_W,L'\otimes_SW)$ is a
$\Z/p$-graded $W$-module, free of rank one as $W$ is factorial and normal of dimension two; as
$\mathcal M/\mathfrak m_W\mathcal M$ is one-dimensional and graded (since $\mathfrak m_W=(u,v)$ is homogeneous), a homogeneous
$m\in\mathcal M$ with nonzero image generates $\mathcal M$ by Nakayama's lemma. After inverting $p$, which makes
$u$ a unit of degree one (since $x$ is vertical), a power of $u$ times $m$ is a generator $m'$ of degree zero of
$\mathcal M[1/p]=\Gamma(S[1/p],L)\otimes_{S[1/p]}W[1/p]$, so $\Gamma(S[1/p],L)=S[1/p]\,m'$.
\end{proof}

\begin{lemma}\label{lem:co-point}
Let $\ell=p$, let $d_P$ be as in \cref{lem:co-pic}, and put $h_P=h(V,d_P)$. (a) $h_P$ is unramified at the horizontal primes of $R$, and
$\sum_{Y\ni P}r_{Y,P}(h_P)=0$. (b) Hence $\sum_{Y\ni P}\lambda_{Y,P}r_{Y,P}(h_P)=0$.
\end{lemma}

\begin{proof}
(a) At each unmarked horizontal prime apply \cref{lem:co-horizontal}(a) to the localized DVR,
before completion could split the radical. At a marking complete instead: simple branching keeps
the radical a field, the residue is a finite extension of $K$ by
\cref{lem:co-horizontal-points}(a), and \cref{lem:co-lift-unique}(c) gives the chart presentation of \cref{lem:co-horizontal}(b),
hence vanishing. Thus all horizontal residues are zero. Apply \cref{prop:co-point-relation}(b).

(b) Failure requires a node with two opposite nonzero residues of different labels. Blow up that
crossing on $\Spec R$, keeping the same $h_P$. The strict-transform flags have the old valuations,
residues and labels. Apply \cref{prop:co-point-relation}(b) on the local rings of the blowup,
computing terms at the completed flags. Away from the two intersections the exceptional line is the
only possible contributor: other primes there are strict transforms of horizontal primes,
unramified as before since the blowup is an isomorphism off the centre. Hence the last residue
along the exceptional line is zero there. At each intersection it is the negative of the old
vertical contribution.

Now use \cref{lem:co-component}(c), (d) for $h_P$ on the exceptional line. Both nonzero terms have
$b\ne0$ upstairs, and their weighted sum is zero. Their labels are therefore equal and a mismatch
with nonzero residues persists at a new crossing. Repeat with the same classes. The henselian
composite flags on the completed point model receive the algebraic henselian flags and map to the
completed flags. Thus the relation $\eta=\lambda b$ holds on the intermediate flags, and
nonvanishing of $b$ on the completed flags implies it there too. This contradicts
\cref{prop:co-two-flags}(iii), since at the original node $p$ is a unit times a monomial of positive
exponents in the vertical parameters.
\end{proof}

\begin{proof}[Proof of \cref{thm:co-local-cover} for $\ell=p$]
By \cref{lem:co-index-p} the setup applies; take $d_P$ as in \cref{lem:co-pic}. Then (1) is
\cref{lem:co-component}(d) and (2) is \cref{lem:co-point}(b). For (3) apply
\cref{prop:co-point-relation}(b) on $S$ to $\eta\cup(d/d_P)$. Vertical flags give
$\lambda_{Y,P}r_{Y,P}(h-h_P)$ (\cref{lem:co-component}(b), \cref{prop:co-h}(a), \cref{prop:co-flag}(b)).
By \cref{lem:co-horizontal-points}(b), with $n_{x_0}=0$ as $d_P$ has no horizontal zero or
pole, the horizontal primes give $\varepsilon\ord_{x_0}(d)\inv\eta(x_0)$. Summing over $P$ gives
(3), and the setup concludes.
\end{proof}

\emph{The case $\ell\neq p$.}

\begin{lemma}\label{lem:co-tame-local}
Let $\ell\neq p$. (a) At the generic point of each vertical component $Y$ of $X$,
$\beta=(f,g_Y)_p+a_0$ with $a_0$ unramified, of index dividing $p$. (b) At each closed point $P$ of
the special fibre, the class $c$ over $R[1/\varpi_K]$, on the root stack at the markings through
$P$, is a cup of two characters, and carries an oriented twisted bundle $U_P$ of rank $p$. (c) The
index of $b$ divides $p$.
\end{lemma}

\begin{proof}
(a) Use the tame sequence with $f$ of order one up to $p$th powers. Being unramified, $a_0$ is the
restriction of a class $\widetilde a_0$ over the completed DVR of $X$ at the generic point of $Y$;
the reduction of $\widetilde a_0$ to the residual global field $\kappa(Y)$ is killed by $p$, so has
index dividing $p$ by period--index over global fields. Applied to $\widetilde a_0$,
\cite[Lemma~5.4]{HHK09} gives that $a_0$ has index dividing $p$.

(b) Take parameters $x,y$ of $R$
including all possible ramification divisors and $u$ lifting a generator of the finite residue
units. The character along $x$ is spanned by $\bar u,\bar y$ by Hensel on the residual DVR;
similarly at $y$. By \cref{prop:co-point-relation}(c) the double residues cancel. Subtract a single
multiple of $(x,y)_p$, then multiples of $(u,x)_p,(u,y)_p$. The unramified rest is zero by purity
\cite[Theorem~3.7.7]{CTS21} and henselian comparison with the finite residue field. If a parameter
is unmarked horizontal, its coefficients vanish by its zero residue.
A bivector on at most three generators is decomposable or zero. Thus one symbol in monomials
suffices. Its two characters extend over $R[1/\varpi_K]$ with a root at any marking. Their cup is
the given normalized lift by \cref{lem:co-lift-unique} and factoriality of the ordinary ring
$R[1/\varpi_K]$. Use \cref{con:co-shift} to obtain an oriented twisted rank-$p$ bundle $U_P$ there.

(c) By (b) the index upstairs divides $p$ at closed completed points, and by (a) also at generic
ones since $(f,g_Y)_p$ splits. Apply \cite[Notation~3.1, Theorem~9.12]{HHK15} on $X'$.
\end{proof}

\begin{proof}[Proof of \cref{thm:co-local-cover} for $\ell\neq p$]
By \cref{lem:co-tame-local}(c) the setup applies.

For (1) the unique extension at each original vertical component is totally ramified. At its
completed flags corestriction preserves the last residue: test the two linear maps on
$\chi\cup(\sqrt[p]g)\cup(y_0)$ as in the first case of the proof of \cref{lem:co-component}(b),
using the tame isomorphism of \cref{prop:co-flag}(a). The first parameter upstairs is replaced by
its norm $g$ and the second parameter and character are unchanged. Choose $d_Y$ giving zero by
\cref{lem:co-tame-local}(a) and \cref{prop:co-h}(b). By variation, transfer and the label,
\[
 \lambda_{Y,P}r_{Y,P}(h)=r_{Y',P'}(\eta\cup(d/d_Y)).
\]
Sum by reciprocity on the normalized residual curve upstairs, applying
\cref{prop:co-point-relation}(a) to the single first residue over its function field.

For (2) pull $U_P$ of \cref{lem:co-tame-local}(b) back to $S[1/\varpi_K]$; a marking pulls back to
$p$ times its reduced preimage.
Transport its determinant generator to a \emph{rational} $d_P$ by an isomorphism with $V$ over
$\operatorname{Frac}S$ (twisted spaces of the same rank). Then $h_P=0$ by \cref{prop:co-h}(c).

For (3) apply \cref{prop:co-point-relation}(b) on $S$ to $\eta\cup(d/d_P)$. The vertical terms are
$\lambda_{Y,P}r_{Y,P}(h-h_P)$ by the same transfer and \cref{prop:co-h}(a). At nonsplit $x_0$,
$p\mid n_{x_0}$ by the relative lengths of the transported lattice and $V$; at split $x_0$,
$\eta(x_0)=0$. Thus the horizontal terms of \cref{lem:co-horizontal-points}(b) are
$\varepsilon\ord_{x_0}(d)\inv\eta(x_0)$. Summing over $P$ gives (3), with a minus sign for the
vertical sum, and the setup concludes.
\end{proof}

\subsection{The global construction}\label{sec:co-global}

\begin{lemma}\label{lem:co-lift-exists}
Let $T$ be a finite set of closed points of $C$ containing the ramification of $\beta$ (possibly $T=\varnothing$) and $\mathscr C$ the root stack
of $(C,T)$. Some normalized $c\in H^2(\mathscr C,\mu_p)$ lifts $\beta$. If $A$ is a line bundle on $C$ and $s\in H^0(C,A^{\otimes p})$
has nonempty divisor with simple geometric zeros containing $T$, the cyclic cover $Z$ extracting
$\sqrt[p]s$ is a curve mapping to $\mathscr C$, and the pullback $\gamma$ of $c$ satisfies
\cref{thm:first-cover}(i), (ii).
\end{lemma}

\begin{proof}
Lift on $C\smallsetminus T$ by Kummer. On each henselian trait at $T$ write the generic class as
$(t,g)_p+a_0$ with $t$ a parameter, $g$ a unit and $a_0$ unramified. Lift on the root trait by the
chart character cupped with $(g)$ plus a lift of $a_0$ (compare the DVR calculation of the Brauer extension in the proof of
\cite[Proposition~3.2.1]{Lieblich11}). These lifts agree on the punctured traits by field Kummer.
Consequently the obstruction to extending the chosen lift on the complement vanishes: by excision
and purity its degree-three support group is the sum of the $H^1(B\mu_p,\Z/p)$ at the markings,
unchanged upon taking these henselian traits. Adjust the resulting extension by the Kummer classes
of the tautological lines, independently at each closed marking, to kill its geometric restrictions
as in \cref{lem:co-lift-unique}(a) (compare \cite[Lemma~5.1, Proposition~5.2]{Lieblich15}). The cover $Z$ is a curve, since $s$ has simple geometric zeros
and nonempty divisor; it maps to $\mathscr C$, since $s$ has order one at the points of $T$, so that
each of them pulls back to $p$ times its reduced preimage. The Brauer image of $\gamma$ is the
pullback of $\beta$, which is~(i). Over
$\kbar$, $c_{\kbar}$ and $0$ are normalized lifts of $0$ (Tsen), so $c_{\kbar}$ is the Kummer class
of a line $L$ (\cref{lem:co-lift-unique}(a)), and $\gamma_{\kbar}$ that of $\pi^*L$, of degree
$p\deg L$, hence a $p$th power in $\Pic(Z_{\kbar})$, as the geometric Jacobian is divisible, so zero,
which is~(ii).
\end{proof}

Let $\Sigma\supset\{v\mid p\infty\}$ be finite and such that, off $\Sigma$, the curve $C$, the set $T$, and an ample $A_0$
spread out (smooth, finite étale disjoint markings, relatively ample), $\beta$ extends off the
markings, and $\beta-(u,t)_p$ extends near each marking ($u$ a unit and $t$ a parameter near the marking); if
$T=\varnothing$, $\Sigma$ contains the set of places of \cref{lem:almost-all} for $(C,c)$.

\begin{lemma}\label{prop:co-prescribed}
For a sufficiently divisible power $A$ of $A_0$ with $p\deg A>\deg T$ and finite $v\in\Sigma$, some
model $X_v$ and nonempty open $\mathcal U_v\subset H^0(C,A^{\otimes p}(-T))\otimes k_v$ make each
$s\in\mathcal U_v$ satisfy the hypotheses of \cref{thm:co-local-cover}, with
$H\supset\overline T_v$.
\end{lemma}

\begin{proof}
By resolution \cite[Tags~0BGP, 0BI8, 0BIC]{Stacks} take $X_v$ regular with $D+\overline T_v$ strict normal
crossings, $\overline T_v$ regular, disjoint, meeting $D$ transversely off its nodes.
To extend an ample power, first extend $A_0$ by closing a divisor
on $X_v$. Write $\sum m_iD_i$ for the full special fibre.
The vector of degrees on the $D_i$ has positive dot product with
$(m_i)$, namely $\deg A_0$. The intersection matrix has kernel
spanned by $(m_i)$: scaling rows and columns by $m_i$ gives the
negative weighted graph Laplacian, since the full fibre is
principal (the divisor of a uniformizer) and connected. For
connectedness, $H^0(X_v,\OO)$ is finite over $\OO_{k_v}$ and
contained in $H^0(C_{k_v},\OO)=k_v$, so it equals $\OO_{k_v}$,
which is integrally closed; hence the finite factor of the Stein
factorization of $X_v\to\Spec\OO_{k_v}$ is the identity, and
the fibres are connected \cite[Tag~03H0]{Stacks}. Thus a rational
vertical correction can make all degrees positive. Clearing
denominators, the corrected line has positive degree on every $D_i$,
so it is ample on the special fibre \cite[Tag~0B5Y]{Stacks} and hence
relatively ample over $\OO_{k_v}$ \cite[Tag~0D2S]{Stacks}; call it
$\mathcal A_v$. Choose a common sufficiently
large divisible power $A$ with $p\deg A>\deg T$; then
$A_{k_v}=\mathcal A_v^{\otimes n}|_{C_{k_v}}$ for $n$ sufficiently
large, possibly depending on $v$.

Let $Z_0$ consist of the nodes of $D$, the points of $D\cap\overline
T_v$, and a smooth closed point on each component of $D$.
Put $L=\mathcal A_v|_D$, $\mathcal N=\OO(-D-\overline T_v)|_D$; take
$e>0$ with $L^{\otimes e}=\OO_D(1)$ very ample.
For each $0\le j<e$ choose $c_j$ sufficiently large and a section
of $(L^{\otimes j}\otimes\mathcal N)^{-1}(c_j)$ nonzero at every point of $Z_0$
(Serre vanishing). Its divisor $G_j=\sum_Q b_Q Q$ is supported
on the smooth locus off $Z_0$ and gives
$L^{\otimes j}\otimes\mathcal N\cong\OO_D(c_j)(-G_j)$.

Write $pn=ed+j$. Apply the Bertini theorem over finite fields \cite[Theorem~1.2]{Poonen04}
to $D$ in this embedding with the fixed finite subscheme
\[
 Z_j=(Z_0)_{\rm red}\ \sqcup\
   \coprod_{Q\in\operatorname{Supp}G_j}
       \operatorname{Spec}(\OO_{D,Q}/\mathfrak m_Q^{b_Q+1}).
\]
In $H^0(Z_j,\OO_{Z_j})$ require units on $Z_0$ and at each $Q$
a nonzero element of $\mathfrak m_Q^{b_Q}/\mathfrak m_Q^{b_Q+1}$.
These conditions are nonempty and unchanged by the unit factors
in dehomogenization. Since $D\smallsetminus Z_j$ is a smooth curve,
the theorem gives positive limiting density, hence for every large
$d$ a form of degree $d+c_j$ cutting this open in a smooth
zero-dimensional scheme and having the stated restrictions.
Its restriction $f$ to $D$ has order exactly $b_Q$ at $Q$.
As a section of $L^{\otimes pn}\otimes\mathcal N\cong
\OO_D(d+c_j)(-G_j)$ it therefore has reduced divisor
$\divisor f-G_j$ disjoint from $Z_0$. There are only finitely
many $j$, so this works for all large $n$.

Put $\mathcal M=\mathcal A_v^{\otimes pn}(-D-\overline T_v)$.
The section on $D$ lifts to $H^0(X_v,\mathcal M)$ since
$H^1(X_v,\mathcal M(-D))=0$ for large $n$ by Serre vanishing.
Multiply a lift by the canonical sections of $D$ and $\overline
T_v$. Its divisor is $D+H$, $H=\overline T_v+H_{\rm mov}$.
There is no moving vertical component. A simple zero on $D$
makes the local equation of the lift and that of $D$ a regular
system of parameters. Thus the moving components are regular,
transverse and disjoint, with multiplicity one, missing the marks
and nodes: it suffices to check on the special fibre by properness.
Their generic degree is $p\deg A-\deg T>0$.
Under the generic identification, $H^0(X_v,\mathcal M)$ is a
full lattice in $H^0(C,A^{\otimes p}(-T))\otimes k_v$ by
properness and localization. Lifts with this fixed restriction
contain a coset of the lattice multiplied by a base uniformizer, since
the latter vanishes on $D$ regardless of the fibre multiplicities;
take that coset for $\mathcal U_v$.
\end{proof}

\begin{lemma}\label{lem:co-good}
Let $v\notin\Sigma$ be finite and $s$ as in \cref{lem:co-lift-exists}, integral at $v$, of
order one or two at each residual marking. Then (iii) of \cref{thm:first-cover} holds at $v$.
\end{lemma}

\begin{proof}
If $T=\varnothing$, $c_{k_v}$ is the Kummer class of a line $L$ (\cref{lem:almost-all}), so
$\gamma_{k_v}$ has a twisted line $\mathcal L$ with $\mathcal L^{\otimes p}\cong\pi^*L$, and
$\mathcal L^{\oplus(p-1)}\oplus\mathcal L\otimes\pi^*L^{-1}$ has rank $p$ and determinant $\mathcal L^{\otimes p}\otimes\pi^*L^{-1}\cong\OO$.

Suppose $T\neq\varnothing$. At a closed point $P$ downstairs
the extending part vanishes on the completed local ring $R$ by henselian comparison with its finite
residue field. Thus $\beta$ is zero there off the markings and
represented by $(u,t)_p$ at a marking, on fraction fields.
The reduction of $s$ is not a $p$th power by the order one or
two at a marking. Hence the finite flat root model has integral
special fibre: the generic residual algebra is a separable field
and the algebra is locally free over the base curve. This model
is normal by Serre's criterion: it is a hypersurface, smooth on
the generic fibre and regular at the generic vertical point.

At the generic vertical point upstairs $b$ extends to a class
$\widetilde b$ over the completed DVR by pullback from the
complement of the markings. Apply \cite[Lemma~5.4]{HHK09}
first to the class $p\widetilde b$ over the completed DVR: its
generic class is zero, hence so is its reduction. Thus the reduction of $\widetilde b$ has
index dividing $p$ by period--index over the global function
field of the component. The same lemma applied to $\widetilde b$
gives this bound on the completed fraction field.
At each closed point upstairs the index also divides $p$,
by restriction from the completed point downstairs (the finite
flat algebra after completion is the product of the completed
local rings above, normal domains by excellence, each flat over
and hence containing the downstairs completed local domain).
Thus $\ind b\mid p$ over $k_v(Z)$ by
\cite[Notation~3.1, Theorem~9.12]{HHK15}. Take $V$, $d$, $\eta$ as in \cref{prop:co-test}.
Off the markings, the vanishing on the completed point field
gives split specializations by injectivity on the horizontal
DVRs. At a marking the finite root algebra $R'$ over $R$
is local since there is a single point in its closed fibre.
Here the vertical order of $s$ is zero. On the residual
curve at $P$ its reduction has order one or two prime to
$p$, so the extension of the completed residual local
field is totally ramified of degree $p$, with just one
normalized branch. At the vertical valuation both $u,t$
are units, so $(u,t)_p$ is unramified there. This degree-$p$
extension kills its residual Brauer class by the local
invariant formula. Thus $b$, and hence $\eta$, vanish at
the completed flag (\cref{prop:co-flag}(b)); the
pair of $(u,t)_p$ gives an orientation $d_P$ over $R'[1/\varpi]$ (as for $\ell\neq p$), and
\cref{prop:co-point-relation}(b) for $\eta\cup(d/d_P)$ on $R'$ kills $\eta(\divisor d)$
over $P$: transported to $V$ by an isomorphism of the generic twisted spaces of rank $p$
(any two are isomorphic), $d_P$ has divisor $\sum n_xx$ on $R'[1/\varpi]$ with $p\mid n_x$ at nonsplit
$x$, lattices differing there by lengths divisible by $p$, while $\eta(x)=0$ at split $x$; so the
horizontal terms are $\varepsilon(\ord_xd-n_x)\inv\eta(x)=\varepsilon\ord_x(d)\inv\eta(x)$, with one
$\varepsilon\in\F_p^\times$ (\cref{prop:co-point-relation}(a)), for any choice of the
isomorphism, and the vertical term vanishes with $\eta$.
\end{proof}

\begin{lemma}\label{prop:co-section}
Some $s\in H^0(C,A^{\otimes p}(-T))$ with simple geometric zeros lies in the set $\mathcal U_v$ of \cref{prop:co-prescribed} for finite
$v\in\Sigma$ and satisfies the hypothesis of \cref{lem:co-good} for finite $v\notin\Sigma$.
\end{lemma}

\begin{proof}
Take $A$ with $H^0(A^{\otimes p}(-T))\to H^0(A^{\otimes p}(-T)/A^{\otimes p}(-3T))$ split
surjective on the spread model; write $s=rt+t_2t^2+O(t^3)$ at the markings. Approximating at the finite
places of $\Sigma$, choose $r$ integral off $\Sigma$ and nonzero at each marking, so zero at finitely
many residual markings; then $t_2$ nonzero there; then the kernel coordinate.
Each choice is strong approximation for $\mathbf G_a$ with the archimedean places omitted: $k$ is
dense in the finite adeles, so a finitely generated projective $\OO_{k,\Sigma}$-module $P$ (a direct
summand of a free one) is dense in $\prod_vP\otimes k_v\times\prod_{v\in\Sigma'}P\otimes\OO_v$, the first
product over the finite places of $\Sigma$, for every finite set $\Sigma'$ of finite places outside
$\Sigma$; this gives approximation at $\Sigma$, integrality off $\Sigma$ and, with $\Sigma'$ the places
of the residual markings where $\bar r$ vanishes, $t_2$ nonzero there. The
$\mathcal U_v$, $v\mid p$, force simple zeros.
\end{proof}

\subsection{Proof of the first cover theorem for odd primes}\label{sec:co-conclusion}

\begin{proof}[Proof of \cref{thm:first-cover} for odd $p$]
\cref{lem:co-lift-exists} and
\cref{prop:co-section} give cyclic $\pi$ and $\gamma$ with (i), (ii); (iii) is
\cref{thm:co-local-cover} at finite $v\in\Sigma$, \cref{lem:co-good} at finite
$v\notin\Sigma$, and $\gamma_{\kbar}=0$ at complex $v$ ($k$ has no real places): as $\kbar$ embeds in $k_v$ over $k$, $\gamma_{k_v}$ is the pullback of
$\gamma_{\kbar}=0$, so the gerbe is trivial and carries a twisted line $\mathcal L$ with
$\mathcal L^{\otimes p}\cong\OO$, and $\mathcal L^{\oplus p}$ has rank $p$ and trivial determinant.
\end{proof}
 \section{The first cover theorem for \texorpdfstring{$p=2$}{p = 2}}\label{sec:cover-two}

In this section $p=2$, and we prove \cref{thm:first-cover} in this case. The cover is
$Z\colon\xi^2=-sTV$, where $s$ cuts out the ramification divisor $H$ of $\beta$ and $T,V$ are
Pfaffians of two orthogonal alternating forms on a twisted bundle $\mathcal F$ of rank four on the
root stack of $(C,H)$.

Throughout this section, base fields of curves and their function fields have characteristic zero, $W(E)$ is the Witt ring of a field $E$, $I^j(E)$ the powers
of its fundamental ideal, and $e_1,e_2,e_3$ identify $I^j/I^{j+1}$ with $H^j(E,\Z/2)$ for
$j\le3$ \cite[Fact~16.2]{EKM08}; Tate twists mod two are identified. We write $N_u=\langle1,-u\rangle$,
$\operatorname{Tr}_*$ for the trace transfer, $(a,b)$ for quaternion classes and invariants of
two-torsion classes in $\F_2$. An \emph{Albert form} for $\delta\in\Br(E)[2]$ is a
six-dimensional form of trivial signed discriminant and Clifford invariant $\delta$; if
$\ind\delta\mid4$ it exists, is unique up to similarity, and is the Pfaffian form on $\bigwedge^2$
of a twisted four-space \cite[Proposition~(16.3)]{KMRT98}; it is hyperbolic if $\delta=0$ and similar to
$N_\delta$ (the reduced norm form) plus a hyperbolic plane if $\delta$ is quaternion. On a curve,
$\partial_Q$ is the residue and $\delta(Q)$ the specialization at $Q$. Twisted bundles are as in
\cref{def:twisted}, on gerbes over root stacks (for gerbes see \cite[\S2.2]{Lieblich08}); duals of weight-one twisted sheaves have weight one, as $p=2$, and even-rank
determinants are ordinary lines (see the paragraph before \cref{rem:det}).

\subsection{Partial reciprocity}\label{sec:ct-partial}

Here $K$ is finite over $\Q_\ell$, $\ell$ any prime, $C/K$ a curve, $L=K(C)$, and
$\beta=\eta+\zeta$ in $\Br(L)[2]$, where on a nonempty open $U\subset C$ over which both extend
no closed point $Q$ has $\eta(Q)\ne0\ne\zeta(Q)$; as $\Br(K(Q))[2]=\Z/2$, $\eta$ vanishes
wherever $\beta$ does on $U$. Classes in $\Br(L)[2]$ have index dividing four, by the theorem of
Parimala and Suresh that over the function field of a curve over a finite extension of $\Q_\ell$
the index divides the square of the period \cite[Theorem~1]{PS14}; for $\ell\neq2$, where the
period is prime to $\ell$, this is due to Saltman \cite{Saltman97}. Fix Albert forms $q_\delta$, $\delta\in\{\beta,\eta,\zeta\}$, and put
$h=e_3(q_\beta-q_\eta-q_\zeta)\in H^3(L,\Z/2(2))$ (the difference lies in $I^3(L)$).

\begin{proposition}[Partial reciprocity]\label{thm:ct-partial}
At every closed point $P$ of $C$ one of $\eta,\zeta$ vanishes over the henselization $L_P^h$,
and if both do, $\partial_Ph=0$. Moreover, as a finite sum,
\begin{equation}\label{eq:ct-partial}
  \textstyle\sum_{P\colon\ \eta|_{L_P^h}\ne0}\inv_{K(P)}\partial_Ph=0 .
\end{equation}
\end{proposition}

Let $\mathcal C$ be a regular proper flat model of $C$. A \emph{flag} $(Y,x)$ is an integral
divisor $Y\subset\mathcal C$ with a closed point $x$ where $Y$ is regular; $L_{Y,x}$ is the
henselization of $L$ for the rank-two valuation (along $Y$, then at $x$) and $L_Y^h$ that for
$Y$. For $Y$ the closure of $P$, $L_{Y,x}=L_P^h$; for $Y$ vertical the first residue field of
$L_{Y,x}$ is $\kappa(Y)^h_x$. Always $L_{Y,x}/L$ is algebraic.

\begin{lemma}\label{lem:ct-flag-cup}
Let $L'$ be $L_{Y,x}$ or $L_P^h$, with first residue field $\kappa$. (a) The composite
\[
  \inv\circ\partial\colon H^3(L',\Z/2(2))\to\Br(\kappa)[2]\to\F_2
\]
is an isomorphism, and the map
$\alpha\mapsto(t\mapsto\inv\partial(\alpha\cup(t)))$ is injective on $\Br(L')[2]$.
(b) For $Y$ vertical, $\partial\colon H^3(L_Y^h,\Z/2(2))\to\Br(\kappa(Y))[2]$ is an
isomorphism compatible with restriction to flags, and a class in $\Br(L_Y^h)[2]$ of positive Swan conductor at
$Y$ (\emph{wild}) stays nonzero at every flag on $Y$.
\end{lemma}

For~(a), compare Kato's theorem and its corollary in \cite[\S5.1]{Kurihara}.

\begin{proof}
Write $F$ for the first henselian discrete valuation field,
$\kappa$ for its residue field and $\pi$ for a uniformizer. For
a vertical $Y$ the passage from $L_Y^h$ to $L_{Y,x}$ is the
filtered union of finite unramified extensions corresponding to
the finite subextensions of $\kappa(Y)^h_x/\kappa(Y)$. Indeed
the union is henselian for the composite valuation (both stages
are henselian); conversely its unramified stages embed compatibly
in the rank-two henselization, whose coarsening is henselian and
whose first residue contains the indicated henselization.

At a flag $\kappa$ is a local field or the henselization of
a global function field at a place. In the latter case one may
test Brauer classes and quadratic characters over its completion:
injectivity follows by henselian approximation on the smooth
Severi--Brauer variety or on a finite étale torsor. Indeed a
point over the completion can be approximated in a smooth chart,
then corrected by Hensel's lemma. For the Brauer group on
$2$-torsion there is also surjectivity by the unramified
quadratic character paired with a uniformizer. Thus $\inv$ is
an isomorphism onto $\F_2$ on this torsion; local reciprocity
detects nonzero quadratic characters by cup with elements
of $\kappa^\times$ (density and openness of the local norm
subgroup suffice).

If $2\in\kappa^\times$, the henselian residue sequence in
degree three has kernel $H^3(\kappa,\Z/2(2))=0$ and quotient
$H^2(\kappa,\Z/2(1))=\Br(\kappa)[2]$, split by cupping
unramified lifts with $(\pi)$. Indeed $\mathrm{cd}_2\kappa\le2$
for these local fields and global function fields and for their
separable algebraic extensions in question. This proves the
residue isomorphism both here and before passage to vertical
flags, compatibly with unramified restriction. For a Brauer class
$b+(\chi,\pi)$, $b$ unramified and $\chi$ a residue character,
the residue of the cup with a unit $u$ is
$\chi\cup\bar u$; if $\chi=0$ the cup with $\pi$ detects $b$.
At flags this proves injectivity.

For vertical residue characteristic two,
$[\kappa:\kappa^2]=2$ (one-variable function field over a
finite field and separable algebraic extensions). Apply the
first assertion of \cite[Lemma~1.4(3)]{Kato86} with $i=1$,
$p=n=2$, to the excellent component DVR and at each finite
unramified stage over its henselization, again excellent.
It gives the stated isomorphism on henselian fields.

In these coordinates, for a lifted unramified character
$\tilde\chi$ and $f,g\in F^\times$,
$\partial(\tilde\chi\cup(f)\cup(g))$ is $\chi$ cupped with
the tame symbol of $\{f,g\}$. Indeed in
\cite[pp.~149--150, clause~(ii) after (1.3)]{Kato86} one passes to
the completion; the edge map places the character on the residue
field and its coefficient map is the preceding Milnor boundary
over the maximal unramified extension. All signs disappear
modulo two. Thus for $c\in\Br(\kappa)[2]$ with unramified lift
$\iota(c)$ the following hold (as also in the prime-to-residue-characteristic
case above):
\[
 \textup{($\ast$)}\qquad
 \partial(\iota(c)\cup(\pi))=c,\qquad
 \partial(\iota(c)\cup(u))=0
\]
for units $u$: write $c$ as a sum of Artin--Schreier characters
paired with elements of $\kappa^\times$, lifting the latter to
units. These generators of degree three show compatibility with
unramified restriction. Passing to the filtered union gives the
same result at a flag, by continuity of finite Galois cohomology
upstairs and of the Brauer group and its $2$-torsion downstairs.

Filtration zero gives the same decomposition and detection as
above \cite[Proposition~2.6 and (2.3)]{BN-wild}, by these symbol
formulas (the summands have order dividing two by injectivity
of the map $\lambda_\pi$ of \cite[(2.3)]{BN-wild}, also on passing to the direct limit).
For a class $\alpha$ of positive conductor $n$ the refined conductor
in $\pi$ coordinates is $(0,\tau)$ with $0\ne\tau\in\Omega^1_\kappa$,
since $\Omega^2_\kappa=0$. Here the conductor and refinement are those of the class on
the flag field itself, a henselian discrete valuation field for
its first valuation. No limit rule for refined conductors is
needed: for a wild class from $L_Y^h$ first apply the finite-stage
persistence argument below, then classify and test the resulting
nonzero class at the flag in its own right.
At a flag, specialize the variable $T$ of
\cite[(2.10), Definition~2.14, Lemmas~2.12--2.13]{BN-wild} to an integral $a$.
The image of $\alpha\cup(1+\pi^n a)$ in degree three with
$\Q/\Z(2)$ coefficients is $\lambda_\pi(0,[\bar a\tau])$,
with brackets denoting the differential symbol.

Choose $\bar a$ with nonzero symbol: the differential space is
a line, and $[b\,d\log c]$ represents the Artin--Schreier
character of $b$ paired with $c$, which can have nonzero
invariant. Injectivity of $\lambda_\pi$ in these coefficients
gives nonvanishing already for the original finite cup.

Finally at every finite unramified stage from $Y$ the same
$\pi$ works. In \cite[Lemma~2.16]{BN-wild} the ramification
index and the uniformizer ratio are both one, so the pair
$(0,\tau)$ pulls back and stays nonzero by separability of
the residue extension. A class vanishing in the union would
vanish at a finite stage. This proves the persistence in (b).
\end{proof}

\begin{lemma}\label{prop:ct-flag-disjoint}
For $L'$ as in \cref{lem:ct-flag-cup}, $\eta_{L'}=0$ or $\zeta_{L'}=0$, and if
both vanish then $h_{L'}=0$.
\end{lemma}

\begin{proof}
The argument follows that of \cref{prop:co-flag}(b) for odd $p$.
An algebraic (we may assume finite) extension of $L$ splitting $\beta$ splits $\eta,\zeta$: above
$Q\in U$ both vanish, as invariants multiply by local degrees, so Lichtenbaum's criterion on an open curve
\cite[Remark~10.5.7(2)]{CTS21} applies. Let $A$ of degree four represent $\beta$.
Put $A'=A_{L'}$, of exponent dividing two. As $e_3(q_\beta-tq_\beta)=\beta\cup(t)$ and twelve-dimensional forms in $I^4$ are hyperbolic
(Arason--Pfister \cite[Theorem~23.7]{EKM08}), $\ker(\beta_{L'}\cup-)$ is the group of similarity factors of $q_\beta$, so it is
$L'^{\times2}\operatorname{Nrd}(A'^\times)$ \cite[Proposition~(16.6)]{KMRT98}; compare \cite[Proposition~2.1]{HuWu}.
Write $A'=M_n(D_0)$ with $D_0$ a division algebra; by Gaussian elimination
$\operatorname{Nrd}(A'^\times)=\operatorname{Nrd}(D_0^\times)$, and each $x\in D_0^\times$ lies in a
maximal subfield $M_0$ of $D_0$, with $\operatorname{Nrd}(x)=N_{M_0/L'}(x)$; such $M_0$ is algebraic over
$L$.
Reduced norms are generated by norms from
maximal subfields of $D_0$, which split $\beta$, hence $\eta$; so the functional $\eta_{L'}\cup-$ on
$L'^\times/L'^{\times2}$, valued in $H^3(L',\Z/2(2))=\F_2$, vanishes on $\ker(\beta_{L'}\cup-)$,
is $0$ or $\beta_{L'}\cup-$, and \cref{lem:ct-flag-cup}(a) gives $\eta_{L'}\in
\{0,\beta_{L'}\}$. If $\eta_{L'}=\zeta_{L'}=0$, all three Albert forms are hyperbolic.
\end{proof}

For a flag with $Y$ vertical the \emph{final residue} of $h$ is defined to be the invariant at $x$ of
$\partial_Yh$; for $Y$ the closure of $P$ it is $\inv_{K(P)}\partial_Ph$. If it is nonzero,
exactly one of $\eta,\zeta$ survives in $L_{Y,x}$ (\cref{prop:ct-flag-disjoint},
\cref{lem:ct-flag-cup}(b)), the \emph{surviving class}. Let $\epsilon(Y,x)$ be the final residue if
$\eta_{L_{Y,x}}\ne0$, and $0$ otherwise.

\begin{lemma}\label{lem:ct-vertical}
For a smooth vertical component $Y$ of a regular proper flat model, $\sum_{x\in Y}\epsilon(Y,x)=0$.
\end{lemma}

\begin{proof}
If $\eta$ or $\zeta$ is wild at $Y$, the other vanishes at all flags on $Y$; use reciprocity
for $\partial_Yh$. Otherwise both are $b+(\chi,\pi)$ over $L_Y^h$, with at most one
$\chi\ne0$, since two nontrivial quadratic characters of $\kappa(Y)$ are both nonzero at some
point (Chebotarev). Exchanging the roles of $\eta$ and $\zeta$ by reciprocity if needed, let $\zeta=c$,
$\eta=(\chi,\pi)+b$, with $b,c$ unramified quaternion classes, and take $Q_\eta=N_{(\chi,\pi)}-N_b$,
$Q_\beta=N_{(\chi,\pi)}-N_{b+c}$, $Q_\zeta=-N_c$ in the Witt group. Write $b=(\chi',f)$,
$c=(\chi',g)$ with one unramified character $\chi'$ of norm form $N$ and units $f,g$: over
$\kappa(Y)$ choose by weak approximation a quadratic character $\bar\chi'$ nontrivial at every place
where $\bar b$ or $\bar c$ has nonzero invariant; restriction to the extension it cuts out
multiplies each such invariant by two, so both classes split there (Brauer--Hasse--Noether), and
the relative Brauer group of this cyclic extension gives $\bar b=(\bar\chi',\bar f)$,
$\bar c=(\bar\chi',\bar g)$; lift $\bar f,\bar g$ to units and $\bar\chi'$ to an unramified
character over $L_Y^h$. Then the difference $Q_\beta-Q_\eta-Q_\zeta=N\otimes\langle1,-f\rangle\otimes
\langle1,-g\rangle$ has invariant $b\cup(g)$, which has zero residue, hence vanishes
(\cref{lem:ct-flag-cup}(b), or the residue sequence if $\ell\ne2$). So $q_\delta\simeq
t_\delta Q_\delta$ gives $h=\eta\cup(t_\beta/t_\eta)+\zeta\cup(t_\beta/t_\zeta)$ over $L_Y^h$.
Where $\zeta$ survives, the final residue is $v_Y(t_\beta/t_\zeta)\inv_x\bar c$ by ($\ast$) in the proof of \cref{lem:ct-flag-cup}, and elsewhere $\inv_x\bar c=0$; these sum to zero by reciprocity for
$\bar c$, and we subtract from reciprocity for $\partial_Yh$.
\end{proof}

Consider a sequence of point blowups of a regular proper flat model, each centred at a transverse
node of the current model and each centre on the previous exceptional curve. Let $x,y$ define the
two divisors at the first centre, with local ring $\mathcal R$ and residue field $l$. At later nodes
the divisors are $u=0$, $v=0$ with $x=u^{a_1}v^{b_1}$, $y=u^{a_2}v^{b_2}$, where $(a,b)$ starts at
the standard basis and becomes $(a,a+b)$ or $(a+b,b)$; so $\det(a,b)=1$ and the residue field stays
$l$. The two flags order $X^m=x^{m_1}y^{m_2}$ lexicographically by $(a\cdot m,b\cdot m)$, resp.\
$(b\cdot m,a\cdot m)$. The cones spanned by $a,b$ shrink to a ray, whose slope is called the
\emph{limiting slope} of the sequence (compare the monomial and irrational valuations of
\cite[\S\S1.5.2, 1.5.4]{FJ04}). A property holds at \emph{late nodes} if it holds at all nodes of
the sequence from some point on.

\begin{lemma}\label{lem:ct-path}
Let $\mathcal C$ be a regular proper flat model on which the reduced special fibre and the
closures of the $P$ with $\partial_Ph\ne0$ form a strict normal crossings divisor, these
closures disjoint \cite[Tags~0BGP, 0BI8, 0BIC]{Stacks}. (a) On $\mathcal C$ and its blowups in closed points, the final residues of $h$ at each
closed point sum to zero. (b) If \eqref{eq:ct-partial} fails there is an infinite
sequence of point blowups, each centred at a transverse node of the current model where the two
divisors carry nonzero final residues of different surviving classes, each centre on the previous exceptional
curve. (c) The limiting slope of such a sequence is irrational.
\end{lemma}

\begin{proof}
(a) This is the vanishing of the composite in Kato's complex $C^{1,0}_{2,\mathcal C}$
\cite[Proposition~1.7]{Kato86}; its condition \cite[(1.1)]{Kato86} holds as closed points have finite residue
fields. (b) If at each closed point the nonzero final residues have one surviving class, the sum of
$\epsilon$ at each point is $0$ or the full sum, zero by (a); summing over points and removing
vertical sums (\cref{lem:ct-vertical}) gives \eqref{eq:ct-partial}. So some point, on two
transverse divisors, carries different surviving classes. Blow it up: residues and surviving classes on strict
transforms are unchanged, and by (a) the exceptional curve has nonzero final residues exactly at
its two new nodes; if at each new node both divisors carried the same surviving class, the surviving classes on the
exceptional curve would be those of the two strict transforms, one $\eta$ and one $\zeta$, and the
exceptional curve would carry exactly one nonzero residue with surviving class $\eta$, contrary to
\cref{lem:ct-vertical}. So one new node carries different surviving classes. Iterate.
(c) Each
nonzero $f\in\mathcal R$ has a finite expansion $f=\sum_{m\in\mathcal S}c_mX^m$, $c_m\in
\mathcal R^\times$ \textup{($\ast\ast$)}, with distinct exponents (expand in the completion via $\operatorname{gr}\mathcal R=l[\bar
x,\bar y]$, keep minimal exponents, descend by faithful flatness, as in the expansion before
\cref{prop:co-two-flags}), whose minimum in either flag
is unique as $\det(a,b)=1$. The rest parallels \cref{prop:co-two-flags}(i). If the slope were rational, one vector, say $a$, would eventually be
fixed. Let $E$ be the component with vector $a$, $z$ the node where $a$ becomes fixed and $b_0$ the other
vector there. Later nodes lie on the strict transforms of $E$ over $z$, the other vector at the
$j$th is $b_0+ja$, and the flag along $E$ is always the rank-two valuation $\nu$ of $(E,z)$,
ordering exponents by $(a\cdot m,b_0\cdot m)$. The flag $\nu_j$ along the other divisor orders them
by $((b_0+ja)\cdot m,a\cdot m)$, which on a finite set of exponents agrees with $\nu$ for $j$
large, as distinct exponents differ in $a\cdot m$ or in $b_0\cdot m$. All these valuations are
centred on the closed point of $\mathcal R$ with residue field $l$; so units of $\mathcal R$ have
value $0$ and residue their image in $l$, and by ($\ast\ast$) a quotient $g_1/g_2$, $g_1,g_2\in\mathcal R$,
is integral for a flag if and only if the least exponent of $g_1$ is not below that of $g_2$, and then its
residue is the quotient of their coefficients in $l$ if these exponents coincide and $0$
otherwise. Let a class $\alpha$ vanish in $L_{E,z}$. As the henselization of $\mathcal O_\nu$ is
the colimit of its standard étale neighbourhoods with trivial residue extension \cite[Theorem~18.4.6(ii), (18.6.4)--(18.6.5)]{EGAIV4}, $\alpha$ vanishes in some $L(\theta)$, $\theta$ a root of a monic irreducible
$F\in\mathcal O_\nu[X]$ whose reduction $\bar F\in l[X]$ has the residue $\bar\theta$ of $\theta$ as a simple root (replace a polynomial with these properties by the minimal polynomial of $\theta$, whose reduction divides it). Expand
the numerators and a common denominator of the coefficients of $F$ by ($\ast\ast$). At late nodes
$\nu_j$ orders the finitely many exponents occurring as $\nu$ does, so $F$ is $\nu_j$-integral
with reduction $\bar F$, Hensel's lemma in the henselian field of $\nu_j$ embeds $L(\theta)$
there over $L$, and $\alpha$ vanishes at both flags of every late
node.
Apply this to whichever of $\eta,\zeta$ vanishes at the fixed flag.
\end{proof}

\begin{lemma}\label{lem:ct-irrational}
Along a sequence as in \cref{lem:ct-path}(b) with irrational limiting slope, a
fixed class of $\Br(L)[2]$ vanishes in both flag fields at all late nodes or in neither.
\end{lemma}

\begin{proof}
The steps correspond to \cref{lem:co-top-units} and the proof of \cref{prop:co-two-flags}(ii) for
odd $p$, with $\{z,z\}=\{-1,z\}$ in place of the vanishing of repeated entries.
Restart at a node with both divisors vertical, keeping $x,y,\mathcal R,l$. Let $w(m)$ be the
pairing of $m\in\Z^2$ with a positive vector on the limiting ray; it is injective, and positive
weight means eventually positive value for both first valuations. By ($\ast\ast$)
each $f\in L^\times$ has a leading monomial of least weight, with coefficient in $l^\times$,
which is its leading term at both late flags. Braces are mod-two symbols, which generate
$H^2(L,\Z/2)$ (Merkurjev--Suslin \cite[Theorem~11.5]{MS82}). If $\ell\ne2$, entries of a fixed symbol are eventually monomials times lifted
constants modulo squares (Hensel), and for $d$ lifting a nonsquare of $l$ the symbols
$\{d,x\},\{d,y\},\{x,y\}$ form a basis at either late flag (residue sequence twice), with the
same coordinates.
Let $\ell=2$, $e=w(2)$. Entries $1+a$ with $w(a)>2e$ are eventually squares. A \emph{composite unit} has first valuation zero and first
residue of second valuation zero. For fixed $t$ of weight zero
this holds at late flags, with final residue $\bar t\in l^\times$.
The character of $1+4t$ is unramified for the composite
valuation: use $X^2+X-t$, whose reduction is separable. Its
last character is the Artin--Schreier class of $\bar t$. The
cup of this character upstairs with any composite unit is
zero: such a unit is a norm from the unramified quadratic
algebra by surjectivity of the norm over the finite last
residue field and Hensel lifting on the smooth unit norm fibre.
In $\{1+4t,x,y\}$ express $x,y$ in an adapted pair of parameters
(first uniformizer, then a unit lifting a second uniformizer).
Unit factors for the composite valuation disappear, as do the
repeated terms by $\{q,q\}=\{q,-1\}$. The remaining coefficient
is the determinant of the monomial change, one modulo two.
The first residue is the last character lifted and paired
with the second uniformizer, so
$\{1+4t,x,y\}=\operatorname{Tr}_{l/\F_2}(\bar t)$
by \cref{lem:ct-flag-cup} and local reciprocity.
At every late flag a fixed class equals $\mathfrak d\{x,y\}+\sum\{1+cX^m,X^n\}$ with
$\mathfrak d\in\F_2$, $m,n\in\Z^2$, $0<w(m)\le2e$ and $c$ square units of $\mathcal R$: factor entries via
($\ast\ast$) into monomials, square units ($l$ is perfect) and principal units;
factor principal units into finitely many $1+cX^m$ by dividing out the least-weight term
repeatedly (the semigroup of the exponents has finitely many elements below $2e$, all generators
having positive weight); use $\{z,z\}=\{-1,z\}$, $-1=1-2$, and for two principal units
$\{1+A,1+B\}=\{1-AB,\,A(1+A)(1+B)\}$ (Steinberg), refactoring $1-AB$, of depth at least the sum
of depths, until it is a square.
\emph{Detection.} If $\mathfrak d=1$, cup with $1+4t$, $\operatorname{Tr}\bar t=1$. Otherwise the terms of
least depth $w(m)$ ($m$ is unique) combine into at most one symbol $\{1+c_iX^m,x_i\}$ per
parameter, $\bar c_i=\lambda_i=\sum_j(n_{j,i}\bmod2)\bar c_j$, up to deeper terms that are
retained: $\prod_j(1+c_jX^m)^{n_{j,i}\bmod2}$ is $1+C_iX^m$ plus terms of depth at least $2w(m)$, with $\bar C_i=\lambda_i$; take $c_i$ a square unit of $\mathcal R$ lifting
$\lambda_i$ ($c_i=0$ if $\lambda_i=0$), divide by $1+c_iX^m$, and refactor the quotient as above.
As $C_i-c_i\in(x,y)$, its depth exceeds $w(m)$ by at least $\min\{w(x),w(y),w(m)\}$. If
$\lambda=0$ pass on. If $w(m)=2e$, write $1+c_iX^m=1+4t$ with $t$ of weight zero, so
$\bar t=\overline{c_iX^m/4}$; a nonzero trace of $\bar t$ is detected by the cup with the other
parameter, and if $\operatorname{Tr}\bar t=0$, then $X^2+X-\bar t$ has a simple root in $l$, which
lifts by Hensel to a root $\rho$ of $X^2+X-t$, so $1+4t=(1+2\rho)^2$ and the symbol vanishes.
If $m=2m'$ with $w(m)<2e$, divide by $(1+\sqrt c\,X^{m'})^2$, moving the term to depth
$e+w(m)/2$. If $\lambda$ is proportional to $m\bmod2$, the term vanishes by
$\{1+cX^m,-cX^m\}=0$ up to the deeper $\{1+cX^m,-1\}$. Otherwise cup with $1+4uX^{-m}$: deeper
terms give squares $1-AB$, and the leading ones give $\operatorname{Tr}(\bar c\bar u)\det(m,n)$,
in total $\operatorname{Tr}(\bar u(m_1\bar c_2-m_2\bar c_1))$ with $m_1\bar c_2\ne m_2\bar c_1$;
choose $\bar u$ by trace duality.
\emph{Termination.} Let $\varepsilon>0$ be less than half of $e$, of each parameter weight and
of the least initial depth. A step at exponent $m$ creates depths $\ge w(m)+\varepsilon$, except
the even step, whose error $-2\sqrt c\,X^{m'}/(1+\sqrt c\,X^{m'})^2$ starts at depth
$e+w(m)/2$; runs of these, $m\mapsto d_2+m/2$ with $d_2$ the exponent of $2$, halve the nonzero
integral vector $2d_2-m$, so they stop. By K\"onig's lemma the process is finite, and one late
stage serves for all tests used.
\end{proof}

\begin{proof}[Proof of \cref{thm:ct-partial}]
The first assertions are \cref{prop:ct-flag-disjoint} for $L_P^h$. If
\eqref{eq:ct-partial} failed, \cref{lem:ct-path} would give mismatched nodes, with $\eta$
surviving at exactly one flag, along a path of irrational slope, which
\cref{lem:ct-irrational} excludes.
\end{proof}

\subsection{The marked determinant}\label{sec:ct-marked}

Let $K$ be a field, $C/K$ a curve, $H$ a reduced divisor (possibly empty), $U=C\smallsetminus H$,
$\beta\in\Br(U)[2]$, $u_P=\partial_P\beta\in K(P)^\times/K(P)^{\times2}$ (possibly trivial; also
a representative), and $\mathscr X=\sqrt[2]{(C,H)}$ with tautological line $\mathcal I$,
$\mathcal I^2=\OO(H)$. Lifts and normalized lifts of $\beta$, and chart characters at the points
of $H$, are as in \cref{ssec:conventions} with $p=2$: a lift is a class in $H^2(\mathscr X,\mu_2)$
with Brauer image $\beta$ on $U$, normalized if it vanishes on each geometric residual gerbe
$B\mu_2$. What changes for $p=2$ is that cup squares need not vanish: the square $a^2$ of a chart
character $a$ is nonzero on the geometric residual gerbe (the summand $\F_2a^2$ in the proof of
\cref{lem:ct-lift}), so, unlike in \cref{lem:co-lift-unique}(b), cups of characters need not be
normalized; \cref{lem:ct-lift} gives the local form of a normalized lift.

\begin{definition}\label{def:ct-tests}
Let $K$ be finite over $\Q_\ell$. An element $\eta\in\Br(U)[2]$ is called a \emph{test} if it vanishes at every closed
point of $U$ where $\beta$ does. For $r=(r_P)$, $r_P\in K(P)^\times$, put
$B_r(\eta)=\sum_{P\in H,\ \partial_P\eta\ne0}\operatorname{Tr}_{K(P)/K,*}(\langle
r_P\rangle N_{u_P})\in W(K)$, and let \textup{(W)}, the \emph{Witt condition}, be the condition
\begin{equation}\label{eq:ct-W}
  B_r(\eta)=0\ \text{ in }W(K)\quad\text{for all tests }\eta.\tag{W}
\end{equation}
\end{definition}

This test differs from that of \cref{sec:co-kato}. There a test is a class on the curve carrying
$\gamma$ (in \cref{sec:co-local}, the cover $Z$), checked against the divisor of a determinant
(\cref{prop:co-test}); here it is a class on $U\subset C$ for $\beta$, checked through the Witt
classes $B_r(\eta)$ at the points of $H$.

For a test $\eta$, the classes $\eta,\beta+\eta$ are as in \cref{sec:ct-partial}, so at $P\in H$ a test is $0$ or
$\beta$ over $L_P^h$ and a nonzero $\partial_P\eta$ is $u_P$ (\cref{thm:ct-partial}). For a
lift $\mathscr G$, a twisted bundle $\mathcal F$ of rank four is called \emph{balanced} if at each
geometric point of $H$ both inertia eigenspaces have dimension two; then $\det\mathcal F$
descends to $C$. Let $D=\omega_C(H)$, framed along $H$ by the residue.

\begin{definition}\label{def:ct-marked}
The \emph{marked determinant condition} for $r$ asks for a balanced $\mathcal F$, an isomorphism
$\det\mathcal F=D$, and at each $P\in H$ an alternating pairing $\phi_P$ with trivial values on
$\mathcal F$ restricted to the residual stack at $P$, with
\begin{equation}\label{eq:ct-pfaff-value}
  \operatorname{Pf}(\phi_P)=\phi_P\wedge\phi_P/2=r_P\quad\text{in }D^{-1}|_P\text{ (dual frame)}.
\end{equation}
\end{definition}

\begin{lemma}\label{lem:ct-lift}
(a) A normalized lift $\mathscr G$ exists; after choosing a frame at $P\in H$ the residual stack of $\mathscr X$
is $B\mu_2$ over $K(P)$ with chart character $a$, and $\mathscr G$ is $B_P+u_Pa$ there, $B_P\in
H^2(K(P),\mu_2)$, also on the completed root trait. (b) If $H\ne\varnothing$, a normalized
lift has zero geometric class. (c) On a geometric twisted four-space at $P$, the descent action exchanges the two
inertia labels by exactly the character $u_P$.
\end{lemma}

\begin{proof}
(a) Start with a Kummer lift on $U$. For the reduced residual
divisor of the root stack use the localization sequence with
purity: étale locally this is purity for a smooth divisor on
the chart, and the purity isomorphism descends on the chart
nerve. By excision the obstruction with supports may be tested
over the henselian traits at the markings, retaining their
residual stacks. Indeed the supports groups identify by purity
with cohomology of those same stacks with shift two and twist
$-1$.

On the henselian puncture at $P$ write the class as an
unramified term plus $(\tilde u_P)\cup(t)$ by the residue
sequence, with $t$ a parameter and $\tilde u_P$ a unit lifting
$u_P$. In the root chart $z^2=t$ modulo the sign on $z$,
$(t)$ extends as the class $a$ of the chart torsor; the other
terms extend from the trait. Hence the obstruction vanishes.
On the residual $B\mu_2$ the splitting furnished by the chart
gives
\[
 H^2(B\mu_2,\mu_2)
 =H^2(K(P),\mu_2)\oplus H^1(K(P),\F_2)a\oplus\F_2a^2
\]
by the cohomology of the product with the order-two group.
This also computes the completed root trait by henselian
invariance on every term of the chart nerve.
The Kummer class of $\OO(P/2)$ has last coordinate one at $P$
(the sign character has no square root as a character over
the geometric point) and zero at the other markings.
Subtract such classes to kill the last coordinates. Now the
local expression is $B_P+u_Pa$, since on the puncture
$a=(t)$ and the middle coefficient must give the residue.

(b) Over $\bar K$, when
$H\ne\varnothing$, $H^2(U_{\bar K},\mu_2)=0$: the Brauer group
vanishes by Tsen and $\Pic(U_{\bar K})$ is a quotient of the
divisible $\Pic^0(C_{\bar K})$, since one removed geometric
point suffices to adjust degrees. Localization writes a class
trivial there as a sum of the Gysin classes of the geometric
residual divisors, the Kummer classes of their divisor lines.
The geometric restrictions just computed detect every
coefficient separately, so normalization makes the sum zero.

(c) Use pairs $(\sigma,i),(\tau,j)$ in
$G_{K(P)}\times\Z/2$. Besides the base cocycle the factor
set is $(-1)^{u_P(\sigma)j}$. The lifted inertia generator
squares to one. Comparing its two orders of composition with
a lift of $\sigma$ gives the sign $(-1)^{u_P(\sigma)}$;
thus precisely this character permutes the two eigenspaces.
\end{proof}

\begin{lemma}\label{lem:ct-balanced}
If $K$ is finite over $\Q_\ell$ and $\mathscr G$ is normalized, a balanced twisted bundle of rank
four exists.
\end{lemma}

\begin{proof}
At $P\in H$ take a $B_P$-twisted two-space on each block if $u_P$ is trivial, and otherwise the
induction from $K(P)(\sqrt{u_P})$ of a $B_P$-twisted two-space with opposite inertia signs on the
summands ($\ind B_P\le2$); on the completed chart $[\Spec K(P)[[z]]/\mu_2]$ twisted bundles are
constant (Nakayama). Glue a generic twisted four-space (it exists, as $\ind\beta\mid4$; see
\cref{sec:ct-partial}), constant lattices
at points of $U$ and these local models (Morita theory and Beauville--Laszlo gluing \cite{BL95}).
\end{proof}

\begin{lemma}\label{lem:ct-dual}
Let $K$ be finite over $\Q_\ell$ and $\Pic(C,H)$ the group of lines with a basis along $H$
(generated by framed divisors on $U$ modulo $\divisor f$, $f|_H=1$). The map
$\eta\mapsto(\sum n_QQ\mapsto\sum n_Q\inv_{K(Q)}\eta(Q))$ is a well-defined surjection
$\Br(U)[2]\to(\Pic(C,H)/2)^\vee$.
\end{lemma}

\begin{proof}
It is well defined by reciprocity for $\eta\cup(f)$, which has no residue on $H$ as $f$ is a square in each $K(P)[[t]]$, with $t$ a uniformizer at $P$. For surjectivity, a functional on the
framings is given by residues $a_P$ via the Hilbert pairings; the residue tuple $(a_P)$ comes
from $\Br(U)[2]$ since its Gysin obstruction pairs to zero with $H^1(C,\mu_2)$ (Poincaré--Tate
duality): a class $\chi\in H^1(C,\mu_2)$ is a line $\mathcal L$ with
$\tau\colon\mathcal L^{\otimes2}\cong\OO$, and for bases $e_P$ of $\mathcal L|_P$ the double of the
framed line $(\mathcal L,(e_P))$ is, via $\tau$, the trivial line framed by
$c_P=\tau(e_P\otimes e_P)$, a representative of $\chi(P)$; as the functional kills
$2\Pic(C,H)$, $\sum_P\inv(a_P\cup\chi(P))=0$; and the rest, on $\Pic(C)/2$, is evaluation by a class of $\Br(C)[2]$ by Lichtenbaum
duality \cite[Theorem~4]{Lichtenbaum69}. For the duality on open curves, compare
\cite[Theorem~3.5]{SvH}.
\end{proof}

Now let $K$ be finite over $\Q_\ell$, $\mathscr G$ normalized, $\mathcal F$ balanced, and
$\phi_P$ nondegenerate with arbitrary Pfaffians. Choose a
rational section $g$ of $(\det\mathcal F)^{-1}$ with $g(P)=\operatorname{Pf}(\phi_P)$ and a
rational differential $\omega$ with simple poles of residue $r_P^{-1}$ at $H$. Then
$\Xi=\divisor(g)+\divisor(\omega)+H$ is supported in $U$ and represents in $\Pic(C,H)$ the line
$\Delta=(\det\mathcal F)^{-1}\otimes D$ framed by $\operatorname{Pf}(\phi_P)/r_P$; so
$[\Xi]=0$ if and only if \eqref{eq:ct-pfaff-value} holds for some $\det\mathcal F\cong D$.

\begin{proposition}\label{prop:ct-error}
For every test $\eta$ we have $B_r(\eta)\in I^2(K)$ and
$\eta(\Xi)=\inv_Ke_2(B_r(\eta))$; in particular the right side is linear in $\eta$.
\end{proposition}

\begin{proof}
The Pfaffian form on $\bigwedge^2\mathcal F^\vee$ divided by $g$ is an Albert form $q_\beta$ for
$\beta$. For a form $q$ over $K(C)$, $R_Q(q)$ is its second residue with respect to $\omega$ (an
entry $a$ with $a\omega=t^mb(t)dt$, $b$ a unit, gives $\langle b(0)\rangle$ if $m$ is odd). Witt reciprocity $\sum_Q\operatorname{Tr}_*R_Q(q)=0$ is the residue
theorem of Geyer--Harder--Knebusch--Scharlau \cite{GHKS70}. At $Q\in U$, $R_Q(q_\beta)$ is
zero or similar to the norm form of $\beta(Q)$ as $\ord_Q\Xi$ is even or odd, so
$e_2R_Q(q_\beta)=\ord_Q\Xi\cdot\beta(Q)$; transfer induces corestriction on $I^2/I^3$. At $P\in
H$, $R_P(q_\beta)=\langle r_P\rangle N_{u_P}$: on the completed chart only the invariant rank-two
part contributes (the sign part acquires a factor $t$); its null lines $\bigwedge^2\mathcal F_\pm^\vee$ are exchanged by
$u_P$ (\cref{lem:ct-lift}(c)), so divided by $g(P)$ it has discriminant $u_P$ and
represents $1$ (by $\phi_P$), and $\omega$ contributes $r_P^{-1}$.
Let $\eta$ be a test, $\zeta=\beta+\eta$. By \cref{thm:ct-partial} and approximation of
scales, choose $q_\eta,q_\zeta$ whose nonzero member equals $q_\beta$ over $L_P^h$, $P\in H$;
then $h=0$ there, and $R_P(q_\eta)$ is $\langle r_P\rangle N_{u_P}$ or $0$ as
$\partial_P\eta\ne0$ or not. At $Q\in U$ with $\eta(Q)\ne0$ (equivalently $\eta|_{L_Q^h}\ne0$),
$\zeta(Q)=0$, $q_\beta,q_\eta$ are locally multiples of one quaternion norm form and
$\inv\partial_Qh=\inv e_2R_Q(q_\beta)-\inv e_2R_Q(q_\eta)$; if $\eta(Q)=0$, $R_Q(q_\eta)=0$.
So \cref{thm:ct-partial} gives $\eta(\Xi)=\sum_{\eta(Q)\ne0}\inv
e_2R_Q(q_\beta)=\sum_{Q\in U}\inv e_2R_Q(q_\eta)$, and by Witt reciprocity
$\sum_{Q\in U}\operatorname{Tr}_*R_Q(q_\eta)=-B_r(\eta)$, which thus lies in $I^2(K)$. As
$I^3(K)=0$, $e_2$ is injective on $I^2(K)$.
\end{proof}

\begin{proposition}\label{prop:ct-marked}
For $K$ finite over $\Q_\ell$ and $\mathscr G$ normalized, \eqref{eq:ct-W} holds if and only if
the marked determinant condition (\cref{def:ct-marked}) holds for $r$.
\end{proposition}

\begin{proof}
If the condition holds, $[\Xi]=0$ for that bundle and \cref{prop:ct-error} gives (W).
Under (W), with $\Xi$ formed from a balanced $\mathcal F$
(\cref{lem:ct-balanced}) and nondegenerate $\phi_P$ (on the invariant pairings at $P$ the
Pfaffian is a nondegenerate binary form, see the proof of \cref{prop:ct-error}, so it
takes nonzero values), every test kills $[\Xi]$; by \cref{lem:ct-dual} the tests give exactly the
functionals vanishing on splitting points of $\beta$, so, by duality in the
$\F_2$-vector space $\Pic(C,H)/2$ and as each class of $\Pic(C,H)$ is represented by a divisor
on $U$ with trivial frames (move the frames by a rational function with the given values on $H$), $\Delta$ is represented by splitting
points of $\beta$ in $U$ plus even multiples of points. An elementary modification
along a simple twisted fibre at a point of $U$ (of dimension one at a splitting point, two
otherwise) changes $\det\mathcal F$ by minus the point, resp.\ its double, and keeps the frames
at $H$; for positive coefficients modify the dual.
\end{proof}

\subsection{Two Pfaffians and the spectral cover}\label{sec:ct-spectral}

Let $K$ be finite over $\Q_\ell$, $\mathscr G$ normalized, (W) hold, and $\mathcal F$,
$\det\mathcal F=D$, $\phi_P$ satisfy \eqref{eq:ct-pfaff-value}. Fix frames along $H$ for an ample
line and for $\OO(H)$, let $s$ be the section of $\OO(H)$, and for powers $M,N_0$ of the ample
line put $N=N_0\mathcal I$, $A_0=MN_0/D$, $A=A_0\mathcal I=MN/D$.

\begin{proposition}\label{prop:ct-spectral}
Take $M$ and then $N_0$ sufficiently high powers of the ample line, in this order, the threshold
for $N_0$ depending on the choices made for $M$. For any prescribed $v_P\in K(P)^\times$ there
are alternating forms $\phi,\psi$ on $\mathcal F$ with values in $M,N$, with $\phi\wedge\psi=0$,
such that $T=\operatorname{Pf}(\phi)\in H^0(C,M^2/D)$ and $V=\operatorname{Pf}(\psi)\in
H^0(C,N_0^2(H)/D)$ have simple disjoint zero divisors and $T(P)=r_P$, $V(P)=v_P$ in the chosen
frames. The curve
\begin{equation}\label{eq:ct-spectral-curve}
  Z\colon\ \xi^2=-sTV,\qquad \xi\in A_0(H),
\end{equation}
is smooth, projective, and geometrically integral, with a morphism $\rho\colon Z\to\mathscr X$,
étale over $H$, whose composite with $\mathscr X\to C$ is the double cover ramified over $H$ and
the zeros of $T$ and $V$. There is a $\rho^*\mathscr G$-twisted bundle $E$ of rank two on $Z$
with $\rho_*E=\mathcal F$ and
\begin{equation}\label{eq:ct-detE}
  \det E=\rho^*(MA)(-R_T),
\end{equation}
where $R_T$ is the reduced ramification divisor above the zeros of $T$.
\end{proposition}

\begin{proof}
For $\phi$ use the $\phi_P$, now $M$-valued. As $N$ has sign inertia at $P$, the invariant
pairings for $\psi$ are the cross terms between the blocks, a four-space over $K(P)$ orthogonal
to $\phi_P$ on which the Pfaffian is a nondegenerate quaternary form, representing $v_P$ as
$u(K(P))=4$. Choose $\phi$ general with these values, $M$ large, so that $T$ has simple zeros and
$\phi$ vanishes nowhere.
Indeed, the $\phi$ with the values $\phi_P$ form an affine space $\Phi$, a translate of
$H^0(\mathscr X,\bigwedge^2\mathcal F^\vee\otimes\mathcal I^{-1}M)$, which for $M$ large is
nonempty and maps onto the first jets at every geometric point $x$ of $U$ (Serre vanishing for the
pushforward to $C$ twisted by $\OO(-2x)$, uniformly in $x$ as the degree is fixed). In local
frames near $x$, $T=q(\phi)$ with $q$ the Pfaffian, a nondegenerate quadratic form in six variables,
so $T$ has a multiple zero at $x$ if and only if $q(\phi(x))=0=b_q(\phi(x),\phi'(x))$, $b_q$ the
polar form. First jets with $\phi(x)=0$ have codimension six, and those with $\phi(x)\ne0$,
$q(\phi(x))=0=b_q(\phi(x),\phi'(x))$ codimension two, as $b_q(\phi(x),-)\ne0$. So the pairs
$(\phi,x)$ with $\phi(x)=0$ or a multiple zero of $T$ at $x$ form a closed subset of
$\Phi\times U_{\bar K}$ of dimension at most $\dim\Phi-1$, whose image lies in a proper Zariski
closed subset of $\Phi$; at $P\in H$, $\phi_P\ne0$ and $T(P)=r_P\ne0$. The good $\phi$ thus form a
nonempty Zariski open subset of $\Phi$, which has $K$-points and is dense in the local
topology.
The kernel of $\phi\wedge-$
on $\bigwedge^2\mathcal F^\vee\otimes\mathcal I N_0$ is a bundle, on which the Pfaffian has rank
four at a zero of $T$ (its radical is the line of $\phi$); so for $N_0$ large we choose $\psi$ in
it with the values $v_P$, $V$ nonzero at the zeros of $T$ and with simple zeros elsewhere (a
multiple zero costs two conditions on free first jets), using invariants on the stack charts and
Serre vanishing.
The cover $y^2=-TV$, $y\in A$, of $\mathscr X$ is \eqref{eq:ct-spectral-curve}, with $\xi=zy$
on the chart at $H$, where $y$ is a unit and inertia swaps the sheets; so $Z$ is smooth, $\rho$ is
étale over $H$, and $Z$ is geometrically integral, since its branch is simple and nonempty. The endomorphism
$\theta=\operatorname{Pf}(\phi)\phi^{-1}\psi$ (Pfaffian adjoint) is $A$-valued, self-adjoint for
$\phi$, with $\theta^2=-TV$: where $TV\ne0$, $\operatorname{Pf}(\phi+t\psi)=T+t^2V$ shows that
$\phi^{-1}\psi$ has two orthogonal symplectic primary planes, on which it is scalar with square
$-V/T$. So $\mathcal F$ is a module over $\OO_{\mathscr X}\oplus A^{-1}$ with product $-TV$, that is,
$\mathcal F=\rho_*E$ with $E$ torsion free of rank two, hence locally free. By self-adjointness $(f,g)\mapsto(a\mapsto\phi(af,g))$ is an alternating form on $E$ with
values in $\rho^!M=\rho^*(MA)$, pushing forward to $\phi$ by finite duality, perfect over $H$.
Over a zero of $T$ lies one point of $Z$, of residue degree one; the cokernel of $E\to
E^\vee\otimes\rho^!M$ there has length $2m$, $m$ the order of the alternating coefficient, and
pushes forward to that of $\phi$, of length two. So $m=1$ and $\det E\to\rho^*(MA)$ has divisor
$R_T$.
\end{proof}

\begin{lemma}\label{lem:ct-norm-line}
Let $K$ be a local field of characteristic zero, including $\R$ and $\mathbf C$.
(a) Let $C'/K$ be a curve with a $\mu_2$-gerbe $\gamma_{C'}$ admitting a twisted bundle of
rank two with trivial determinant, and $B_0$ an ample line on $C'$. For every sufficiently large
$n$ put $\mathcal B=B_0^{2n}$, with chosen half $B_0^n$. Then a nonempty open subset, in the
local topology, of $H^0(C',\mathcal B^2)$ gives smooth double covers $\pi\colon Y\to C'$, $y^2=b$,
$y\in\mathcal B$, with nonempty simple branch and a $\pi^*\gamma_{C'}$-twisted line $\Lambda$ of trivial norm $\Nm_\pi\Lambda=\det(\pi_*\Lambda)\otimes\mathcal B$.
Conversely, a twisted line of trivial norm on such a cover gives a twisted bundle of rank two
with trivial determinant on $C'$. (b) In a smooth projective family of curves over a
$K$-scheme of finite type, with a $\mu_2$-gerbe and a line on the family, the existence of a
twisted bundle of rank two with that determinant is an open condition on $K$-points of the base,
in the local topology.
\end{lemma}

\begin{proof}
For a twisted line $\Lambda$ on $Y$ the norm of \cref{ssec:twisted-lines} is
$\Nm_\pi\Lambda=\det(\pi_*\Lambda)\otimes\mathcal B$, as $\det\pi_*\OO_Y=\mathcal B^{-1}$; $\Lambda\otimes\pi^*N$ has norm multiplied by $N^2$. If the norm is trivial,
$\pi_*\Lambda\otimes B_0^n$ has trivial determinant, which proves the converse in~(a). Given a twisted bundle $E$ of rank two with trivial determinant as in (a), put $E_0=E\otimes B_0^{-n}$.
Then $\det E_0=\mathcal B^{-1}$ and
$\operatorname{End}_0(E_0)=\operatorname{End}_0(E)$ is an
ordinary bundle. For large $n$, sections $\theta_0$ of its
tensor product with $\mathcal B$ give arbitrary first jets at
each geometric point. For $b=-\det\theta_0$, a double zero at
a given point costs at least two conditions: a nonzero
isotropic matrix and a tangent derivative, or a zero matrix
(three conditions), since the trace-zero determinant is a
nondegenerate ternary form. Thus some $K$-section has simple
zeros, nonempty by degree, as $K$ is infinite.

The cover is smooth and geometrically integral, since $b$ has
a simple zero. By Cayley--Hamilton $\theta_0$ makes $E_0$ a
module for the cover algebra. It is a twisted line there:
geometrically, locally trivialize the gerbe, and the matrix
has a cyclic vector at each point (distinct eigenvalues or a
nonzero nilpotent at a simple branch point). Lifting this
vector gives a free generator over the algebra by Nakayama
and equality of the underlying ranks. Its norm is trivial.

\emph{Openness.} In a family of such smooth covers $Y\to C'$
over $S$, with $C'$ possibly moving, suppose a twisted line
$\Lambda$ of trivial norm is given at $s_0\in S(K)$. First,
any ordinary line on that fibre of $Y$ extends after a pointed
étale base change. Write it by a divisor and work over the
henselization at $s_0$. For each closed point take the finite
étale local extension with its residue field (here one may
simply extend constants by that finite separable extension of
$K$). Lift the point to a section by smoothness and Hensel's
lemma, using étale coordinates \cite[Tag~054L]{Stacks}. The sections
descend to some pointed étale neighbourhood by finite presentation
\cite[Tag~01ZC]{Stacks}; their graphs are Cartier divisors on the
corresponding relative curves \cite[Tag~0B9D]{Stacks}.
Take the norm of each divisor line along the finite étale
base change, with the original multiplicity. On the original
fibre this gives precisely the initial line, since each lifted
point has the residue field of the chosen point and so pushes
forward with residue degree one.

On the fibre the gerbe on $Y$ identifies with the root gerbe
of the ordinary line $\Lambda^2$, since $\Lambda$ defines such
a map inducing the identity on the band. Extend $\Lambda^2$ as
above. Its Kummer class agrees with the given gerbe class on the
curve over the henselization: use proper base change on higher
direct images of $\mu_2$, henselian comparison on the base and
Leray \cite[Tags~095T, 09ZI]{Stacks}. By continuity this equality
holds over some pointed étale neighbourhood \cite[Tag~09YQ]{Stacks}.
Identify the gerbes there. The tautological root may differ
from $\Lambda$ on the original fibre by an ordinary line;
extend this difference too and adjust. This extends the
chosen twisted line; its norm is not yet fixed.

The norm has relative degree zero nearby. Choose a finite
flat relative divisor of degree $d>0$ on $C'$ after shrinking,
by a high relatively very ample section nonzero on the given
fibre. Take a $2d$th part $x$ of the norm class in the relative
Jacobian after pointed étale base change, using the point
zero over $s_0$ and étaleness of $[2d]$. Such neighbourhoods
lift all sufficiently close $K$-points by the local inverse
function theorem.
On each lifted fibre the descent obstruction (\cref{def:obstruction}) of $x$ is
killed by $d$ by \cref{lem:index-kernel}(i); thus $dx$ is
represented by an actual line, a half of the norm since actual
lines inject into rational Picard classes. Tensor by the inverse
of its pullback to correct the norm. Applying this to the
universal family over the simple-branch open proves (a).

For (b), subtract the gerbe of square roots of the prescribed
determinant, tensoring by the inverse tautological root to
reduce to trivial determinant. This is reversible: the tensor
product descends to the contracted product of the gerbes and
divides the determinant by the prescribed line. Choose a high
even power of a relatively ample line. Construct $b$ at the
point in question and extend the section locally by vanishing
and cohomology and base change. Restrict to the simple-branch
open, apply the family argument, push forward and tensor by
the chosen half as in (a), then reverse the gerbe adjustment.
\end{proof}

\begin{lemma}\label{prop:ct-local}
In the situation of \cref{prop:ct-spectral}, the pairs $(T,V)$ with
$T(P)=r_P$, $V(P)=v_P$ and simple disjoint zero divisors whose covers carry a
$\rho^*\mathscr G$-twisted bundle of rank two with determinant $\rho^*(MA)(-R_T)$ contain a
nonempty open set, in the local topology.
\end{lemma}

\begin{proof}
The curves \eqref{eq:ct-spectral-curve} form a smooth family over these pairs, carrying $R_T$
and \eqref{eq:ct-detE}; apply \cref{lem:ct-norm-line}(b) at the point of
\cref{prop:ct-spectral}.
\end{proof}

\subsection{Global marked values}\label{sec:ct-marked-values}

Now $k$ is a number field, $C/k$ a curve, $\beta\in\Br(k(C))[2]$, $H$ the reduced divisor where
$\beta$ has nonzero residue (so $\beta\in\Br(U)$ by purity), $K_P=k(P)$, $u_P\in K_P^\times$ a
representative of the residue, $\mathscr G$ a normalized lift as in \cref{lem:ct-lift}, and
$\mathcal I$, $D$, $s$ as in \cref{sec:ct-marked,sec:ct-spectral}; fix a very ample line $\mathcal A$ and frames along $H$. Each
$\mathscr G_{k_v}$ is a normalized lift of $\beta_{k_v}$, and the points $(P,w)$, $w\mid v$, of
$H_{k_v}$ with $u_P$ a square in $(K_P)_w$ have trivial residue character and no inertia-label exchange, though the continued Brauer value may be nonzero. For high powers $M,N_0$ of
$\mathcal A$ we seek
\begin{equation}\label{eq:ct-sections}
  T\in H^0(C,M^2/D),\ T(P)=r_P;\ \ V\in H^0(C,N_0^2(H)/D),\ V(P)=v_P,
\end{equation}
with $r_P,v_P\in K_P^\times$ and simple disjoint zero divisors, and, with $A_0=MN_0/D$,
$A=A_0\mathcal I$, a $\rho^*\mathscr G$-twisted bundle of rank two and determinant $D_Z$ at every
place, where
\begin{equation}\label{eq:ct-cover}
  Z\colon\xi^2=-sTV,\ \xi\in A_0(H);\quad\rho\colon Z\to\mathscr X;\quad
  D_Z=\rho^*(MA)(-R_T).
\end{equation}
At a real place, near a real point $(P,w)$ of $H$, $\beta=(u_P,t)+B$ with $B$ unramified, so the
value of $\beta$ on real points changes across $(P,w)$ exactly when $u_P<0$ at $w$. On each real circle, the two endpoints of each maximal arc on which
the value of $\beta$ is nonzero (continued across the points of $H$ where it does not change) are
called a \emph{pair}; the pairs partition the real points of $H$ at which the value of $\beta$
changes. A circle that is a single definite arc (defined below) has no endpoint pair; it is still subject to condition~2 below.

\begin{lemma}\label{lem:ct-marked-values}
There are $r_P\in K_P^\times$ such that \eqref{eq:ct-W} holds for $\beta_{k_v}$ at every finite
$v$, and at every real place the $r_P$ have opposite signs at the two points of each pair;
moreover the signs of $r_P$ at real places $w$ of $K_P$ with $u_P>0$ may be prescribed.
\end{lemma}

\begin{proof}
Let $S$ be a finite set of places containing the archimedean and dyadic places,
and the places over which $C$, $\mathcal A$ and the frames do not spread out smoothly with $H$
finite étale, the $u_P$ units and $\beta$ unramified off $H$; for each $J\subset H$ with
$d_J=\prod_{P\in J}\Nm_{K_P/k}u_P$ a nonsquare, add a place where it is a nonsquare (Chebotarev).
At $v$, let $I_v$ be the set of $i=(P,w)$, $w\mid v$, with $u_i=u_P$ a nonsquare in
$K_i=(K_P)_w$. At finite $v$ the residue supports of local tests form a subspace $\mathcal S_v\subset
\F_2^{I_v}$ (\cref{thm:ct-partial}); for $l\in \mathcal S_v$, $B_v(l)=\sum_{l_i=1}
\operatorname{Tr}_*N_{u_i}$ has square discriminant (reciprocity for a test of support $l$), and
$c_v(l)=\inv e_2B_v(l)$ is linear by \cref{prop:ct-error} with all $r_i=1$. At real $v$, $I_v$ is
the set of points where $\beta$ changes, $\mathcal S_v$ is spanned by the pairs, and $c_v$ is one on each
pair; at complex $v$, $\mathcal S_v=0$. Weighting the $i$th summand by $r_P$ changes $e_2$ by
$x_i=\inv_w(u_P,r_P)$; at real $w$, $x_i=1$ iff $r_P<0$ there. We solve
\begin{equation}\label{eq:ct-rows}
  \textstyle\sum_{i\in I_v}l_ix_i=c_v(l)\ \ (v\in S,\ l\in \mathcal S_v),\qquad
  \sum_wx_{P,w}=0\ \ (P\in H),
\end{equation}
with $x_{P,w}=0$ outside $S$ and where $u_P$ is a square; outside $S$, $c_v=0$, as $B_v(l)$ is
unimodular of even rank and square discriminant over a nondyadic field, hence hyperbolic. In a
linear relation among the rows let $J$ index the point rows occurring. At $v\in S$ the indicator
$l_{J,v}$ of $J$ is a sum of local rows, so lies in $\mathcal S_v$, and $d_J$ is a local square (positive
at real $v$, pairs giving two negative factors), hence a global square. So $\sum_{P\in
J}\operatorname{Tr}_*N_{u_P}\in I^2(k)$, with local invariants $c_v(l_{J,v})$ in $S$ and $0$
outside; their sum, the sum of the right sides, vanishes by reciprocity, and \eqref{eq:ct-rows}
is solvable. For each $P$ the $x_{P,w}$ sum to zero and have local degree two where nonzero, so
by Brauer--Hasse--Noether they are the invariants of some $(u_P,r_P)$; multiplying $r_P$ by a
norm prescribes the signs where $u_P>0$. At finite $v$ the invariant of $B_r(\eta)\in I^2(k_v)$
for a test of support $l$ is $c_v(l)+\sum l_ix_i=0$, which gives (W).
\end{proof}

At a real place call the points of $I_v$ \emph{active}, the other real points of $H$
\emph{inactive}. The components of the locus where $\beta$, continued
across inactive points, is nonzero are called \emph{definite arcs}; the components of the rest are called \emph{zero arcs}. Condition~1 is that at every active point
$-sTV$ (a section of a square line) is positive on the zero-arc side. Condition~2 is that on the definite
locus $-sTV>0$ only on small intervals between an inactive point and a nearby simple zero of $T$,
one per inactive point on the definite locus, and $V$ has no zeros there.

\begin{lemma}\label{lem:ct-real-sections}
The signs of $r_P$ at inactive points of definite arcs and of $v_P$ at real markings can be
chosen so that, for $M,N_0$ high, the pairs \eqref{eq:ct-sections} satisfying conditions~1 and~2
contain a nonempty open subset, in the local topology, of the affine spaces with values fixed on
$H$, meeting the Zariski open of pairs with simple disjoint zero divisors.
\end{lemma}

\begin{proof}
Orient each real circle and frame $D$ off $H$ by $\omega_{\mathrm{pos}}\otimes s$, $\omega_{\mathrm{pos}}$
positive. As $dt/t$ is the residue-one frame, $T$ has sign $\mp\operatorname{sgn}r_P$ just
before, resp.\ after, a marking. On a definite arc the marked signs at active ends are opposite
(\cref{lem:ct-marked-values}), so the interior signs agree; one zero of $T$ just after each
inactive point fixes the free signs there. Choose the sign of $V$ with $-sTV<0$ on definite arcs
off the small intervals (consistent, as sign changes come in pairs); this gives condition~1 and,
in the frame of \eqref{eq:ct-sections}, the signs of $v_P$, realized by weak approximation. On
zero arcs interpolate signs with simple disjoint zeros. Requiring one simple real zero near each chosen zero, none elsewhere, and these signs is open,
and nonempty for high powers,
as follows.
We treat $T$, with $M=\mathcal A^m$; for $V$ replace $m$, $D^{-1}$, $r_P$ by $n$ (where
$N_0=\mathcal A^n$), $D^{-1}(H)$, $v_P$. Signs of sections of $M^2/D$ are read in $D^{-1}$, since $M^2$
is a square. Let $\Theta$ be the reduced divisor of the chosen real zeros, $\sigma_\Theta$ its section.
Read in a frame continuous across $H$, the signs fixed above change exactly at $\Theta$ (the jumps at
the markings come from the frame), so gluing by a partition of unity gives a continuous section
$\tau$ of $D^{-1}$ over $C(\R)$ with simple zeros exactly at $\Theta$ and these signs, of the sign of
$r_P$ near each real marking. Put $J=D^{-1}(-2H-\Theta)$, so that $s^2\sigma_\Theta$ maps
$\mathcal A^{2m}J$ into $M^2/D$. As $\tau/\sigma_\Theta$ has no real zeros and $s^2$ is a nonnegative
section of the square line $\OO(2H)$ vanishing only on $H$, there is a continuous nowhere vanishing
section $g$ of $J$ over $C(\R)$ with $s^2\sigma_\Theta g$ a nonnegative multiple of $\tau$; in
particular, near each real marking $P$, $s^2\sigma_\Theta g$ has the sign of $r_P$ in a local frame, as
$T$ must have there. Let $b=\sum_ix_i^2$, $(x_i)$ a basis of $H^0(C,\mathcal A)$, positive on
$C(\R)$ as $\mathcal A$ is very ample. The functions $F/b^j$, $F\in H^0(C,\mathcal A^{2j})$, form an
algebra containing the constants and the $x_ix_{i'}/b$, which separate points, hence dense in the
continuous functions on $C(\R)$ (Stone--Weierstrass). Writing $g$, by a partition of unity, as a
combination with continuous coefficients of sections of $\mathcal A^{2j_0}J$ (globally generated for $j_0$ large) divided by
$b^{j_0}$, we find for all $m$ beyond a bound some $F\in H^0(C,\mathcal A^{2m}J)$ with
$|F/b^m-g|<|g|/2$ on $C(\R)$, so $F$ has no real zeros and the signs of $g$. Let
$T_0\in H^0(C,M^2/D)$ have the values $r_P$ (Serre vanishing) and $T=T_0+\lambda s^2\sigma_\Theta F$,
$\lambda>0$. On fixed neighbourhoods of the real markings where $T_0$ and $\tau$ are nonzero of
the same sign, $T$ has that sign for every $\lambda$. On fixed small intervals about the points of
$\Theta$, where $s^2\sigma_\Theta F$ has derivative bounded away from zero in a local frame, $T$ has for
$\lambda$ large derivative of fixed sign and opposite signs at the ends: one simple zero in each.
On the rest of $C(\R)$, $s^2\sigma_\Theta F$ is bounded away from zero, so for $\lambda$ large $T$ has no
zero there and the sign of $\tau$.
The Zariski open set is dense, since it is nonempty by first-jet interpolation.
\end{proof}

A line bundle on a real curve is called \emph{orientable} on a union of components of its real
locus if its restriction there is topologically trivial (compare \cite[(2.14)]{Benoist}).

\begin{lemma}\label{lem:ct-real-det}
At a real place, if $(T,V)$ satisfies conditions~1 and~2 and has simple disjoint zero divisors,
$Z_{k_v}$ carries a $\rho^*\mathscr G$-twisted bundle of rank two with determinant $D_Z$. At a
complex place this holds for every pair.
\end{lemma}

\begin{proof}
An oval here means a connected component of $Z(\R)$; call it
\emph{split} if the pulled-back Brauer class evaluates to zero
on it, and nonsplit otherwise. Tensoring by the
line of one real point, or by its inverse, toggles orientability
on its oval: a local parameter changes sign across the point.
The value of the Brauer class on $Z(\R)$ is locally constant, equal to that downstairs off the
branch points, so by the sign conditions it is nonzero exactly on the ovals over the small
intervals of condition~2, each meeting $R_H$ (reduced, over $H$) and $R_T$ once. Indeed on each small positive interval in the definite locus
the two sheets join at the two simple branch points to give
one nonsplit oval. The pullback of $MA_0$ from that interval
is topologically trivial. Since $\rho^*\mathcal I=\OO_Z(R_H)$,
$D_Z=\pi_C^*(MA_0)(R_H-R_T)$, where $\pi_C\colon Z\to C$
is the ordinary map; the two single real points change
orientation twice, so $D_Z$ is orientable there. A generic twisted two-space exists (it splits over $\mathbf C(C)$); extend it, as
in \cref{lem:ct-balanced}, to $E'$ of rank two on $\mathscr G$, with trivial inertia at
inactive and nonreal markings and induced from $\mathbf C$ at active ones. Then $\det E'$
descends off the active markings, which the nonsplit ovals avoid, so $\Delta=D_Z\otimes
\det(\rho^*E')^{-1}$ is orientable on the nonsplit ovals, since the determinant factor also comes from their intervals. Let $\Pi$ be the sum of one point on each split oval where $\Delta$ is nonorientable (zero if none). Then $\Delta(-\Pi)$ is
orientable on every component of $Z(\R)$, so it has a continuous nowhere vanishing section $\mu$
over $Z(\R)$. If $Z(\R)=\varnothing$, one simply takes a nonzero section for
large $j$ in the construction below. With $b_Z>0$ a sum of squares of coordinates for a very ample line $\mathcal A_Z$ on
$Z$, the Stone--Weierstrass argument of the proof of \cref{lem:ct-real-sections}, run on $Z$,
gives for large $j$ a section $F_Z$ of $\Delta(-\Pi)\otimes\mathcal A_Z^{2j}$ with
$|F_Z/b_Z^j-\mu|<|\mu|/2$ on $Z(\R)$, hence with no real zeros; with $\Sigma_1=\divisor F_Z$ and
$\Sigma_0=\divisor b_Z^j$ this
gives $\Delta(-\Pi)\cong\OO_Z(\Sigma_1-\Sigma_0)$, where $\Sigma_0,\Sigma_1$ have no real points. Thus $\Delta$ is represented by $\Pi+\Sigma_1-\Sigma_0$. Its support splits the class (split
ovals for $\Pi$, complex residue fields otherwise), and elementary modifications for this full
signed divisor (\cref{prop:ct-marked}) give
determinant $D_Z$. Where the Brauer class vanishes, as at complex places (Tsen), a twisted line
$\Lambda$ exists (\cref{ssec:twisted-lines}) and $\Lambda\oplus(\Lambda^\vee\otimes D_Z)$ has
determinant $D_Z$.
\end{proof}

\subsection{Proof of the first cover theorem for \texorpdfstring{$p=2$}{p = 2}}\label{sec:ct-global}

\begin{proof}[Proof of \cref{thm:first-cover} for $p=2$]
Fix the $r_P$ of \cref{lem:ct-marked-values}, with signs and $v_P$ as in
\cref{lem:ct-real-sections}, and add to the set $S$ of its proof the places where some $r_P$
or $v_P$ is not a unit. Choose a
finite $v_0\notin S$ split in all $K_P(\sqrt{u_P})$ (Chebotarev); then $\beta_{k_{v_0}}=0$, since $\beta$
extends by purity over the smooth proper model over $\OO_{k_{v_0}}$, whose Brauer group vanishes
\cite[Theorem~10.3.1(ii)]{CTS21}. Choose $M$ above the first thresholds of
\cref{prop:ct-spectral} at the finite $v\in S$ and above the
threshold for $M$ of \cref{lem:ct-real-sections}, then $\phi_v$, then $N_0$ above the
second thresholds and those of \cref{lem:ct-real-sections}, with
$\deg H+\deg(T)_0+\deg(V)_0>4$ so that $Z$ has positive genus (Riemann--Hurwitz).
\cref{prop:ct-local} and \cref{lem:ct-real-sections}, \cref{lem:ct-real-det}
give nonempty open sets of pairs \eqref{eq:ct-sections} at the places of $S$ whose covers carry
twisted bundles of rank two with determinant $D_Z$. Starting from an interpolant integral over
$\OO_{k,S\cup\{v_0\}}$ (relative Serre vanishing), strong approximation off $v_0$ in
$H^0(C,M^2(-H)/D)\times H^0(C,N_0^2/D)$ gives one pair in all these open sets and integral
outside $S\cup\{v_0\}$. Its zero divisors are simple and disjoint, so $Z$ is smooth, projective,
and geometrically integral, and $\beta_{k(Z)}$ extends over $Z$ as the Brauer image of
$\rho^*\mathscr G$. (If $H=\varnothing$, there are no marked values to prescribe.)
For finite $v\notin S\cup\{v_0\}$ let $\mathcal Z$ be a regular proper model
dominating the double cover \eqref{eq:ct-cover} of the smooth model of $C$ over $\OO_{k_v}$; it
exists by Lipman's theorem \cite[Tag~0BGP]{Stacks}, as condition~(4) there holds for excellent
schemes. At a vertical divisor $\Gamma$
of $\mathcal Z$ centred off the closure of $H$, $\beta$ is unramified. Otherwise the centre is on
one branch of the closure of $H$, with equation $s$; for a unit $u$ lifting $u_P$, $\beta-(u,s)$
is unramified there, and as $T,V$ are units at $\Gamma$, $\xi^2=-sTV$ gives $s$ even valuation,
so $(u,s)$ is unramified at $\Gamma$. By purity $\beta_{k(Z)}$ extends over $\mathcal Z$, whose
Brauer group vanishes \cite[Theorem~10.3.1(ii)]{CTS21}. So $\beta_{k_v(Z)}=0$ for all finite
$v\notin S$, and the end of the proof of \cref{lem:ct-real-det} gives a bundle of
determinant $D_Z$ there.
The gerbe $\rho^*\mathscr G$ is geometrically zero: by \cref{lem:ct-lift}(b) if
$H\ne\varnothing$, and since pullback of degree two kills $H^2(C_{\kbar},\mu_2)=\Z/2$ otherwise.
As $\deg(T)_0=2\deg M-\deg D$, $\deg D=2g(C)-2+\deg H$ and $\rho^*\mathcal I=\OO_Z(R_H)$, we have
$\deg D_Z\equiv\deg H-\deg(T)_0\equiv0\pmod2$, so the Kummer class $\delta(D_Z)$ is geometrically
zero too. Put $\gamma=[\rho^*\mathscr G]-\delta(D_Z)\in H^2(Z,\mu_2)$. Tensoring by the inverse
tautological twisted line of $\delta(D_Z)$ divides determinants by $D_Z$ and keeps Brauer images.
Hence, for the double cover $Z\to C$, with $Z$ of positive genus: (i) the Brauer image of
$\gamma$ restricts to $\beta_{k(Z)}$; (ii) $\gamma_{\kbar}=0$; (iii) at every place there is a
$\gamma_{k_v}$-twisted bundle of rank two with trivial determinant.
\end{proof}

\bibliographystyle{alpha}

\end{document}